%% file: paper.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,longtable,enumitem,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link]{hyperref}
\hypersetup{pdftitle={Which Step Broke the Agent? What We Can Still Say When the Log or the Randomness Changes},pdfauthor={Ryan Saklad}}
\newtheoremstyle{result}{6pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}{\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{text}{6pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}{}{}{\bfseries}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{text}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lean}[1]{\texttt{\small #1}}
\renewcommand{\_}{\textunderscore\allowbreak}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}

\setlist{itemsep=1pt,topsep=3pt,parsep=1pt}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.6ex plus -.8ex minus -.2ex}{1.4ex plus .2ex}{\normalfont\Large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.2ex plus -.7ex minus -.2ex}{1ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.6ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\newcommand{\Rcal}{\mathcal R}
\newcommand{\F}{\mathcal F}
\newcommand{\low}{\operatorname{low}}
\newcommand{\high}{\operatorname{high}}
\newcommand{\dd}{\mathbin{\oplus}}
\newcommand{\Force}{\operatorname{Force}}
\newcommand{\Can}{\operatorname{Can}}
\newcommand{\Pass}{\operatorname{Pass}}
\newcommand{\Ok}{\operatorname{Ok}}
\newcommand{\Win}{\operatorname{Win}}
\title{\vspace{-1cm}Which Step Broke the Agent?\\[4pt]\large What We Can Still Say When the Log or the Randomness Changes}
\author{Ryan Saklad}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
\noindent
A tool call failed. If one more intermediate decision is logged and may be held fixed, another step can count as the cause, even if every intervention on the original steps still gives the same answer. Two samplers that agree on every rerun can also disagree about whether changing a step would have saved the run. For an agent whose next-step probabilities are known, we give an exact test for which verdicts survive both choices. For each of the three Halpern--Pearl definitions, a single step can be a certain cause, but no step before the outcome can be cleared for good. A group of two or more can never be certain to form a minimal cause. Yet it can be certain that at least one member is to blame. The groups for which this is certain determine exactly which lists of blamed steps can occur. The test works backward over all possible histories, whose number can grow exponentially with the length of the run. We show how to report the remaining uncertainty, how to sample the lost randomness, and how paired evaluations find inputs that no number of fresh reruns would reveal.
\end{abstract}

\input{core}
\input{practice}

\appendix
\input{models}
\input{joint}
\input{range}
\input{interval}
\input{recovery}
\input{parents}
\input{populations}
\input{cost}
\input{stable}
\input{combine}
\input{credit}
\input{pairing}
\input{other}
\input{declare}
\input{verification}
\clearpage
\input{experiment}

\section*{Use of AI}

Most of the arguments, the Lean proofs, the programs, the literature search and the text were produced with AI systems (Claude and OpenAI Codex) under the author's direction. Lean checks the proofs of the theorems that Appendix~\ref{app:lean} names. It does not check that a Lean statement says what the text says, or that a cited work says what we report. AI systems made these two comparisons, too. An automated review of the formalization suggested the example with countably many switches in Appendix~\ref{sec:models}. Some cited works were seen only in part or through other papers, as Appendix~\ref{sec:related} says. The author is responsible for the whole content. This preprint has not been peer reviewed.

\end{document}

%% file: core.tex
\section{The request, the certificate and the answer}\label{sec:intro}

An agent calls a tool. Its trace has three bits. Did the agent request review ($A$)? Did the tool return a certificate ($B$)? Was its answer usable ($C$)? The run we are investigating was $000$. The system accepts an answer exactly when it is usable and certified, so this run failed.

\paragraph{One more field.}
The engineer who wrote the checker explains that it runs when review is requested or a usable answer arrives. She shows us a fourth field, $L$, which says that the review ran and rejected the answer. We can now write the same decision in two ways.
\[
\begin{array}{rll}
\text{From the three bits} && Y=B\land C,\\
\text{Through the checker} & L=(A\lor C)\land\neg(B\land C),&
    Y=(A\lor C)\land\neg L .
\end{array}
\]
Try any three inputs. If $B=C=1$, review runs and accepts. In every other case, review either rejects or never runs. Thus the two descriptions agree on every test of the old inputs. Even forcing several of them at once will never distinguish the descriptions.

Now ask which steps caused the failure. One widely used test allows us to change some steps and hold others at their recorded values. Suppose first that changing any bit leaves the other two alone. With only three bits, both $B$ and $C$ must change for the system to accept. With the checker in the model, hold $L$ at its actual value, zero. Changing $A$ alone now suffices. An omission that used to be irrelevant has become a cause.

\paragraph{What the log means.}
A passive copy of $L$ cannot do this. The test through the checker treats $L$ as a decision on the path to the outcome that the auditor can hold fixed. Holding it fixed while changing the request asks what would happen if a review were triggered but rejection suppressed. Whether to allow that intervention is a choice about the audit. A better record makes the choice visible.

\paragraph{The same failure on two engines.}
Suppose each step tosses a fresh fair coin. The first engine returns the coin at every step. The second does the same, except that it complements the two later coins whenever $A=1$. At every history the next bit is fair on both engines. For the recorded run $000$, all the coins had to be zero on either engine.

Change only the request to $1$. With fresh coins the chance of success is $1/4$ on both engines. With the original coins the first engine gives $100$ and the second $111$. On one the change certainly fails. On the other it certainly succeeds. No experiment that draws a fresh coin for every answer can tell us which engine we have.

\section{Three questions to separate}\label{sec:questions}

Here and below a \emph{refinement} adds variables while preserving the old outputs under every intervention on old variables, for each fixed choice of the randomness. It can give an existing step a more detailed mechanism. A \emph{replay} keeps the original random draws. A \emph{rerun} uses fresh draws after the change. The table asks what can vary when we keep all the rerun probabilities fixed.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}Xcc@{}}
\toprule
Question about an old step &
\shortstack{Can a refinement\\change it?} &
\shortstack{Can the choice of\\sampler change it?}\\
\midrule
Is this step by itself an actual cause of failure? & Yes & Yes\\
Would this particular edit alone have saved the run on replay? & No & Yes\\
How often does a fresh rerun after the edit succeed? & No & No\\
\bottomrule
\end{tabularx}
\end{center}

A yes in this table means that a change is possible. The last two rows refer to the same specified edit, with every other step free. The first row allows a search over holds and further changes. Settings with which a group passes one of the tests below are called a \emph{witness}. A particular failure can have a certain cause. Suppose a final step sent the answer and could instead have requested a review that always repairs it. That step is a cause in every refinement on every compatible engine. Grading a specified edited transcript with every other token held fixed also gives an unambiguous answer.

\paragraph{Three tests of actual cause.}
A group must pass a test, and no proper subset may pass. A single step qualifies if it passes alone. We always leave the outcome itself free. The following are the Halpern--Pearl tests for the failure of a binary outcome \cite{hp01,hp05,halpern15}.

\begin{itemize}[leftmargin=1.5em]
\item \emph{Modified.} Change the group. You may hold other variables at their actual values. Can the run succeed?
\item \emph{Original.} You may set other variables to chosen values as a contingency. The change must then succeed. Put the group back, keeping the contingency. Failure must return even if any further variables are restored to their actual values.
\item \emph{Updated.} The restoration test must also pass with any subset of the contingency in force, including the empty subset.
\end{itemize}

Apply these rules to the first engine on $000$. The entries below list all minimal causes made solely of the three old steps.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Test & Three bits or a passive log & Decision through $L$\\
\midrule
Modified & $\{B,C\}$ & $\{A\},\ \{C\}$\\
Original or updated & $\{B\},\ \{C\}$ & $\{A\},\ \{C\}$\\
\bottomrule
\end{tabular}
\end{center}

Why does $B$ disappear? In the first description, set $C=1$ and the decision turns on $B$. In the second, any successful change of $B$ requires review to be triggered. If the contingency sets $L$, the decision cannot depend on $B$. Otherwise restore $B$ to zero and hold $L$ at zero. Review is still triggered and the run succeeds, violating the restoration test. This is why the two older lists exchange $B$ for $A$.

On the second engine $A$ alone passes even in the first description, with no holds. Together with the table above this proves both yes entries in the first row. The two replays of the request prove the remaining yes. Refinement preserves the result of an old edit at every choice of the coins, hence also its average over coins fitting the run. Fresh draws use only the specified probabilities. This proves all entries ``No'' in the table of Section~\ref{sec:questions}. Appendix~\ref{app:joint} gives the general argument.

\paragraph{What was known.}
Verdicts about actual causes are known to change when variables are added \cite{hh10,halpern16stab,gallow21}. Our refinements are Halpern's conservative extensions \cite{halpern16stab}. He proved that a step that passes the modified test alone keeps doing so in every refinement \cite[Theorem~4.4.2]{halpern16}. It is also known that fresh runs leave the replay open \cite{triantafyllou2022}, and in which interval the result of one replay lies \cite{lally2026,zhousun2026}. We let the model and the sampler vary together. We found no earlier exact test for this, and no earlier description of all possible lists of blamed steps. Appendices~\ref{app:closest} and~\ref{sec:related} compare our results with the closest works.

\section{Which verdicts are final?}\label{sec:certificates}

Write the failed run as $s=(s_1,\ldots,s_T)$. A step can be a token, an action or a tool reply. The finite alphabet has at least two values. At every history $h$ we know the probabilities $K(b\mid h)$ of the next answer, including at histories reached only after a forced edit. The outcome $g(s)$ is zero for failure and one for success.

A \emph{compatible sampler}, or \emph{engine}, computes the next answer from the complete history and one fresh random input for this step. It has the stated probabilities at each history. The random inputs of different steps are independent unless we say otherwise. On replay the same random input serves the same step, even if its history changes. We assume that the recorded path has positive probability. The answer that the sampler gives by itself, without an intervention at this step, is the \emph{natural} answer. After a prefix of the recorded run, a \emph{factual} prefix, it must be the recorded token. After any other history it can be any token of positive probability. An intervention may force any token.

In a fixed model, a verdict is \emph{certain} if it holds almost surely given the recorded run under every compatible sampler. It is \emph{final} if it is certain in every refinement. The original model has one variable per step and a final outcome. Refinements may add intervenable variables, as the checker did. Their equations may depend on the random inputs. The test below uses only the original model.

\paragraph{One step.}
At a complete history mark success true and failure false. Work backward. At a prefix before step $r$, there are two ways to get a true mark.
\begin{enumerate}[leftmargin=1.7em]
\item Holding the recorded token $s_r$ leads to a true child.
\item Every possible natural answer leads to a true child.
\end{enumerate}
Call this mark $\Force(h)$. For a second mark $\Can(h)$, replace \emph{every} by \emph{some}. A child $hb$ is the history formed by appending $b$ to $h$.

\begin{theorem}[One step]\label{thm:single-joint}
For all three definitions, step $t$ is a final yes exactly when
\[
              \Force(s_{<t}a) \quad\text{for some } a\ne s_t .
\]
No step before the outcome is a final no. In the original model alone, the modified test gives a certain no exactly when no such changed child has the mark $\Can$. If neither mark decides the verdict in the original model, one compatible sampler gives each answer there positive conditional probability.
\end{theorem}

One backward pass gives both marks for every step. It can be a large pass, since the number of histories can grow exponentially in the length of the run. A witness may depend on the \emph{hidden answers}, those that the sampler would have given at histories that the run did not reach. A final yes does not promise one list of holds that would work on every replay.

In the example, changing $A$ reaches $1$. From there, $B$ might be zero and holding it also gives zero. We cannot force success. It is possible, since $B=C=1$ can occur. For $B$ alone the modified test in the original model is open as well. For $C$ alone it gives a certain no because the earlier $B$ is zero. The extra gate turns that last no into a yes. Such gates are mathematical constructions. Whether a given one describes something real, and could really have been held fixed, is a separate question. If the outcome is graded from the transcript alone, some steps can be excluded for good as modified causes on their own (Theorem~\ref{thm:honest}).

\paragraph{Groups.}
Let $D$ be a nonempty set of $m$ proposed steps. The question is whether $D$ itself is a minimal cause. A positive answer is stronger than saying that its members occur in some cause. Give the auditor a budget $k$ of edits in $D$. A hold costs nothing. So does a natural continuation, even if the natural answer at the new history differs from the recorded one.

At a complete path put $F_D(h,k)=g(h)$. Otherwise, with step $r$ next, mark $F_D(h,k)$ true if at least one of the following holds.
\begin{enumerate}[leftmargin=1.7em]
\item $F_D(hs_r,k)$ holds.
\item $r\in D$, $k>0$ and $F_D(hb,k-1)$ holds for some token $b$.
\item $F_D(hb,k)$ holds for every possible natural answer $b$.
\end{enumerate}
Write $F_D(k)=F_D(\emptyset,k)$. The mark $\Force$ is the case with no edits left.

\begin{theorem}[Every group]\label{thm:joint}
For $m=1$ the final yes test is $F_D(1)$ in all three definitions. For $m\ge2$ a group is never a final yes. Its final no test is
\[
\begin{array}{lll}
\text{Modified} & F_D(m-1) & \text{a proper subset must pass},\\
\text{Updated} & F_D(m) & \text{the group must pass},\\
\text{Original} & \text{always} & \text{only singletons can be causes}.
\end{array}
\]
In the first two rows, passing refers to the modified test before refinement. The passing subset may vary with the hidden answers. If neither verdict is final, one compatible sampler gives each answer positive conditional probability, each in a suitable refinement.
\end{theorem}

\paragraph{Why one table suffices.}
Imagine filling in the answer the sampler would give at every possible history on this run. For any such table, a successful walk down the marked tree gives an ordinary witness. Just record the holds and edits used on that walk.

The harder direction is to make \emph{every} walk fail when the root is unmarked. The same history can be reached with different budgets. At each history choose a natural child that fails at the largest losing budget. Truth only increases with budget, so the same child defeats all smaller losing budgets too. The recurrence already rules out a rescue by holding or editing. The resulting single table defeats every plan. An implementation drawing its answers at distinct histories independently gives that whole table positive probability, even after conditioning on the observed run.

This proves the exact test for a passing subset of bounded size. The remaining step is a theorem about adding variables. A proper passing subset blocks minimality in every refinement under the modified test. Under the updated definition, a group that passes the modified test before refinement contains a singleton cause in each refinement. Conversely, when those obstructions are absent, the desired group and every outside singleton can be realized together. Appendix~\ref{app:joint} proves the combination and Appendix~\ref{sec:range} gives the full range of possible families.

\paragraph{What a report can still say.}
Count a step as \emph{blamed} if it belongs to any minimal cause, including one involving a new field. Call $D$ a \emph{certain group} if $F_D(|D|)$ holds. The next result explains the name.

\begin{corollary}[At least one of these]\label{cor:certain-group}
For each definition, $D$ is a certain group if and only if, for every compatible sampler and every refinement, $D$ contains a blamed step almost surely given the run.
\end{corollary}

These disjunctions describe every possible list of blamed steps. A list can occur exactly when it meets every certain group. It suffices to check that the omitted steps together are not a certain group. In our example $B$ and $C$ can always save the run together. The field $L$ gives the list $A,C$ on the first engine. Checking instead whether $B$ was supplied but the answer still failed gives $B$ alone on the same engine: take $L=B\land\neg C$ and $Y=B\land\neg L$.

\paragraph{An edit test without reruns.}
If an edit confined to $D$ gives an accepted transcript with every other token held fixed, $D$ is certain. The converse holds if at every step $r$ the recorded token $s_r$ stays possible after every history of length $r-1$. Otherwise a changed step can force later steps to change too. Appendix~\ref{app:joint} gives the proofs, the exact list and frequency tests, and the corresponding results for the NESS test, a definition that follows chains of causes.

\paragraph{From certainty to probability.}
Suppose a group can pass but need not. How small can its probability of passing be? Count the depths outside the group at which a history other than the recorded one permits two or more answers. At two such depths a single ordering of the answers attains the minimum (Theorem~\ref{thm:ind-quantile}). At three, deciding whether the minimum is at most a given bound is already NP-hard (Theorem~\ref{thm:ind-hard}). Yet for any fixed additive error we can still approximate it in polynomial time in the explicit tables at three such depths (Proposition~\ref{prop:ind-grid} and the calculation following it).

\section{How likely was a particular repair to work?}\label{sec:replay-main}

The verdicts above allow the auditor to hold variables fixed. An engineer considering a single patch may instead want every other step to run freely. Let $b_t(a)$ be the chance that changing $s_t$ to $a$ would save the run on replay. We average over the missing randomness conditional on this run. The appendices call this chance the \emph{blame} of the change. It is not one of the verdicts of Section~\ref{sec:certificates}.

\paragraph{What the reruns settle.}
At step $r>t$ let $\alpha_r=K(s_r\mid s_{<r})$. Exactly a fraction $\alpha_r$ of the random inputs give the recorded token. On exactly these random inputs the answer at a new history $h$ can follow any part of the law $K(\cdot\mid h)$ that has mass $\alpha_r$. To get the least possible chance of repair, work backward from the success bit and average the worst fraction $\alpha_r$ at every step, splitting a token's mass if necessary. For the greatest chance average the best fraction. In the example each fraction is one half, so the interval for changing $A$ is $[0,1]$.

The interval for a complete record is known in much greater generality. So is the fact that one sampler can realize any choice of points in the intervals of all single edits \cite{lally2026,zhousun2026}. Theorem~\ref{thm:step} states both for full histories. After two different edits of one run, no history is common. So one edit is at least as good as another under every sampler exactly if the lower end of its interval is at least the upper end of the other's. For edits of two different runs this argument fails. After the edits both can reach the same history, and there one sampler has to serve both (Appendix~\ref{sec:many}). Table~\ref{tab:needs} in Appendix~\ref{sec:practice} lists what the probabilities settle for each kind of question about a change.

\paragraph{When steps share randomness.}
Consider a different three-bit task. Accept if $A=B=1$ and observe $000$. Every bit is fair except that $B$ is one with probability $3/4$ after $A=1$. Changing $A$ succeeds in $3/4$ of fresh reruns. With independent draws across steps it would have saved this run with probability at least $1/2$. With shared randomness the lower bound is zero. Let $B_1$ be the reply after $A=1$, let $B_0$ be the reply after $A=0$, and let $C_{00}$ be the answer after $00$. Let $B_1$ be zero exactly when $B_0$ and $C_{00}$ are both zero. No single run reads all three, so no rerun notices the link, even with forced tokens. The same drop from $1/2$ to zero holds for the least probability of blaming $A$ across refinements. Theorem~\ref{thm:linked-paths} gives the exact calculation for groups too.

A different observation reveals the link. While the inputs are available, ask on the same run whether the second step would answer zero after $1$ and the third step would answer zero after $00$. Both answers are yes with probability $1/4$. With independent inputs this probability would be $1/8$. Appendix~\ref{app:linked-tests} shows which collections of such questions suffice and how many independent repetitions one comparison needs.

\paragraph{How to bring back the run.}
Suppose the original sampler is available and will answer twice using a specified random input. For each $r>t$, draw fresh inputs at the original history until one returns $s_r$. Save that input. On the changed path, use the saved input with the newly computed history. Repeat the procedure independently for a second copy.

The retained draws have exactly the conditional law we need. They do not identify the historical draws. One copy takes $\sum_{r>t}1/\alpha_r$ draws on average. A recorded token of probability $10^{-5}$ contributes $100{,}000$ draws by itself. Store its random input if that cost matters. A copy serves every proposed change at $t$ or later. Averaging $N$ copies gives error less than $\varepsilon$ with probability at least $1-\delta$ for a fixed edit whenever
\[
                 N\ \ge\ \frac{\log(2/\delta)}{2\varepsilon^2}.
\]
Thus 738 copies suffice for five percentage points at 95\% confidence. If none of the $m$ later tokens of the run had a probability above $1-\frac1{3m}$, then in the worst case no method that pays for every fresh draw needs fewer draws, up to a constant factor at fixed confidence and for small $\varepsilon$ (Theorem~\ref{thm:price}).

For a given agent we can sometimes skip a step entirely. The test is whether using a fresh draw there leaves the expected result unchanged for every possible pairing at the other steps. All steps that pass this test can be skipped together. For each step that fails, some sampler requires order $1/\varepsilon^2$ trials there at fixed confidence, even if the other answers away from the recorded path are known (Proposition~\ref{prop:redraw}).

\section{Finding an input that always cancels on average}\label{sec:parents-main}

What should we record in the first place? Take the example of Janzing et al.\ \cite[eqs.~(22)--(23)]{janzing}. Consider one step with a binary input $X$ and a fair private bit $U$. Compare a tool returning $U$ with one returning $X\mathbin{\oplus}U$, where $\oplus$ denotes exclusive or. Every fresh experiment sees a fair answer at either setting. Yet on a fixed draw of $U$, changing $X$ always changes the second tool's answer. Paired evaluations detect this difference on the first try.

Whole runs show the same problem. Mahale \cite[Propositions~1 and~2]{mahale2026} gives a chain of four steps. If everything after the changed step is drawn afresh, a step that does nothing has the same average effect as the decisive step, on every run. If the old noise is kept, the idle step always has effect zero. But on some runs the decisive step has effect zero too, because its two paths to the outcome cancel. So one replay without a change does not show that a step does nothing, and we ask about all draws of the noise.

More generally, let a step have several inputs. Set them to values of our choice, and evaluate its mechanism repeatedly with one draw of its randomness. Call an input a \emph{functional parent} if two settings differing only there can change the answer on a positive fraction of draws. This asks which inputs the step uses. It does not say which inputs caused one observed failure.

Suppose there are $d$ binary inputs and at most $r$ parents, where $1\le r\le d$ and $r$ is known, and each parent is capable of changing the answer on at least a fraction $\gamma$ of the draws. If two settings disagree, split the differing positions in half and try the intermediate setting on the same draw. One half still has a disagreement. In at most $\lceil\log_2 d\rceil$ more evaluations we have a parent. Continue to explore that draw. It may be the only draw in a long time on which several other inputs matter.

At fixed confidence, or when $\gamma\le1/2$, the worst-case number of evaluations to find all the parents with error probability at most $\delta\le1/4$ is, up to constant factors,
\[
             \frac{2^r}{\gamma}\log\frac1\delta+r\log d .
\]
Appendix~\ref{app:parents} proves both bounds and gives a matching characterization for all parameters. In one step of an agent run, this tells us the cost of finding which earlier binary decisions feed that step, provided we can set them separately and restore the right randomness. If some intermediate inputs cannot be seen or set, this procedure can find an effect through a hidden link. It cannot tell us the link is direct.

There is also an exact result for missing or incorrect answers on one fixed draw. Suppose at most $r$ inputs matter on that draw. Read each available setting once. If up to $m$ settings are missing and up to $e$ answers are wrong, the inputs that matter are recoverable for every such pattern of errors and omissions exactly when $2e+m<2^{d-r}$ (Proposition~\ref{prop:read-errors}). This is a guarantee for the particular draw. Finding inputs that matter on other draws still requires sampling them.

%% file: practice.tex
\section{What to put in a failure report}\label{sec:practice-main}

Before the run, name the outcome, the steps that can be blamed and the decisions that an auditor may hold fixed. List passive logs separately. Save the random input of every step. If you save a seed instead, save its place in the random stream, the engine, its version and its settings, too, and check the replay (Appendices~\ref{sec:looks} and~\ref{sec:inexact}). After a failure, give the smallest certain groups first. Under each of them one can write: at least one of these steps is to blame, whatever is added to the log and whichever compatible engine was used. One successful edit with all other messages held fixed already gives such a group. For a particular edit, report how often fresh reruns succeed and, separately, the interval for the replay of this run. A repair that worked once shows that it can work. A list of failed repairs leaves all others open. To call something an actual cause, name the definition and give a witness. To exclude a step, say which refinements are allowed, since without such a limit no step before the outcome is ever cleared for good. One natural limit is that the outcome is graded from the transcript alone, so that no added variable feeds the grade directly. Then step $t$ is no modified cause on its own if no successful transcript starts with $s_{<t}a$ for any $a\ne s_t$ (Theorem~\ref{thm:honest}). Theorem~\ref{thm:honest-groups} treats larger causes. All this needs complete histories and the exact sets of possible tokens. Small errors in positive probabilities do not change the marks $\Force$ and $\Can$, but one token wrongly taken to be impossible can.

Appendices~\ref{sec:models}--\ref{sec:range} prove the results on groups and lists. Appendix~\ref{app:tools} reads three existing audit tools in these terms. For single repairs and their probabilities see Appendices~\ref{sec:one}, \ref{sec:revive}, \ref{sec:many} and~\ref{sec:cost-range}, for finding the inputs of a step Appendix~\ref{app:parents}, and for other rules Appendices~\ref{sec:unique}--\ref{sec:declare}. Appendix~\ref{app:lean} says what is checked in Lean. Appendix~\ref{app:illustrations} illustrates the distinction between a change of description and a change of sampler on recorded repairs and a constrained decoder.

%% file: models.tex
\section{Models, recordings and witnesses}\label{sec:models}

The same finite run can be viewed in two ways. The structural description treats the context as fixed and records the answers under interventions. The probabilistic description supplies the law of that context. The joint theorem uses both. In the more general structural results below, the variables need not represent successive tokens. Table~\ref{tab:words} lists words and symbols that several appendices use.

\begin{table}[!ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.2\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Word or symbol & Meaning\\
\midrule
sampler, engine & The rule that computes the next token from the history and the random input of the step. It is \emph{compatible} with the kernel $K$ if, after every history $h$, this token has the law $K(\cdot\mid h)$.\\
\addlinespace[2pt]
noise, random input & What the sampler reads at a step besides the history.\\
\addlinespace[2pt]
replay, rerun & Both continue a run after a change, a replay with the old noise and a rerun with fresh noise.\\
\addlinespace[2pt]
refinement & A model with further variables that agrees with the old one under every intervention on the old variables (Definition~\ref{def:refinement}).\\
\addlinespace[2pt]
blamed, blame & A step is \emph{blamed} if it belongs to some minimal cause. The \emph{blame} of a change is a number, the chance that it would have saved the run on replay (Definition~\ref{def:blame}).\\
\addlinespace[2pt]
certain, final & A verdict about one model is \emph{certain} if, given the run, it holds almost surely under every compatible sampler. It is \emph{final} if it is certain in every refinement. Where only models matter, as in Appendix~\ref{sec:final}, final means the same in every refinement.\\
\addlinespace[2pt]
list, family & The set of all blamed steps, and the set of all minimal causes.\\
\addlinespace[2pt]
natural answer & The token that the sampler gives at a history if nobody sets or holds the step.\\
\addlinespace[2pt]
$\Force$, $\Can$, $F_D(h,k)$, $E_D(h,k)$ & The marks of Section~\ref{sec:certificates} and, for $E_D$, of Appendix~\ref{app:joint}. $E_D$ has \emph{some} natural answer where $F_D$ has \emph{every} natural answer.\\
\addlinespace[2pt]
$\mathcal U_s$ & The tables of natural answers that can occur when the run is $s$ (Appendix~\ref{app:joint}).\\
\addlinespace[2pt]
$V(h)$, $\alpha_r$ & The expected outcome of a fresh continuation from $h$, and the probability of the recorded token of step $r$.\\
\addlinespace[2pt]
$L(h)$, $H(h)$ & The least and the greatest blame of a change that leads to the history $h$ (Appendix~\ref{sec:one}).\\
\bottomrule
\end{tabularx}
\caption{Words and symbols.}
\label{tab:words}
\end{table}

\subsection{The structural description}

\begin{definition}[Model]\label{def:model}
A \emph{model} has a set of variables, each with a set of values and a rank in $\{0,1,2,\dots\}$. In each \emph{context} $u$, variable $i$ is computed by an equation from the values of variables of smaller rank. An \emph{intervention} $d$ sets some variables to chosen values. The other variables follow their equations. We write $M_u[d]$ for the resulting assignment, and $a=M_u[\,]$ for the \emph{actual} one, where nothing is set.
\end{definition}

The context settles what the model does not explain, such as that both switches are on. The sets of variables, values and contexts may be infinite. Each variable has a finite rank but may read infinitely many lower-ranked variables. The \emph{support} of an intervention consists of all variables it sets, including those it holds at their actual values.

\begin{lemma}[Holding]\label{lem:hold}
Let $p=M_u[d]$. If we also set each variable $i$ in any set $H$ to $p_i$, the resulting assignment is still $p$.
\end{lemma}
\begin{proof}
Induct on rank. A variable set by $d$ or in $H$ receives its value in $p$. Every other variable reads the same inputs as under $d$ by the induction hypothesis. This proves the assertion for all variables at that rank at once.
\end{proof}

\begin{definition}[Refinement]\label{def:refinement}
A model $N$ \emph{refines} $M$ if it contains the variables of $M$ and, in every context, each intervention on them gives them the same values in both models when the added variables are left free. A \emph{finite refinement} adds finitely many variables. It places no finiteness condition on their value sets or on the contexts.
\end{definition}

We assume that there are always unused names for added variables. Halpern calls a refinement a conservative extension \cite[Definition~4.1]{halpern16stab}, \cite[Definition~4.2.1]{halpern16}.

\begin{lemma}[Projection]\label{lem:proj}
Let $N$ be a model and let $P$ be any set of its variables. There is a model with exactly the variables $P$ that $N$ refines. We call it the \emph{projection} of $N$ to $P$.
\end{lemma}
\begin{proof}
Substitute out the other variables. For $i\in P$, the new equation takes values for the members of $P$ before $i$, sets those variables to these values in $N$, lets the rest of $N$ run, and returns the value of $i$. Now fix an intervention $d$ on variables in $P$ and go through $P$ by rank. If $i$ is set, both models give it the set value. If not, the variables of $P$ before $i$ have the same values in both models by induction. The new equation sets them to exactly the values they have under $d$ in $N$. By Lemma~\ref{lem:hold} this does not change $i$.
\end{proof}

This operation is often called marginalization, and is known to preserve interventions for a wider class of models \cite{bongers21}.

\begin{definition}[Modified Halpern--Pearl cause \cite{halpern15}]\label{def:hp}
Let $E$ be an event that holds actually. A group of variables $C$ \emph{passes} for $E$ if $E$ fails under some intervention that sets the members of $C$ to any values and holds some other variables at their actual values. A \emph{cause} of $E$ is a passing group none of whose proper subgroups passes. A group passes for a variable $y$, or causes $y$, if it does so for the event that $y$ has its actual value.
\end{definition}

For a variable outcome $y$ we require $y\notin C$. By Lemma~\ref{lem:hold} we may leave some members of $C$ free, since we could instead set them to the values they take under the intervention. Hence any larger admissible group also passes. The empty group cannot pass. A passing group keeps passing in every refinement because the old intervention still works. It may lose minimality when a smaller group starts passing.

\begin{definition}[Bystander]\label{def:bystander}
A variable $x$ is a \emph{bystander} for $y$ if it never makes a difference to $y$: whatever other variables are set, $y$ has the same value for every value to which $x$ is set, and also if $x$ is not set.
\end{definition}

\begin{samepage}
\begin{definition}[Original and updated versions \cite{hp01,hp05}]\label{def:old}
Let $y\notin C$. A \emph{contingency} for $C$ assigns values $w$ to a set $W$ disjoint from $C\cup\{y\}$ such that
\begin{enumerate}[label=(\roman*)]
\item $y$ differs from its actual value when $W$ is set to $w$ and the members of $C$ are set to suitable values, and
\item $y$ has its actual value whenever $W$ is set to $w$, the members of $C$ are set to their actual values, and any further variables are set to their actual values.
\end{enumerate}
In the original version, a group passes if it has a contingency. In the updated version, it passes if it has one for which (ii) also holds when only a part of $W$ is set to $w$ and the rest of $W$ is left alone. In both versions, a cause is a passing group none of whose proper subgroups passes.
\end{definition}
\end{samepage}

A group that passes in the sense of Definition~\ref{def:hp} also passes in both older versions. Take as $W$ the variables held at their actual values. In (ii) every variable set receives its actual value, even when we retain only a subset of $W$. Lemma~\ref{lem:hold} applies. Unless we specify a version, passing means the modified test.

\paragraph{Infinite models.}
Unless specified otherwise, $C$, the changes and holds, the contingency $W$ and the further holds in (ii) may all be infinite. Minimality tests every proper subset of $C$, and the updated test checks every subset of $W$. In the \emph{finite} version, $C$ and the support of every intervention, including each restoration, must be finite. The same restriction applies when testing proper subsets. A modified pass then extends to every larger finite group. The two readings agree whenever the model has finitely many variables.

For example, let $X=Y=0$ be constant equations. Add switches $B_i=0$ for $i\ge1$ and replace the outcome equation by $Y=X\land\bigwedge_{i\ge1} B_i$. This preserves all old interventions, since the switches stay off when left free. Setting all switches to one makes $X$ a cause under both older tests. Restoring $X$ to zero restores failure for every subset of the switches. Under the modified test $X$ and all the switches together form the unique minimal cause, since every input must change. No finite intervention leaving $Y$ free can turn it on.

This difference concerns a fixed refinement. Theorems~\ref{thm:single-joint} and~\ref{thm:joint} and Corollary~\ref{cor:certain-group} hold under either reading, both for arbitrary refinements and for finite ones (Appendix~\ref{app:finite-verdicts}).

\subsection{A lamp with two switches}

Two switches are on, and a lamp is lit when either one is on. Which switch caused the light? Turning off one switch leaves the lamp lit, so neither passes the \emph{but-for test}: it is false that but for this switch, the lamp would be dark.

Definitions of actual cause were developed to do better in such cases \cite{hp01,hp05,halpern15,halpern16}. The modified Halpern--Pearl definition says that the two switches cause the light together. Now describe the same lamp in more detail. Call the switches $A$ and $B$ and the lamp $Y$, and add one variable:
\[
\begin{array}{lll}
\text{original} & Y=A\lor B,\\
\text{first description} & H_1=B\land\lnot A, & Y=A\lor H_1,\\
\text{second description} & H_2=A\land\lnot B, & Y=B\lor H_2.
\end{array}
\]
In both descriptions, every way of setting $A$, $B$ and $Y$ has the same effect as before. But the definition also lets us hold an added variable at its actual value, which is $0$. In the first description, holding \mbox{$H_1=0$} and turning off $A$ makes the lamp dark, so $A$ alone is the cause. In the second, it is $B$ alone.

The two descriptions look like rivals. In the first one $B$ is the backup, and in the second one $A$ is. Yet one lamp can satisfy both. Let a log say which switches are on, with one entry for ``only $B$'', one for ``only $A$'' and one for ``both'', and let the lamp be lit when some entry is $1$:
\[
\text{full log}\qquad H_1=B\land\lnot A,\qquad H_2=A\land\lnot B,\qquad H_3=A\land B,\qquad Y=H_1\lor H_2\lor H_3.
\]
Here $H_2\lor H_3=A$, so if we leave out $H_2$ and $H_3$, the first description remains. And $H_1\lor H_3=B$, so if we leave out $H_1$ and $H_3$, the second one remains. Now each description is also the standard model of a cause with a backup. Textbooks blame the cause there and not the backup. Whoever agrees blames only $A$ in the first description and only $B$ in the second, and must change a verdict about this one lamp when more of it is described.

Changes of verdict are well known \cite{hh10,meliou10,halpern15,halpern16stab,gallow21,hu25}, and so are these models. Meliou et al.\ \cite[Section~3.2]{meliou10} give both descriptions, for two rocks thrown at a bottle. Hu \cite[Section~3.1]{hu25} gives both for one story. A poisoner holds back and a bodyguard has added an antidote. A proposed condition on good models cannot choose between the two. Halpern \cite[Example~3.6]{halpern15} gives the first one and the full log, for a forest fire with two causes. In his book he gives two more functions, each with two descriptions that disagree about one variable \cite[Examples~4.1.1 and~4.1.2]{halpern16}. He takes them for different stories. He does not say that one model can refine both descriptions, and we have not found anyone who does. Halpern and Hitchcock \cite[Section~4.1]{hh10} suggested that a model can be trusted once further variables stop changing its verdicts. They added that ``a more complete mathematical characterization'' of when verdicts remain stable would be worthwhile and had not yet been undertaken. We give one for all three versions of the Halpern--Pearl definition and for the NESS test, ask whether some other definition would do better, and show how little a verdict can say once it has stopped changing.

\subsection{Runs, samplers, reruns, replays}\label{sec:setting}

Let $A$ be a finite set of tokens. A token can be a word piece, an action or the reply of a tool. A \emph{run} is a sequence $s=(s_1,\dots,s_T)$ of tokens. We write $s_{<t}=(s_1,\dots,s_{t-1})$ and $s_{\le t}=(s_1,\dots,s_t)$, and $ha$ for the history $h$ followed by the token $a$. After the history $h$ the agent draws its next token from a law $K(\cdot\mid h)$. We call $K$ the \emph{kernel}. The \emph{outcome} $g(s)$ is a number for every complete run. In most examples it is $1$ for success and $0$ for failure. Let $V(h)$ be the expected outcome when the agent continues from the history $h$. So $V(s)=g(s)$ for a complete run, and $V(\emptyset)$ is the expected outcome before the first step.

A \emph{sampler} says how the agent draws. Step $t$ has a random input $U_t$, its \emph{noise}. The noises of different steps are independent unless stated otherwise. Proposition~\ref{prop:linked} gives exact numerical bounds under a weaker condition. After the history $h$ the agent answers $f(h,U_t)$, and for every $h$ this answer has the law $K(\cdot\mid h)$. Many samplers have the same kernel. The \emph{inverse CDF} in Example~\ref{ex:opposite} lists the tokens in a fixed order and uses one uniform number. \emph{Gumbel-max} draws an independent exponential variable $E_a$ of rate one for every token and returns the token with the smallest $E_a/p_a$, where $p$ is the law it is asked for.

\paragraph{What reruns show.} An \emph{experiment} goes through the steps once. At each step it shows the agent a history of its choice, which may depend on everything seen so far, and reads the token. So it can let the agent run, overwrite tokens, or restart from an earlier point. Each noise is used once. Given what was seen before, the next token has the law $K(\cdot\mid h)$ for the history $h$ that is shown. So everything that such experiments reveal, repeated as often as we like, depends on the kernel only. We give reruns the best case and assume that $K$ is known.

\paragraph{What a replay shows.} A replay keeps the noise of a finished run, writes another token at one step, and computes the later tokens again. What it adds is the joint law of the answers that one step gives to different histories. We call this joint law the \emph{pairing}.

\begin{definition}[Blame]\label{def:blame}
Let $s$ be a run of positive probability, $t$ a step and $a\ne s_t$ a token. The \emph{blame} $b_t(a)$ is the expected outcome of the replay with $a$ at step $t$, given that the run was $s$.
\end{definition}

If $s$ failed and success counts $1$, the blame is the chance, given what was seen, that this change would have saved this run. It averages over the noises that fit the run. If the noise is known, a replay is one computation and there is no chance left.

\paragraph{May a replay keep the noise?} Some authors say no: what happens at random after a change belongs to a new course of events and has to be drawn again. Others keep what the change does not influence: the coin showed heads, so you would have won if you had bet on it. Beckers takes the first side. In a complete model, he argues, the answers of one mechanism to different inputs ``have to be mutually independent'' \cite[page~3]{beckers2025}, a rule he relates to conditional independence assumptions in \cite{dawid2000,robinsgreenland2000} (see his Sections~7.3.1--7.3.2). This rule leaves one value for every such question \cite[Theorem~3.7]{galhotra2024}, and a rule of Lin gives the same one \cite[Section~4.2]{lin2026}. For our question it is the rerun rate $V(h)$, where $h$ is the history after the change. The reason is short: if the answers to different histories are independent, the run says nothing about the answers that the replay asks for.

For an agent, independence depends on the sampling procedure. Giving every history its own independent random number makes the answers independent. Reusing one number at every history of that step can make them dependent. Galhotra and Halpern name this exception, a hidden input that acts for several settings \cite[page~2]{galhotra2024}. So whoever wants every later step drawn again needs only $V(h)$. Whoever wants to keep the noise needs the interval below, or the sampler, or the noise.

We call $b_t(a)$ the blame of a \emph{specified edit}. An actual-cause verdict permits a search over interventions and, depending on the version, holds or contingencies. A chronological credit, introduced in Appendix~\ref{sec:split}, is a signed change of expectation. These three answer different questions. The first is an expected outcome, the second a yes or a no, and the third a difference of expected outcomes. They also react differently when variables are added or another sampler is used.

%% file: joint.tex
\section{Proof of the joint classification}\label{app:joint}

The structural model and the sampler answer different parts of the question. We first fix the answers at every history. Then the structural model determines which interventions work. We next vary the answers within the support of the observed run. Finally we allow new variables to intervene on the way to the outcome.

\subsection{Which tables can occur?}

Take the finite alphabet $A$, kernel $K$ and failed run $s$ of Section~\ref{sec:certificates}. A \emph{response table} $u$ assigns a token $u(h)$ to every history of length less than $T$. The noise of a run supplies such a table by $u(h)=f(h,U_{|h|+1})$. In the unrefined model the endogenous variables are
\[
 X_r=u(X_1\cdots X_{r-1}),\qquad 1\le r\le T,\qquad
 Y=g(X_1\cdots X_T).
\]
The notation for actual assignments in Appendix~\ref{sec:models} becomes $(s,0)$ here. We do not expose the noise as an endogenous variable. The old equations see the random inputs only through this table. A refinement may also read the inputs themselves.

Let $\mathcal U_s$ be the set of tables with $K(u(h)\mid h)>0$ at every history and $u(s_{<r})=s_r$ for every $r$. Its definition constrains natural answers only. Holding $s_r$ after an altered prefix remains legal even if the new history gives $s_r$ probability zero.

\begin{lemma}[Conditional support]\label{lem:support}
For a property $P$ of a response table, the following are equivalent.
\begin{enumerate}[label=(\alph*)]
\item $P$ holds almost surely conditional on $s$ under every compatible sampler.
\item $P(u)$ holds for every $u\in\mathcal U_s$.
\end{enumerate}
One sampler suffices to witness all failures of (a). In particular if neither $P$ nor its negation is certain, each has positive posterior probability under that sampler.
\end{lemma}
\begin{proof}
A natural answer outside its support has probability zero. There are finitely many histories, so with probability one no such answer occurs anywhere in the table. Conditioning on a positive-probability record preserves this fact and fixes the factual answers. Conversely, use independent draws for the rows at each depth, bundling them into one random input at that depth. This implementation gives table $u$ probability $\prod_{|h|<T}K(u(h)\mid h)>0$ whenever $u\in\mathcal U_s$. Each such table produces $s$. Its conditional probability is its mass divided by the mass of $s$, hence positive.
\end{proof}

For a final verdict, fix the random inputs. The old equations are exactly those of the resulting table. Thus a conclusion valid at every legal table under every refinement holds almost surely, even when the new equations read the inputs themselves. Conversely, our witness refinements specify equations for all tables at once. Composing them with the map from inputs to tables preserves every old intervention at every input. A witness at one legal table then works on the entire event of drawing that table, which has positive conditional probability under the sampler of Lemma~\ref{lem:support}.

\begin{remark}[Shared randomness]\label{rem:shared}
Lemma~\ref{lem:support} needs only two features of the class of samplers. Every row gives a supported answer almost surely and the class contains the independent-row sampler. With a positive probability of the record these suffice for all the qualitative table tests, even if noise can be shared across steps. In particular they hold when all experiments along a single chain of histories have the prescribed laws, as in Proposition~\ref{prop:linked}. Numerical bounds can change. Row marginals alone do not guarantee the stated law of a fresh continuation.
\end{remark}

\subsection{Why passive fields do nothing}

\begin{proposition}[Passive recording]\label{prop:passive}
Suppose that after every intervention, including one on both old and new variables, the old part of the solution is the solution in the original model under the old part of the intervention. All three versions have exactly the same old-only causes of an old outcome in the two models.
\end{proposition}
\begin{proof}
For modified passing, restrict a witness to the old variables. Actual old values agree, so any old hold is still a hold. The new fields cannot affect the changed outcome. Conversely, leave all new fields free to lift a witness.

For either older definition restrict the contingency and the group values to the old variables. Every restoration of old variables is also a restoration in the larger model. For the updated definition, every subset of the restricted contingency is obtained by taking the corresponding subset in the larger model. In the other direction lift an old contingency leaving the new fields free. On every restoration, including a restoration of new variables, project to the old variables. The hypothesis gives the original solution there. This proves equivalence of passing in all three versions. Every subgroup of an old-only group is old-only, so minimality agrees too.
\end{proof}

If no new variable has an old descendant, the assumption follows by induction on rank. For an arbitrary refinement a weaker assertion suffices for the second and third rows of the table in Section~\ref{sec:questions}. For each tape, forcing just $X_t=a$ and leaving every new field free is an old intervention. Its structural solution is precisely the replay, by induction over the later steps. Its value, and hence its average conditional on $s$, agree across refinements. For a fresh suffix the sequence $b_{t+1},\ldots,b_T$ after $s_{<t}a$ has probability
\[
                \prod_{r>t} K(b_r\mid s_{<t}a b_{t+1}\cdots b_{r-1}).
\]
Both the law and the outcome on each path agree. Allowing an adaptive choice of history on each \emph{fresh} call does not distinguish compatible samplers either. Conditional on all past replies and the chosen history, the law of the next reply is its row of $K$. Induction gives equality of the entire observation law.

\subsection{Passing with a budget}

Fix the candidate group $D$. Let $P_u(h,k)$ follow the three rules for $F_D(h,k)$ in Section~\ref{sec:certificates}, replacing the universal natural branch with the one child $hu(h)$. Let $E_D(h,k)$ use an existential natural branch over the permitted answers. Thus $E_D$ differs from $F_D$ only in that quantifier. We call the walk down the tree that $P_u$ describes the \emph{play} at $u$.

\begin{lemma}[Recording a witness]\label{lem:path}
Let $u\in\mathcal U_s$. Then $P_u(\emptyset,k)$ holds if and only if some subset of $D$ of size at most $k$ passes the modified test in the original model at $u$.
\end{lemma}
\begin{proof}
One direction follows by walking down the tree with the intervention in force. A held step follows the recorded token, a free one follows its own recomputed prefix and a paid one takes the specified value. Each step occurs only once. Conversely choose a successful path. Set the paid steps to their path values and hold exactly those other steps that used the first rule. Leave the rest alone. Induction on the position shows that the solution follows the chosen path. This gives a single fixed intervention. No adaptation during its execution is needed. For the empty group the holding lemma excludes success, since $g(s)=0$.
\end{proof}

\begin{theorem}[Exact tests at every budget]\label{thm:budget}
The universal and existential marks satisfy
\[
\begin{split}
 F_D(k)&\ \Longleftrightarrow\ \forall u\in\mathcal U_s,\ P_u(\emptyset,k),\\
 E_D(\emptyset,k)&\ \Longleftrightarrow\ \exists u\in\mathcal U_s,\ P_u(\emptyset,k).
\end{split}
\]
In each right-hand side one can replace the play by the passing-subset condition in Lemma~\ref{lem:path}. The existential assertion is equivalent to positive conditional probability for some compatible sampler.
\end{theorem}
\begin{proof}
At every node and budget, backward induction gives $F_D(h,k)\Rightarrow P_u(h,k)\Rightarrow E_D(h,k)$. For the existential converse, follow a winning path, filling in the table at each natural response. No history is visited twice. Complete the unused rows arbitrarily within their supports, using the recorded answer at every factual prefix. This last restriction also applies to a natural answer on the chosen path. Ignoring it can produce a false positive even before any edit.

For the universal converse fix a starting budget $k$. Truth is increasing in remaining budget by induction on remaining length. At each history having a losing budget in $0,\ldots,k$, take the largest such budget $j$. A natural child loses at $j$ since the third rule failed. Put its token into the table. This is also a losing child at all smaller budgets. At other histories choose any permitted token. At a factual prefix the choice is forced, and the hold rule already implies that this choice loses if the node loses. The table belongs to $\mathcal U_s$.

Go backward again. Whenever $F_D(h,i)$ fails with $i\le k$, the hold child loses at $i$, all allowed paid children lose at $i-1$ if available, and the chosen natural child loses at $i$. By induction the same holds for $P_u$ on these children. Thus $P_u(h,i)$ fails. In particular one table defeats all witnesses from an unmarked root. Lemma~\ref{lem:support} converts these table assertions into the conditional statements.
\end{proof}

For a singleton $\{t\}$ the only possible path before $t$ follows the record. Paying for the actual token at $t$ also forces the run to finish as recorded, since holds alone cannot change it. Thus both tests reduce to looking for a changed child at $t$ and using the corresponding zero-budget test on its suffix. In a history tree the first different token is always remembered. Each suffix test is common to all $t$. With an explicitly listed tree each pass examines each child a constant number of times per budget, so two arrays of $m+1$ marks per history suffice for the group tests.

\subsection{If the sampler sees only part of the history}\label{app:view}

At each depth partition histories into visible states. Let $q(h)$ be a canonical representative, with $|q(h)|=|h|$, $q(q(h))=q(h)$ and $K(\cdot\mid q(h))=K(\cdot\mid h)$. A sampler restricted to this view returns the same token at $h$ and $q(h)$ for each fixed draw. This limits the randomness in the old step equations. We still ask that refinements preserve old interventions at every response table.

\begin{theorem}[Partial histories]\label{thm:view}
In Lemma~\ref{lem:support}, replace the class of samplers by those restricted to the view and the set of tables by
\[
     \mathcal U_s(q)=\{u\in\mathcal U_s:u(q(h))=u(h)\text{ for all }h\}.
\]
The equivalence and the single witnessing sampler still hold. Suppose further that the visible state determines the next state after each token and determines the final grade,
\[
 q(q(h)a)=q(ha)\quad(|h|<T),\qquad g(q(x))=g(x)\quad(|x|=T).
\]
Then Theorem~\ref{thm:budget} holds on the visible states. In the marks, the only possible natural answer at a history with $q(h)=q(s_{<r})$ is $s_r$. At every other history the possible natural answers are those in the support of its row.
\end{theorem}
\begin{proof}
The ties are necessary by construction. Starting from the full independent-row sampler, read the draw at $q(h)$ at every visit to $h$. This preserves the law, and each tied table of positive probability before this change is still produced whenever it was before. For a legal table the run is then $s$.

With the two additional assumptions the marks are constant within each visible state, by induction from the leaves. Every compatible table gives plays between the universal and the possible marks as before. At each representative take, if there is one, a possible natural answer whose child still loses at the largest losing budget of the universal test. Copy this response to every history in the same class. It defeats every smaller losing budget as well, so the proof of Theorem~\ref{thm:budget} applies. For the possible test choose the child that can win at the least budget permitting a natural win. It serves all larger budgets. Either choice respects the ties and the factual answers, as required.
\end{proof}

\paragraph{Why the additional assumptions matter.}
Let the record be $00$. After a first token of $1$ or $2$ the sampler sees one common state with possible replies $1,2$. Only $11$ and $22$ succeed. With full histories a table can answer $2$ after $1$ and $1$ after $2$. With the tie, every table has a successful one-step edit, although the edit depends on the draw. The grade distinguishes the two hidden prefixes.

\paragraph{An exact finite test for arbitrary views.}
One can enumerate the tied tables. Alternatively keep a set of reachable histories, each with its largest remaining budget, starting with $(\emptyset,k)$. Choose a single legal response for each visible state at the current depth and expand all reachable histories under holds, permitted edits and those responses. Discard smaller budgets for a repeated history. At depth $T$ test whether the set contains a success. Require a successful terminal test for every sequence of response vectors, or for some sequence, respectively. Induction shows that each layer records all attainable histories and their largest budgets. The vectors specify one table, since a state occurs at just one depth. Conversely every tied table supplies such vectors. Under the assumptions of Theorem~\ref{thm:view} the simpler mark calculation examines each visible transition only a constant number of times per budget. Without them the calculation for the possible test is still exact. For the certain test the sets above can be exponentially many, and by the next proposition no polynomial method exists unless P${}={}$NP.

\begin{proposition}[Arbitrary views]\label{prop:view-hard}
Let the partition into visible states be arbitrary, with $K(\cdot\mid q(h))=K(\cdot\mid h)$ only.
\begin{enumerate}[label=(\alph*)]
\item Some tied table in $\mathcal U_s(q)$ lets $D$ pass with at most $k$ edits if and only if the mark $E_D(\emptyset,k)$ holds, where in the marks $s_r$ is the sole possible natural response at every history with $q(h)=q(s_{<r})$.
\item Given the full probability and grade tables, the view, the record and $D$, it is NP-complete to decide whether $D$ fails to pass at some table in $\mathcal U_s(q)$. The horizon may be part of the input and the numbers may be binary or unary. This is so already for three steps, a group $D$ of one step, recorded tokens that are certain, and after every other history either one certain token or three equally likely ones.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) A play visits one history of each length, so no two of these are in one visible state. Let a winning play use permitted responses. Give each history that it visits with a natural response this response, copy it to the whole visible state, and use one permitted response for each other visible state. This table is legal and tied, and the play wins at it. The converse is clear.

(b) A table is a certificate, since the histories are listed in the input. For a given table the marks $P_u$ decide in polynomial time whether $D$ passes. For the reduction take a graph with the vertices $1,\dots,n$. The record is $000$, it is certain, and $D=\{1\}$. The other first tokens are the pairs $(v,w)$ of vertices. After $(v,w)$ step 2 sees only $v$, and step 3 sees only $w$. Each draws one of three colours. The run succeeds if $v=w$ and the two colours differ, or if $v$ and $w$ are joined by an edge and the two colours are equal. Any other run fails, also if a later token is held at $0$. So a tied table consists of two colourings, one for each later step. The step fails to pass if and only if the two colourings are the same one and it is proper. Whether a graph has a proper colouring with three colours is NP-complete to decide \cite{garey1976}. The two later steps play a known game, in which two players who cannot talk to each other name the colours of two vertices \cite[Section~4.1]{cleve2004}.
\end{proof}

\subsection{Passing and minimality after adding variables}\label{app:finite-verdicts}

\begin{proof}[Proof of Theorems~\ref{thm:single-joint} and~\ref{thm:joint}]
Fix a legal table $u$ and use either reading of the tests in Appendix~\ref{sec:models}. If $D$ passes the modified test before refinement, its witness uses only old variables, hence is finite and still works in every refinement. Since $D$ is finite and the empty group cannot pass, it contains a minimal passing group $C$ in the refinement.

Each $x\in C$ is a cause on its own under both older tests \cite[Theorem~2.3]{halpern15}. Move all assignments of a modified witness for $C$ except the one to $x$ into the contingency. On restoring $x$, retaining any part of the contingency and adding actual holds, only members of $C\setminus\{x\}$ can be set to nonactual values. A change in the outcome would contradict minimality. In the finite test the witness and the extra holds are finite.

For a singleton this proves persistence of a modified pass under all three tests. If the singleton fails the modified test before refinement, Theorem~\ref{thm:older} supplies a refinement in which the step fails even the older tests. A refinement making that step a cause always exists. Both constructions add just one variable. Each step has an alternative and precedes the binary outcome $Y$.

For $m\ge2$, making one member a cause on its own rules out a final yes. To decide a final no, consider the tests separately.
\begin{itemize}
\item \emph{Modified.} A proper passing subset before refinement still passes afterwards, ruling out minimality. If none passes, request $D$ and every singleton outside $D$ among the steps. This is an antichain. Every set of steps that passes the modified test before refinement contains a requested group, since a passing set contained in $D$ can only be $D$. Theorem~\ref{thm:groups} realizes the request.
\item \emph{Updated.} If $D$ passes the modified test before refinement, the argument above gives a singleton cause inside it in every refinement. Otherwise every group that passes that test before refinement meets the complement of $D$. The same request now meets the updated condition of Theorem~\ref{thm:groups}.
\item \emph{Original.} Every cause is a singleton \cite{eiter02}. To see why in either reading, take $x$ in a passing group $C$ of size at least two. Move the other members into the contingency at their witness values. Either $x$ passes alone or restoration fails with $x$ at its actual value and some extra holds. In the latter case, keep $x$ and those holds at their actual values as part of the initial contingency for $C\setminus\{x\}$. The failed restoration gives (i), and (ii) follows by adding the same holds to the original restoration of $C$. All sets used here are finite in the finite test. Thus a larger group cannot be minimal.
\end{itemize}

Request every earlier singleton at the other outcomes and tables. The constructions are finite. The modified one adds at most one bit per old variable, the updated one two notes per old variable and at most one trigger per pair of outcome and group of earlier variables (Appendix~\ref{app:older}). Hence the witnesses work under both readings.

By Theorem~\ref{thm:budget}, every legal table admits a passing proper subset of $D$ exactly when $F_D(m-1)$ holds. By upward closure $F_D(m)$ says that $D$ passes at every legal table. The singleton specialization gives the two tests before refinement. When neither verdict is final, Lemma~\ref{lem:support} gives both witnessing tables positive conditional probability under one sampler. The finite refinements may differ. The same lemma gives both answers positive probability before refinement when the modified verdict for a singleton is open.
\end{proof}

\subsection{Which complete lists can occur?}\label{app:lists}

A list counts a step if it belongs to \emph{any} minimal cause, including one with new variables. The list can differ from the set of singleton causes. In the three-bit example on the first engine, the modified test before refinement has no singleton causes and its list is $\{B,C\}$. We ask which lists are possible when the sampler and the intervenable fields can change.

For a given acyclic model and context, Woydt et al.\ \cite[Theorem~7]{woydt26} enumerate the minimal causes under the modified definition. Strobel et al.\ \cite[Theorem~1]{strobel26} study complete enumeration for a network prediction from structured inputs. Liu et al.\ \cite[Theorems~7--8]{liucause26} reduce bounded epistemic questions about causes to first-order reasoning in an action language. Here we vary the model and the table. We first ask which \emph{unions} of minimal causes, restricted to old steps, can result. The finer question of realizing a specified family of minimal causes is answered in Theorem~\ref{thm:whole-list}, using the structural range theorem of Appendix~\ref{sec:range}.

For a table $u$ let $\Pass_u(D)$ say that $D$ passes the modified test at $u$ before refinement. Let
\[
 F(D)=F_D(|D|),\qquad E(D)=E_D(\emptyset,|D|).
\]
Passing is preserved on enlarging the group since any extra member can still be held or left free. Thus $F(D)$ says that $\Pass_u(D)$ holds at every legal table and $E(D)$ says it holds at some legal table.

\begin{theorem}[Complete lists]\label{thm:joint-lists}
Fix $S\subseteq\{1,\ldots,T\}$ and any of the three definitions. Write $S^c$ for its complement among the steps.
\begin{enumerate}[label=(\alph*)]
\item Some refinement gives exactly $S$ with positive conditional probability for some sampler if and only if $S$ meets every $D$ with $F(D)$. Equivalently $F(S^c)$ fails.
\item One refinement gives exactly $S$ almost surely for every compatible sampler if and only if $S$ meets every $D$ with $E(D)$. Equivalently $E(S^c)$ fails.
\end{enumerate}
In both cases the witness can give the same answer under all three definitions and make every listed step a cause on its own. At any fixed sampler the largest probability of this list is $\Pr(\neg\Pass_u(S^c)\mid s)$.
\end{theorem}
\begin{proof}
At a fixed table, every group passing the modified test still passes in every refinement under all three tests. It contains a minimal passing group, so its members cannot all be missing from the list. In particular $S^c$ cannot pass if the list is $S$.

Conversely, prescribe $S$ exactly at the tables where $\Pass_u(S^c)$ fails. There every passing group meets $S$, by monotonicity. At every other table, and for every other outcome variable, request every earlier variable. These lists meet every passing group. Theorem~\ref{thm:range3} gives one refinement realizing the requested lists for every table, with singleton causes under all three definitions. This proves the probability formula. Apply Lemma~\ref{lem:support} to its event, then Theorem~\ref{thm:budget} to the complement test. The same construction works if we prescribe a different list at each table.
\end{proof}

In the example, changing both $B$ and $C$ always succeeds, so the list must include at least one of them. Either step by itself can be the entire list with positive probability. For (b), both $A$ and $B$ are necessary. On one legal table changing $A$ gives $111$, and on another changing $B$ gives $011$. They also suffice. If only $C$ can change, then $B=0$ and success is impossible.

\subsection{Certain groups and edits of a transcript}\label{app:blamed}

\begin{proof}[Proof of Corollary~\ref{cor:certain-group}]
If $\Pass_u(D)$ holds, the argument in Appendix~\ref{app:finite-verdicts} gives a cause inside $D$ in every refinement under each test. Otherwise, requesting the list $D^c$ as in Theorem~\ref{thm:joint-lists} clears all of $D$ at once, even of membership in causes involving new variables. The construction adds just two notes per old variable, so both readings agree there. Apply Lemma~\ref{lem:support} and Theorem~\ref{thm:budget}.
\end{proof}

At a fixed $u\in\mathcal U_s$, write
\[
 I_u(x)=\{r:x_r\ne s_r\ \text{and}\ x_r\ne u(x_{<r})\}.
\]
Call these the \emph{edited steps} of $x$. A change in the transcript can arise for free from a natural response to an altered prefix.

\begin{lemma}[Passing means editing]\label{lem:edited}
$\Pass_u(D)$ holds exactly when $I_u(x)\subseteq D$ for some successful transcript $x$.
\end{lemma}
\begin{proof}
Outside $D$ each step in a witness either is held at the recorded token or follows its natural equation. Conversely, set just the edited steps to their tokens in $x$. Hold the steps matching the record and let the others run. Induction gives $x$.
\end{proof}

\begin{corollary}[When recorded answers remain possible]\label{cor:all-possible}
If $g(x)=1$ and $x$ differs from $s$ in at most $k$ positions, all in $D$, then $F_D(k)$ holds. This test is also necessary if $K(s_r\mid h)>0$ for every $r$ and every $h$ of length $r-1$.
\end{corollary}
\begin{proof}
The differing positions include $I_u(x)$ for every $u$. They therefore give a passing subset at all tables. For necessity take the single legal table $u(h)=s_{|h|+1}$. It works simultaneously for every group and budget. Here $I_u(x)$ is exactly the set of differences. Apply Lemmas~\ref{lem:path} and~\ref{lem:edited} and Theorem~\ref{thm:budget}.
\end{proof}

Under this support condition the inclusion-minimal certain groups are the modified causes at that one table before refinement. Without it the edit test can miss a certain group. Suppose that a tool always returns the current value for a live query and a stale value for a cached one. After a change of the query the reply changes too, and the run succeeds. With the stale reply held fixed it fails. Appendix~\ref{app:price-example} gives a three-step example.

\subsection{One extra bit and its limits}\label{app:one-field}

\begin{proposition}[One added field]\label{prop:one-field}
Take $u\in\mathcal U_s$ and a desired list $S$ with $\neg\Pass_u(S^c)$. A single intervenable bit $L$ between the steps and the outcome suffices to make the entire family of minimal causes precisely the singleton steps in $S$, both for the modified and for the updated test. The same refinement works for the original test if $u(h)=s_{|h|+1}$ at every history $h$.
\end{proposition}
\begin{proof}
At this table keep the equations for the steps. Let $J$ abbreviate the predicate $I_u(X)\cap S\ne\emptyset$, recomputed from the step values. Set
\[
               L=J\land\neg g(X),\qquad Y=J\land\neg L.
\]
At other tables keep the original equations and set $L=0$. Every successful transcript triggers $J$ by Lemma~\ref{lem:edited}. Hence, with $L$ free, the outcome agrees under every old intervention, including interventions that set $Y$ itself. On the observed run $L=Y=0$. For $i\in S$, change step $i$ to any different token, hold every other step at its recorded value and hold $L=0$. The prefix at $i$ stays factual, so $i$ is edited and $Y=1$. Each such singleton passes all three tests.

It remains to exclude a passing group $C$ disjoint from these steps, even one containing $L$. The modified test can neither set a step in $S$ to anything but its actual value nor make a free step depart from its equation. Thus $J$ cannot hold.

For the updated test suppose a successful change uses a contingency $(W,w)$. Then $L=0$ and some $i\in S$ is edited. It must be in $W$ with $w_i\ne s_i$. Restore $C$, keep just $i$ and any setting of $L$ from the contingency, and hold $L$ at zero if it is neither in $W$ nor in $C$. Leave everything else, \emph{including $Y$}, free. The prefix at $i$ is factual by induction. Thus $i$ is still edited. The flag is still zero in every case, so success persists, contradicting restoration.

For the original test keep the entire contingency. If the table repeats the recorded tokens, $i$ is edited regardless of its prefix, and the same contradiction follows. Each passing group contains an already passing singleton, proving the claim.
\end{proof}

On the first engine of Section~\ref{sec:intro} the construction for $S=\{A,C\}$ is exactly its checker. For $S=\{B\}$ it gives $L=B\land\neg(B\land C)$ and $Y=B\land\neg L$.

\paragraph{Earlier fields for the original test.}
For arbitrary legal tables it suffices to add a draft $Q_i=u(X_{<i})$ before each $i\in S$, write $X_i=Q_i$ and trigger $J$ when a listed token differs from both $s_i$ and $Q_i$. With drafts free the refinement proof is unchanged. For $i\in S$ change only step $i$, and hold the other steps, the drafts and $L$ at their actual values. Then $J$ holds and $L=0$, so each listed step is a cause on its own. For the original test a successful change by a disjoint group again needs a listed step $i$ set by the contingency, with $w_i\ne s_i$ and $w_i\ne Q_i$. Restore the group and hold $L$ and $Q_i$ at their actual values wherever the contingency leaves them free. If the contingency sets the draft, its value is unchanged. Otherwise the draft now equals $s_i$. Either way $i$ still triggers $J$ and $L$ is still low. The outcome stays free and gives success. This rules out the original test and hence the other two as well.

\paragraph{Why the original test may need fields between the steps.}
Use three bits, record $000$, let the first two steps return zero for sure, set $X_3=(1-X_1)X_2$ and accept only $111$. The list $\{3\}$ is possible because step 3 must be edited to succeed. Suppose all added fields come after step 3. Under the setting $X_2=X_3=1$ the old bits are $011$, just as when only $X_2$ is set. The same holds with any subset of the new fields fixed to actual values. If such a hold can give success, step 2 passes alone. Otherwise setting $X_2=X_3=1$ is an original contingency for step 1. Changing that step gives $111$ and success with the new fields free. Restoring it fails under every subset of holds. In either case a step outside the list is a cause. Thus for the original test even arbitrarily many fields confined to the end need not suffice.

\subsection{Which groups can be causes together?}\label{app:whole-list}

The list $\{A,B,C\}$ would tell us nothing about which pairs need one another. We now specify the entire family of causes containing at least one step. In particular a mixed cause containing a step and an added variable would violate the specification. We put no restriction on causes consisting solely of added variables.

\begin{theorem}[The whole family]\label{thm:whole-list}
Let $\mathcal G$ be an antichain of nonempty subsets of the steps, possibly the empty family. At $u\in\mathcal U_s$ a refinement realizes exactly $\mathcal G$ in the preceding sense if and only if the indicated condition holds for every $x$ with $g(x)=1$.
\begin{center}
\begin{tabular}{@{}ll@{}}
Modified & $I_u(x)$ contains a member of $\mathcal G$.\\
Updated & Some $i\in I_u(x)$ satisfies $\{i\}\in\mathcal G$.\\
Original & The updated condition, and $\mathcal G$ consists of singletons.
\end{tabular}
\end{center}
The original restriction on $\mathcal G$ applies even when no $x$ succeeds. For a fixed version one refinement realizes the family at precisely all tables meeting the test. At a fixed sampler the largest conditional probability of that family is therefore the probability of this event given $s$.
\end{theorem}
\begin{proof}
The groups passing before refinement are exactly the supersets of some $I_u(x)$ for a successful $x$. This is Lemma~\ref{lem:edited}. Apply Theorem~\ref{thm:groups}. Its necessity proof applies at each context separately. For sufficiency request $\mathcal G$ at $Y$ on every legal table meeting the condition. At every other context or outcome request all earlier variables as separate singleton causes. These requests obey the range conditions simultaneously. The resulting refinement attains the stated probability, and necessity precludes any larger value.
\end{proof}

\paragraph{Two backward tests.}
Use $\mathcal H=\mathcal G$ for the modified test and just the singleton members for the two older versions. Reject a nonsingleton member outright in the original case. Given a history $h$ and a set $I$ of edited steps so far, define a mark $\Ok(h,I)$. At a leaf the mark means $g(h)=0$ or $H\subseteq I$ for some $H\in\mathcal H$. Before step $r$ require a possible natural answer $b$ for which all the following hold:
\[
 \Ok(hs_r,I),\qquad \Ok(hb,I),\qquad
 \Ok(ha,I\cup\{r\})\quad(a\notin\{s_r,b\}).
\]
At a factual prefix the only possible natural answer is $s_r$. Then $\Ok(\emptyset,\emptyset)$ says exactly that the family occurs with positive posterior probability on some engine in some refinement. Requiring the conditions for \emph{every} possible $b$ tests whether one refinement can give the family almost surely on every engine.

Indeed, for a fixed table the three kinds of children have exactly the indicated edited sets. In the existential test choose a witnessing row at the root and continue down every child. Each history has a unique parent and the choices already made determine a unique edited set there. Thus the choices form a single table. The converse follows by reading a witnessing table from the leaves to the root. In the universal test a failing choice extends to a failing table by following a failing branch and filling all other rows arbitrarily. Apply Lemma~\ref{lem:support} and Theorem~\ref{thm:whole-list}. With the tree explicit, the pass needs at most $2^{|h|}$ edited sets per history.

In the example of Section~\ref{sec:intro} there are $19$ antichains of nonempty sets of the three steps, including the empty family. The modified test permits $13$, the updated $8$ and the original $6$. For instance the modified test permits the three pairs with no singletons, whereas the older tests always make $\{B\}$ or $\{C\}$ a cause. Appendix~\ref{app:price-example} gives a different set of counts.

\begin{remark}[A proper part may depend on the table]\label{rem:parts}
If $F_D(|D|-1)$ holds and the recorded answers remain possible, the repeating table supplies a \emph{fixed} proper subset that passes everywhere by Corollary~\ref{cor:all-possible}. If one edit is enough at every table, so if even $F_D(1)$ holds, then some fixed step of $D$ is enough at every table, without the support condition. Otherwise each single step could be defeated on one table. Edits of different steps lead to different histories, so one table can use all these defeating tables at once.

For three proposed steps this can fail. Use alphabet $\{0,1,2\}$, record $0000$ and let $D=\{1,3,4\}$. After a nonzero first token, step 2 gives either $1$ or $2$ with positive probability, never $0$. Every other row gives $0$ for sure. Only $1110$ and $1201$ succeed. Depending on the answer after $1$, the pair $\{1,3\}$ or the pair $\{1,4\}$ passes. The other pair fails, and no fixed proper subset works at every table.
\end{remark}

\subsection{Repairing with the other steps left free}\label{app:repair}

Changing some steps of $D$ while every other step runs freely asks a but-for question. Holds outside $D$ are forbidden. There is no minimality requirement.

\begin{proposition}[Group repairs]\label{prop:repairs}
The existence of such a repair is invariant under every refinement at a fixed table. Mark success at the leaves. Before step $r\in D$ require a marked child of any token. At $r\notin D$ require marked children for all possible natural answers. The root is marked exactly when a repair exists almost surely given the record on every compatible engine. If we require a marked child only for some possible natural answer, the root is marked exactly when a repair exists with positive probability given the record on some compatible engine.
\end{proposition}
\begin{proof}
The interventions use only old steps, so refinement preserves each outcome. At a fixed table, the mark with its own natural answer is equivalent to a successful play. Reading off the settings on a successful path yields a fixed intervention, and any such intervention gives a path. If a universal mark fails at a step outside $D$, choose one failing response. A step in $D$ then has all children failing whenever it is unmarked. These choices defeat every intervention from an unmarked root. For the existential test fill in the natural rows on one successful path. The possible choices on the record are singletons throughout. Apply Lemma~\ref{lem:support}.
\end{proof}

With one specified edit $s_t\mapsto a\ne s_t$ and every other step free, let $V(s_{<t}a)$ be its fresh success probability. Every supported suffix succeeds exactly when $V=1$, and none succeeds exactly when $V=0$. The independent-row sampler gives each such suffix positive probability conditional on the original record. Thus in the two extreme cases the answer to this replay question is final. A single edited transcript with \emph{all} other tokens held fixed instead has the deterministic grade $g(s_{<t}a s_{>t})$.

\begin{table}[!ht]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xcc>{\raggedright\arraybackslash}p{.19\linewidth}>{\raggedright\arraybackslash}p{.26\linewidth}@{}}
\toprule
Question about the failed run & Log & Engine & Final yes & Final no\\
\midrule
Is step $t$ a cause on its own? & Yes & Yes & $F_{\{t\}}(1)$ & Never\\
Is some member of $D$ blamed? & Yes & Yes & $F_D(m)$ & Never\\
Is $D$ itself a cause, $m\ge2$? & Yes$^*$ & Yes$^*$ & Never & Modified $F_D(m{-}1)$, updated $F_D(m)$, original always\\
\midrule
Would edit $a$ at step $t$ save the run on replay? & No & Yes & $V(s_{<t}a)=1$ & $V(s_{<t}a)=0$\\
Is the edited transcript accepted with all other steps held fixed? & No & No & \multicolumn{2}{l}{The grade decides.}\\
How often does a fresh rerun after this edit succeed? & No & No & \multicolumn{2}{l}{The answer is the number $V(s_{<t}a)$.}\\
\bottomrule
\end{tabularx}
\caption{Exact conditions for final answers. Here $m=|D|\ge1$ and $a\ne s_t$. The first two columns after the question indicate whether a change is possible in general. Log means a refinement: the added variables can be held or set. Engine means a compatible sampler. $^*$The original definition always excludes nonsingletons.}
\label{tab:final}
\end{table}

To see both kinds of variation in the third row for modified HP, take $D=\{B,C\}$ in the three-bit example. On the first engine it is a cause only before the rejection field is added. A further compatible engine flips the fair coin for $C$ whenever $B=1$. With the coins of the recorded run, changing $B$ alone then gives success even without the rejection field, so $D$ is no longer minimal. Under updated HP take $D=\{A,C\}$. It fails the modified test on the first engine, so a refinement can make it an updated cause. It passes on the second engine, where no refinement can do so. The same refinement works for comparing the engines, since its equations may depend on the table. The two tables have conditional probability one on their respective engines. The first two rows change in the same way for $A$. On the first engine $A$ becomes a cause when $L$ is added, and on the second engine it is a cause without $L$. For the second row take $D=\{A\}$.

\subsection{How often can a step be blamed?}\label{app:frequencies}

At a table $u$ write
\[
  \mathcal L(u)=\{S:\neg\Pass_u(S^c)\}.
\]
This family is never empty, since the list of every step belongs to it. Consider an arbitrary question $Q(u,S)$ about the list, for example whether at least three of its steps used tools. Define
\[
 B_-=\{u:\forall S\in\mathcal L(u),\ Q(u,S)\},\qquad
 B_+=\{u:\exists S\in\mathcal L(u),\ Q(u,S)\}.
\]

\begin{theorem}[Attainable probabilities for a fixed sampler]\label{thm:rates}
For any of the three definitions, the attainable probabilities of a yes to $Q$ over refinements with response-table contexts are exactly
\[
               \bigl\{\Pr(u\in B\mid s): B_-\subseteq B\subseteq B_+\bigr\}.
\]
Every such event $B$ is attainable with the same list under all three definitions and each listed member a cause on its own.
\end{theorem}
\begin{proof}
By the fixed-table argument of Theorem~\ref{thm:joint-lists} the actual list at a table belongs to $\mathcal L(u)$. This gives both inclusions. Conversely choose one list in $\mathcal L(u)$ answering yes at each $u\in B$, and one answering no at each $u\notin B$. The inclusions guarantee both choices. The construction in that theorem realizes them simultaneously.
\end{proof}

\begin{corollary}[Blaming at least one member]\label{cor:group-rates}
For nonempty $D$ put $B_D=\{u:\Pass_u(D)\}$. The attainable probabilities of blaming at least one member of $D$ are the posterior masses of \emph{all} supersets of $B_D$. For a single step the same holds for being a cause on its own.
\end{corollary}
\begin{proof}
At a passing table some member must be listed. Elsewhere the complement of $D$ is a feasible list. The full list is always feasible. A singleton pass is already minimal. For the converse, prescribe the full list on the target event and the complement off it. Thus all members of $D$ can be made singleton causes together on the event and omitted together elsewhere.
\end{proof}

The attainable probabilities can be discrete. On the first engine in Section~\ref{sec:intro}, conditioning on $000$ fixes the whole table. For the request bit $A$, the frequencies over refinements are just $0$ and $1$. If the context may contain an additional independent coin of any bias, every probability in $[\Pr(B_-\mid s),\Pr(B_+\mid s)]$ is attainable. Use the coin to choose between the two endpoint prescriptions. Both preserve every old intervention for either coin value.

\paragraph{An exact finite calculation over samplers.}
A table property $B$ such as $B_D$ need not concern a single replay. At depth $r$ let $q_r$ range over distributions of entire response rows $z=(z_h)_{|h|=r-1}$ with
\[
 z_{s_{<r}}=s_r\ \text{almost surely},\qquad
 \alpha_r \sum_{z:z_h=a} q_r(z)\le K(a\mid h)\quad\text{for every }h,a ,
 \qquad \alpha_r=K(s_r\mid s_{<r}).
\]
The conditional probability of $B$ over compatible samplers ranges over all values of
\[
              \sum_{z_1,\ldots,z_T} {\bf1}_{B}(z_1,\ldots,z_T)
                                   \prod_{r=1}^T q_r(z_r).
\]
Indeed, the factual event conditions each independent random input separately. The constraints follow by restricting the original joint law to the recorded answer. Conversely, use the entire table row from $q_r$ with probability $\alpha_r$. On the remaining mass choose the residual row entries independently, subtracting the used mass from each marginal and dividing by $1-\alpha_r$. Omit this branch when $\alpha_r=1$. The residual factual entry never equals $s_r$. This proves sufficiency. Each factor is a compact polytope and the displayed expression is affine in one factor at a time, so both endpoints occur at tuples of vertices. Interpolating the factors gives every intermediate probability for \emph{this fixed event}. The number of entries can be exponential already in the number of histories.

\paragraph{A cheaper bound with exact tests at zero and one.}
For $0<\alpha\le1$ let $\low_\alpha(p,w)$ be the minimum of $\sum_b c_bw_b$ over distributions $c$ with $\alpha c_b\le p_b$. This is the mean of the lowest mass $\alpha$ of $w$ under $p$, splitting a token if needed. Put $L_D(x)=g(x)$ at a leaf. Just before step $r$ set
\[
L_D(h)=\begin{cases}
  \max_{a\in A} L_D(ha), & r\in D,\\
  \max\left\{L_D(hs_r),\ \low_{\alpha_r}(K(\cdot\mid h),b\mapsto L_D(hb))\right\},
       & r\notin D .
\end{cases}
\]
Call $h$ \emph{safe} if $L_D(h)=0$. Thus a safe leaf fails. At a step in $D$ all children must be safe. At any other step the recorded child must be safe and the safe children must have total probability at least $\alpha_r$.

\begin{proposition}[Frequency bound]\label{prop:frequency-bound}
In every refinement, under every compatible sampler with independent inputs across steps, the conditional probability of blaming a member of $D$ is at least $L_D(\emptyset)$. This bound equals one exactly when $F(D)$ holds. It is zero exactly when some sampler and refinement can clear all of $D$ with conditional probability one.
\end{proposition}
\begin{proof}
Let $\Win(h)$ be the event that, starting at $h$, one can finish successfully by editing members of $D$ and holding or running other steps. At the root this is $B_D$. At a step in $D$ it contains each $\Win(ha)$. Elsewhere it contains $\Win(hs_r)$ and also the disjoint union over $b$ of
\[
            \{u(h)=b\}\cap \Win(hb).
\]
The factors in each intersection are conditionally independent given $s$, since the latter event depends only on later inputs. The conditional chances of the first factors obey the caps above. Backward induction therefore gives $\Pr(\Win(h)\mid s)\ge L_D(h)$. Apply Corollary~\ref{cor:group-rates}.

For values in $[0,1]$, the lower mean is one exactly when every supported value is one, since $p$ itself is feasible. At a factual prefix the recorded child is available anyway. Thus $L_D(h)=1$ is precisely the unlimited-budget force test. The lower mean is zero exactly when the zeros have mass at least $\alpha_r$. This proves the stated safety rule.

For a safe root construct the conditional row laws $q_r$ above. At each safe history outside $D$, choose a conditional response supported entirely on safe children, subject to the caps. The safety rule guarantees room, and at factual histories we take the recorded token. At all other off-record histories use their original row laws. Couple rows at the same depth independently. The extension by residual masses gives a compatible sampler. Every possible play stays safe given $s$. Now use the complement list from Corollary~\ref{cor:group-rates}.
\end{proof}

\paragraph{An exact backward pass.}
Fix $D$ and ask whether $D$ passes before refinement. By Corollary~\ref{cor:group-rates} the smallest probability of this event is also the smallest probability that at least one step in $D$ is blamed. We can retain the effects of shared answers on several histories without retaining the whole response table. Let $H_r=A^{r-1}$ be the histories just before step $r$. For a set $B\subseteq H_r$ and a vector $z$ of responses at that depth, put
\[
 J_h(z)=\begin{cases}A&r\in D,\\
                      \{s_r,z_h\}&r\notin D,\end{cases}\qquad
 J(B,z)=\{ha:h\in B,\ a\in J_h(z)\}.
\]
Thus a hold and a natural answer are both allowed whenever that step cannot be edited. Write $\mathcal Q_r$ for the polytope of conditional laws $q_r$ above.

\begin{theorem}[Backward probabilities for independent steps]\label{thm:ind-pass}
Keep a finite set of vectors. A vector has one entry $v(B)$ for every set $B$ of histories of one length. Start with the one vector $v(B)={\bf1}\{\exists x\in B:g(x)=1\}$ for $B\subseteq H_{T+1}$. At step $r$ form the vectors
\[
             B\longmapsto\sum_z q_r(z)v(J(B,z))
\]
using every retained vector $v$ and every vertex $q_r$ of $\mathcal Q_r$. Retain the vertices of their convex hull. The smallest and largest entries at $B=\{\emptyset\}$ after the last update are the smallest and the largest conditional probability that $D$ passes. To find only the minimum one may also discard a vector if another retained vector is no larger in any coordinate.
\end{theorem}
\begin{proof}
For fixed laws at all subsequent steps, the vector at $r+1$ records the probability of success from \emph{some} history in the given set, using the same suffix inputs. Independence between steps gives exactly the displayed update. It is affine in each argument separately. Thus the convex hull of feasible vectors is computed by the stated operation. Every vertex is attainable, by induction, since each comes from one of the displayed pairs. The minimum of the final coordinate is unchanged under convexification or the stated dominance rule, since all earlier updates are positive linear maps on the vectors. The maximum follows without the dominance rule.
\end{proof}

For a smaller calculation one need only retain coordinates reachable from the initial set by some choices of supported response vectors. Steps in $D$ use one fixed map. The number of coordinates and of vertices can still be large. A common difficulty is that a continuation which is best for one collection of possible prefixes need not be best for another. Minimizing separately at each coordinate would allow the later coupling to depend on the earlier draw. Here is an example with five steps, record $00000$ and $D=\{1\}$. After the first token $0$ every token is certain. After any other first token, the tokens of steps 4 and 5 are fair bits, and a mark says which of them count. After the first token $1$ the mark is the third token, and it says ``none'' or ``both''. After the first token $2$ it is the third token, too, and it says ``only step 4'' or ``only step 5''. After the first token $3$ it is the second token, and it says ``only step 4'' or ``only step 5''. The two values of each mark are equally likely, a held mark says ``none'', and all other tokens are certain. The run succeeds if a bit that counts is $1$. Minimizing separately gives $5/8$, while the true minimum is $11/16$.

\paragraph{When two steps can still vary.}
Call the depth of step $r$ \emph{variable} if $r\notin D$ and some history before it, other than $s_{<r}$, has at least two possible answers. Other depths give deterministic maps $J$. In a three-step run the first row is pinned, so there are at most two variable depths.

\begin{theorem}[A quantile pass]\label{thm:ind-quantile}
Suppose that at most two depths are variable, and take the conditional probability that $D$ passes, over all compatible samplers with independent inputs across steps. With no more than one variable depth its minimum is $L_D(\emptyset)$. With two, let $r$ be the first. Use the deterministic maps before $r$ to obtain the reachable set $B$. For each $h\in B$ form the scores
\[
                    c_h(b)=\max\{L_D(hs_r),L_D(hb)\}.
\]
At a nonfactual $h$ let $Q_h(t)$, for $0<t\le1$, be the smallest $x$ such that the scores $c_h(b)\le x$ have total probability at least $\alpha_rt$ under $K(\cdot\mid h)$. So $Q_h$ is the quantile function of the scores when only the lowest part of the row, of mass $\alpha_r$, is kept and rescaled to total mass one. At the factual $h$ let $Q_h$ be the constant $c_h(s_r)$. The minimum is
\[
                        \int_0^1\max_{h\in B} Q_h(t)\,dt .
\]
\end{theorem}
\begin{proof}
At the last variable depth the child values are zeros and ones. Where the hold wins, the parent wins. Else the smallest conditional chance of success is the mass forced onto successful children by the marginal caps. This is the value $L_D$ there. At a factual row the factual answer is fixed, as is already enforced by the hold and the cap. At each row realize the minimizing conditional law on a common uniform draw, putting all successes first. Thus simultaneously each row has the smallest possible success probability and its success set is an initial interval. Deterministic disjunctions preserve this description by taking maxima of the lengths. This proves the first assertion and covers the suffix after $r$ in the two-depth case.

Condition on the responses at $r$. The later input is independent. Success from some history in $B$ has conditional probability at least $\max_{h\in B} c_h(z_h)$ and the construction just given attains it for every response vector. The marginal caps make each $c_h(z_h)$ stochastically at least as large as the law defining $Q_h$. For any threshold the probability that the maximum exceeds it is at least the largest of the individual lower tail bounds for exceeding it. Using the same uniform argument for all $Q_h$ attains every such bound simultaneously. This is the known fact that numbers with given laws have the smallest mean maximum if they grow and fall together \cite[Theorem~2.1(d)]{puccetti2015}. Split equal-score intervals among their tokens, independently of the later input. This gives feasible row laws. Their unconditioned extensions were constructed above. Integrating proves the formula.
\end{proof}

So one sorts the values of each row and merges the sorted lists. No coupling has to be enumerated.

For example take three steps with tokens $0,1,2$, record $000$, and edit only the first step. After $1$ the second token is a fair bit and success means it is one. After $2$ use the same rule, and let all other rows give zero. An engine can align the two fair replies, giving minimum $1/2$. Now move the second branch's trial to the third step, with its second token always zero. Each branch still has the same minimum and maximum $1/2$. But the two trials are now independent and the minimum is $3/4$. In the first case both quantile functions are the same step function. In the second one is the constant $1/2$. Thus even the sharp individual ranges of the children need not determine the answer at their parent.

\begin{example}[An arbitrarily large gap with binary steps]\label{ex:frequency-gap}
Even for a singleton and strictly positive kernels, the minimum probability can exceed the bound by an amount arbitrarily close to one.

Take $D=\{1\}$ and record all zeros. The first bit opens a choice of $m=2^k$ labels. After an initial one, the next $k$ bits naturally give ones. Holding a suitable set of them at zero selects any desired binary label $j$. Success means that at least one of the next $m$ trials returns one. Trial $j$ alone has a chance $p$ of a one, provided the chosen label is $j$ and the earlier trials were zero. Every unspecified row, including the initial bit, gives zero.

For the unperturbed system the recursion takes the maximum over the labels and returns $p$. In contrast, the $m$ possible successful responses are at different depths. They are independent under \emph{every} compatible sampler, and the record imposes no condition. An edit works exactly when one of them is one. So it works with probability $1-(1-p)^m$ under every such sampler. By Corollary~\ref{cor:group-rates}, this is also the minimum over samplers and refinements. For two labels and fair trials these numbers are $1/2$ and $3/4$.

Now let $p<1$, and give every deterministic row error probability $\eta$ with $0<\eta<\min(p,1/2)$. All $\alpha_r=1-\eta$. The recursion now returns $(p-\eta)/(1-\eta)\le p$, since one may use the original deterministic answers under the caps and has to put this mass on a one at a special row. At the $m-1$ prefixes of the label tree the conditional probability of losing a required one is at most $\eta/(1-\eta)$ each. If all those responses are available, any label can be selected. Hold earlier trials at zero to reach the selected trial. Its special row gives one with conditional probability at least $(p-\eta)/(1-\eta)$. The $m$ answers use distinct depths after the label tree. They are independent of each other and of the tree, even conditional on the record. Consequently the true minimum is at least
\[
     \left(1-\frac{(m-1)\eta}{1-\eta}\right)
     \left(1-\left(\frac{1-p}{1-\eta}\right)^m\right).
\]
With $p=m^{-1/2}$ and $\eta=m^{-4}$ this tends to one, while the backward bound tends to zero.
\end{example}

\paragraph{When three steps can still vary.} With one more variable depth than in Theorem~\ref{thm:ind-quantile} there is no exact calculation in polynomial time, unless P${}={}$NP.

\begin{theorem}[Three variable depths]\label{thm:ind-hard}
Fix a number $T\ge4$ of steps. Given an agent by the tables of all its probabilities and grades, a failed run, a group $D$ and a rational number $q$, it is NP-complete to decide whether for some sampler with independent steps $D$ passes with conditional probability at most $q$. This holds for numbers in either binary or unary. This is so already if $D$ is a single step and all recorded tokens are certain. More exactly, every graph with $k\ge1$ edges gives such an agent, with four steps, for which the smallest probability is
\[
 \frac12-\frac1{36k}+\frac b{36k^2},
\]
where $b$ is the least number of edges with two ends of one colour, over all colourings of the vertices with three colours.
\end{theorem}
\begin{proof}
\emph{In NP.} The probability is linear in each of the laws $q_r$, so the minimum is attained at vertices of the polytopes $\mathcal Q_r$. A vertex has at most as many atoms as there are constraints, and its weights are rational numbers of polynomial length. For fixed $T$ there are polynomially many ways to choose one atom for each step, and for each of them one checks whether $D$ passes.

\emph{The reduction.} Give every edge a first and a second end. Put $N=6k$ and number the triples $(e,i,c)$ of an edge $e$, an end $i\in\{1,2\}$ and a colour $c\in\{1,2,3\}$ from $0$ to $N-1$. The record is $0000$, it is certain, and $D=\{1\}$. The other first tokens are the vertices and the edges. After a vertex the second token is one of the three colours. After an edge it is a pair of different colours, one for each end. The third token is one of $N$ further tokens. They are numbered by $j$ from $0$ to $N-1$ and differ from the recorded token. In each case all possible tokens are equally likely. The last token means success with probability $(j+\varphi)/N$ and failure otherwise. Here $\varphi=1$ if the first two tokens say that the $i$th end of $e$ has the colour $c$, where $(e,i,c)$ is the triple number $j$. Otherwise $\varphi=0$. All other runs fail, in particular every run whose second, third or fourth token is the recorded one. So holding a step does not help, and $D$ passes exactly if the natural run after some vertex or some edge succeeds.

Fix the answers of the second step: a colour for every vertex and a pair for every edge. Let $S_h$ be the set of the numbers $j$ with $\varphi=1$ after the history $h$ that they give, and let $S$ be the union of these sets. Let $j_h$ be the third token after $h$. The last noise is independent of all this. So the chance that one of the runs succeeds is at least the mean of the largest of the numbers $(j_h+\mathbf 1\{j_h\in S_h\})/N$. For $1\le l\le N$ the number $j_h+\mathbf 1\{j_h\in S_h\}$ is at least $l$ with probability $(N-l)/N$, or $(N-l+1)/N$ if $l-1\in S_h$. So the largest one is at least $l$ with at least the probability $(N-l+\mathbf 1\{l-1\in S\})/N$. The sum over $l$, divided by $N$, is
\[
 \frac{N-1}{2N}+\frac{|S|}{N^2}.
\]
This chance is attained if all histories get the same $j$ and if one uniform number decides about all successes in the last step.

For each pair of an edge and one of its ends, $S$ contains the number for the colour of this vertex and the number for the colour that the edge gives to it. These are one or two numbers. If the two ends of an edge have the same colour, they are two for at least one end, because the edge gives its ends different colours. So $|S|\ge2k+b$. For equality take a best colouring. Let each edge give its ends their colours if these differ. Otherwise let it give the first end its colour and the second end another one. Then permute the three colours at random, which gives all answers the right laws. With $N=6k$ we get the formula. It is $\frac12-\frac1{36k}$ if and only if the graph has a proper colouring with three colours, and this is NP-complete to decide \cite{garey1976}. Further steps with one possible token can be added.
\end{proof}
By Corollary~\ref{cor:group-rates} the same holds for the smallest probability that a given step is blamed, over all samplers with independent steps and all refinements.

\paragraph{How much precision matters.}
Write $P_*$ for the smallest conditional probability that $D$ passes, with independent
inputs at the steps. The first hard case in Theorem~\ref{thm:ind-hard} admits an
approximation in polynomial time at any fixed additive error. The dependence on
the error matters.

\begin{corollary}[Precision and the number of tokens]\label{cor:ind-gap}
There is an integer $d>0$ such that for each fixed $T\ge4$ it is NP-hard to
distinguish $P_*\le q$ from $P_*\ge q+1/(d|A|)$, with numbers in unary or
binary. This holds for a single editable step and a certain failed record.
\end{corollary}
\begin{proof}
For some fixed $\gamma>0$ it is NP-hard to distinguish a graph that can be
properly coloured with three colours from one for which every such assignment
leaves at least a fraction $\gamma$ of the edges with both ends the same colour
\cite[Theorem~3.3]{petrank1994}. Count repeated edges separately.
Use Theorem~\ref{thm:ind-hard} with $q=1/2-1/(36k)$. In the second case the
excess over $q$ is at least $\gamma/(36k)$. There are at least $k$ tokens, so
take $d\ge36/\gamma$. The construction uses only polynomially large integers.
\end{proof}
An estimate within $\eta=1/(3d|A|)$ separates the cases by comparison with
$q+\eta$. Thus a running time polynomial in both the input length and the reciprocal
of the additive error would imply $\mathrm{P}=\mathrm{NP}$.

\begin{proposition}[A grid for three variable depths]\label{prop:ind-grid}
Suppose there are three variable depths. For each positive integer $m$, the
linear program below uses at most $4^m$ grids. Its minimum $U$ and the pass
probability $P$ of a compatible sampler obtained from an optimal solution satisfy
\[
             P_*\le P\le U\le P_*+2/m .
\]
\end{proposition}
\begin{proof}
Write $r<u<v$ for the three depths. The proof of Theorem~\ref{thm:ind-quantile} chooses one pair
of laws at $u,v$ that works for \emph{every} incoming set $B$ before $u$.
Indeed, at $v$ all successful events are initial intervals of minimum length.
At $u$ the scores at the different histories use the same quantile level,
independent of the draw at $v$. Thus for every threshold the events of exceeding
it are nested and have minimum probability. Neither construction uses $B$.

Let $H$ be the set reached before $r$ by the deterministic updates $J$.
For $h\in H$ and answer $b$, start with $\{hs_r,hb\}$ and apply the deterministic
updates up to $u$, obtaining $B_{hb}$. With the quantiles $Q_x$ at $u$, put
\[
 f_{hb}(t)=\max_{x\in B_{hb}}Q_x(t),\qquad
 F_z(t)=\max_{h\in H} f_{h,z_h}(t).
\]
An update takes a union to the union of its images. Given the vector $z$ at
$r$, the set arriving at $u$ is therefore $\bigcup_{h\in H} B_{h,z_h}$.
The same two later laws attain the minimum for every $z$, so
\[
            P_*=\min_{q_r\in\mathcal Q_r}
                 \sum_z q_r(z)\int_0^1 F_z(t)\,dt .
\]

For the given $m$, cover the graph of each $f_{hb}$ from above
by columns of heights $g_{hb,j}=\lceil m f_{hb}(j/m)\rceil$ in units of $1/m$,
for $1\le j\le m$. The least heights covering all the selected graphs are
$R_j(z)=\max_h g_{h,z_h,j}=\lceil m F_z(j/m)\rceil$. Put $C(R)=\sum_j R_j/m^2$.
Since $F_z$ is nondecreasing, the upper and lower rectangle sums differ by
at most $1/m$, taking $F_z(0)=0$. Rounding the heights adds at most $1/m$.
Thus
\[
             0\le C(R(z))-\int_0^1 F_z(t)\,dt\le 2/m .
\]
This cost is paid once for the maximum, however many histories are reached.

Enumerate all $\binom{2m}{m}\le4^m$ nondecreasing vectors $R$ of $m$ heights
in $\{0,\ldots,m\}$. Minimize $\sum_R w_R C(R)$ over nonnegative masses with
\[
 \sum_R w_R=1,\qquad
 \sum_b x_{hbR}=w_R\quad(h,R),\qquad
 \alpha_r\sum_R x_{hbR}\le K(b\mid h)\quad(h,b).
\]
Set $x_{hbR}=0$ if some $g_{hb,j}>R_j$ or if $h=s_{<r}$ and $b\ne s_r$.
For histories outside $H$ use zero heights.

Each feasible law of $z$ gives such masses by taking the probabilities of
$R(z)=R$ and of this event together with $z_h=b$. Conversely, draw $R$ with
masses $w_R$. Given a draw of positive mass, choose the answers independently
with probabilities $x_{hbR}/w_R$. This meets the caps, pins the factual answer
and gives $R(z)\le R$ in every column. Only answers at depth $r$ share this
draw. Extending by residual masses as above gives a compatible sampler.
Hence the optimum $U$ of this linear program equals the least expected rounded
area. Applying the error bound to a minimizing law for $P_*$ proves the claim.

\end{proof}

\paragraph{Time at fixed precision.}
For rational $0<\eps\le1$, set $m=\lceil 2/\eps\rceil$. With at most two
variable depths use Theorem~\ref{thm:ind-quantile}. With three use
Proposition~\ref{prop:ind-grid}. This covers every four-step instance since the
first response is pinned. In either case the additive error is at most $\eps$.
For nonempty $D$, Corollary~\ref{cor:group-rates} gives the same minimum for the
probability of blaming at least one member.

The profiles need only be evaluated at the grid points. Traverse the explicit
tree, sort row scores and compare cumulative masses with $\alpha_u j/m$.
Sums of input rationals have polynomial bit length by using the product of their
denominators. Only the variable depths require new arithmetic on probabilities.
The program has at most $4^m(1+|H_r||A|)$ unknowns and coefficients of polynomial
bit length in the input and $\log m$. Polynomial-time rational linear programming
\cite{khachiyan1979} gives a running time of $2^{O(1/\eps)}$ times a polynomial in the bit
length of the explicit rational tables and the question, including the time to
compute the weights describing the sampler. There is no need to list all outcomes of its independent draws.

With exactly three variable depths, the upper estimate alone can also be computed
directly on binary integers. Fix the resolution
$n=m+1$. For a history $h$ let $N_h(S)$ be the answers allowed at $h$ by at
least one grid in a set $S$ of grids, including the restriction on the recorded
answer. For nonnegative $w_R$ summing to one, the masses $x_{hbR}$ exist exactly when
\[
  \alpha_r\sum_{R\in S} w_R\le\sum_{b\in N_h(S)}K(b\mid h)
  \qquad\text{for every $h$ and $S$}.
\]
Indeed, send demand $\alpha_r w_R$ from each grid to its allowed answers,
with capacity $K(b\mid h)$ at answer $b$. These inequalities are precisely the
cut conditions for sending all the demand. For each $S$ retain the smallest
right side over $h$. Thus only a fixed number of variables and inequalities
remain at fixed $n$. The tests for membership in $N_h(S)$ compare sums of
integer row entries, after clearing the common denominator. Add the cost
constraint $\sum_R w_R C(R)\le k/n^2$ and eliminate the variables by pairing
lower and upper bounds. Here $C$ uses resolution $n$. The number of elimination
steps depends only on $n$, so the integers have polynomial bit length. The
first feasible $k=0,\ldots,n^2$ gives an upper estimate $k/n^2$ of $P_*$
with error at most $2/n+1/n^2\le 2/m$. This test computes the value bound
without solving for the sampling weights. For fixed $m$, the machine finds
the three depths by scanning the binary table, record and group.

\paragraph{Relative accuracy.}
For three variable depths, the encoding of probabilities matters if we require
$P_*\le P\le U\le(1+\eps)P_*$. Suppose that every input probability is
an integer divided by $D_0$. In time $(2D_0)^{O(1/\eps)}$ times a polynomial
in the input length one can achieve this guarantee, including at zero. This
is polynomial time for each fixed $0<\eps\le1$ when $D_0$ is in unary.

Indeed, at $v$ the least probability when the hold fails is the positive
part of one minus the failing mass divided by $\alpha_v$. The scores at $u$
are thus multiples of $1/(D_0\alpha_v)$, since the intervening updates take
maxima. At $u$ the quantiles change at multiples of $1/(D_0\alpha_u)$.
Every positive height of $F_z$ is at least $1/D_0$, and every nonempty
strict superlevel set of $F_z$ is a terminal interval of length at least $1/D_0$.

Put $\rho=1+\eps/3$ and take the least $m\ge0$ with $\rho^m\ge D_0$.
Place column boundaries at $1-\rho^{-j}$ for $0\le j\le m$ and at $1$.
On each column take the value at its right endpoint. Each nonempty strict
superlevel interval grows in length by a factor at most $\rho$, since its
length rounds up to the next grid distance from $1$. Integrating these lengths
bounds the area by $\rho$ times its original value. Round each positive
height up to a member of $\{\rho^{-j}:0\le j\le m\}$, at a further factor
of at most $\rho$. Both operations commute with maxima. Use the same linear
program with areas weighted by column widths. There are at most $4^{m+1}$
grids, their entries have polynomial bit length in $m$ and the input length,
and $\rho^2\le1+\eps$.

In binary, even some fixed relative accuracy is NP-hard in four steps.
In the graph construction of Theorem~\ref{thm:ind-hard}, give index $j$
probability $2^{N-1-j}/(2^N-1)$ at step three. Make the probability of
success at step four $(1+\varphi)2^j/2^N$. The scores are nondecreasing
in $j$ at each history, with possible ties. By Theorem~\ref{thm:ind-quantile},
a common index and nested success events still minimize the chance given
the second answers. Each index mass times its base score is $1/[2(2^N-1)]$.
Thus the minimum given those answers is $(N+|S|)/[2(2^N-1)]$.
The same random permutation of colours attains $|S|=2k+b$.
As $N=6k$, the ratio between the lower bound when $b\ge\gamma k$
and the value at $b=0$ is $1+\gamma/8$, with $\gamma$ as in
Corollary~\ref{cor:ind-gap}. Even two-sided relative error $\gamma/32$
separates these cases, taking $\gamma\le1$. A common denominator
$6\cdot2^N(2^N-1)$ has polynomial bit length.

\paragraph{More depths with few uncertain histories.}
The obstacle to iterating the grid construction is the random set of histories
entering the last three variable depths. The five-step example before
Theorem~\ref{thm:ind-quantile} shows why we must choose a single law for
all these sets. We give an additive bound with no restriction on the horizon
when only a bounded number of earlier histories require a choice of law.

Write $r<u<v$ for the last three variable depths. Set $\delta=\eps/8$
and divide it into nonnegative rational budgets $\delta_j$ for $j<r$,
for example $\delta/(r-1)$ each when $r>1$. At a history before step
$j\notin D$, the conditional cap on answer $b$ is
$\min(1,K(b\mid h)/\alpha_j)$, with the factual row pinned.
Call an answer a default if the other caps sum to at most $\delta_j$.
Count in $B$ the histories at these earlier steps without a default.
We can omit histories unreachable by edits, holds and supported answers.
An upper bound and a compatible sampler within additive $\eps$ can be
computed in time $f(B,1/\eps)$ times a polynomial in the explicit input length.

\emph{Freezing the defaults.}
Force all defaults, keeping holds available. The new minimum $P_0$ is at most
$P_*+\delta$. To see this, change one depth at a time, fixing the other depths'
draws. If a new success can arise, choose one reachable default that leads to
success. It already occurs with probability at least $1-\delta_j$, independently
of the other depths. Conversely, restore all defaults at depth $j$ using a
single exceptional event of probability $\delta_j$, independently across depths.
For each frozen row subtract $1-\delta_j$ at its default from any feasible
marginal and use the normalized remainder on the exceptional event. Zero
budgets require no change. Restoration costs at most $\delta$ in total.

\emph{Separating the histories.}
Cut the history tree at each of the $B$ remaining choices, keeping the hold
edge and cutting the other outgoing edges. Follow all allowed updates within
each component. Each answer selects a component below its cut edge, or the
empty set for the held answer. Include the root component as a separate
choice with only one answer. Each component gives a disjoint group of histories
before $r$ and a list of further choices. Starting at the root, activate the
choices in its list, then those in the components selected by their answers,
and so on. At most $n=B+1$ groups are selected. At most $B$ answers have
a nonempty list. Call those answers special. Their identities determine
which choices are active.

Use $m=\lceil2/\delta\rceil$ and let $K_0\le4^m$ count the grids.
For each group $x$ let $\Pi_x$ be the possible distributions of a covering
grid in the linear program of Proposition~\ref{prop:ind-grid} restricted to
its histories. An empty group can use the zero grid. Draw a vector of grids
$Y_x$ for \emph{all} groups, with marginals in $\Pi_x$, independently of the
earlier answers. Minimize the expected area of the maximum of the selected
grids over this vector law and the earlier laws. Its minimum $W$ satisfies
$P_0\le W\le P_0+\delta$. Indeed, the groups are disjoint, so given all grids
we can realize the conditional row laws separately within each group. Conversely,
an optimal law at $r$ gives the least covering grid of each group. Taking
their maximum rounds the overall profile only once.

\emph{A common list of slots.}
Assign to each group one fixed list of $M=\lceil n^2K_0/\delta^2\rceil$ grids.
Use a common uniform slot in these lists. Charge each selected group a penalty
equal to the least total variation distance of its uniform slot law from
$\Pi_x$, rounded up to a multiple of $1/\lceil n/\delta\rceil$.
Compute the distance by linear programming. Minimize the expected area plus
penalties over lists and earlier laws. Its minimum $W'$ satisfies
$W\le W'\le W+2\delta$. For the first inequality, correct every group's
grid to its nearest feasible law by matching the common mass and pairing
the remainders, before consulting the earlier answers. The sum of penalties
bounds the probability that any selected grid changes. For the second, take
$M$ independent copies of an optimal vector as slots. The expected area is
$W$. At a marginal $p$, the expected distance from the empirical law is at most
$\tfrac12\sum_i\sqrt{p_i(1-p_i)/M}\le\tfrac12\sqrt{K_0/M}$.
Independence charges this for at most $n$ groups. Rounding adds at most
$\delta$, so some fixed lists suffice.

\emph{Finding the lists.}
There are $s_0=K_0^M$ possible lists. Label each answer by its list,
rounded penalty and, for special answers, identity. The cost for given labels
at all choices is known and at most $n+1$. At each early depth the number
of label tuples is at most
$N=[s_0(1+\lceil n/\delta\rceil)(B+1)]^n$.
Include the root choice at its own depth. There are at most $n$ depths with choices.

Put $\tau=\delta/(2nN)$. Enumerate lists for special answers. Within each
row group the ordinary answers by their vector of rounded penalties for all
lists, and sort each group by decreasing cap. Answers used with marginal mass
above $\tau$ can come first. Indeed, exchange such an answer with any preceding
lighter one, swapping both lists and occurrences throughout the row law.
Both caps still hold and the labels are unchanged. Enumerate these prefix
lengths up to $\lfloor1/\tau\rfloor$ and lists for the prefix answers.
The number of groups per row is at most $(1+\lceil n/\delta\rceil)^{s_0}$.

Let $Q=\lceil(n+1)nN/\delta\rceil$. For each tuple at each depth enumerate
a lower probability $t$ in multiples of $1/Q$ from zero to one.
At each depth independently use a linear program to find a tuple distribution
with each probability in $[t,t+1/Q]$. In each row allocate mass to answers
and lists, matching the tuple marginals on labels. Impose the caps, the
assigned lists and a total mass at most $\tau$ per remaining answer.
Score each feasible guess by summing the costs weighted by products of
the lower probabilities. Rounding down shows the least score $V$ is at most
$W'$. With the feasible product law the cost is at most $V+\delta$, since
the total mass lost in the products is at most $nN/Q$.

Fix the tuple laws, answer totals and assigned allocations. In each row
choose a vertex of the remaining transportation polytope between answers
and labels. Positive entries form a forest, since a cycle permits alternating
perturbations. Thus at most $N$ answers split between labels. Draw each
depth's tuple independently and choose each answer conditionally on its
label. Give each split answer just one of its lists permanently. This leaves
activation unchanged. The area increases by at most one if a selected list
changes and each changed penalty by at most one, an expected increase at
most $2nN\tau=\delta$. Correct the slot laws and restore the defaults.
This gives the claimed sampler and the upper bound
$V+3\delta\le W'+3\delta\le P_*+7\delta$.
All enumeration bounds depend only on $B,1/\eps$. The remaining traversals
and rational linear programs have polynomial cost in the input length for
these fixed parameters. The argument gives no such guarantee for unrestricted $B$.

\subsection{Sharp probabilities with shared randomness}\label{app:linked-paths}

Allow the step inputs to be dependent as in Proposition~\ref{prop:linked}. On every fixed chain of nested histories the corresponding natural answers in the response table must be independent with the stated row laws. We impose no conditions across incomparable histories. Any joint law of a table satisfying the chain condition can serve as a sampler. Give every step a copy of the random table and read the required row.

For a complete transcript $x$ let $z_u(x)=(u(x_{<1}),\ldots,u(x_{<T}))$. Given a predicate $\Phi$ on pairs of strings of length $T$, consider the event
\[
       W=\{u:\text{some transcript }x\text{ satisfies } \Phi(x,z_u(x))\}.
\]
For instance $\Phi$ can require success and allow at most $k$ edited positions, all in $D$. It may read the natural answers even at steps that were forced. This permits an intervention chosen with knowledge of the table.

For a history $h$ let $E_h$ be the event that the table gives the recorded answer $s_r$ at every recorded prefix $s_{<r}$ that begins with $h$. If there is no such prefix, $E_h$ always holds. Write $m_h=\Pr(E_h)$. Thus $m_h=1$ off the factual path and $m_h=\prod_{j>|h|}\alpha_j$ on it. In particular $m_{\emptyset}$ is the probability of the record. At a nonterminal $h$ put $e_h=\min_a m_{ha}$. At most one of the child masses can be less than one. Let $A_h$ contain all tokens at an off-record history and only $s_{|h|+1}$ on the record.

\begin{theorem}[A successful path under linked noises]\label{thm:linked-paths}
At a leaf put $\ell(x,z)=v(x,z)=\mathbf 1\{\Phi(x,z)\}$. For shorter prefixes $h$ and natural-answer strings $z$ of the same length, write $\ell_a^b=\ell(ha,zb)$ and $v_a^b=v(ha,zb)$. Set
\begin{align*}
 \ell(h,z)&=\sum_{b\in A_h}K(b\mid h)
       \left[e_h-\min_a\{m_{ha}-\ell_a^b\}\right],\\
 v(h,z)&=\sum_{b\in A_h}K(b\mid h)
       \min\left\{e_h,\sum_a v_a^b\right\}.
\end{align*}
The attainable values of $\Pr(W\mid s)$ under the chain condition are the whole interval
\[
 \left[\frac{\ell(\emptyset,\emptyset)}{m_{\emptyset}},
       \frac{v(\emptyset,\emptyset)}{m_{\emptyset}}\right].
\]
\end{theorem}
\begin{proof}
For the subtree at $h$, fix the ancestor answers $z$ as parameters. The two marks bound the \emph{unconditional} mass in that subtree on which $E_h$ holds and some continuation satisfies $\Phi$. We show both bounds are attained. This is immediate at leaves.

Condition on row $u(h)=b$ of positive probability. Within each child subtree the law still satisfies the chain condition, since $u(h)$ belongs to every extended chain and is independent of the vector of later answers on it. Conversely, any coupling of child laws satisfying their chain conditions may be used given $b$, and the choices may differ with $b$. Each chain visits just one child and its law there is the prescribed product for every $b$. This proves the converse without any independence assumption between children.

Rows $b\notin A_h$ preclude $E_h$. Otherwise $E_h$ is just the one possible remaining factual constraint of probability $e_h$ among the children. In each child $a$ let $W_a$ be the existence of a qualifying continuation. The event we want is $E_h\cap\bigcup_a W_a$. Its mass is at most $e_h$ and at most $\sum_a v_a^b$, since $E_h\subseteq E_{ha}$. The complementary event within $E_h$ equals $\bigcap_a(E_{ha}\setminus W_a)$. Its mass is at most $\min_a(m_{ha}-\ell_a^b)$. These are the two stated bounds.

For the lower endpoint take child laws attaining their lower marks. Couple the events $E_{ha}\setminus W_a$ as initial intervals of one uniform number, so the intersection has the smallest of their masses. For the upper endpoint use upper-attaining child laws. Lay out the factual child first, with $E_h$ an interval of length $e_h$ and its successful part at one end. If no child is factual, start with the entire unit interval and no part covered. Place each remaining child's success event on as much of the still uncovered part of $E_h$ as possible and any excess anywhere else. Its mass is $v_a^b$ because that child is off the record. The covered length is exactly the upper bound. In both constructions draw each child's full table conditionally on the assigned event or its complement, using the three-way partition into success on the record event, failure on it and outside it for the factual child when needed. Null cells require no sampling. The marginal child laws are preserved.

Average over $b$. At the root divide by the common record probability. Mixing two table laws preserves all prescribed chain laws and that denominator, yielding every intermediate probability.
\end{proof}

\begin{corollary}[Clearing a group on the recorded run]\label{cor:linked-clear}
For $\Phi$ requiring $g(x)=1$ and $I_u(x)\subseteq D$, the smallest probability of blaming some member of $D$ over linked samplers and refinements is $\ell(\emptyset,\emptyset)/m_{\emptyset}$ under each definition. In particular a group can be cleared almost surely exactly when the lower mark vanishes. The largest probability of any specified complete list $S$ is one minus this minimum for $D=S^c$.
\end{corollary}
\begin{proof}
The event is exactly $\Pass_u(D)$ by Lemma~\ref{lem:edited}. At a fixed table this event forces blame in $D$. Otherwise one refinement can realize precisely $D^c$ on every such table by the construction in Theorem~\ref{thm:joint-lists}. That argument does not need step independence.
\end{proof}

For the full family in Theorem~\ref{thm:whole-list}, take $\Phi$ to report a successful transcript whose edited positions violate the family condition. Once the unconditional singleton restriction in the original case is checked, one minus the lower endpoint is the greatest probability of attaining the family. With a group and a budget one need track only the remaining budget, rejecting immediately if an edited step is outside $D$ or exceeds the budget. Without a budget a single admissibility flag suffices. For a family the edited set suffices. In these cases the recursion can discard the rest of $z$.

\begin{example}[A half becomes zero]\label{ex:linked-half}
In the three-bit example of Section~\ref{sec:replay-main} write $B_a$ for the response after $a$ and $C_{ab}$ for the response after $ab$. Modified passing of $\{A\}$ is exactly $B_1=1$. With independent step inputs only $B_0=0$ matters for predicting $B_1$ from the record. Since $\Pr(B_1=0)=1/4$ and $\Pr(B_0=0)=1/2$, the smallest chance of passing is $1/2$, attained by placing all zeros of $B_1$ among the zeros of $B_0$. Under the chain condition draw $A,B_0$ and the four $C_{ab}$ as independent fair bits. Set
\[
           B_1=0\quad\Longleftrightarrow\quad B_0=C_{00}=0 .
\]
The law of $B_1$ is correct and it is independent of $A$ and both $C_{1b}$ jointly. Every chain has its required law. Conditional on $000$, $B_1$ is now zero for sure. Both classes permit the upper endpoint one, by placing all zeros of $B_1$ among the ones of $B_0$.
\end{example}

\subsection{Testing for links without saving the random inputs}\label{app:linked-tests}

In Example~\ref{ex:linked-half} one can check the link by asking two questions on a fresh run. Would step two give $B_1=0$? Would step three give $C_{00}=0$? The probability of two yeses is $1/4$, twice the product of the individual probabilities. This requires access to the answers at the proposed histories while the random inputs are available. Watching the natural run alone misses the link.

Let $Q$ be the joint law of the $T\ge1$ random inputs $U_r$, and $Q^\otimes$ the product of their marginal laws. For each step choose a measurable test $U_r\in A_r$. A step can be skipped by making its test always true. Write $E_A$ for the event that all tests pass. For example, prescribe a record and a transcript after an edit. At each step, check that the input gives the prescribed answer at each of the two proposed histories, applying the edit where specified. All tests pass exactly when both transcripts occur on the same tape. This works for any finite number of prescribed transcripts.

\begin{proposition}[Two bits per run]\label{prop:linked-cuts}
Split the steps into two groups. Each group reports one bit, whether all its tests pass. For each split compare the probability of two yeses with the product of the probabilities of the two yeses separately.
\begin{enumerate}[label=(\alph*)]
\item Call the splits sufficient if, for every choice of input space and law, agreement for all tests on all splits is equivalent to independence. They are sufficient exactly when they separate every pair of steps. A sufficient family of $m$ splits exists exactly when $T\le 2^m$.
\item Given such splits, for any one $E_A$ there is a list of at most $T-1$ comparisons such that, if each differs by at most $\eta\ge0$, then
\[
             |Q(E_A)-Q^\otimes(E_A)|\le (T-1)\eta .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
To check a set of at least two steps, choose a split separating two of them and skip all steps outside the set. Repeat on each side down to single steps. There are $T-1$ splits in this tree, counting repeats. At each split the error for the set is at most $\eta$ plus the errors for its two parts, since changing two factors in $[0,1]$ changes their product by at most the sum of their absolute changes. Single steps have zero error. This proves (b), and at $\eta=0$ gives independence by testing all rectangles. Independence itself gives agreement on every split.

If two steps are never separated, let them read the same fair bit and make all other inputs constant. On each split one side is constant, so every comparison agrees. For the count, assign each step the string of its $m$ sides. Separation means exactly that the strings are distinct \cite[p.~76]{renyi1961}.
\end{proof}

The count in (a) concerns comparisons within each split, with arbitrary tests and exact probabilities. It counts neither the possible tests nor the runs. If the tests can read only functions of the individual inputs, the conclusion concerns the independence of those readings.

\paragraph{One question with finitely many runs.}
For a fixed $E_A$ we can estimate the signed difference directly. In a batch of $T$ independent runs use run $r$ to record one bit, whether step $r$ passes. In the first run also record whether every step passes. Score the batch by the extra bit minus the product of the $T$ individual bits.

We can also ask about $E_A$ given a record $s$. Let $F_r$ be the test that the input at step $r$ gives $s_r$ at $s_{<r}$, so the record event is $E_F$. Assume $Q(E_F)>0$. This time draw the extra bit on a separate run retained only if the entire record matches. For the individual bit at step $r$, retain a run if $F_r$ alone holds, regardless of what the other inputs would give. Use independent streams of fresh runs for all these draws.

\begin{proposition}[One prescribed event]\label{prop:linked-samples}
For $\varepsilon>0$ and $0<\delta<1$, take
\[
                    N\ge 2\log(2/\delta)/\varepsilon^2
\]
independent batches. With probability at least $1-\delta$ their mean score differs by less than $\varepsilon$ from $Q(E_A)-Q^\otimes(E_A)$ in the first experiment, and from $Q(E_A\mid E_F)-Q^\otimes(E_A\mid E_F)$ in the second, each guarantee taken separately. The second count is in retained batches. Including discarded runs, the expected number of fresh runs per such batch is
\[
             \frac{1}{Q(E_F)}+\sum_{r=1}^T \frac{1}{Q(U_r\in F_r)} .
\]
\end{proposition}
\begin{proof}
In the first experiment the extra bit has mean $Q(E_A)$. The individual bits come from separate runs, so their product has mean $Q^\otimes(E_A)$. For any test of probability $p>0$, the time to the first match has the geometric law of mean $1/p$, and the first match has the original law given that test. This gives the stated cost. In the second experiment the extra bit has mean $Q(E_A\mid E_F)$. The mean of the product is
\[
          \prod_r Q(U_r\in A_r\mid U_r\in F_r)=Q^\otimes(E_A\mid E_F).
\]
Indeed each $F_r$ has positive probability, and conditioning the product law on a rectangle conditions each factor separately. In either experiment the score lies in $[-1,1]$. Hoeffding's inequality \cite[Theorem~2]{hoeffding1963} bounds the chance of an error of at least $\varepsilon$ by $2\exp(-N\varepsilon^2/2)$.
\end{proof}

Selecting all runs by the entire record before combining their answers would instead multiply the marginals of $Q$ given $E_F$. In Example~\ref{ex:linked-half} the linked sampler has $B_1=1$ with probability zero given $000$, but with probability $1/2$ given just $B_0=0$. Thus for the question whether $B_1=1$, the second experiment estimates a signed difference of $-1/2$.

\subsection{A countable alphabet}\label{app:countable}

The positive mass of each entire table in Lemma~\ref{lem:support} uses finiteness. Consider a first step with recorded token $0$ and alternatives $a_n$, $n\ge2$. A second step gives $0$ after the recorded token. After $a_n$ it gives $1$ with probability $1-1/n$, and $0$ otherwise. Success requires $1$ at step 2. No changed child passes the finite universal test. Yet conditional on the record, the probability of every edit failing is at most $1/n$ divided by the probability of the record, for every $n$. Hence it is zero.

There is a replacement for the finite test. Keep $T\ge1$ finite and the alphabet countable, with a positive-probability failed record. Let $p_h$ be the row law except that on a factual prefix it assigns probability one to $s_r$. Compute $R_D(h,k)$ from $g$ at the leaves by taking the maximum of
\[
  R_D(hs_r,k),\qquad
  \sup_a R_D(ha,k-1)\quad(r\in D,\ k>0),\qquad
  \sum_b p_h(b)R_D(hb,k).
\]
Omit the middle expression when unavailable. The values refer to an auxiliary experiment that pins the factual responses. They need not equal the posterior probability that a witness exists.

\begin{theorem}[Certainty with countably many tokens]\label{thm:countable}
Consider the original model. On every compatible engine, almost surely given $s$, some subset of $D$ of size at most $k$ passes the modified test, if and only if $R_D(\emptyset,k)=1$. The subset may depend on the table. The same criterion holds for the larger class satisfying the chain condition of Theorem~\ref{thm:linked-paths}. If $\delta=1-R_D(\emptyset,k)>0$, there is an engine with independent inputs across steps on which the conditional probability that no such subset passes is at least
\[
            \prod_{r=1}^T \min\{1,\delta/(T\alpha_r)\}.
\]
Some compatible engine gives such a pass positive conditional probability exactly when $E_D(\emptyset,k)$ holds, as in Theorem~\ref{thm:budget}.
\end{theorem}
\begin{proof}
The value is the supremum of success probabilities of policies in the auxiliary experiment. One inequality follows by induction. For the other choose within $\varepsilon/T$ of the best branch and token at each node. The accumulated loss is at most $\varepsilon$. There are only countably many choices. Under any law satisfying the chain condition, simulating the policy on the response table, with factual responses pinned, has this auxiliary law. Indeed each single path tests prescribed responses at a subset of one chain, so its probability is the same product. Sum over paths.

On the event of the record, every success of this simulation gives an ordinary intervention witness by Lemma~\ref{lem:path}. With root value one the probability of the record together with absence of a witness is therefore at most $\varepsilon$ for every $\varepsilon>0$.

For the converse put $d_r=\delta(1-r/T)$ for $0\le r\le T$. Call a budget $j$ bad at a history $h$ just before step $r$ if $1-R_D(h,j)\ge d_{r-1}$. At a complete transcript $x$ every budget is bad if $g(x)=0$, and none is bad if $g(x)=1$. At each history with any bad budget among $0,\ldots,k$, consider the largest such budget $j$. All hold and paid choices then have next deficit at least $d_{r-1}>d_r$. Under $p_h$ the deficit after a natural response has mean at least $d_{r-1}$. It lies in $[0,1]$, so the responses with next deficit strictly above $d_r$ have probability at least $d_{r-1}-d_r=\delta/T$. They serve all smaller bad budgets by monotonicity.

Use one fresh uniform draw in $[0,1)$ per depth. At each off-record row put these good responses for defeating the auditor first in the unit interval, preserving all row masses. At factual prefixes put the recorded response first. It already gives the hold child. On the box with draw $r$ below $\min\{\alpha_r,\delta/T\}$ the record occurs, and every walk from the initial budget ends in failure by induction. Divide its probability by $\prod_r\alpha_r$.

Finally a successful existential play uses finitely many rows. The sampler drawing independently at distinct histories gives the prescribed answers on them and on the factual path with positive probability. Conversely, with countably many rows every realized answer is supported almost surely. This proves the positive-probability test.
\end{proof}

\subsection{When the edit can be any real number}\label{app:real-edits}

There are two uses of countability in Theorem~\ref{thm:countable}. A single policy needs to follow only countably many natural answers. To rule out \emph{every} successful edit, however, we may need to control the answers at uncountably many histories at once.

Keep the horizon finite and the failed record of positive probability. Allow any alphabet, with all its tokens available as edits. Assume that each natural row puts total mass one on its positive atoms. Different histories can have different sets of atoms. For each fixed history the event of giving a specified answer must be measurable. We say that a pass is almost sure if the failures lie in a measurable null set, and exhibit positive probability by giving a measurable set of passes.

\begin{theorem}[Arbitrary edits and discrete natural answers]\label{thm:atomic-edits}
The certainty test $R_D(\emptyset,k)=1$ and the lower bound on failure in Theorem~\ref{thm:countable} still hold, including the certainty test under the chain condition.

For the positive-probability test let the alphabet be a separable topological space. Restrict the samplers by requiring that on almost every tape, for each depth $r$, the set
\[
           \{h:\ |h|=r-1,\ K(u(h)\mid h)=0\}
\]
is open in the space of histories of length $r-1$. Then $E_D(\emptyset,k)$ is again exact for both classes of samplers.
\end{theorem}
\begin{proof}
Each policy in the proof of Theorem~\ref{thm:countable} chooses just one edit wherever it pays. At a natural branch follow the countably many positive atoms. Thus even on the larger alphabet the policy uses only countably many paths. For a fixed chain, the answer vectors made of positive atoms have product masses summing to one. We may therefore sum out unused coordinates. This gives the same policy bound, using a measurable union of successful paths. For the converse, split each row into the two parts used in the spoiling construction and sample each part on its own positive atoms. A common uniform draw at each depth chooses the part. The box of small draws still forces failure and has the same conditional probability as before. Neither argument needs openness.

For possibility, fix a countable dense set of histories at each depth. At each of these histories the answer is supported almost surely. Intersect these countably many events. An open set of unsupported histories would meet the dense set, so on almost every tape every answer is supported. This remains true given the record. Hence a pass requires $E_D(\emptyset,k)$. Conversely, draw independently at all histories using the product of their sets of positive atoms with their row laws. Now the displayed sets are empty on every tape. A winning play and the record specify consistent answers at only finitely many histories, giving a measurable event of positive probability.
\end{proof}

For example, suppose the pairs $(h,b)$ with $K(b\mid h)>0$ form a closed set at each depth. A sampler whose answers are continuous in the history on almost every tape meets the openness requirement, by taking the inverse image of the complement under $h\mapsto(h,u(h))$. The sampler witnessing possibility in the proof need only meet the openness requirement.

\begin{example}[One exceptional edit per draw]\label{ex:diagonal-edits}
Take real tokens, two steps, record $(0,0)$ and success when the second token is nonzero. All rows give zero with probability one. The existential test rejects $D=\{1\}$, $k=1$. Yet the probability that the first step is a modified cause can be any $p\in[0,1]$.
\end{example}
\begin{proof}
The first step gives zero. With a fresh uniform draw $z\in[0,1)$ the second gives one exactly when the first token is $z-1$ and $z<p$. This answer is jointly measurable in the token and draw. Each fixed token gives one with probability zero. The record occurs on every tape, and some edit saves it exactly when $z<p$. The exceptional set of edits on such a tape is a singleton. If instead the set of successful edits is open almost surely, Theorem~\ref{thm:atomic-edits} rules out a pass with positive probability.
\end{proof}

A different difficulty arises if the record itself has probability zero. It persists even for a fixed sampler.

\begin{proposition}[Conditioning at one record]\label{prop:null-record}
Let the run and a Boolean verdict on its response table be measurable, with measurable singletons in the record space. At a record of positive mass every regular conditional law gives the ordinary conditional probability of the verdict. At a record of zero mass the conditional probability can be set to any number in $[0,1]$ without changing the joint law. At a record in the support of the run, versions continuous there agree there, if such versions exist.
\end{proposition}
\begin{proof}
Integrate the conditional probability over the singleton. At an atom division by its mass gives the answer. At a null singleton replace the conditional law there by any Bernoulli law. This preserves measurability and all the defining integrals. Finally, two versions agree almost everywhere. If both were continuous at a support point and disagreed there, they would disagree on a neighbourhood of positive mass.
\end{proof}

\subsection{Repairs with no time limit}\label{app:stopped}

Return to a countable alphabet. Fix a finite failed record $s$ of probability $b>0$. An edited run may continue indefinitely. Suppose success has a finite witness, as when an allowed edit eventually reaches an accepting transcript. There is no common deadline. Write $[q]$ for the event that a table gives a specified finite list $q$ of natural answers. The record specifies such an event $[s]$. A successful transcript constrains only the natural answers along it, omitting edits and holds. Thus success is a countable union $\bigcup_{q\in W}[q]$.

Consider table laws with marginals $K(\cdot\mid h)$ and record mass $b$. Impose a collection $D$ of equations
$\Pr([q]\cap[r])=\Pr([q])\Pr([r])$.
For independent steps take all pairs using disjoint sets of depths. For the chain condition take all pairs using disjoint sets of histories on one chain. These equations suffice since finite answer events generate the corresponding sigma fields.

\begin{proposition}[No time limit]\label{prop:stopped}
Assume the constraints are feasible. Let $m(F,G)$ be the infimum of $\Pr(\bigcup_{q\in F}[q]\mid s)$ imposing only $G\subseteq D$ in addition to the marginals and record mass. Then
\[
  m(W,D)=\sup_{\substack{F\subseteq W,\ G\subseteq D\\ F,G\ \mathrm{finite}}}m(F,G),
\]
and a single law attains the left side.
\end{proposition}
\begin{proof}
Give tokens the discrete topology. The marginal constraints give uniform tightness. For each history $h$ choose a finite set of answers missing mass at most $\varepsilon_h$, with $\sum_h\varepsilon_h<\varepsilon$. Their product is compact and misses mass below $\varepsilon$ by the union bound. Prokhorov's theorem applies on this countable product of countable discrete spaces.

Finite answer events are clopen, so their probabilities are continuous under weak convergence. Thus the marginal and record constraints define a compact set of laws, and the finite problems attain their minima. Write $c$ for the displayed supremum. Requiring the equations in $G$ and conditional success for $F$ at most $c$ gives closed sets with the finite intersection property, by taking unions of finite lists. A law in their intersection satisfies $D$ and has conditional success at most $c$ by continuity from below. The reverse bound follows by restriction.
\end{proof}

Each finite problem uses only finitely many histories. Pool the unmentioned tokens at each row. Split any pool of positive mass using its conditional row law and fill unused rows independently. This preserves every tested event.

Thus every strict lower bound has a finite certificate. Certainty can require the limit. With independent steps, suppose the record stops at step one and changing that token starts fair tosses until the first head. Success is certain but its probability by toss $n$ is only $1-2^{-n}$. The result gives no general convergence rate and excludes verdicts requiring the entire infinite run.

\subsection{The NESS test and an exact probability formula}\label{app:ness-lists}

The structural NESS test follows chains of necessary elements of sufficient sets. See Appendix~\ref{sec:existing} for its definition. Here use finite refinements, or more generally require that every variable have a finite sufficient set in each context. Fix a list $S$. An assignment $x$ \emph{agrees with $S$} if $x_i=s_i$ for all $i\in S$. Consider every such assignment, even one with zero probability in an unedited run. Let $\mathcal H_r(S)$ consist of the recorded history $s_{<r}$ and, when $r\in S$, every $x_{<r}$ for $x$ agreeing with $S$.

\begin{theorem}[Complete NESS lists]\label{thm:ness-lists}
The list $S$ can occur only if $g(x)=0$ for every assignment agreeing with $S$. Given this condition, the following are exact.
\begin{enumerate}[label=(\alph*)]
\item Some refinement gives $S$ with positive posterior probability under some sampler if and only if $K(s_r\mid h)>0$ for every $r$ and $h\in\mathcal H_r(S)$.
\item One refinement gives $S$ almost surely under every compatible sampler if and only if $K(s_r\mid h)=1$ at every \emph{nonfactual} $h\in\mathcal H_r(S)$.
\item The greatest posterior probability over samplers and refinements is
\[
                \prod_{r=1}^T
                \frac{\min_{h\in\mathcal H_r(S)}K(s_r\mid h)}
                     {K(s_r\mid s_{<r})}.
\]
One sampler attains these maxima for all proposed lists, with a refinement chosen separately for each list. Wherever this construction realizes the NESS list it gives the same list under all three Halpern--Pearl definitions, each member a singleton cause.
\end{enumerate}
\end{theorem}
\begin{proof}
Add the outcome to $S$ and call the set $S^+$. At a fixed response table, $S^+$ must suffice at actual values for the equation of each of its members. If some equation can change while the other members are fixed, the unlisted variables pass for this member. By Theorem~\ref{thm:ness}, some unlisted variable is a NESS cause of it and, by transitivity, of the outcome. This contradicts the proposed list.

Conversely, whenever this sufficiency condition holds, request as causes of each variable in $S^+$ all earlier variables in $S^+$. For each other variable request all earlier variables. When sufficiency fails, request all earlier variables throughout. These requests are transitive. They meet every passing group, since by induction over the equations no intervention changing only outside variables can alter any member of a sufficient $S^+$ if the others are free or held at their actual values. The construction of Theorem~\ref{thm:ness} realizes the requests with a single refinement at all tables and makes every listed step a cause on its own under the other tests.

For the output equation, sufficiency is exactly the condition on $g$. For a listed step $r$, it says that $u(h)=s_r$ for all $h\in\mathcal H_r(S)$. The factual row is fixed by the record. At any other requested row the answer is possible exactly when its probability is positive and forced exactly when its probability is one. All requested answers can be put into one legal table, since rows at equal histories request the same token. This gives (a) and (b) by Lemma~\ref{lem:support}.

Finally, at a given step all the required answers must occur on the same random input. Their intersection has mass at most the smallest marginal. Put the factual token first in the inverse distribution function of every row at this step. The required events are initial intervals and their intersection has exactly that smallest mass. The inputs of different steps are independent, and the event includes the factual answer at every step. Divide the product by the probability of the record. The choice of the first token used only the record.
\end{proof}

\begin{example}[Two rare answers]\label{ex:ness-product}
Let the recorded bits be $000$, let success mean $B\lor C$, and propose $S=\{B,C\}$. Along the record the chance of a zero is $2/3$ at each step. The chance of $B=0$ given $A=1$ and that of $C=0$ given $A=1,B=0$ are both $1/3$. Other rows can be arbitrary. Fixing $B=C=0$ forces failure. At each of the two listed steps we need a zero on two histories, with probabilities $2/3$ and $1/3$. Their greatest conditional agreement is $1/2$ at each step, so the greatest posterior probability of this complete NESS list is $1/4$.
\end{example}

\subsection{Clearing a whole group under NESS}\label{app:ness-groups}

Suppose we want to clear every member of $D$, leaving the rest of the list open. Summing the preceding maxima would double-count some tables. Taking only the largest one can miss others.

Start with $S=\emptyset$. Scan the steps in order. Skip each member of $D$. At another step $r$, let $\mathcal H_r$ consist of the histories $h$ of length $r-1$ agreeing with the record at the steps already in $S$. Add $r$ to $S$ when every $h\in\mathcal H_r$ passes the test in the chosen column, using the same column throughout the scan.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
At a table $u$ & Possible (some sampler) & Required (every sampler)\\
\midrule
$u(h)=s_r$ & $K(s_r\mid h)>0$ &
$h=s_{<r}$ or $K(s_r\mid h)=1$\\
\bottomrule
\end{tabular}
\end{center}
A scan succeeds if fixing the final $S$ to its record forces the grade to be zero, whatever tokens are assigned elsewhere.

\begin{theorem}[Clearing a group]\label{thm:ness-groups}
Some refinement clears $D$ at a given legal table exactly when the table scan succeeds. Some refinement clears it with positive conditional probability for some sampler exactly when the possible scan succeeds. One refinement clears it almost surely under every sampler exactly when the required scan succeeds. In this last case a single fixed list disjoint from $D$ suffices.
\end{theorem}
\begin{proof}
For each column, consider sets disjoint from $D$ that meet the column's tests at all their own members. The scan returns the largest such set. Each addition preserves all earlier tests. Conversely suppose a candidate set contains a first step missed by the scan. All its earlier members would already have been kept. The scan would test only a subset of the histories on which the candidate meets the condition, so it would keep this step too. Fixing more steps at their recorded values preserves sufficiency for failure.

The table and possible assertions now follow from Theorem~\ref{thm:ness-lists}, as does sufficiency in the required case. For necessity in that case choose a legal table which answers differently from the record at every row where a different answer is allowed. The table scan here is exactly the required scan. By Lemma~\ref{lem:support} this table must admit clearance.
\end{proof}

Equivalently, start with the free set $C=D$. If some step $r$ outside $C$ has a history $h$ before it that agrees with $s$ outside $C$ and has $K(s_r\mid h)=0$, add $r$ to $C$. Repeat until nothing changes. The steps outside $C$ are exactly the list of the possible scan. Thus some member of $D$ is a NESS cause in every refinement almost surely under every sampler exactly when \emph{some successful transcript} agrees with the record outside this closure $C$. One table giving the recorded answer wherever possible witnesses all possible scans at once. It has positive posterior mass under the independent-row sampler.

Forced modified passing of $D$ always implies that at least one member must be a NESS cause, by the passing-group condition in Theorem~\ref{thm:ness}. The converse holds whenever $K(s_r\mid h)>0$ for every step $r$ and every history $h$ just before it. Then the closure is just $D$, and a successful transcript agreeing outside $D$ gives a modified witness using holds. With zeros, let a tool answer $0$ after query $0$ and $1$ after any other query. Use the alphabet $\{0,1,2\}$, record $00$ and accept only $12$. For $D=\{1\}$, query $1$ makes the recorded reply impossible, so the closure includes step 2. The query must be a NESS cause, although no edit to it, even with holds, can produce reply $2$.

\paragraph{The exact chance of clearing a group.}
At step $r$ with retained set $S$ let
\[
 p_r(S)=
 \begin{cases}
 0,& r\in D,\\
 \displaystyle\frac{\min_{h\in\mathcal H_r}K(s_r\mid h)}{\alpha_r},&r\notin D.
 \end{cases}
\]
Set $V_{T+1}(S)$ to one if fixing $S$ forces failure and zero otherwise. Compute
\[
 V_r(S)=p_r(S)V_{r+1}(S\cup\{r\})+(1-p_r(S))V_{r+1}(S).
\]

\begin{theorem}[Sharp group probability]\label{thm:ness-group-rate}
The greatest conditional probability of clearing all of $D$ over compatible samplers and refinements is $V_1(\emptyset)$. The sampler in Theorem~\ref{thm:ness-lists} attains every group maximum, with a refinement for each question. One added variable per original variable suffices.
\end{theorem}
\begin{proof}
At any sampler and table, clearance requires the table scan to succeed. Conversely, at every successful table request the scan's final list. Elsewhere request every step. The construction in Theorem~\ref{thm:ness-lists} realizes these choices in one refinement, because the sufficiency and transitivity checks are separate for each context. Hence the scan's success probability is the exact maximum for that sampler.

At a step outside $D$, the scan retains $r$ when a single random input reproduces $s_r$ at every requested history. This event implies the factual answer. Its unconditional probability divided by $\alpha_r$ gives the exact transition probability $\rho_r(S)$, since the state depends only on earlier inputs, independent of the current input even given the record. At a step in $D$ put $\rho_r(S)=0$. This proves the recursion with $\rho$ in place of $p$. One can avoid conditioning on unreachable states by multiplying each transition by the probability of reaching it.

For $S\subseteq S'$ there are fewer constraints at $S'$, so
$\rho_r(S)\le \rho_r(S')\le p_r(S')$. Couple the two recursions with one fresh uniform number at each step. Starting from nested retained sets, a step admitted by the first recursion is also admitted by the second. This preserves inclusion, and the terminal test is increasing under inclusion. Finally, the sampler putting the recorded answer first in every row realizes $\rho_r(S)=p_r(S)$ for all states by nested initial intervals.
\end{proof}

\begin{example}[Changing the list with the table]\label{ex:ness-gain}
Use bits $A,B,C$, record $000$, clear $D=\{A\}$, and now accept if $B\land C$. The recorded token has probability $2/3$ on each recorded prefix and on $11$, and $1/3$ on each other prefix. Keeping $B$ alone or $C$ alone has maximum probability $1/2$. For $\{B,C\}$ it is $1/4$. The empty list cannot occur. But in the scan we keep $B$ with probability $1/2$, and if we miss it we can still keep $C$ with probability $1/2$. Either suffices. Thus the greatest probability of clearing $A$ is $3/4$.

Sharing the sampler does not imply sharing the refinement. With just $B,C$, record $00$ and the same grade, take both steps to give zero deterministically at every prefix. Either step can be cleared for certain, by listing only the other one. Clearing both would give the empty list, ruled out by the successful assignment $11$.
\end{example}

\subsection{What if the grader can see only the transcript?}\label{app:honest}

The rejection bit in Section~\ref{sec:intro} feeds the output. Now allow intervenable fields inside the steps but keep the grade a fixed function of the transcript. More precisely, at every supported response table, under \emph{any} intervention, require a free $Y$ to equal $g(X_1\cdots X_T)$ and each free step to give a token of positive probability at its current prefix. We call such a refinement \emph{honest}. Forced tokens may still be arbitrary. As above, refinement compares old interventions at all response tables, even tables of probability zero.

\begin{lemma}[Step order]\label{lem:chronological}
Every such refinement puts $X_i$ before $X_j$ whenever $i<j$. Agreement at every response table suffices for this conclusion.
\end{lemma}
\begin{proof}
Choose distinct tokens $a,b$ and a table whose answer at step $j$ is the token at position $i$ of its prefix. Set every step except $j$ to $a$, then change the setting of $i$ to $b$. The two values at $j$ must differ. If $i$ were tied with $j$ or later in the recursive order, the interventions would agree through the rank of $j$, so induction over the equations would give the same value there.
\end{proof}

\begin{theorem}[A fixed grader]\label{thm:honest}
For the modified test and any group $D$, the following hold.
\begin{enumerate}[label=(\alph*)]
\item $D$ passes in every honest refinement almost surely under every sampler exactly when $F(D)$ holds.
\item A pass in any honest refinement at any table in $\mathcal U_s$ requires $E(D)$.
\item One honest refinement with $T|A|$ bits makes every $D$ with $E(D)$ pass at every table in $\mathcal U_s$.
\end{enumerate}
Thus step $t$ is a modified cause on its own in every honest refinement, almost surely under every sampler, exactly when $F(\{t\})$ holds. It is one in some honest refinement with positive conditional probability under some sampler exactly when $E(\{t\})$ holds. With full support, a step $t$ can never be such a cause exactly when no successful transcript starts with $s_{<t}a$ for any $a\ne s_t$.
\end{theorem}
\begin{proof}
For (a), modified passing persists. The unrefined model, or a passive copy, is honest. Apply Theorem~\ref{thm:budget}.

For (b), take the transcript $x$ of a witness. The output is free since a hold would keep the failure. Therefore $g(x)=1$. A forced step either belongs to $D$ or is held at its recorded token. A free step $r$ after a different prefix gives a supported answer. At a factual prefix it must give $s_r$ itself. Indeed every forced variable earlier in rank then has its actual value. This holds for added variables by the rule for holds and for all earlier steps by Lemma~\ref{lem:chronological} and the prefix equality. The holding lemma through the rank of $r$ gives the claim. These are precisely the moves allowed by the existential test.

For (c), insert a bit $J_{r,a}$ before step $r$ for every $a\in A$. Its equation is
\[
        J_{r,a}=\mathbf 1\{X_{<r}\ne s_{<r}\}.
\]
All bits are actually zero. At a changed prefix $h$ the step takes the first token $a$ in a fixed order with $J_{r,a}=0$ and $K(a\mid h)>0$, if one exists. In every other case it uses $u(h)$. With all bits free no request can take effect, at any table. With arbitrary settings any free step still gives a supported token at a supported table. Keep $Y=g(X_1\cdots X_T)$.

Take a successful path for $E(D)$. Set the steps in $D$ to their path tokens. Hold the other steps whose path token equals the record. At each remaining step $r$ hold just $J_{r,x_r}$ low. Its prefix differs from the record and its path token is supported, so this is the unique request. Induction gives exactly the path. The intervention depends only on the path and $D$, and the refinement does not depend on either.
\end{proof}

\paragraph{One chosen group.}
For a single target path $x$, keep only one bit at each step $r\notin D$ with $x_r\ne s_r$. Let that bit request $x_r$ only at $x_{<r}$ and only when held low. This uses at most $T-|D|$ bits. For a singleton in the three-bit example, no honest refinement makes $C$ alone a modified cause. It still occurs in the cause $\{B,C\}$ on the first engine. The rejection field of Section~\ref{sec:intro} violates the condition because $Y$ reads it even when it is held fixed.

\paragraph{Why the order matters.}
If one compares only the contexts of a particular implementation, one must impose the step order separately. Take two independent fair bits $a,b$ and the steps $X_1=a$, $X_2=b$, with $g(x)=x_1$ and record $00$. Then $E(\{2\})$ fails. In the order $X_2,J,X_1,Y$, set $J=X_2$ and let $X_1$ be one if $X_2=1$ and $J=0$, and $a$ otherwise. This preserves all old interventions for each pair $(a,b)$ and meets both conditions on free variables. Setting $X_2=1$ and holding $J=0$ now succeeds. This description cannot refine the model at \emph{all} tables, which include tables making $X_2$ depend on $X_1$.

\paragraph{Older contingencies.}
Even with step order the two older tests need not satisfy (b). Let the first bit always be zero, let the recorded pair be $00$ and let $g(x)=x_1x_2$. The second step cannot repair the run from its recorded prefix. Yet in every honest refinement both older tests allow the contingency $X_1=1$. Set $X_2=1$ to succeed. Restoring $X_2=0$ gives failure with or without the contingency and with any further restorations, since a free grader uses the transcript and a held grader stays at zero.

\paragraph{Application to a decoder.}
Fix a trained language model and a prompt. Let $K$ give the probabilities of its next token, after all changes that the decoding method makes to the logits. A program that draws each token from these probabilities with fresh random numbers is one compatible engine. So a certificate holds with probability one for this program, given its transcript. Lean checks this implication for any compatible sampling rule. A softmax of finite logits assigns positive probability to every token before any masking. Necessity over the larger class need not be necessity within a fixed implementation family. For instance, a sampler reading only a probability vector and its noise must answer identically on two identical rows at the same depth. The independent table used in Lemma~\ref{lem:support} need not have this property.

\subsection{Larger causes with a fixed grader}\label{app:honest-groups}

Theorem~\ref{thm:honest} classifies passing. To decide whether a step might belong to a \emph{minimal} cause, two kinds of tables are needed. Call $w$ supported if $K(w(h)\mid h)>0$ at every history. A legal table is supported and also reproduces $s$. At any supported table define
\[
 B_w(D)\quad\Longleftrightarrow\quad
 \exists x,\quad g(x)=1,\quad
 x_r\in\{s_r,w(x_{<r})\}\quad(r\notin D).
\]
Write $M_w(D)$ if $B_w(D)$ holds and $B_w(D\setminus\{i\})$ fails for every $i\in D$. This tests minimality by monotonicity. The values used for holds are always the recorded $s_r$, even if $w$ is only supported. Thus $B_w(\emptyset)$ can be true.

\begin{theorem}[Old steps in a minimal cause]\label{thm:honest-groups}
Fix a nonempty set of steps $D$. Use the modified test and the promise of Theorem~\ref{thm:honest}. Each of the following events has positive conditional probability in some honest refinement under some compatible sampler exactly when the stated test holds.
\begin{enumerate}[label=(\alph*)]
\item $D$ itself is a cause. The test is that $M_u(D)$ holds at some legal table $u$.
\item A cause contains an added variable, and its old steps are exactly $D$. The test is that $F(D)$ fails and $M_w(D)$ holds at some supported table $w$. A single added bit suffices. More generally one can require any given positive finite number of added bits in the cause.
\end{enumerate}
A specified step belongs to no larger cause under the promise exactly when (a) fails for every nonsingleton $D$ containing it and (b) fails for every $D$ containing it.
\end{theorem}
\begin{proof}
At a legal table suppose a minimal cause passes by some intervention. Keep every setting on added variables from this witness, including the holds. For each prefix $h$ let $w(h)$ be the answer of the next free step with these settings and the old prefix forced to $h$. The steps are chronological by Lemma~\ref{lem:chronological}, so no later step matters. Substitution in rank order shows that any further intervention on the old steps produces its transcript by this table. Indeed fixed old predecessors can be held at the values they take in the solution without changing the next response. The grade of a free outcome is $g$, and honesty implies that $w$ is supported.

The successful transcript gives $B_w(D)$. If a proper subset sufficed, the same settings of the added variables and the smaller set of old steps, with the allowed holds, would contradict minimality. Hence $M_w(D)$. In (a) all retained settings are actual holds. Without other changes they leave the record unchanged, so $w$ is legal. Conversely a legal table witnessing (a) works in the old model by Lemma~\ref{lem:edited}.

In (b) a pass by $D$ in the original model would persist, contradicting minimality of the mixed cause. Hence $F(D)$ fails. Conversely take a legal table $u$ where $D$ fails, and a supported $w$ satisfying $M_w(D)$. Add one or more bits before the first step, each constantly zero. When all are one, let the free steps use $w$. Otherwise use the original table at the current context. Keep the grade $g$. This is honest even under interventions on the bits, and it preserves every old intervention in every context. At $u$, changing all bits and allowing changes to $D$ gives success. Omitting any bit leaves the original table, where $D$ fails. With every bit on, omitting any step of $D$ rules out success by $M_w(D)$. This proves minimality. Lemma~\ref{lem:support} supplies the required positive probabilities.
\end{proof}

Both tests can be computed backward. Use Boolean vectors with one entry for each subset $E$ of $D$. The entry says whether success can be reached when only steps in $E$ may be changed. At a leaf every entry is the grade. Before a step choose one answer for this history and one vector for each child. The entry for $E$ is true if it is true at the child of the recorded token, at the child of the chosen answer, or, if $E$ contains this step, at some child. The same choices serve every $E$. Keep all vectors that some choice gives. This enumerates exactly the attainable vectors by induction using disjoint subtrees. It suffices to keep entries for $D$ and its one-step deletions. In (a) require the recorded response at each factual prefix. In (b) use the whole support.

\begin{example}[A step that needs a new variable to be blamed]\label{ex:only-mixed}
Take two steps with alphabet $\{0,1,2\}$. The first gives $0$ or $1$ with equal probability and the second always gives $0$. Record $00$. Accept if the first token is $2$ or if both tokens are $1$. In every legal table the first step passes alone by a change to $2$, and the second cannot pass on its own. Thus no cause consisting of steps alone contains the second one. But the supported table whose first answer is $1$ makes the second step alone minimal with holds at $00$. Add a bit switching to this table. The bit and the second step together form a minimal cause, and neither suffices alone.
\end{example}

\subsection{Restricting the older contingencies}\label{app:filtered}

The promise about a grader leaves the two older restoration tests free to introduce new settings through their contingencies. One can test each setting locally on the successful branch. Inspect the complete assignment, including added fields.

\begin{proposition}[A check on contingency values]\label{prop:conforming}
At any fixed context and in any recursive model, an assignment can be produced by interventions on $D$ and actual-value holds elsewhere exactly when every variable outside $D$ has either its actual value or the value of its equation at the predecessors in that assignment. Impose this condition on the successful branch of each older test, leaving all restoration clauses unchanged. Both then agree with modified passing and with modified minimality for every candidate group.
\end{proposition}
\begin{proof}
Necessity follows from the equations. For sufficiency set $D$ to the proposed values and hold at their actual values every outside variable equal to its actual value in the assignment. Each remaining variable already satisfies its equation. Uniqueness gives precisely this assignment. In particular any successful older witness passing the check gives modified success. Conversely, if modified success is possible, set all of $D$ to its values in the witness and use only actual holds for the contingency. The outcome must be free. Restoring $D$ and retaining any subset of such holds returns the factual outcome even with further restorations. The local condition holds, and applying this equivalence to every subset proves equality of minimal causes.
\end{proof}

This permits an outside value different from its recorded one when forcing it is redundant. Merely checking membership in the row support does less. Take two fair bits, a table answering zero everywhere, record $00$ and accept only $11$. A contingency setting the second bit to one makes the first bit a singleton cause under both older definitions, even though the equation at the changed prefix gives zero. Both values have positive probability.

\subsection{A failed price lookup}\label{app:price-example}

A customer asks for the current price in dollars. Encode each of the following choices by $0$ for the first answer and $1$ for the second.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Step & Answers & Natural response\\
\midrule
1. Source & Cache, live & Fair coin\\
2. Tool reply & Old, new & Old after cache, new after live\\
3. Unit & Euro, dollar & Fair coin after every history\\
\bottomrule
\end{tabular}
\end{center}
The observed transcript $000$ has probability $1/4$. The checker accepts a new price in dollars. Changing either the source or the reply gives a fresh success probability of $1/2$. Correcting the unit alone leaves the old price.

\paragraph{Order of the checks.}
One grader checks the price first. Its flag $U=X_2(1-X_3)$ records a failed unit check, and $Y=X_2(1-U)$. The other checks the unit first. Its flag $P=X_3(1-X_2)$ records a failed price check, and $Y=X_3(1-P)$. The two graders agree on every triple. Neither flag was raised on the recorded run.

Suppose that on the recorded draw step 3 would choose euros after any prefix. The following are the minimal causes containing a step.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Model & Modified & Updated and original\\
\midrule
No intermediate & $\{1,3\},\{2,3\}$ & $\{1\},\{2\},\{3\}$\\
Price first & $\{1\},\{2\}$ & $\{1\},\{2\}$\\
Unit first & $\{3\}$ & $\{3\}$\\
\bottomrule
\end{tabular}
\end{center}
With no intermediate, one needs dollars and either a live source or a new reply. The two older tests let one of these changes serve as a contingency for the other. With the price first, hold $U=0$. A live source or a new reply suffices. To make dollars matter a contingency must supply a new price. Restoring euros and holding $U=0$ then leaves success, violating restoration. The same argument with $P$ exchanges the roles of price and unit. In both cases a proposed cause that includes the flag and omits the already passing singletons cannot succeed without a contingency on another step, and with one it fails the same restoration test.

\paragraph{How the menu is ordered.}
On engine I the menu is always (euro, dollar). On engine II a new reply reverses it. The draw chooses a fair position, so every rerun experiment agrees. The recorded run tells us that the first position was chosen. Switch to the live source and retain that draw. Engine I fails and engine II succeeds. With the unit checked first on engine II, all three steps are now singleton causes under all three definitions. The first two changes lead naturally to dollars. The third works with $P$ held low.

\paragraph{What survives.}
The inclusion-minimal certain groups are $\{1,3\}$ and $\{2,3\}$. For the first one, set the source to live and the unit to dollars, leaving the reply to update. It cannot work with the reply frozen at its old value. Thus the possible lists are
\[
 \{3\},\quad\{1,2\},\quad\{1,3\},\quad\{2,3\},\quad\{1,2,3\}.
\]
Of the $19$ antichains, $10$ can occur under the modified test, $6$ under the updated test and $5$ under the original test. Now let step 4 choose with equal probability to send the answer or request a review that always repairs it. On the failed record ending in \emph{send}, this last step is a singleton cause in every refinement on every compatible engine. Fresh success rates after changing steps 1 through 4 respectively are $3/4$, $3/4$, $1/2$ and $1$.

\subsection{How to read three audits of agents}\label{app:tools}

Each tool uses different admissible changes. A guarantee for one search space need not apply to a finer decision model or to a fresh stochastic continuation.

\paragraph{AUDITA \cite{bgaudita}.}
A message must first pass a production test. The tool then grades a minimal modified cause $X^*$ with witness $W^*$ at its actual values by $1/(|X^*|+|W^*|)$. A principal receives the largest grade of a certified cause involving one of its messages, or zero if there is none (equations (1)--(2)). A separate breach test is needed for culpability. Note~S1 specifies variables for certified messages, missed duties and the outcome. Exact replay is distinguished from a demonstration of a drop in risk on a hosted system.

On fixed draws, a certified modified singleton still passes the structural test in every refinement. A certified group still contains a cause. These statements concern the causal test after production has been checked. They do not assert that the production or breach checks will still apply. Robustness to other engines requires a further certificate such as Corollary~\ref{cor:certain-group}. Completeness of a bus record alone does not specify the intervenable variables.

AUDITA uses increasing models, so the rejection flag of Section~\ref{sec:intro} is outside that restriction. For independent message inputs and increasing refinements see Proposition~\ref{prop:negation} and \cite{burnat26}. Even an increasing relay can affect grades. Let three distinct messages all be present with $Y=m_1\lor m_2\lor m_3$. The modified cause is the triple and each grade is $1/3$. Add $n=m_2\lor m_3$ and use $Y=m_1\lor n$. The pair $\{m_1,n\}$ is a second minimal cause, so the strongest grade of $m_1$ rises to $1/2$. This adds a causal intermediate. The result on contracting a single author's conjunctive messages in Note~S6 addresses a different operation.

\paragraph{Pipeline audit \cite{bgaudit}.}
Section~III(c) tests one component against a prescribed null output, keeping the other components at their recorded values. A reversal supplies the edit certificate of Corollary~\ref{cor:all-possible}, with the grade oriented so that reversal is success. Section~V.A(b) reports this for the override on $159$ of $160$ stored traces, including all $70$ flagged cases. When necessary the audit also considers updated contingencies on components, grading a smallest contingency of size $k$ by $1/(1+k)$.

On eight case--model pairs a gate and a later downgrade both supported rejection and the gate preempted the downgrade. Abstract the two positive flags by $G=D=1$. The flat rule $G\lor D$ assigns both responsibility $1/2$. At $L=(1-G)D$, $Y=G\lor L$, the downgrade loses its contingency and gets $0$. After setting $G=0$ and restoring $D=1$, holding $L$ at its actual zero still prevents rejection. With contingencies on components only, as in the audit, the gate keeps $1/2$. If the auditor may also hold $L$, and $k$ counts only the variables that are changed, the responsibility of the gate rises to $1$. The decision is unchanged on old interventions. This comparison illustrates a change of representation, independently of the paper's interval over missing field values. The second layer of the audit averages over fresh runs for each set of disabled components. Its Shapley comparison is invariant when these intervention laws and the null outputs are fixed.

\paragraph{CausalFlow \cite{bgflow}.}
Definition~1 scores a step by the maximum success indicator over proposed replacements with affected descendants recomputed. Section~5.3 uses execution on MBPP and outcome prediction on the other three benchmarks. The procedure searches for an edit and uses no actual-value holds. One verified success with a deterministic continuation certifies a singleton cause. With independent fresh draws, a proposal with success probability $1/2$ would succeed at least once in three trials with probability $7/8$. A positive observation then says little about the historical draws. A prediction requires a separate accuracy argument, and a zero over the proposals does not exclude other repairs. Appendix~\ref{sec:recorded-tests} studies the aggregation of verified outcomes, independently of these interpretation questions.

\subsection{Which uncertainty is being resolved?}\label{app:closest}

\paragraph{Possible executions and possible mechanisms.}
Khan, Lesp\'erance and Rostamigiv \cite[Definitions~7--8]{khan2025} quantify over executions of a nondeterministic action sequence in which the effect holds. Their subsequent work \cite{khan2025knowledge} studies how the agent's knowledge of a cause changes. Our factual execution is known. The response to unseen prefixes and the choice of intervenable variables are unknown. Beckers \cite{beckers25} defines actual causes for models with random equations. We keep the three structural tests and vary the mechanism. Triantafyllou et al.\ \cite[Section~2.2]{triantafyllou2022} explain the ambiguity in counterfactual trajectories and adopt a Gumbel-max model. The follow-up \cite{triantafyllou2023} approximates responsibilities in a specified class of such models. The replay bounds of \cite{lally2026,zhousun2026} handle a specified counterfactual under partial knowledge of the mechanism. Theorem~\ref{thm:whole-list} adds minimality, actual-value holds and variation of the intervenable variables.

\paragraph{Families of repairs.}
Li et al.\ \cite[Section~II.A]{li2026} recover inclusion-minimal sets of events whose replacement by paired clean values makes a replay succeed. A ranking would obscure whether one needs both messages or either one. A verified repair with deterministic continuation or with the remaining steps held fixed supplies a certain group in our setting. Its minimality within a fixed search space need not make it a minimal cause after refinement. Their language-model experiment uses an acceptance threshold of two successes in three trials.

\paragraph{Reruns and restored executions.}
Shah \cite[Section~7]{shah2026} uses a distributional contrast and leaves shared draws across divergent branches open. Pakhomov and Nijkamp \cite{bgreplay} test restoration itself. Luan et al.\ \cite[Section~5.3]{luan2026} repeated $54$ successful executions three times each. Of $162$ attempts, $85$ failed. Glass et al.\ \cite[Section~3]{glass2026} continue recorded runs from every step with fresh draws and measure how much each step changed the chance of success. Such reruns can be informative about the law of a continuation while leaving the original draws unknown.

\paragraph{Evidence removed from a log.}
Zhu and Pu \cite{zhu2026} pair traces with different planted faults but the same visible information. Later work studies trace exports that preserve diagnostic comparisons \cite{xu2026trace,anne2026trace}. If the agent at fault withholds the log of its fault, language models that had named it before blame an innocent agent in $54$ to $62\%$ of the cases of one benchmark \cite{jiao2026}. In the examples here every old value and every old intervention response is retained. The auditor can now also hold an intermediate value.

%% file: range.tex
\section{Exact families under refinement}\label{sec:range}

The proof of Theorem~\ref{thm:joint} needs two facts at a fixed context. First, a group that passes in the old model still passes in every refinement. Second, if no proper part of a nonempty group of variables before the outcome passes in the old model, then some refinement makes the group a cause. The stronger results here prescribe the answers simultaneously at every context and every outcome. It was noted early that added variables can change causal verdicts \cite{strevens08,hh10}, and Halpern began the systematic study \cite{halpern16stab}. For the modified definition he proved that in every refinement some nonempty part of each old cause is a cause \cite[Theorem~4.4.2]{halpern16}. So a cause with one member stays a cause, and a passing group keeps passing. That a passing group keeps passing also follows from a more general comparison of abstract and concrete models \cite[Theorem~16]{kerkhove26}.

In this section, the original model has finitely many variables with distinct ranks, and every variable has at least two values. New variables may share a rank. We call the variables of the original model \emph{old}, and say that $x$ is \emph{before} $y$ if it has smaller rank. Until Appendix~\ref{sec:older}, \emph{cause} means modified Halpern--Pearl cause.

\subsection{Everything not ruled out is possible}\label{sec:free}

Which patterns of verdicts can a refinement produce?

\begin{theorem}[Total freedom]\label{thm:free}
For every context $u$ and every variable $y$, choose a family $\F_{u,y}$ of groups of variables before $y$ such that
\begin{enumerate}[label=(\alph*)]
\item every group of variables before $y$ that passes for $y$ in the original model is in $\F_{u,y}$,
\item if a group is in $\F_{u,y}$, so is every larger group of variables before $y$, and
\item the empty group is not in $\F_{u,y}$.
\end{enumerate}
Then one refinement has, for all $u$ and $y$ at once, exactly the groups in $\F_{u,y}$ as the passing groups of old variables before $y$. No other choice of families occurs in any refinement.
\end{theorem}

The last sentence restates the remarks after Definition~\ref{def:hp}: passing groups keep passing, larger groups pass, and the empty group does not. The theorem says that nothing else is ruled out. For the lamp, neither switch passes alone, so (a) only forces the pair $\{A,B\}$ into the family. Four families remain: only the pair passes, $A$ also passes alone, $B$ also passes alone, or both do. All four occur. The first is the original model, and the other three are the two descriptions and the full log.

The proof is in Appendix~\ref{app:class}. Its idea is as follows. Directly before each old variable we add one bit that turns on when something before it has changed. If the bit is held at its actual value $0$ after a change, the old variable stops following its equation. It finds out which variables have been set, since their values disagree with their equations, and changes if this group is in its family.

No new bit belongs to a cause of an old variable in this refinement. It adds one bit before each old variable except the first, and in general fewer variables do not suffice (Proposition~\ref{prop:count}). Appendix~\ref{app:class} classifies more: it finds every pattern of verdicts on \emph{all} events about old variables, such as ``exactly one of the two lamps is lit''.

\subsection{Persistence of a singleton cause}

Can more detail overturn a verdict about a single variable?

\begin{theorem}[One-way verdicts]\label{thm:oneway}
\begin{enumerate}[label=(\alph*)]
\item If a single variable $x$ is a cause of $y$ in $M$, then it is a cause of $y$ in every refinement of $M$.
\item Some refinement of $M$ makes every variable, on its own, a cause of every later variable, in every context.
\end{enumerate}
\end{theorem}
\begin{proof}
A single variable is a cause exactly when it passes, because the empty group never does. Passing survives refinement, which gives (a). For (b), add directly after each variable $x$ a \emph{copy} $h_x=x$. Let each old variable $y$ keep its equation as long as $h_x=x$ for all old $x$ before it. Otherwise let it take a fixed value other than $a_y$. If only old variables are set, all copies agree with their originals, so this is a refinement. Now hold $h_x$ at its actual value and change $x$. Then every later $y$ takes its nonactual value.
\end{proof}

We call the refinement in this proof the \emph{copied model}. It needs no finiteness, and it returns in Appendices~\ref{sec:final}, \ref{sec:existing} and~\ref{sec:declare}. Part (a) is in Halpern's book \cite[Theorem~4.4.2]{halpern16}. It concerns the definition as stated here. If the definition also consults an ordering of what is normal, (a) still holds as long as the ordering of the old states stays the same \cite[p.~120]{halpern16}. If the new variables change it, a yes can be lost \cite[note~26]{gallow21}.

Part (b) covers bystanders too. For a small example, give the lamp a third switch $Z$ that is on and connected to nothing. Then add one variable:
\[
H=\lnot Z,\qquad Y=(A\lor B)\land(Z\lor H).
\]
Whatever is done to the three switches, $Z\lor H$ is true, so the lamp works as before. But holding $H$ at its actual value $0$ and turning off $Z$ makes the lamp dark. So $Z$ is a cause of the light.

This limits the advice to trust a model once its verdicts settle. A yes about a single variable has settled as soon as it appears. A no about $x$ never settles while $x$ stays before $y$. So if we wait until nothing can change any more, the answer is yes for every variable before the outcome.

\subsection{Who can be cleared}

Verdicts can also be lost. In the first description of the lamp, $A$ passes alone. So there the pair $\{A,B\}$ is no longer a cause of the light, and $B$ is part of no cause.

\begin{theorem}[Who can be cleared]\label{thm:clear}
Let $y$ be a variable and let $X$ be a group with $y\notin X$. Some refinement has no cause of $y$ with a member in $X$ if and only if $X$ does not pass for $y$ in the original model.
\end{theorem}
The proof is in Appendix~\ref{app:class}. It applies Theorem~\ref{thm:free} to a choice of families in which every variable before $y$ outside $X$ passes alone, and in which no group inside $X$ passes.

So two people who each could have been replaced by the other can both be cleared, by two different refinements, but never by the same one. Someone who could have prevented the harm alone can never be cleared. And being cleared is never final, by Theorem~\ref{thm:oneway}(b).

\begin{corollary}[What survives]\label{cor:survive}
A group is a cause of $y$ in every refinement if and only if it consists of a single variable that is a cause of $y$ in $M$.
\end{corollary}
\begin{proof}
One direction is Theorem~\ref{thm:oneway}(a). By Theorem~\ref{thm:oneway}(b), some refinement makes each variable before $y$ a cause on its own, so no larger group is a cause there. A single variable that is not a cause in $M$ is not one in the trivial refinement.
\end{proof}
So the verdict ``the two switches caused the light together'' can always be undone by further detail.

\subsection{The two older versions, and larger groups}\label{sec:older}

\begin{theorem}[The older versions]\label{thm:older}
Let $x$ be before $y$. The following holds for the original, the updated and the modified version alike. In both parts one added variable is enough, for all contexts at once.
\begin{enumerate}[label=(\alph*)]
\item Some refinement makes $x$ a cause of $y$.
\item If $x$ alone passes for $y$ in $M$, it is a cause of $y$ in every refinement. If not, some refinement makes $x$ on its own not a cause of $y$.
\end{enumerate}
\end{theorem}

The proofs of this subsection are in Appendix~\ref{app:older}. The corollary on what survives extends to all versions: a group is a cause of $y$ in every refinement if and only if it consists of a single variable that passes for $y$ in $M$. A group with several members is not a cause where one of them is a cause on its own, and (a) provides such a refinement.

The older versions let us hold variables at values they do not have, so they blame more in a fixed model. This difference is not stable either.

\begin{theorem}[One range for all three versions]\label{thm:range3}
For every context $u$ and every variable $y$ choose a set $\mathcal C_{u,y}$ of variables before $y$. Suppose that $\mathcal C_{u,y}$ contains a member of every group of variables before $y$ that passes for $y$ in the original model. Then one refinement has the following property for all $u$ and $y$, and for the original, the updated and the modified version alike: the old variables that belong to a cause of $y$ are exactly the members of $\mathcal C_{u,y}$, and each of them is a cause on its own. The three versions have the same causes of $y$ in this refinement. If a choice violates the condition, no refinement has the property for any of the three versions.
\end{theorem}

Taking for $\mathcal C_{u,y}$ the variables that belong to a cause of $y$ in the original model under the modified definition, we get the following.

\begin{corollary}[The versions can agree]\label{cor:agree}
Every model has a refinement in which the three versions have the same causes of every old variable. The old variables among their members are those that belong to a cause under the modified definition in the original model.
\end{corollary}

\begin{example}[The loader \cite{hopkinspearl03}]\label{ex:loader}
A prisoner dies if one soldier loads a gun and a second one shoots it, or if a third soldier shoots. The first soldier has loaded, the second has not shot, and the third has. The original version blames the first soldier: if the second had shot and the third had not, the death would have depended on the loading. This example led Halpern and Pearl to change their definition, and the two later versions blame the third soldier only. By Corollary~\ref{cor:agree}, it also goes away without a new definition: in some refinement all three versions blame the third soldier and neither of the others. By Theorem~\ref{thm:older}(a), it comes back just as easily: in another refinement all three blame the first soldier.
\end{example}

The versions do differ in which \emph{groups} they can blame.

\begin{theorem}[The range with groups]\label{thm:groups}
For every context $u$ and every variable $y$ choose a family $\mathcal G_{u,y}$ of nonempty groups of variables before $y$, none of which contains another. Consider one of the three versions. Some refinement has the following property for all $u$ and $y$ at once: the causes of $y$ that contain an old variable are exactly the groups in $\mathcal G_{u,y}$. This is so if and only if the following holds for all $u$ and $y$. Here $D$ ranges over the groups of variables before $y$ that pass for $y$ in the original model.
\begin{center}
\begin{tabular}{@{}ll@{}}
modified version & Every $D$ contains a group in $\mathcal G_{u,y}$.\\
updated version & Every $D$ contains a group with only one member in $\mathcal G_{u,y}$.\\
original version & The same as for the updated version. And all groups in $\mathcal G_{u,y}$\\
& have only one member, even if there is no such $D$.
\end{tabular}
\end{center}
\end{theorem}

In plain words, those who could already have changed the outcome together must still contain a cause. In the updated version they must contain somebody who is to blame alone. So under that version a group of two or more variables before $y$ is a cause of $y$ in some refinement exactly if it does not pass for $y$ in the original model: let $\mathcal G_{u,y}$ consist of this group and all single variables outside it. That causes under the original version have only one member is a theorem of Eiter and Lukasiewicz \cite{eiter02}.

For the lamp, ``both together, neither alone'' is the verdict of the modified version in the original model. Under the updated version no refinement gives it, because the pair passes. For an example of the other kind, let a button turn on two lights, and let a bell ring if the button is pressed and at least one light is on. Nobody presses the button. Under the updated version the two lights together are a cause of the silence. If the button had been pressed, the bell would have rung with the lights on, and stayed silent with both held off. One light alone is not a cause, since the other would have come on. The two lights do not pass, since without the button they make no difference.

\subsection{The range of the modified definition}\label{app:class}\label{sec:proof}

The assumptions are those of Appendix~\ref{sec:range}.

\begin{proof}[Proof of Theorem~\ref{thm:free}]
The last sentence of the theorem was shown after its statement. Fix a context. The new equations may depend on it. Directly before each old variable $j$ except the first, add one bit:
\[
H_j=1\ \text{ if some old variable before } j \text{ differs from its actual value, and } 0 \text{ otherwise.}
\]
So all new bits are actually $0$. After a change the later bits turn on, unless they are held at $0$. Say that there is an \emph{override} at $j$ if some old variable before $j$ has changed and $H_j=0$. This does not depend on whether $j$ itself is set. The new equation of $j$ returns a value $p_j$, defined in order of rank. Let $e_j$ be $a_j$ if there is an override at an earlier variable, and otherwise the value that the original equation gives.
\begin{itemize}
\item Without an override at $j$, let $p_j=e_j$.
\item With an override at $j$, let $T$ be the set of old variables $i$ before $j$ whose value differs both from $a_i$ and from $p_i$. If $e_j=a_j$ and $T\in\F_{u,j}$, let $p_j$ be a fixed value other than $a_j$. Otherwise let $p_j=a_j$.
\end{itemize}
The members of $T$ must have been set, since their values disagree with their equations. So no equation has to be told which interventions were made.

\emph{It is a refinement.} If only old variables are set, all bits follow their equations. Then there is no override, and the original equations run.

\emph{Nothing else passes.} Suppose that $p_j\neq a_j$ after an intervention that sets members of a group $C$ of old variables before $j$ and holds other variables. If there is no override up to $j$, the original model gives $j$ the same value under the same settings of old variables, so $C$ passes there and is in $\F_{u,j}$ by (a). If there is an override before $j$ but none at $j$, then $p_j=e_j=a_j$, which was excluded. If there is an override at $j$, then $T\in\F_{u,j}$. The members of $T$ were set to nonactual values, so $T\subseteq C$, and $C\in\F_{u,j}$ by (b).

\emph{Everything chosen passes.} Let $C\in\F_{u,j}$. Set the members of $C$ to nonactual values and hold the other old variables before $j$. Go through the members $i$ of $C$ by rank. If $e_i\neq a_i$, then something before $i$ has changed. Hold $H_i=0$. This is an override, and $p_i=a_i$. If $e_i=a_i$, leave $H_i$ alone, and again $p_i=a_i$. So $T=C$ at $j$. If $e_j\neq a_j$, leave $H_j$ alone, and $j$ takes the value $e_j$. If $e_j=a_j$, hold $H_j=0$. This is an override, since $C$ is not empty by (c), and $j$ takes the fixed nonactual value. In both cases $j$ changes.
\end{proof}

No new bit belongs to a cause of an old variable in this refinement. A bit matters only through an override, and for that it must have its actual value $0$. If $H_j$ is set to $1$, there is no override at $j$, and there is none either if $H_j$ is left alone. So a group that passes with a new bit in it passes without the bit.

\begin{proof}[Proof of Theorem~\ref{thm:clear}]
If $X$ passes, it passes in every refinement and contains a minimal passing group. If $X$ does not pass, let $\F_{u,y}$ consist of the groups before $y$ that pass in the original model or have a member outside $X$. By Theorem~\ref{thm:free}, some refinement has these as its passing groups. There, each old variable before $y$ and outside $X$ passes alone. Consider a cause of $y$ with a member in $X$. It has no member after $y$, since such a member has no effect on $y$. It has no other old member outside $X$, since that one would be a cause alone. And it has no new member, as we have just seen. So all its members are in $X$ and before $y$, and it passes in the original model. Then so does $X$, a contradiction. One refinement does this for all contexts in which $X$ does not pass, because the families are chosen for each context separately.
\end{proof}

\paragraph{All events.} Theorem~\ref{thm:free} is about single outcomes. We now cover all events about old variables. For an assignment $x$ to the old variables and a group $C$ of old variables, write $(x,C)\in\Rcal(N)$ if some intervention in the refinement $N$ brings the old variables to $x$ by changing only members of $C$ and holding any other variables, old or new, at their actual values. The verdict on every event about old variables can be read from $\Rcal(N)$: the group $C$ passes for $E$ exactly when $(x,C)\in\Rcal(N)$ for some $x$ outside $E$.

Write $D(x)$ for the set of variables where $x$ differs from the actual assignment $a$. Consider these rules for a table $\Rcal$ of pairs $(x,C)$, at each context.
\begin{enumerate}[label=(R\arabic*)]
\item $\Rcal$ contains $\Rcal(M)$, where $M$ is the original model.
\item If $(x,C)\in\Rcal$ and $C\subseteq C'$, then $(x,C')\in\Rcal$.
\item If $(x,C)\in\Rcal$ and $i$ is the first variable in $D(x)$, then $i\in C$.
\item Let $(x,C)\in\Rcal$, and let $x'$ agree with $x$ on the variables of rank below $n$. Then $(x',C')\in\Rcal$, where $C'$ consists of the members of $C\cap D(x)$ of rank below $n$ and the members of $D(x')$ of rank at least $n$.
\end{enumerate}
Rule (R4) says that one can keep the state up to some point and pay for every later difference.

\begin{theorem}[Classification]\label{thm:class}
The tables $\Rcal(N)$, where $N$ ranges over the refinements of $M$ that keep the order of the old variables, are exactly the tables that satisfy \textup{(R1)--(R4)}. One refinement realizes any choice of such tables for all contexts at once.
\end{theorem}

\begin{proof}[Proof that the rules are necessary]
Rule (R1) holds because an intervention on old variables has the same effect in $N$, and (R2) by definition. For (R3), suppose the first variable $i\in D(x)$ is not in $C$. Then every variable before $i$, old or new, has its actual value: old ones by choice of $i$, and new ones because they are either held at their actual values or computed from actual values. Since $i$ is not changed directly, it gets its actual value too, a contradiction. For (R4), repeat the intervention for $x$ on all variables, old and new, that come before the first old variable of rank at least $n$. Then set each later old variable $j$ to $x'_j$ and leave the later new variables alone. A variable set to its actual value counts as held, so only $C'$ is changed.
\end{proof}

\paragraph{The construction.} Let $\Rcal$ satisfy the rules. The bits in the proof of Theorem~\ref{thm:free} tell a variable to change, but not to which value. So directly before each old variable $j$, add one such bit $H_{j,z}$ for every value $z$ of $j$. Say that $z$ is \emph{selected} at $j$ if some old variable before $j$ has changed and $H_{j,z}$ is the only bit of $j$ equal to $0$. The new equation returns a value $p_j$ for $j$, defined in order of rank.
\begin{itemize}
\item If $z$ is selected at $j$, let $T$ be the set of old variables $i$ before $j$ whose value differs both from $a_i$ and from $p_i$. Let $y$ be the assignment that agrees with the current values before $j$, has $y_j=z$, and is actual after $j$. If $(y,T)\in\Rcal$, then $p_j=z$. Otherwise $p_j=a_j$.
\item If nothing is selected at $j$, but something was selected earlier, then $p_j=a_j$.
\item Otherwise $p_j$ is the value given by the original equation.
\end{itemize}

\begin{proof}[Proof that the construction works]
\emph{It is a refinement.} If only old variables are set, the bits of $j$ are all $1$ as soon as something before $j$ has changed. So nothing is ever selected, and the original equations run.

\emph{Nothing else is reachable.} Take an intervention that changes only members of $C$ and leads to $x$. For each $n$, let $x^n$ agree with $x$ on ranks below $n$ and be actual from $n$ on, and let $T_n$ be the set of $i$ of rank below $n$ with $x_i\ne a_i$ and $x_i\neq p_i$. We show $(x^n,T_n)\in\Rcal$ by induction on $n$. For $n=0$ this is (R1). For the step, let $j$ have rank $n$. If $x_j=a_j$, nothing changes. If $x_j$ is neither $a_j$ nor $p_j$, then $T_{n+1}=T_n\cup\{j\}$, and (R4) applies. Now let $x_j=p_j\ne a_j$. If a value was selected at $j$, the equation has just checked the claim. If not, then nothing was selected earlier either, and all values $p_i$ up to $j$ come from the original equations. So the original model reaches $x^{n+1}$ by setting the members of $T_{n+1}$ and holding the variables that have actual values, and (R1) applies. At the end, $(x,T)\in\Rcal$ for the full set $T$. Its members were set to nonactual values, so $T\subseteq C$, and (R2) gives $(x,C)\in\Rcal$.

\emph{Everything in $\Rcal$ is reachable.} Let $(x,C)\in\Rcal$. By (R4), we may assume that $C\subseteq D(x)$. For $j\in C$, set $j$ to $x_j$ and hold $H_{j,a_j}$ at $0$. For $j\notin C$ with $x_j=a_j$, hold $j$ at $a_j$. For the other $j$, only hold $H_{j,x_j}$ at $0$. We show by induction on rank that the old variables take the values $x$. Only the third case needs an argument. By (R3), some variable before $j$ has changed, so $x_j$ is selected at $j$. Each $i\in C$ before $j$ has $p_i=a_i$: if something before $i$ has changed, then $a_i$ is selected at $i$, and otherwise the original equation gives $a_i$. Since $x_i\neq a_i$, the set $T$ contains all members of $C$ before $j$. By (R4) with $n$ just above $j$, together with (R2), the pair $(y,T)$ is in $\Rcal$. So $p_j=x_j$.
\end{proof}

For Theorem~\ref{thm:free}, one bit for each old variable except the first is enough. In general, fewer are not.

\begin{proposition}[How many variables are needed]\label{prop:count}
For every $n\ge2$ there is a model with $n$ variables and a choice of families in Theorem~\ref{thm:free} for which $n-1$ added variables are necessary, whatever values they can take.
\end{proposition}
\begin{proof}
Let all original equations be constant, and choose $\F_{u,j}$ for $j>1$ as the groups that contain $j-1$. In a refinement that realizes this, each $j-1$ passes alone for $j$, so it comes before $j$. Hence the old variables keep their order, and no old variable lies between $j-1$ and $j$. Suppose that no added variable has a rank strictly between them. Change $j-1$ alone and hold any variables at their actual values. The other variables before $j$ have at most the rank of $j-1$. So they do not depend on $j-1$ and are actual, and $j$ sees the same inputs as when $j-1$ is changed and nothing is held. In that case $j$ keeps its constant value. So $j-1$ does not pass alone after all. The $n-1$ gaps are disjoint, and each needs an added variable.
\end{proof}

\subsection{The three Halpern--Pearl versions}\label{app:older}\label{app:range3}

As in Appendix~\ref{sec:older}, \emph{passes} without further words means the sense of Definition~\ref{def:hp}. The empty group has no contingency, since (i) and (ii) in Definition~\ref{def:old} would contradict each other. So in each version, a single variable is a cause exactly when it passes.

\begin{proof}[Proof of Theorem~\ref{thm:older}]
A group that passes also passes in the older senses. So for (a) and for the first half of (b) the modified version is enough, and the first half of (b) is Theorem~\ref{thm:oneway}(a).

For (a), fix $b\neq a_y$. Just before $y$ add $H$, which is $1$ if $x$ differs from its actual value and $0$ otherwise. Let $y=b$ if $x$ differs from its actual value and $H=0$. Otherwise $y$ keeps its equation. If only old variables are set, nothing changes. Holding $H=0$ and changing $x$ gives $y=b$.

For the second half of (b), call a state of the variables before $y$ \emph{lawful} if every variable other than $x$ either has its actual value or obeys its equation. The original model reaches a lawful state by setting $x$ and holding some other variables at their actual values. Since $x$ does not pass, the equation of $y$ gives $a_y$ there. Fix $b\neq a_y$. Just before $y$ add $H$. It is $b$ in a lawful state, and what the equation of $y$ gives in any other. The new equation is $y=a_y$ in a lawful state and $y=H$ in any other. If only old variables are set, nothing changes. The actual state is lawful, so $H$ is actually $b$.

Suppose that $x$ has a contingency $(W,w)$ in the new model. Set $W$ to $w$, and set $x$ and all other variables before $y$ to their actual values, including $H$ if it is not in $W$. By (ii), $y=a_y$. Let $r$ be the state of the old variables before $y$.

If $r$ is not lawful, then $y=H$, so $H=a_y\ne b$. Hence $H\in W$ and $w_H=a_y$. But then $y=a_y$ in the state (i) too, a contradiction.

If $r$ is lawful, it is the actual state. Otherwise look at the first variable that does not have its actual value in $r$. It is not $x$, and its equation reads actual values only, so it does not obey it. So $w$ gives the old members of $W$ their actual values. Then the state in (i) is lawful, and $y=a_y$ there, a contradiction again.

So $x$ has no contingency, and it is not a cause on its own in any of the three versions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:range3}]
\emph{The condition is necessary.} A group that passes for $y$ in the original model passes in every refinement, in all three senses. In each version it contains a minimal passing group, and this is a cause. So some member of the group belongs to a cause of $y$.

\smallskip\noindent
\emph{The construction.} Fix a context $u$. The new equations may depend on it. For each old variable $j$ let $f_j$ be its equation, let $b_j$ be a value other than $a_j$, and let $X_j$ be the set of variables before $j$ outside $\mathcal C_{u,j}$. The assumption says that $X_j$ does not pass for $j$. Directly before $j$ add two variables, first the \emph{proposal} $L_j$ and then the \emph{record} $K_j$. The value of each is a \emph{note}. A note has a list of values for the old variables before $j$, a value for $j$, and possibly a mark. No equation gives a note a mark, and both notes list the current values. The rest is as follows.
\begin{itemize}
\item The variable $j$ copies the value in its record.
\item The value in the proposal is what $f_j$ gives at the current values, if each record before $j$ has the value that the original equation gives at the current values. Otherwise it is $a_j$.
\item The value in the record is the value in the proposal, with two exceptions. It is $b_j$ if the proposal for $j$ or some note for an earlier variable has a mark. And it is $b_j$ if the value in the proposal is $a_j$ but the list in the proposal is not \emph{plausible}.
\end{itemize}
A list $q$ in the proposal for $y$ is plausible if it is plausible at $y$ in the following sense, with $X=X_y$. It is plausible at $i$ if for every old variable $j$ before $i$:
\begin{itemize}
\item if $j\in X$, then $q_j$ is $a_j$ or the current value of $j$,
\item if $j\notin X$, then the current value of $j$ is $q_j$, or $a_j$, or it is the value in the record $K_j$ and the list in $K_j$ is plausible at $j$.
\end{itemize}
This is a recursion on the rank of $i$. In words: the difference between the list and the current values can be explained by changes of members of $X$. The list of current values is always plausible.

\smallskip\noindent
\emph{It is a refinement.} Suppose that only old variables are set. Then there is no mark. By induction on rank, every record has the value that the original equation gives at the current values: the earlier records do, so the proposal has this value, its list is the list of current values, and the record repeats it. So each old variable that is not set follows its original equation.

The actual value of $L_j$ and $K_j$ is therefore the list of actual values together with $a_j$, without a mark.

\smallskip\noindent
\emph{Every variable before $y$ outside $X_y$ passes for $y$ on its own.} Let $x$ be such a variable. Change $x$, and hold all other variables except $y$ and $K_y$ at their actual values. Then $L_y$ has the list of actual values and the value $a_y$. This list is not plausible: the current value of $x$ is not $a_x$, which is both its entry in the list and the value in $K_x$. So $K_y$ and $y$ get the value $b_y$.

Every note for $y$ or for an earlier variable also passes alone: give it a mark, and if it is $K_y$, the value $b_y$.

\smallskip\noindent
\emph{No group inside $X_y$ has a contingency.} Write $X=X_y$. Variables after $y$ do not matter, and neither do notes for them. Suppose that a group $C\subseteq X$ has the contingency $(W,w)$ in the new model. Let $\sigma$ be the state in (i). For a set $Z$ of further variables without $y$ and $K_y$, let $\rho_Z$ be the state in (ii) where $C\cup Z$ is set to actual values and $W$ to $w$. By (ii), $y=a_y$ in every $\rho_Z$, and by (i), $y\neq a_y$ in $\sigma$.

The variable $y$ copies $K_y$. So $K_y\notin W$, since otherwise $y$ would have the same value in $\sigma$ and in $\rho_Z$. By the equation of $K_y$, the following holds in every $\rho_Z$: there is no mark, $L_y$ has the value $a_y$, and its list is plausible at $y$. There is no mark in $\sigma$ either, since only $W$ could bring one.

We claim: \emph{if a list $q$ is plausible at $i$ in $\rho_Z$ for every $Z$, then it is plausible at $i$ in $\sigma$.} We use induction on the rank of $i$. Let $j$ be an old variable before $i$.
\begin{itemize}
\item $j\in X\cap W$. Then $j$ has the same value in all these states.
\item $j\in X\setminus W$. In $\rho_Z$ with $Z=\{j\}$ the value of $j$ is $a_j$, so $q_j=a_j$. This is enough in $\sigma$.
\item $j\in W\setminus X$. If $w_j$ is $q_j$ or $a_j$, this is enough. Otherwise, in every $\rho_Z$, the record $K_j$ has the value $w_j$ and a list that is plausible at $j$. So $K_j\in W$, since otherwise $Z=\{K_j\}$ would give $w_j=a_j$. Then $K_j$ is the same note in all these states, and by induction its list is plausible at $j$ in $\sigma$.
\item $j\notin X\cup W$. Then $j$ copies $K_j$ in $\sigma$. If $K_j\notin W$, its list is the list of current values, which is plausible. If $K_j\in W$, it is the same note in all these states, and $j$ copies it in every $\rho_Z$ with $j\notin Z$. If its value is $q_j$ or $a_j$, this is enough. Otherwise its list is plausible at $j$ in every $\rho_Z$ with $j\notin Z$. Then it is so in every $\rho_Z$, because plausibility at $j$ depends only on the variables before $j$ and their records. By induction its list is plausible at $j$ in $\sigma$.
\end{itemize}

Suppose first that $L_y\in W$. Then $L_y$ is the same note in all these states. Its value is $a_y$, and its list is plausible at $y$ in every $\rho_Z$, so by the claim also in $\sigma$. Hence $K_y$ and $y$ have the value $a_y$ in $\sigma$, a contradiction.

Now suppose that $L_y\notin W$. For every $Z$ that contains $L_y$, the list of actual values is plausible at $y$ in $\rho_Z$. Leaving $L_y$ out of $Z$ makes no difference to this, because plausibility at $y$ only depends on variables that come before $L_y$. By the claim, the list of actual values is plausible at $y$ in $\sigma$. In $\sigma$ the proposal $L_y$ lists the current values, which is plausible, so $y$ has the value in $L_y$. If some record before $y$ does not have the value that the original equation gives at the current values, then this value is $a_y$, a contradiction. If all of them do, then every $j\notin X$ before $y$ has its actual value or the value that $f_j$ gives at the current values, because the list of actual values is plausible. So the original model reaches the current values before $y$ by setting members of $X$ and holding other variables at their actual values. Since $X$ does not pass, $f_y$ gives $a_y$ there. This is again the value of $L_y$ and of $y$, a contradiction.

\smallskip\noindent
\emph{Conclusion.} A group that passes for $y$ in any of the three senses has a contingency. So it has a member that is a variable before $y$ outside $X_y$, or a note for $y$ or for an earlier variable. Each of these passes on its own, in all three senses. So in all three versions the causes of $y$ are exactly these variables, each on its own. The old ones among them are the members of $\mathcal C_{u,y}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:groups}]
\emph{Modified version.} Suppose that a refinement has the property and that $D$ passes for $y$ in the original model. Then $D$ passes in the refinement and contains a minimal passing group. This is a cause of $y$ with old variables, so it is in $\mathcal G_{u,y}$. For the converse, apply Theorem~\ref{thm:free} to the families of those groups of variables before $y$ that contain a group in $\mathcal G_{u,y}$. The minimal groups in such a family are the members of $\mathcal G_{u,y}$, because none of these contains another. As in the proof of Theorem~\ref{thm:clear}, a cause of $y$ with an old member has no new member and no member after $y$.

\smallskip\noindent
\emph{Older versions, necessary.} Suppose that a refinement has the property for one of the two older versions, and that $D$ passes for $y$ in the original model. Then $D$ passes in the refinement. Take a minimal passing group $C\subseteq D$ there and a member $x$ of $C$. Some intervention changes $y$ by setting the members of $C$ and holding other variables. Let $W$ be the set of all variables other than $x$ that it sets, with the same values. This is a contingency for $x$ in both older versions. Condition (i) holds by choice. In (ii), $x$ has its actual value, a part of $W$ is set as before, and further variables have their actual values. So only members of $C$ other than $x$ are changed. Since $C$ is minimal, they do not pass, and $y$ keeps its actual value. So $x$ alone is a cause, and the group with the only member $x$ is in $\mathcal G_{u,y}$. This argument is Halpern's \cite[Theorem~2.3]{halpern15}.

In the original version, every cause has only one member \cite{eiter02}. So all groups in $\mathcal G_{u,y}$ have only one member.

\smallskip\noindent
\emph{Older versions, sufficient.} Let $\mathcal C_{u,y}$ be the set of variables that are the only member of a group in $\mathcal G_{u,y}$. By the condition, it contains a member of every group that passes for $y$ in the original model. For the original version, Theorem~\ref{thm:range3} gives the refinement. For the updated version, we extend its construction. For every $y$ and every group $C$ of at least two variables that is in $\mathcal G_{u,y}$ for some context $u$, add a \emph{trigger} $t_{C,y}$. The triggers come first and have no inputs. Each has the values $0$, $1$ and $*$, and is actually $0$. The value $1$ of $t_{C,y}$ has an effect only in the contexts $u$ with $C\in\mathcal G_{u,y}$. The value in the record $K_j$ is now $b_j$ in three more cases:
\begin{itemize}
\item \emph{push}: some trigger $t_{C,y}$ with $j\in C$ is $1$,
\item \emph{alarm}: some trigger $t_{C,j}$ is $1$, and a member of $C$ does not have its actual value,
\item \emph{mark}: some trigger is $*$.
\end{itemize}
If only old variables are set, all triggers are $0$. So it is a refinement, and each member of $\mathcal C_{u,y}$ still passes.

\emph{Every group $C\in\mathcal G_{u,y}$ with several members passes in the updated version.} Setting $t_{C,y}=1$ is a contingency. For (i), change the members of $C$. The alarm gives $K_y$ and $y$ the value $b_y$. For (ii), set the members of $C$ and any further variables to their actual values. By induction, all old variables before $y$ have their actual values: the equations of the proposals give the actual lists and values, and only the records of members of $C$ are pushed. So there is no alarm, and $y=a_y$. If the trigger is left alone, everything is actual.

\emph{If a group $G$ of variables before $y$ contains no group in $\mathcal G_{u,y}$, it does not pass in the updated version.} Let $G$ have a contingency $(W,w)$ for which (ii) also holds for parts of $W$. First, no trigger acts at $y$.
\begin{itemize}
\item If a trigger in $W$ is $*$, set only this part of $W$. The mark gives $y=b_y$, against (ii).
\item If some $t_{C,y}\in W$ is $1$, set only this part of $W$. Some member of $C$ is not in $G$. It is pushed, so the alarm gives $y=b_y$, against (ii).
\item If some $t_{C,z}\in W$ with $y\in C$ is $1$, set only this part of $W$. Then $y$ itself is pushed, against (ii).
\end{itemize}
So push, alarm and mark never act at $y$, neither in $\sigma$ nor in any $\rho_Z$. Moreover, $G\subseteq X_y$, since $G$ has no member in $\mathcal C_{u,y}$. From here on, the proof that no group inside $X_y$ has a contingency applies word for word. It uses that notes list the current values, that an old variable copies its record unless it is set, and the equations of $K_y$ and of the proposals. It never uses how the other records get their values.

\emph{Conclusion.} Each trigger passes for $y$ on its own if it is set to $*$, and so does each note for $y$ or for an earlier variable. So a cause of $y$ that contains an old variable contains none of these. It has no other new member and no member after $y$, since these do not affect $y$. So it consists of old variables before $y$, and it contains a group in $\mathcal G_{u,y}$. That group passes in the updated version too, so the two are equal. Conversely, a group in $\mathcal G_{u,y}$ passes, and none of its proper subgroups does, because these contain no group in $\mathcal G_{u,y}$.
\end{proof}

%% file: interval.tex
\section{What the kernel determines}\label{sec:one}

Added variables do not change what a replay of a given change does. What remains open is how the sampler pairs its answers to two histories. We start with an example in which even the ranking of edits reverses.

\begin{example}[Same reruns, opposite blame]\label{ex:opposite}
An agent takes three steps. Steps 1 and 2 are fair bits. Step 3 draws one of three tokens $F,x,y$.
\begin{center}
\begin{tabular}{lcccl}
\toprule
steps 1 and 2 & $F$ & $x$ & $y$ & success if step 3 is\\
\midrule
$(1,1)$ & $1/6$ & $4/6$ & $1/6$ & none of them\\
$(1,0)$ & $1/6$ & $2/6$ & $3/6$ & $F$ or $x$\\
$(0,0)$ or $(0,1)$ & $1/6$ & $2/6$ & $3/6$ & $y$\\
\bottomrule
\end{tabular}
\end{center}
The agent drew $(1,1,F)$ and failed. If we change step 1 to $0$ and rerun, step 3 has to draw $y$, so the rerun succeeds with probability $\frac12$. If we change step 2 to $0$ and rerun, step 3 has to draw $F$ or $x$, and again this has probability $\frac12$. Further reruns reveal this table and nothing else.

Now replay. A common way to draw a token is to cut the interval $[0,1)$ into one piece per token, as long as the token is likely, and to return the token whose piece contains one random number (Figure~\ref{fig:pieces}). Suppose that the pieces lie in the order $F,x,y$. In the failed run the random number of step 3 fell into the piece of $F$, which is $[0,\frac16)$. After either change this piece is the same, so both replays draw $F$. Changing step 2 saves the run, and changing step 1 does not. Suppose instead that the pieces lie in the order $x,F,y$. Then the piece of $F$ in the failed run is $[\frac46,\frac56)$. After either change these numbers lie in the piece of $y$, so both replays draw $y$. Now changing step 1 saves the run, and changing step 2 does not.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=6.1cm,y=.62cm,font=\small]
\definecolor{cF}{HTML}{E8B4A8}\definecolor{cx}{HTML}{E9E9E9}\definecolor{cy}{HTML}{B7CFE6}
\newcommand{\piece}[5]{\draw[fill=#4,draw=black!55] (#1,#3) rectangle (#2,#3+1);\node at ({(#1+#2)/2},#3+.5) {#5};}
\begin{scope}
\node[anchor=south] at (.5,3.45) {pieces in the order $F,x,y$};
\piece{0}{.16667}{2.1}{cF}{$F$}\piece{.16667}{.83333}{2.1}{cx}{$x$}\piece{.83333}{1}{2.1}{cy}{$y$}
\piece{0}{.16667}{.5}{cF}{$F$}\piece{.16667}{.5}{.5}{cx}{$x$}\piece{.5}{1}{.5}{cy}{$y$}
\draw[densely dashed,thick] (.04,.2)--(.04,3.4);
\node[anchor=east] at (-.03,2.6) {the run};\node[anchor=east] at (-.03,1) {after a change};
\end{scope}
\begin{scope}[xshift=7.1cm]
\node[anchor=south] at (.5,3.45) {pieces in the order $x,F,y$};
\piece{0}{.66667}{2.1}{cx}{$x$}\piece{.66667}{.83333}{2.1}{cF}{$F$}\piece{.83333}{1}{2.1}{cy}{$y$}
\piece{0}{.33333}{.5}{cx}{$x$}\piece{.33333}{.5}{.5}{cF}{$F$}\piece{.5}{1}{.5}{cy}{$y$}
\draw[densely dashed,thick] (.71,.2)--(.71,3.4);
\end{scope}
\end{tikzpicture}
\caption{Step 3 of Example~\ref{ex:opposite}. The dashed line is a random number that gives $F$ in the run. After a change, the same number gives $F$ if the pieces are listed in one order and $y$ in the other.}
\label{fig:pieces}
\end{figure}

The two agents have the same probabilities. They differ in the order in which their vocabulary is listed. They blame different steps, each with certainty.

\subsection{The interval}

Fix a run $s$ of positive probability. Let $\alpha_r=K(s_r\mid s_{<r})$ be the probability of its token at step $r$. We know one thing about the noise of step $r$: after the history $s_{<r}$ it gave $s_r$. Such noises have probability $\alpha_r$. After another history $h$ they can give any part of $K(\cdot\mid h)$ of mass $\alpha_r$. The blame is smallest when they give the worst part and largest when they give the best part.

For a law $p$ on $A$, a function $w$ on $A$ and $\alpha\in(0,1]$ let
\[
\low_\alpha(p,w)=\min\Bigl\{\sum_b c_b\,w_b:\ 0\le c_b\le p_b/\alpha,\ \sum_bc_b=1\Bigr\},
\]
and let $\high_\alpha(p,w)$ be the maximum. This is the average of $w$ over the worst or the best part of $p$ of mass $\alpha$. If $w$ is $1$ on a set of probability $q$ and $0$ elsewhere, they are
\begin{equation}\label{eq:tail}
\low_\alpha=\max\Bigl(0,\,1-\frac{1-q}{\alpha}\Bigr),\qquad \high_\alpha=\min\Bigl(1,\,\frac q\alpha\Bigr).
\end{equation}
Now go backward from the end. For complete runs put $L(h)=H(h)=g(h)$. For a history $h$ after which step $r>t$ comes next put
\[
L(h)=\low_{\alpha_r}\bigl(K(\cdot\mid h),\,b\mapsto L(hb)\bigr),\qquad
H(h)=\high_{\alpha_r}\bigl(K(\cdot\mid h),\,b\mapsto H(hb)\bigr).
\]

\begin{theorem}[One run]\label{thm:step}
Fix the kernel of all samplers, the outcome and a run $s$ of positive probability. For a step $t$ and a token $a\ne s_t$ write $h=s_{<t}a$ for the history after the change.
\begin{enumerate}[label=(\alph*)]
\item \emph{Range.} Every sampler has $L(h)\le b_t(a)\le H(h)$. Conversely, choose for every step $t$ and every token $a\ne s_t$ any number in its interval. One sampler has all these blames at once. If different histories have different next-token laws, it can be chosen to read only the next-token law and the noise.
\item \emph{Three cases.} Always $L(h)\le V(h)\le H(h)$. Both ends are equal to $V(h)$ if, at every history that has positive probability after $h$, say with step $r$ next, either $\alpha_r=1$ or $V$ is the same after every possible token. Otherwise $L(h)<V(h)<H(h)$. For outcomes $0$ and $1$, the interval is $[0,1]$ exactly when $h$ has a heavy tree of failures and one of successes.
\item \emph{Certainty.} For outcomes $0$ and $1$, the blame is $0$ or $1$ for every sampler if and only if $V(h)\in\{0,1\}$.
\item \emph{Ranking.} Let $(t,a)\ne(t',a')$. The blame of $t$ against $a$ is at least the blame of $t'$ against $a'$ for every sampler if and only if $L(s_{<t}a)\ge H(s_{<t'}a')$.
\end{enumerate}
\end{theorem}
A \emph{heavy tree} of failures is a set of histories that contains $h$, whose complete runs are all failures, and in which every incomplete history, say with step $r$ next, is extended within the set by tokens of total probability at least $\alpha_r$. Heavy trees of successes are defined in the same way.

Part (a), except for its last sentence, is known. Lally, Kazemi and Paoletti prove it for Markov decision processes \cite[Theorem D.7]{lally2026}, and one can take histories as states. For every finite causal model with independent noises and a complete record, Zhou and Sun give the admissible local laws, one model that attains any choice of them at once, and the sharp interval \cite[Theorems 1 and 2, Corollary 2]{zhousun2026}. We give the short proof because the later sections build on it. The other parts are proved in Appendix~\ref{app:interval-proofs}.

In plain words: the rerun rate is the blame in one simple case, and otherwise it lies strictly inside the interval. Reruns prove that a change would not have helped only if they never succeed after it, and that it would have helped only if they always succeed.

\begin{proof}[Proof of (a)]
Given the run, the noises are still independent, and $U_r$ is conditioned on the event that $f(s_{<r},U_r)=s_r$, which has probability $\alpha_r$. The replay differs from the run at step $t$, so it never returns to a history of the run. After the history $h'$ its token at step $r>t$ has the law
\[
c(b\mid h')=\Pr\bigl(f(h',U_r)=b\mid f(s_{<r},U_r)=s_r\bigr)\le K(b\mid h')/\alpha_r .
\]
Backward induction over $r$ gives the two bounds.

Conversely, choose for every history $h'$ that is not a history of the run, with step $r$ next, any law $c(\cdot\mid h')\le K(\cdot\mid h')/\alpha_r$. Let step $r$ draw its answer $i$ to $s_{<r}$ from $K(\cdot\mid s_{<r})$. Independently for each other history $h'$, let it draw the answer from $c(\cdot\mid h')$ if $i=s_r$, and from what is left, $\bigl(K(\cdot\mid h')-\alpha_rc(\cdot\mid h')\bigr)/(1-\alpha_r)$, if $i\ne s_r$. (If $\alpha_r=1$, the second case does not occur.) The noise $U_r$ is the whole table of answers. Every answer has the right law. The replay $(t,a)$ only meets histories that start with $s_{<t}a$. No history starts with two of these, so the laws can be chosen separately for each pair. For one pair the blame is a continuous function of the chosen laws, which form a convex set. The laws at different histories are free, so its smallest value is $L(h)$, its largest is $H(h)$, and it takes every value between. If different histories have different next-token laws, the table is a function of the next-token law and the noise. It extends to all other laws.
\end{proof}

\begin{example}[Steps that reruns can rank]\label{ex:rank}
All tokens are bits. The first bit is fair. The run is $(1,1,1)$ and it fails. Success means $(1,0,1)$ or $(0,1,1)$. The other probabilities of a $1$ are
\[
K(1\mid1)=\tfrac34,\quad K(1\mid11)=\tfrac23,\quad K(1\mid0)=\tfrac12,\quad K(1\mid10)=\tfrac12,\quad K(1\mid01)=\tfrac16 .
\]
So the run took tokens of probability $\alpha_2=\frac34$ and $\alpha_3=\frac23$.

\emph{Change step 2.} The history is $(1,0)$, and success needs a $1$ of probability $\frac12$ at step 3. Formula~\eqref{eq:tail} with $\alpha=\frac23$ gives the interval $[1-\frac{1/2}{2/3},\frac{1/2}{2/3}]=[\frac14,\frac34]$. \emph{Change step 1.} After $(0,1)$, success needs a $1$ of probability $\frac16$, which gives $[0,\frac14]$. After $(0,0)$ there is no success, so $K(1\mid00)$ does not matter. The best part of mass $\frac34$ at step 2 gives $(0,1)$ the weight $\frac{1/2}{3/4}=\frac23$. So the interval is $[0,\frac23\cdot\frac14]=[0,\frac16]$. Changing step 3 never helps. So every sampler blames step 2 most, though the values are open.
\end{example}

In Example~\ref{ex:opposite} both intervals are $[0,1]$, by~\eqref{eq:tail} with $\alpha=\frac16$ and $q=\frac12$.

\subsection{How wide the interval is}\label{sec:wide}

The width depends on how likely the tokens were that the run took after the change. If none of them was likely, and reruns neither always succeed nor always fail, the interval is wide for every agent.

\begin{theorem}[The interval is wide]\label{thm:wide}
Let outcomes be $0$ and $1$, and $h=s_{<t}a$ as in Theorem~\ref{thm:step}.
\begin{enumerate}[label=(\alph*)]
\item If $\alpha_r\le\frac12$ for every $r>t$, then $L(h)=0$ or $H(h)=1$.
\item If $k\ge1$ is a whole number and $\alpha_r\le\frac1k$ for every $r>t$, then
\[
L(h)\le V(h)^k\qquad\text{and}\qquad H(h)\ge1-(1-V(h))^k .
\]
\item The bounds in (b) are best possible. For all $k$, all $v\in[0,1]$ and all $\varepsilon>0$ there are an agent and a run with $\alpha_r=\frac1k$ for every $r>t$ and $V(h)=v$ such that $L(h)\ge v^k-\varepsilon$. For another agent, $H(h)\le1-(1-v)^k+\varepsilon$.
\end{enumerate}
\end{theorem}

In plain words, (b) says that the lower end is at most the chance that $k$ independent reruns all succeed, and the upper end is at least the chance that at least one succeeds. For $k=2$ and reruns that succeed half of the time, the interval contains $[\frac14,\frac34]$, and by (a) it reaches $0$ or $1$. If a step is a whole long message, no single message is likely, and $k$ is large. For $k=1000$, even reruns that succeed in $99\%$ of the cases leave the lower end below $0.0001$.

\begin{proof}
(a) Go backward. For a complete run $L=H$ is $0$ or $1$. Let step $r$ come next after $h'$, and let the claim hold after every possible token $b$. The possible tokens form two groups, one with $L(h'b)=0$ and one with $H(h'b)=1$, and one of them has probability at least $\frac12\ge\alpha_r$. If it is the first group, the worst part of mass $\alpha_r$ can be taken from it, and $L(h')=0$. Otherwise $H(h')=1$.

(b) Draw $k$ independent tokens $b_1,\dots,b_k$ from $K(\cdot\mid h')$ and keep the one with the smallest $L(h'b_i)$. The kept token has a law of at most $k\,K(\cdot\mid h')\le K(\cdot\mid h')/\alpha_r$. So this law is allowed in the minimum that defines $L(h')$. By induction $L(h'b)\le V(h'b)^k$, and the smallest of the numbers $V(h'b_i)^k$ is at most the product of all $V(h'b_i)$. So
\[
L(h')\le\E\min_iL(h'b_i)\le\E\prod_iV(h'b_i)=V(h')^k .
\]
Exchange success and failure for the bound on $H$.

(c) On the run's own branch let every later token have probability $\frac1k$. After the change let $n$ steps follow. At each the agent goes on with probability $v^{1/n}$ and fails for good otherwise, and it succeeds if it always goes on. Then $V(h)=v$. By~\eqref{eq:tail} the lower end is $\max(0,1-k(1-v^{1/n}))^n$, and this tends to $v^k$. Exchange success and failure for $H$.
\end{proof}

\begin{remark}[Likely tokens]\label{rem:small}
In Theorem~\ref{thm:wide}(b) a step may be left out if the token drawn there never changes $V$. The induction works for any $\alpha_r$ at such a step. If $0<\alpha_r\le\alpha\le1$ for every $r>t$, and if no possible token after step $t$ ever lowers $V$ by more than $\kappa>0$, then $L(h)\le e^{-2(1-\alpha)(1-V(h))/\kappa}$. For $\alpha=0.9$, $\kappa=0.01$ and $V(h)=\frac12$ the bound is $e^{-10}$, below $0.0001$.
\end{remark}
\begin{proof}
It suffices to treat $0<\alpha<1$ and $\kappa>0$. Write $p=\alpha$, $q=1-p$, $\lambda=2q/\kappa$. At a history let $X$ be the change in $V$ on one fresh step. Thus $\E X=0$ and $X\ge-\kappa$. Keep the lowest mass $p$ of $X$, splitting ties, then renormalize. This law is feasible because $\alpha_r\le p$. We claim that its mean of $e^{\lambda X}$ is at most one.

Let $d$ be the largest value of $X$ that is kept. If $d\le0$ the claim is immediate. For $d>0$ the chord bound on $[-\kappa,d]$, extended to the right with nonpositive right side, gives
\[
  (e^{\lambda d}-e^{\lambda X})^+
  \ge (d-X)\,\frac{e^{\lambda d}-e^{-\lambda\kappa}}{d+\kappa}.
\]
Under the full law of $X$ the left side has a mean of at least $p(e^{\lambda d}-1)$. Indeed with $z=\lambda d$ this follows after rearranging from
\[
 z(qe^z+p-e^{-2q})\ \ge\ zpq(e^z+1)\ \ge\ 2pq(e^z-1).
\]
The first inequality uses $e^{-2q}\le 1-2q+2q^2=p^2+q^2$. The second integrates the convex function $e^u$ below its chord on $[0,z]$. The difference $e^{\lambda d}-e^{\lambda X}$ is positive only where $X<d$, and all of this mass is kept. So the kept part, which has mass $p$, has a mean of $e^{\lambda X}$ of at most one.

Consequently $e^{\lambda(V-1)}$ cannot increase in conditional mean under these choices. It majorizes the binary outcome at a terminal history. Backward induction gives the bound on $L$. Exchanging success and failure gives the corresponding upper-end estimate when no step increases $V$ by more than $\kappa$.
\end{proof}

For $k=2$ and random walks, (b) and its idea are due to Georgakopoulos and others: a walker who chooses between two random steps can push a chance $p$ down to $p^2$ \cite[Theorem 6.4]{georgakopoulos2022}. How far a small influence on each step can move a random walk was asked before by Azar and others. Let a controller pick the next vertex of a walk on a connected regular graph with probability $\varepsilon$ at each step. Then the long-run share of a set can be raised from $p$ to at least $p^{1-c\varepsilon}$, where $c>0$ depends only on the degree \cite[Corollary 1]{azar1992}.

\begin{corollary}[Ranking needs a wide gap]\label{cor:gap}
Let two different changes of one run have the rerun rates $v$ and $v'$, for outcomes $0$ and $1$. Let every token that the run took after the step of the first change have probability at most $\frac1k$, and every token that it took after the step of the second change at most $\frac1{k'}$, for whole numbers $k,k'\ge1$. If
\[
v^k+(1-v')^{k'}<1,
\]
then some sampler with this kernel blames the first change less than the second.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:wide}(b) the lower end for the first change is at most $v^k$, and the upper end for the second is at least $1-(1-v')^{k'}>v^k$. By Theorem~\ref{thm:step}(a) one sampler attains both.
\end{proof}

\begin{example}[Two fixes]\label{ex:fixes}
A coding agent fails at a task, and two of its steps look wrong. Reruns succeed in $80\%$ of the cases after the first fix and in $50\%$ after the second. No later token of the run had a probability above $\frac12$. Then $0.8^2+0.5^2=0.89<1$. So some sampler gives the first fix a blame of at most $0.8^2=0.64$ and at the same time the second a blame of at least $1-0.5^2=0.75$. Neither more reruns nor exact probabilities can rule this out. Against a second fix at $50\%$ the first one needs $v^2\ge\frac34$, that is, at least $86.6\%$. Between this value and $100\%$ it depends on the agent. At $87\%$ there is an agent, with some twenty later steps, for which every sampler blames the first fix more.
\end{example}

\subsection{What a few reruns tell}

The backward pass needs the whole kernel. A weaker bound needs two numbers: the rerun rate $V(h)$ and the probability $\Pi=\prod_{r>t}\alpha_r$ of the later tokens of the run.

\begin{corollary}[A quick bound]\label{cor:quick}
If the outcome lies in $[0,1]$, every sampler with this kernel has
\[
1-\frac{1-V(h)}{\Pi}\ \le\ b_t(a)\ \le\ \frac{V(h)}{\Pi},\qquad\text{so}\qquad |b_t(a)-V(h)|\le1-\Pi .
\]
Nothing better follows from $V(h)$ and the numbers $\alpha_r$. If there is a later step, then for all $\alpha_r\in(0,1]$ and all $v\in[0,1]$ some agent with $V(h)=v$ has $H(h)=\min(1,v/\Pi)$, and by exchanging success and failure the other end is attained, too.
\end{corollary}
\begin{proof}
Given the run, every continuation of the replay has at most $1/\Pi$ times its probability in a rerun. So $\Pi\,b_t(a)\le V(h)$, and the same holds for $1-g$. For the last claim let the agent go on with probability $p_r$ at every later step $r$ and fail for good otherwise, and let it succeed if it always goes on. Then $V(h)=\prod_rp_r$, and by~\eqref{eq:tail} $H(h)=\prod_r\min(1,p_r/\alpha_r)$. For $v\le\Pi$ take $p_r=\alpha_r$ except at the last step $T$, and $p_T=v\alpha_T/\Pi$. Then $H(h)=v/\Pi$. For $v>\Pi$ raise the numbers $p_r$ from $\alpha_r$ towards $1$ until their product is $v$. Then $H(h)=1$.
\end{proof}

If reruns after the change succeed in $80\%$ of the cases and $\Pi=0.9$, the blame is between $0.77$ and $0.89$. If $\Pi=0.1$, the bound says nothing. So plain reruns almost give the blame if the run took nearly certain tokens after step $t$. Only steps that matter count here. Let $D_r$ be the largest difference between the values of $V$ after two possible tokens of step $r$. Then $|b_t(a)-V(h)|\le\sum_{r>t}(1-\alpha_r)D_r$. To see this, let $h'$ be a history that the replay reaches before step $r$, and let $c$ be the law of its next token, given the run. The noise of step $r$ gave $s_r$, which has probability $\alpha_r$. So $K(\cdot\mid h')=\alpha_rc+(1-\alpha_r)e$ for some law $e$. Hence the mean of $V$ after the next token under $c$ differs from $V(h')$, its mean under $K(\cdot\mid h')$, by $1-\alpha_r$ times the difference of two means of $V$ over possible tokens. This is at most $(1-\alpha_r)D_r$. Add it up over the later steps. The comparison of the backward pass with one average over the worst part of mass $\Pi$ is known \cite[Theorem 4.4]{iancu2015}. For random walks with bounded relative changes at each step, Olesker-Taylor, Sauerwald and Sylvester give the upper bound \cite[Theorem 5.1]{oleskertaylor2026}. The argument is older \cite[proof of Theorem 3]{azar1992}.

Without a rule such as top-$k$, a language model gives every token a positive probability. Then the interval is one point only if nothing is left to decide.

\begin{corollary}[When every token is possible]\label{cor:softmax}
Suppose that there are at least two tokens and that every token has positive probability after every history. Then $L(h)=H(h)$ if and only if all ways to finish the run after the change have the same outcome. Otherwise $L(h)<V(h)<H(h)$.
\end{corollary}
This is Theorem~\ref{thm:step}(b): now every $\alpha_r<1$, so $L=H$ only if no later token can change $V$.

\subsection{Proofs for certainty, the full interval and ranking}\label{app:interval-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:step}(b), (c), (d)]
(b) The choice $c=K$ is allowed and gives the blame $V(h)$. If the condition holds, backward induction gives $L=H=V$ at every history of positive probability after $h$: either $c=K$ is forced, or every allowed $c$ gives the same mean. If it fails at some history $h'$, use $c=K$ except at $h'$, and there the worst or the best part of mass $\alpha_r<1$. Since $V$ is not constant there, its average over this part is strictly below or above its mean. The history $h'$ is reached with positive probability, so $L(h)<V(h)<H(h)$. For outcomes $0$ and $1$, $L(h)=0$ holds exactly when the tokens $b$ with $L(hb)=0$ have probability at least $\alpha_r$. Unfolding this gives the heavy tree. The other end is the same for $1-g$.

(c) If $V(h)\in\{0,1\}$, all complete runs of positive probability after $h$ have the same outcome, and almost surely the replay is one of them. If $0<V(h)<1$, the sampler with $c=K$ has the blame $V(h)$.

(d) By (a), some sampler has $b_t(a)=L(s_{<t}a)$ and $b_{t'}(a')=H(s_{<t'}a')$ at once.
\end{proof}

\subsection{Related work on the interval}

\paragraph{Ranges.} For one later step see Tian and Pearl \cite[Theorem 1]{tianpearl2000}. Li and Pearl's bounds for several outcomes \cite{lipearl2024} can be loose. Shu and Li give sharp ones \cite[Theorem 17]{shuli2026}. For two later steps Demuru, Musio and Dawid give the range in Theorem~\ref{thm:often} when the first step has two values \cite{demuru2026}. Qi and Xiong give the general answer \cite[Section 6 and Appendices L and U.3]{qixiong2026}. Wang et al.\ allow any number of values for the first of the two steps, without evidence on its value in the run \cite[Theorem 3.1]{wang2026}. Their interval multiplies pairwise bounds for the two steps. Once each negative factor in its lower end is replaced by $0$ it is valid, but it is not sharp. The recursion for pairings respecting time on both sides is known in transport theory \cite[Proposition~5.2]{backhoff2017}. For the nested distance and its finite-tree linear program see \cite[Sections~5 and~8]{pflugpichler2012}. On fair binary trees it has the form used for causal distance by Ben Daniel \cite[Lemma 2.1]{bendaniel2026}.

\paragraph{The same gap elsewhere.} In epidemiology, comparable rates under exposure and no exposure identify the excess fraction but generally leave the etiologic fraction undetermined \cite{robinsgreenland1989}. Physicists ran two copies of a spin system on the same random numbers and asked whether a small difference spreads. For some systems the answer depends on how the random numbers are used \cite{hinrichsen1997}. In quantum error correction, the number of causes of a failure depends on the pairing \cite{jincha26}.

%% file: recovery.tex
\section{Recovering a lost run}\label{sec:revive}

To decide whether a verdict is final, it was enough to know which answers were possible. For the number $b_t(a)$ we need their probabilities given the run. If the sampler can still be called, we can draw from this law without a table of all answers.

So far we knew the tokens of the run and nothing else about its noise. Now suppose that the noise is lost, but that the same sampler can still be called, and that one noise can be shown to several histories. An engine that accepts a seed allows this: one sends the same seed with another prompt. A \emph{draw} takes one fresh noise of one step, shows it to one or more histories of this step, and reads the answers. The experiments of Appendix~\ref{sec:setting} show every noise to one history only. With people nothing more is possible, because nobody goes through the same moment twice \cite[Assumption 3.1]{raghavan2025}. With a program it is.

\subsection{Keep the noise that fits}

The lost noise is known to do one thing: it gives the recorded token after the recorded history. So we draw noises until one of them does this.

\begin{theorem}[Bringing a run back]\label{thm:revive}
Let $s$ be a run of positive probability and $t$ a step. For every later step $r>t$, draw noises until one gives the token $s_r$ after the history $s_{<r}$, and keep this one. The kept noises form one \emph{copy}.
\begin{enumerate}[label=(\alph*)]
\item A copy has the law of the lost noises given the run. So $b_t(a)$ is the expected outcome of the replay on a copy. The same copy serves every change at step $t$ or later.
\item A copy costs $\sum_{r>t}1/\alpha_r$ draws on average.
\item Let the outcome lie in $[0,1]$. The mean outcome of the replays on $N$ independent copies differs from $b_t(a)$ by $\varepsilon$ or more with probability at most $2e^{-2N\varepsilon^2}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Given the run, the noises are still independent, and $U_r$ is conditioned on the event that $f(s_{<r},U_r)=s_r$. The first of many independent noises that lies in an event has the law of a noise conditioned on this event, and it comes after $1/\alpha_r$ draws on average. This gives (a) and (b). Part (c) is Hoeffding's inequality.
\end{proof}

The expected cost in (b) is exact among procedures that keep fresh draws. At each $r$ the kept draw must give the recorded token. The first one to do so already costs $1/\alpha_r$ draws on average. Summing gives the lower bound even if the draws of different steps are interleaved. See also the general lower bound for a single rejection sampler in Goc and Flamich \cite[Theorem III.1]{gocflamich2024}. A direct conditional sampler with additional access need not incur this cost.

By (c), $\ln(2/\delta)/(2\varepsilon^2)$ copies give the blame up to an error of $\varepsilon$ with probability $1-\delta$. To be within $0.05$ with probability $95\%$, $738$ copies are enough.

\begin{example}[Six seeds]\label{ex:seeds}
Take Example~\ref{ex:opposite} again, with the noise lost. Try seeds for step 3 until one gives $F$ after $(1,1)$. This takes six seeds on average, because $F$ had probability $\frac16$. Show the kept seed to the history after each change. In the order $F,x,y$ every kept seed gives $F$ again, so changing step 2 saves the run and changing step 1 does not. In the order $x,F,y$ every kept seed gives $y$, and it is the other way round. With Gumbel-max a kept seed gives $F$ with probability $\frac34$ and $y$ with probability $\frac14$, so the blames are $\frac14$ for step 1 and $\frac34$ for step 2. The method is the same each time, and it finds the right answer without knowing which sampler it is.
\end{example}

Why step by step? One could also wait until the whole recorded continuation comes back at once, but this takes $1/\Pi$ attempts on average. For $20$ later tokens of probability $\frac12$ these are $2^{20}$, about a million. The method needs $40$ draws, because it shows each step the recorded history.

Rare tokens carry the cost. A step takes the token $b$ with some probability $p_b$ and then costs $1/p_b$ draws. Averaged over this token, the cost is the sum of $p_b\cdot1/p_b$ over the possible tokens, which is their number. For a language model this can be a hundred thousand. But the network runs only once for the recorded history. The search repeats only the last stage, which turns probabilities and noise into a token.

Drawing noise until it fits the record is not new. Oberst and Sontag describe it for Gumbel-max \cite[Section 3.4]{oberst2019}, and Parafita and Vitri\`a for any finite mechanism \cite[Section 4.1]{parafita2020}. For Gumbel-max one can also draw the fitting noise directly \cite[Section 3.4]{oberst2019}, \cite[Proposition 3.1]{ravfogel2025}. We give the price when a call redraws one step, and the savings when one call supplies several draws.

\subsection{When each fresh draw is paid separately}

A copy recovers all of the lost noise. Is there a cheaper way to estimate just the chance of rescue? Here a fresh noise of a single step costs one unit. A method may know all probabilities. It may choose each draw after it has seen the earlier ones, show every noise to all histories of the step, toss coins, and stop when it likes. In the worst case the price stays the same, up to a constant factor, if no later token was nearly certain. Appendix~\ref{sec:looks} changes the prices.

\begin{theorem}[The price of a lost run]\label{thm:price}
Take $m\ge1$ numbers $\alpha_1,\dots,\alpha_m$ in $(0,1)$, and put
\[
C=\sum_r\frac1{\alpha_r}\qquad\text{and}\qquad \beta=\min\Bigl(\frac16,\ \frac C2\,\min_r(1-\alpha_r)\Bigr).
\]
There are an agent with two tokens, a failed run in which the $m$ steps after the first had the probabilities $\alpha_1,\dots,\alpha_m$, and a change of the first step with the following property. For every $\varepsilon$ with $0<\varepsilon\le\beta/3$ there are two samplers with this kernel such that every method that names the blame with an error below $\varepsilon$ with probability at least $1-\delta$ for both of them, where $0<\delta<\frac12$, needs under each of them on average at least
\[
\frac\beta{21}\,(1-2\delta)\,\ln\frac{1-\delta}\delta\cdot\frac C{\varepsilon^2}\quad\text{draws.}
\]
This also holds for a method that is made for this agent and these two samplers.
\end{theorem}

If no $\alpha_r$ is above $1-\frac1{3m}$, then $\beta=\frac16$. For $\delta=0.05$ the theorem then asks for $0.021\,C/\varepsilon^2$ draws, and Theorem~\ref{thm:revive} needs $1.84\,C/\varepsilon^2$. So the two are a factor of about $88$ apart, however long the run is. The theorem speaks of the worst agent for given probabilities. A particular agent can be cheaper, for instance if some steps do not matter.

The proof is in Appendix~\ref{app:price}. In its agent every later step can turn the replay from success to failure or back, and this is rare. The two samplers differ only in how often such a turn comes together with the recorded token. Each of the two events alone is equally frequent in both, so it takes many draws to tell the samplers apart.

\subsection{The cheapest mix of looks}\label{sec:looks}

Do we have to ask every step on its own? One can also put the recorded tokens back and go through all later steps once. Every step answers its recorded history with a fresh noise, but we write the recorded token in any case. Such a \emph{sweep} gives every later step one more try. It can cost much less than one call for every step, because the history is read only once. But it wastes noises on steps that have enough of them. What is the cheapest mix?

A \emph{trial} of a later step $r$ shows one fresh noise of this step to the recorded history $s_{<r}$. It \emph{fits} if the answer is $s_r$. A \emph{look} is a finite recipe of trials. After each trial the recipe may stop or choose the step of the next trial, and for this it uses only which of its trials have fitted. The method observes the tokens and can show the same noise to other histories of its step. As with a draw, the sampler itself stays hidden. A look of kind $w$ has a price $c_w>0$ and shows on average $e_w(r)$ noises to $s_{<r}$. There are finitely many kinds. A draw has $e_w(r)=1$ at one step, and a sweep has it at every later step. A call that returns $k$ tokens for one history has $e_w(r)=k$ at this step. We can also let the recorded run go on from a later step $i$ on fresh seeds. Then $e_w(r)=\alpha_i\cdots\alpha_{r-1}$ for $r\ge i$, because the run must not leave the record before step $r$. Here we count only calls that permit reusing a noise at a second history. Ordinary logs, activations computed from the kernel and unseeded reruns provide no such trials.

Suppose that every later step $r$ needs $\rho_r\ge0$ noises on average. If $n_w$ is the number of looks of kind $w$, the least price for this is
\[
\Lambda(\rho)=\min\Bigl\{\sum_wc_wn_w:\ n_w\ge0,\ \ \sum_wn_w\,e_w(r)\ge\rho_r\ \text{ for every later step }r\Bigr\}.
\]
If no mix is enough, we put $\Lambda(\rho)=\infty$. This is a small linear program. For many independent copies the target per copy is $\rho_r=1/\alpha_r$ on average. To check that a mix is the cheapest, give a noise shown to $s_{<r}$ a value $y_r\ge0$, such that no look is worth more than its price: $\sum_ry_re_w(r)\le c_w$ for every $w$. Then no mix costs less than $\sum_ry_r\rho_r$. For the best values the two numbers are equal.

\begin{example}[108 instead of 200]\label{ex:looks}
A run has $51$ steps after the change. Fifty of them took a token of probability $\frac12$, and one took a token of probability $\frac1{100}$. A draw costs $1$ and a sweep costs $5$. Per copy the linear program charges $5\cdot100=500$ with sweeps only and $50\cdot2+100=200$ with draws only. With two sweeps and $98$ draws at the rare step it costs $2\cdot5+98=108$.

No feasible mix costs less. Let a noise be worth $\frac4{50}$ at each of the fifty steps and $1$ at the rare one. Then a sweep is worth $50\cdot\frac4{50}+1=5$ and a draw at most $1$, so no look is worth more than its price. But the noises for a copy are worth $50\cdot2\cdot\frac4{50}+100=108$.
\end{example}

If only single draws and a sweep are for sale, the cheapest mix follows a simple rule. Let a sweep cost $c_{\rm sweep}$ and a draw at step $r$ cost $c_r$. With $u$ sweeps the price is $c_{\rm sweep}u+\sum_r c_r(\rho_r-u)^+$. Increase $u$ as long as one draw at every step with $\rho_r>u$ costs more in total than one sweep. Then fill the remaining steps with draws. By Theorem~\ref{thm:revive}, $185$ copies give the blame within $0.1$ with probability $95\%$. For $185$ copies buy $370$ sweeps, then draw at each step until all its copies are ready. This costs about $20{,}363$ on average. Indeed with $B_p\sim\operatorname{Bin}(370,p)$ the exact expectation is
\[
  1850+100\,\E(185-B_{1/2})^++100\,\E(185-B_{1/100})^+.
\]
The linear program gives the price per copy for many copies. A small batch can cost more, because some step can end up with too few fitting noises even if there are enough on average. Take one later step of probability $\frac12$ and a call that returns two tokens for the price $1$. The program says $1$ per copy. But one copy costs $\frac43$ on average, because with probability $\frac14$ neither noise fits.

\begin{theorem}[The price of one blame]\label{thm:looks}
Let the outcome lie in $[0,1]$, let $\varepsilon>0$, $0<\delta<\frac12$ and put $\kappa=(1-2\delta)\ln\frac{1-\delta}\delta$. A method may know all probabilities of the agent. It buys looks one by one and may choose them by what it has seen. To show a noise to a history that is not recorded is free. It is \emph{right} for a sampler if it names the blame within $\varepsilon$ with probability at least $1-\delta$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Enough.} Let draws be for sale at every later step. Then $N=\lceil\ln(2/\delta)/(2\varepsilon^2)\rceil$ copies, with one replay on each, give a method that is right for all samplers of all agents. For given looks and $\alpha_r$ they cost at most $N\,\Lambda(1/\alpha)+O(\sqrt N)$ on average. No way to collect $N$ copies by such looks at noises that have not been seen before costs less than $N\,\Lambda(1/\alpha)$ on average.
\item \emph{Needed for some agent.} Let $\alpha_1,\dots,\alpha_m$ lie in $(0,1)$, put $\rho_r=(1-\alpha_r)/\alpha_r$, and let $\Lambda(\rho)$ be finite. There are an agent with two tokens, a failed run in which the later tokens had the probabilities $\alpha_1,\dots,\alpha_m$, a change and one sampler $S_0$ of this agent with the following property. If $\varepsilon\le\frac1{24}$ and $24\varepsilon\le\rho_r$ for all $r$, then every method that is right for all samplers of this agent pays under $S_0$ at least $\kappa\,\Lambda(\rho)/(21\,\varepsilon^2)$ on average.
\item \emph{Needed for every agent.} Take any agent, any run and any change to a token $a\ne s_t$. Draw all later steps afresh after the change, and let $\mu_r$ be the mean of $|V(hb)-V(h)|$, where $h$ is the history before step $r$ and $b$ its token. Put $\rho_r=\mu_r^2(1-\alpha_r)/\alpha_r$. The agent has one sampler $S_0$ with the following property. If $16\varepsilon<\mu_r\min\bigl(1,\frac{1-\alpha_r}{\alpha_r}\bigr)$ whenever $\rho_r>0$, then every method that is right for all samplers of this agent pays under $S_0$ at least $\kappa\,\Lambda(\rho)/(10\,\varepsilon^2)$ on average.
\end{enumerate}
The agent, the run and the sampler $S_0$ in (b) depend on the $\alpha_r$, on the looks and on their prices, and $S_0$ in (c) only on the agent, the run and the change. None of them depends on $\varepsilon$, $\delta$ or the method. The bounds in (b) and (c) hold even for a method that knows in advance what every noise gives after the histories that were not recorded.
\end{theorem}

For fixed error probability the leading price of collecting copies in (a) is proportional to $\Lambda(1/\alpha)/\varepsilon^2$. Part (b) gives a matching order in the worst case for fixed probabilities in $(0,1)$. If no $\alpha_r$ is above $\frac12$, then $\Lambda(\rho)$ in (b) is at least half of $\Lambda(1/\alpha)$. For $\delta=0.05$ and small $\varepsilon$ the prices in (a) and (b) are then at most a factor of $30$ apart, and about $15$ if all these tokens were rare. The sampler $S_0$ is one for which the record says nothing about the answers after the change. Its blame is the rerun rate. So even where reruns give the right number, one has to pay to know that it is right.

Part (c) is about the agent at hand. There $\mu_r$ says how far step $r$ moves the expected outcome. By Theorem~\ref{thm:step}(b) either reruns settle the blame, or some later step has $\mu_r>0$ and $\alpha_r<1$. Then the price grows like $1/\varepsilon^2$. If different histories have different next-token laws, (c) also holds for methods that only have to be right for samplers that read nothing but this law and the noise. Indeed the laws then identify the histories. The proof is in Appendix~\ref{app:looks}.

\paragraph{If the agent is not known after the change.} Part (b) says little about tokens that were nearly certain. This is different if a method knows the probabilities of the run, but learns what happens after the change only from the looks that it buys. It may show each of their noises to all histories of the step. Then no condition on the $\alpha_r$ is needed. For all looks and all $\alpha_1,\dots,\alpha_m$ in $(0,1]$ there are an agent with two tokens, a failed run in which the later tokens had these probabilities, a change and one sampler $S_0$ of this agent with the following property. For every $\varepsilon\le\frac1{16}$ there is a second agent that differs from the first one only after the change, such that every method that is right for all samplers of both agents pays under $S_0$ at least $\kappa\,\Lambda(1/\alpha)/(14\,\varepsilon^2)$ on average. For $\delta=0.05$ and small $\varepsilon$ the price in (a) is less than ten times this bound.

\paragraph{What to store.} Store the random input of every step, or the seed with its place in the stream of random numbers, together with the engine, its version and its settings. Then an exact replay of this realization needs no search for a fitting noise. Stored activations or probabilities do not replace the random input. They are computed before the token is drawn, and they are the same for every sampler with this kernel. If the weights and activations determine only the kernel and impose no further constraint on the coupling, the blame can be every number between $L(h)$ and $H(h)$ in Theorem~\ref{thm:step}.

\paragraph{Which steps need a trial?} Suppose the kernel is known. At a later step $r$, drawing a token from the known row is free. What costs a trial is finding out how that token is paired with the recorded one. The mean move in (c) can miss this cost. For instance, take two fair bits after the change and let success mean that they differ. The first bit leaves the mean at $1/2$. If the second bit has conditional probability $5/8$ of being $1$ after either first bit, then the first bit moves the mean by $1/8$ either way.

\begin{proposition}[Which steps need a trial]\label{prop:redraw}
Under the assumptions of Theorem~\ref{thm:looks}, fix a change $a\ne s_t$. Compute the intervals of Theorem~\ref{thm:step}. A later step $r$ passes if $\alpha_r=1$. For $\alpha_r<1$, look at every history $h$ just before step $r$ that a rerun after the change reaches with positive probability. The step passes exactly when, at each such $h$ with at least two possible tokens, the intervals $[L(hb),H(hb)]$ for all possible $b$ are the same single point.

In estimating this one blame, all steps passing the test can draw afresh from $K$ together, with no change in the mean. For each step failing it there are a sampler of this agent and constants $d,\varepsilon_0>0$ such that every method using single draws and right for all samplers needs on average at least $d\kappa/\varepsilon^2$ trials of that step under this sampler whenever $0<\varepsilon<\varepsilon_0$. This holds even given all answers at unrecorded histories in advance.
\end{proposition}

One backward pass and a scan of the possible histories suffice for all these tests. The sampler in the lower bound may depend on the step. The proof in Appendix~\ref{app:looks} gives an explicit bound for a mix of looks.

In the example, take three fair bits, the record $000$, change step one to $1$, and let only $101$ and $110$ succeed. Every method as in the proposition needs at least $\kappa/(640\varepsilon^2)$ trials on average at step two under one sampler, for $0<\varepsilon<1/128$. Thus at fixed confidence the first fair bit after the change alone requires order $1/\varepsilon^2$ trials, even though its demand in (c) vanishes.

\paragraph{Limits of the price bounds.} The constants are not exact, and the price leaves out the $N$ replays after the change. The mix matters if every call is paid. With an engine of our own the network runs once, and then a draw repeats only its last stage and is almost free. To plan the mix one has to know the $\alpha_r$. If many tokens were nearly certain, (b) says little, and Theorem~\ref{thm:price} says more if every fresh noise is paid. A step that cannot be asked again may be reached by no look. Theorem~\ref{thm:partly} bounds the remaining uncertainty.

\subsection{Some steps, several changes, many runs}

Rare tokens are expensive. One may want to leave them out, but they matter most.

\begin{theorem}[Some steps only]\label{thm:partly}
Let $M$ be a set of later steps. Suppose that for $r\in M$ the laws
\[
c(b\mid h')=\Pr\bigl(f(h',U_r)=b\mid f(s_{<r},U_r)=s_r\bigr)
\]
are known for the histories $h'$ after the change, and that otherwise only the kernel is known.
\begin{enumerate}[label=(\alph*)]
\item The blame $b_t(a)$ can be every number between two ends, and no other. The ends come from the backward pass of Appendix~\ref{sec:one} if steps in $M$ use the mean under $c$ instead of $\low$ and $\high$.
\item Let the outcome lie in $[0,1]$, and let $V_M$ be the expected outcome when the steps in $M$ draw from $c$ and the other later steps from $K$. Then $|b_t(a)-V_M|\le1-\prod\alpha_r$, where the product runs over the later steps outside $M$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Given the run, the replay draws from $c(\cdot\mid h')$ at the steps in $M$. At the other steps it can have any law that is at most $K(\cdot\mid h')/\alpha_r$, as in the proof of Theorem~\ref{thm:step}. The two kinds of steps do not interfere, because their noises are independent. (b) So the proof of Corollary~\ref{cor:quick} works, with the product over the steps outside $M$.
\end{proof}

For example, a step whose token had probability $0.9$ can be left to reruns at a cost of at most $0.1$. A step whose token had probability $\frac16$ can cost $\frac56$. So bring back the steps with rare tokens, although they are the expensive ones.

We can also estimate the rescue fraction in Appendix~\ref{sec:many}. For $738$ independent failures from the stated population, replay the change using each failure's original noises. The fraction rescued is within $0.05$ of the conditional probability with confidence at least $95\%$, by Hoeffding's inequality. To estimate the joint probability of failure and rescue, use $738$ unselected pairs of runs with common fresh noises. From the kernel alone the range can be NP-hard to find (Theorem~\ref{thm:hard}).

For two changes of one run, noises shown to two histories are not enough.

\begin{example}[Pairs do not settle two changes]\label{ex:parity}
Step 1 draws one of the tokens $0,1,2$. Step 2 is a fair bit after each of them, and $1$ means success. The run was $(0,0)$ and failed. The two changes put $1$ or $2$ at step 1. So the noise of step 2 holds three bits $x_0,x_1,x_2$, the answers after $0$, $1$ and $2$. One agent draws them from the four triples with an odd sum, each with probability $\frac14$. Another agent draws them from the four triples with an even sum. In both agents, any two of the three bits are independent and fair, so a noise that is shown to one or two histories looks the same. But given $x_0=0$, exactly one of $x_1,x_2$ is $1$ for the first agent, and both or none for the second. Would at least one of the two changes have saved the run? For the first agent the answer is yes. For the second it is yes in half of the cases.
\end{example}

By Theorem~\ref{thm:revive}, noises shown to the recorded history and to $j-1$ changed ones settle every question about $j-1$ changes of one run. Fewer than $j$ histories are not enough for any $j\ge2$: the example works in the same way with $j$ tokens. For the second agent the answer is then yes with probability $1-2^{-(j-2)}$.

\paragraph{Rules for practice.} The engine must give the same answer again for the same seed and history. It must be the sampler of the failed run, since by Example~\ref{ex:seeds} another one can turn the answer around. Take a new seed for every step and every draw, because the noises of different steps are independent. And bring back one token at a time because a whole message has a tiny probability. To test independence with stored noises, take many fresh runs, each with its replay after the change. Then build new pairs of a run and its replay. In each of them every step takes its noise from a different one of these trials. If the noises of the steps are independent, both collections have the same rate of rescue among failures. Build the new pairs before selecting the failures. A discrepancy beyond sampling error is then evidence against independence, if the restoration is exact (Proposition~\ref{prop:linked}).

Reruns can be made less noisy. Take any guess $G(h)$ of the expected outcome after the history $h$. For every later step $r$ of a rerun $s$, subtract $G(s_{\le r})-\sum_bK(b\mid s_{<r})\,G(s_{<r}b)$ from its outcome. This number has mean zero, so the mean outcome stays the same. If the guess is good, little of the noise is left, and with $G=V$ none at all. The method is known from games \cite{zinkevich2006,burch2018}. It also serves pairs of runs on fresh noises. It does not serve replays on a kept copy, because their tokens do not follow $K$.

\subsection{If the replay is not exact}\label{sec:inexact}

Engines do not always repeat themselves. With the same seed and the same history a token can change, because of rounding, the size of the batch or the hardware. How wrong can a verdict then be? One rule covers all such errors: \emph{divide each error by the probability of the token that the run took.} For an event of probability $\varepsilon$ at step $r$ can have probability $\varepsilon/\alpha_r$ given the run.

\begin{proposition}[Inexact replay]\label{prop:inexact}
Let the outcome lie in $[0,1]$. For every step $r>t$ and every history, let the engine, on the stored noise, give another token than the sampler with probability at most $\varepsilon_r\in[0,1]$. Let the noise and the fault of each step together be independent of the noises and faults of the other steps.
\begin{enumerate}[label=(\alph*)]
\item Given the run, the replay of the change differs from the exact one with probability at most
\[
1-\prod_{r>t}\Bigl(1-\min\bigl(1,\tfrac{\varepsilon_r}{\alpha_r}\bigr)\Bigr)\ \le\ \sum_{r>t}\frac{\varepsilon_r}{\alpha_r}.
\]
So the mean outcome of such replays differs from $b_t(a)$ by at most this number.
\item On average over all runs, for a change that is chosen without looking at the tokens after step $t$, this probability is at most $1-\prod_{r>t}(1-\varepsilon_r)\le\sum_{r>t}\varepsilon_r$.
\end{enumerate}
\end{proposition}
\begin{proof}
As long as the two replays agree, they stand at the same history before step $r$. It does not depend on the noise and the fault of step $r$. So a fault at step $r$ has probability at most $\varepsilon_r$, on average over all runs. Given the run, the noise of step $r$ is conditioned on an event of probability $\alpha_r$, so this becomes $\varepsilon_r/\alpha_r$. Multiply over the steps the chances that they go on agreeing.
\end{proof}

Both conditions are needed. For the first, let the engine err at step 3 exactly when the noise of step 2 lies in a rare event that fits the record, and never err at step 2. Then the faults of the two steps are independent, but the record makes the fault at step 3 more likely. For the second, let step 2 return its noise, one of $n$ equally likely numbers, and let the engine err there exactly when this number equals the changed first token $a$. For a fixed $a$ this has probability $1/n$. For the change to $a=s_2$, which looks at a later token, the replay is always wrong. Both bounds are attained, for all $\alpha_r\in(0,1]$ and all $\varepsilon_r\in[0,1]$, and so is the bound for the mean outcome.

Published numbers show the size of the problem. One test compares the tokens that two set-ups draw with the same seed after the same history \cite[Table 6]{karvonen2025}. For the best pair of set-ups the printed standard deviation of agreement is $0.03$. For a number that is $0$ or $1$ this means that between $0.0006$ and $0.0012$ of the tokens differed. If the faults are independent, $500$ tokens pass without a fault with a probability between $0.54$ and $0.73$. For $2000$ tokens it is between $0.09$ and $0.29$. Even with a wrong seed, $76$ to $85\%$ of the tokens agreed. So a high rate of agreement does not show that a replay is exact. The random numbers of the tools matter as well. In a test with $71$ failed runs whose program code was fixed, $42$ gave the same output, data and verdict again under the declared settings. When the random number generator was also reset before every interaction, $68$ did \cite[Section~3.1]{liulu2026}.

Two controls help. \emph{Replay the unchanged run} and compare it with the record. \emph{Replay the change twice} and compare the two. Neither is enough alone. Stored answers pass the first and say nothing about other histories. And replays can agree with each other and still be wrong: in one test five copies of a saved state agreed in all $24$ cases. But they differed from the live run in $9$ cases at one rate of tool failures and in $20$ at another, because the position in the random stream had not been saved \cite{bgreplay}. A change can alter how many random numbers a step uses. This shifts all later ones, unless they are tied to steps \cite{buffalo2026}. And engines can read the same seed differently \cite[Appendix C.4]{davidov2026}.

It also matters which noise is stored. Let rounding move a next-token law by $\tau$ in total variation. Gumbel-max uses one number per token. It then changes its choice with probability at most $2\tau/(1+\tau)$, for a vocabulary of any size \cite[Proposition 6]{angelspinka2021}. The inverse CDF uses one number per step, and an error at the start of the list shifts all pieces. Take $100$ equally likely tokens and move the probability $\frac1{100}$ from the last to the first. The inverse CDF changes its choice with probability $0.99$, and Gumbel-max with at most $\frac2{101}$.

One number per token has a price, too. Suppose that the agent gives up with the same probability $a$ before and after a change, but that it uses disjoint sets of words for giving up, keeping all other token probabilities unchanged. With Gumbel-max, run and replay then differ in whether the agent gives up with probability $\frac{2a(1-a)}{1+a}$, up to about $34\%$. If a first random number decides whether the agent gives up and a second one picks the words, the two differ with probability zero.
\begin{proof}[Giving up in other words (Appendix~\ref{sec:inexact})]
Look at the smallest of all numbers $E_b/p_b$ over the other tokens and over the old and the new wordings together. The rates of these clocks add up to $1+a$. So with probability $\frac{2a}{1+a}$ the smallest number belongs to one of the wordings. Then one of the two draws gives up, and the other draw is a fresh one, which does not give up with probability $1-a$. If it belongs to another token, both draws give this token. The largest value is $6-4\sqrt2<0.344$, at $a=\sqrt2-1$.
\end{proof}

\subsection{The point of no return}\label{sec:cost}

For a binary outcome with $V(\emptyset)>0$, define the \emph{point of no return} of a failed run as the first step $t^*$ with $V(s_{\le t^*})=0$. It is the last step with nonzero credit in Theorem~\ref{thm:split}, and the decisive step in the second meaning of Appendix~\ref{sec:two}, the first step after which the run can no longer succeed. Shen et al.\ use the first step from which an upper confidence bound stays below a tolerance \cite[Definition 3]{shen2026}. Shah and Glass et al.\ take the last step at which reruns still show an effect \cite[Section~4]{shah2026}, \cite[Section~3]{glass2026}. With more and more reruns both rules lead to $t^*$. A rerun \emph{from $m$} keeps $s_{\le m}$ and draws the rest afresh. It always fails if $m\ge t^*$. So one success from $m$ proves $t^*>m$.

\begin{proposition}[Finding it]\label{prop:cost}
Let $T\ge2$ and let reruns from every $m<t^*$ succeed with probability at least $v$. Let $q=1-v\in(0,1)$ and $0<\delta<\frac12$. The goal is to name $t^*$ with error probability at most $\delta$. The only observations bought are independent success bits from requested prefixes. A fixed plan specifies each sample count before any observations.
\begin{enumerate}[label=(\alph*)]
\item With a plan fixed in advance, $\lceil\log(1/\delta)/\log(1/q)\rceil$ reruns from each $m=1,\dots,T-1$ are enough. Name the step after the last $m$ with a successful rerun, or step 1 if there is none. Every correct plan needs at least $\log((1-\delta)/\delta)/\log(1/q)$ reruns from each of them.
\item With adaptive choice, bisection with $k=\lceil\log(\lceil\log_2T\rceil/\delta)/\log(1/q)\rceil$ reruns per question is enough. It uses at most $k\lceil\log_2T\rceil$ reruns.
\end{enumerate}
\end{proposition}
The proof is in Appendix~\ref{app:locate-proofs}. Bisection with reruns is in use for this step \cite{luo2024,liang2026,shen2026}. Bisection between a passing and a failing test case is an old tool for debugging programs \cite[Proposition~18]{zeller2002}. A search that goes back when an answer turns out to be wrong avoids the factor $\log\log T$ in (b). It is due to Feige and others \cite[Section 3 and Theorem 3.2(1)]{feige1994}, who allow errors in both directions. We use their walk with explicit constants (Appendix~\ref{app:locate-proofs}). Here it is simpler, because a success is never wrong: only the right end of the current interval needs a check, and if a rerun from there succeeds, the search returns to the interval before. Let $\delta\le\frac13$ and put $M=\frac{\log T}{v}+\frac{\log(1/\delta)}{\log(1/q)}$. Then the search needs at most $16M$ reruns, and up to the constant this is the best possible number. Every search with a fixed limit on its reruns needs a limit of at least $M/4$, also if it tosses coins. A search without a limit makes on average at least $M/6$ reruns for some agent. For $v\le\frac12$ all this holds with $(\log T+\log(1/\delta))/\log(1/q)$ in place of $M$ and $20$ in place of $16$. The first term comes from the limited information in one answer \cite[Theorem~4]{gretta2024}, the second from the comparison in (a). We give direct proofs below. The gain shows only for long runs or a very small $\delta$. For $T=50$, $v=0.2$ and $\delta=0.05$ bisection needs at most $132$ reruns, and our bound for the other search is $187$. If every answer is wrong with one known probability, the best leading constant is known \cite[Theorem 3]{dereniowski2025}. The same holds in the model of Karp and Kleinberg, where the chance of success is unknown and rises along the sequence \cite{karpkleinberg2007}, \cite[Theorem 1]{gretta2024}. So the point of no return is cheap to find. But changing it need not save the run, as Example~\ref{ex:opposite} shows.

\subsection{Related work on counterfactual text}

Chatzi and others replay a language model with stored Gumbel noise \cite{chatzi2025}. Ravfogel and others draw this noise given the text \cite{ravfogel2025}. Li and others give new continuations of the original and of a changed step the same Gumbel noise. Compared with independent noise, this lowers the variance of the difference exactly if the paired scores are positively correlated \cite[Proposition~1]{liguo2026}. Farzaneh and others learn the noise of a simulator from its output \cite{farzaneh2026}. A simulator of wildfires stores the state of its random number generator, so that every moment can be played again with other actions and the same random events \cite{moghaddasi2026}. Beckers argues that the sampler is no part of the model and that a counterfactual should be a plain rerun \cite{beckers2026}. Our results say what is lost in that case: a rerun answers how often a change helps, not whether it would have helped this time.

\subsection{The price of a lost run: proof}\label{app:price}

\begin{proof}[Proof of Theorem~\ref{thm:price}]
\emph{The agent.} Its tokens are two signs. After the first token of the run every later step $r$ gives the recorded token $s_r$ with probability $\alpha_r$, whatever came before, and the run fails. The change puts $+$ at the first step. After it, every later step repeats the last sign with probability $1-2k$ and \emph{flips} it with probability $2k$, where $k=\beta/C$. Success means that the last sign is $+$, that is, that the number of flips is even. The choice of $\beta$ gives $6k\le\alpha_r$ and $2k\le1-\alpha_r$ for every $r$.

\emph{Two samplers.} The noise of step $r$ fixes whether the answer after the first token of the run is $s_r$, and whether there is a flip after the change. For the sampler with the number $x$ their joint law is this.
\begin{center}
\begin{tabular}{lcc}
\toprule
& flip & no flip\\
\midrule
$s_r$ & $k-x$ & $\alpha_r-k+x$\\
the other token & $k+x$ & $1-\alpha_r-k-x$\\
\bottomrule
\end{tabular}
\end{center}
The sums of the rows and columns do not depend on $x$, so all these samplers have the same kernel. We compare $x$ and $-x$ for $x=\varepsilon/(PC)$, where $P=\prod_r(1-2k/\alpha_r)$. Since $\sum_r2k/\alpha_r=2\beta\le\frac13$, we have $P\ge\frac23$. With $\varepsilon\le\beta/3$ this gives $x\le k/2$, and all entries are positive.

\emph{The blames differ by at least $2\varepsilon$.} Given the run, step $r$ flips with probability $(k\mp x)/\alpha_r$. The number of flips is even with probability $\frac12(1+\prod_r(A_r\pm y_r))$, where $A_r=1-2k/\alpha_r$ and $y_r=2x/\alpha_r$. Multiply the products out. In their difference the terms with an odd number of factors $y_r$ remain, all with a plus sign. So the blames differ by at least $\sum_ry_r\prod_{i\ne r}A_i\ge P\sum_ry_r=2xCP=2\varepsilon$.

\emph{One draw tells little.} A draw at step $r$ reveals at most which of the four entries occurs, and a draw at step 1 tells nothing. We bound the relative entropy between the tables for $x$ and $-x$. Let $\ell(u)=\ln\frac{1+u}{1-u}$. For $0\le u\le\frac12$ we have $2u\le\ell(u)\le2u/(1-u^2)$ and $\ell(u)\le2.2\,u$. The first column contributes $2x\,\ell(x/k)\le4.4\,x^2/k$. The second has the entries $a\pm x$ and $b\mp x$ with $a=\alpha_r-k\ge5k$ and $b=1-\alpha_r-k\ge k$. It contributes
\[
x\,\ell(x/a)+x\,\ell(x/b)\pm\bigl(a\,\ell(x/a)-b\,\ell(x/b)\bigr).
\]
The first two terms are at most $2.2\,(\frac15+1)\,x^2/k$. Both $a\,\ell(x/a)$ and $b\,\ell(x/b)$ lie between $2x$ and $2x/(1-u^2)$ with $u=x/b$ or $u=x/a$. So they differ by at most $2xu^2/(1-u^2)\le\frac43xu\le\frac43x^2/k$. Altogether the relative entropy is at most $9x^2/k$, in both directions.

\emph{The number of draws.} Let a method make on average $n<\infty$ draws under one of the two samplers. By the chain rule the relative entropy between the laws of all that it sees, under this sampler and under the other, is at most $9nx^2/k$. Consider the event that it names a number that differs by less than $\varepsilon$ from the blame of the first sampler. It has probability at least $1-\delta$ under this sampler and at most $\delta$ under the other. So the relative entropy is at least $(1-\delta)\ln\frac{1-\delta}\delta+\delta\ln\frac\delta{1-\delta}=(1-2\delta)\ln\frac{1-\delta}\delta$. This way to bound a mean number of draws is standard for bandits \cite[Lemma~1]{kaufmann2016}. Now
\[
\frac k{9x^2}=\frac{\beta P^2}9\cdot\frac C{\varepsilon^2}\ \ge\ \frac{4\beta}{81}\cdot\frac C{\varepsilon^2}\ \ge\ \frac\beta{21}\cdot\frac C{\varepsilon^2}.\qedhere
\]
\end{proof}

\subsection{Proof for the cheapest mix of looks}\label{app:looks}

\begin{proof}[Proof of Theorem~\ref{thm:looks}(a)]
Let $n_w$ be the cheapest mix for one copy. Buy $\lceil Nn_w\rceil$ looks at fresh noises of every kind $w$ that is not a draw. Then draw at every later step until $N$ noises of this step \emph{fit}, that is, give the recorded token. At every step keep the first $N$ that fit. Which noises are kept depends only on which ones fitted. So the kept noises are independent, have the law of the lost ones and form $N$ copies, and Theorem~\ref{thm:revive}(c) bounds the error.

For the price let the looks in the mix that are not draws show on average $x_r$ noises to $s_{<r}$. Then the mix has at least $(1/\alpha_r-x_r)^+$ draws at this step. Let $F_r$ be the number of noises of step $r$ that fitted before the draws began. Given what was seen before, a look of kind $w$ adds on average $e_w(r)\alpha_r$ to $F_r$ and at most a fixed number. So $F_r$ has a mean of at least $Nx_r\alpha_r$. What the single looks add beyond their means is uncorrelated, so the standard deviation of $F_r$ is $O(\sqrt N)$. Hence on average at most $N(1-x_r\alpha_r)^++O(\sqrt N)$ noises are missing, and each of them takes $1/\alpha_r$ draws. Rounding up adds at most one look of every kind.

Conversely, let some way to find $N$ copies buy on average $m_w$ looks of kind $w$. If some $m_w$ is infinite, so is the price. Otherwise these looks show on average $\sum_wm_we_w(r)$ fresh noises to $s_{<r}$. Each of them fits with probability $\alpha_r$, whatever was seen before. So on average $\alpha_r\sum_wm_we_w(r)$ of them fit, and at least $N$ have to fit. The numbers $m_w/N$ are therefore allowed in the linear program for one copy, and $\sum_wc_wm_w\ge N\Lambda(1/\alpha)$.
\end{proof}

\paragraph{A family of samplers.} For the lower bounds fix an agent, a run and a change, and put $\theta_r=\alpha_r/(1-\alpha_r)$ for $\alpha_r<1$. Set $\theta_r=\lambda_r=0$ at a deterministic recorded step. For every history $h$ after the change choose a function $\psi_h$ of the next token with $|\psi_h|\le1$ and mean $0$ under $K(\cdot\mid h)$. The noise of a later step $r$ has three parts. The first gives the answer to the recorded history $s_{<r}$. The second gives the answers after the change. It is a coin $Y=\pm1$ and a uniform number that draws the answer to $h$ from the law $K(\cdot\mid h)(1+Y\psi_h)$. The third gives all other answers and is independent of the rest. In the sampler $S_0$ the coin is fair and independent of the first part. In $S_\lambda$ it \emph{leans}: it shows $1$ with probability $\frac12(1+\lambda_r)$ if the noise fits, and with probability $\frac12(1-\lambda_r\theta_r)$ if it does not. Here $\lambda_r$ and $\lambda_r\theta_r$ lie in $[0,\frac14]$, and a coin with $\alpha_r=1$ never leans. Overall the coin is still fair, because $\alpha_r(1+\lambda_r)+(1-\alpha_r)(1-\lambda_r\theta_r)=1$. So all these samplers have the same kernel. Given the run, step $r$ answers $h$ by the law $K(\cdot\mid h)(1+\lambda_r\psi_h)$. Under $S_0$ this is a rerun, so the blame is $V(h)$ at the history $h$ after the change.

What does a noise tell? The second and third parts of all noises have the same law under $S_0$ and $S_\lambda$, and we tell them to the method at the start. Then a noise tells something new only when it is first shown to its recorded history. Given its coin $Y$, it fits with probability $\alpha_r$ under $S_0$ and $\alpha_r(1+Y\lambda_r)$ under $S_\lambda$. Which other token it gives if it does not fit says nothing more. For $0\le v\le1$ and $u=Y\lambda_rv$ one of the factors $1+u$ and $1-\theta_ru$ is at least $1-v/4$ and the other at least $1$. So the relative entropy of the first chance with respect to the second is
\[
\int_0^{Y\lambda_r}\frac{\theta_ru\,du}{(1+u)(1-\theta_ru)}\le\theta_r\lambda_r^2\int_0^1\frac{v\,dv}{1-v/4}<0.61\,\theta_r\lambda_r^2 .
\]

Let the blames of $S_0$ and $S_\lambda$ differ by more than $2\varepsilon$, and let a method be right for both. Under $S_0$ let it buy on average $m_w$ looks of kind $w$, and let these numbers be finite, since otherwise its price is infinite. Then it shows on average at most $E_r=\sum_wm_we_w(r)$ noises to $s_{<r}$. As in the proof of Theorem~\ref{thm:price}, the relative entropy of all that it sees under $S_0$ with respect to $S_\lambda$ is at least $\kappa$. By the chain rule it is at most the mean, under $S_0$, of the sum over the noises that are shown:
\begin{equation}\label{eq:looks}
\kappa\le0.61\sum_r\theta_r\lambda_r^2E_r .
\end{equation}
For bandits in which one action shows several arms with given probabilities, there is a bound of the same form \cite[Theorem~2]{russo2025}.

\begin{proof}[Proof of Theorem~\ref{thm:looks}(b)]
Let $y_r$ be the best values for $\Lambda(\rho)$ and put $q_r=\sqrt{y_r\rho_r/\Lambda(\rho)}$. Since $\sum_ry_r\rho_r=\Lambda(\rho)$, we have $\sum_rq_r^2=1$. The tokens of the agent are the signs $1$ and $-1$. Without the change it fails, and the recorded tokens have the given probabilities. After the change every later step draws a fair sign $b_r$, whatever came before. The agent succeeds if $Q=\sum_rq_rb_r$ is positive, and also if $Q=0$ and the first later sign is $1$.

Take $\psi_h(b)=b$, so that the sign after the change is the coin. Put $z=5.84\,\varepsilon$ and $\lambda_r=\tanh(zq_r)\le zq_r$. Since $\theta_r=1/\rho_r$, the conditions on $\varepsilon$ give $z<\frac14$ and $z\theta_r<\frac14$. Let $\sigma$ be $1$ for success and $-1$ for failure. Given the run, the signs are fair under $S_0$. Under $S_\lambda$ they have the density $\prod_r(1+\lambda_rb_r)=e^{zQ}/\prod_r\cosh(zq_r)$ with respect to fair signs. Let $\E$ be the mean over fair signs. If all signs are reversed, so are $\sigma$ and $Q$. So $\E\,\sigma=0$, and the blames differ by
\[
\frac{\E\,\sigma e^{zQ}}{2\prod_r\cosh(zq_r)}\ge\tfrac12\,e^{-z^2/2}\,\E\sinh(z|Q|)\ge\tfrac12\,e^{-z^2/2}\,z\,\E|Q|\ge\frac{z\,e^{-z^2/2}}{2\sqrt2}>2\varepsilon .
\]
The first step uses $\cosh x\le e^{x^2/2}$. The third is Khinchin's inequality $\E|Q|\ge\sqrt{\E Q^2/2}$ with the constant of Szarek \cite{szarek1976}. For completeness, put $F=|Q|$ and write $F=\sum_A c_A\prod_{i\in A}b_i$ in the orthonormal basis of sign products. The products are orthogonal by independence and there are as many as sign vectors. All odd coefficients vanish by symmetry. If $F^{(i)}$ flips sign $i$ in the input, then
\[
 2\operatorname{Var} F\le\sum_A |A|c_A^2
 =\sum_i\E\bigl[((F-F^{(i)})/2)^2\bigr]
 \le\sum_i q_i^2=1 ,
\]
where the expectation applies to the squared difference. Since $\E F^2=1$, this gives $\E|Q|\ge1/\sqrt2$. This is the scalar argument from the even sign expansion of Lata\l a and Oleszkiewicz \cite[Theorem~1]{latala1994}. The last strict bound in the display for the blames holds because $5.84\,e^{-z^2/2}/(2\sqrt2)>2.004$ for $\varepsilon\le\frac1{24}$.

We have $\theta_r\lambda_r^2\le z^2\theta_rq_r^2=z^2y_r/\Lambda(\rho)$. So \eqref{eq:looks} gives $\kappa\Lambda(\rho)\le0.61\,z^2\sum_ry_rE_r\le21\,\varepsilon^2\sum_ry_rE_r$. No look is worth more than its price. So $\sum_ry_rE_r\le\sum_wm_wc_w$, and this is the mean price under $S_0$. The sampler $S_0$ depends neither on the method nor on $\varepsilon$ and $\delta$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:looks}(c)]
For a history $h$ after the change let $\sigma_h(b)\in\{-1,0,1\}$ be the sign of $V(hb)-V(h)$, and let $\bar\sigma_h$ be its mean under $K(\cdot\mid h)$. Take $\psi_h=\frac12(\sigma_h-\bar\sigma_h)$. The mean of $V(hb)$ is $V(h)$, so $\sum_b{K(b\mid h)\psi_h(b)V(hb)}=\frac12\sum_b{K(b\mid h)\,|V(hb)-V(h)|}$. Fix a later step $r$ with $\rho_r>0$, and let only the coin of this step lean. Given the run, all other later steps answer as in a rerun. So the blames differ by $\lambda_r\mu_r/2$. This is more than $2\varepsilon$ if $\lambda_r>4\varepsilon/\mu_r$, and by the condition on $\varepsilon$ such $\lambda_r$ are allowed. Let them tend to $4\varepsilon/\mu_r$. Then \eqref{eq:looks} gives $E_r\ge\kappa\mu_r^2/(9.76\,\theta_r\varepsilon^2)\ge\kappa\rho_r/(10\,\varepsilon^2)$. The sampler $S_0$ does not depend on $r$. So this holds for all later steps at once, the numbers $10\,\varepsilon^2m_w/\kappa$ are allowed in the linear program for $\rho$, and the mean price under $S_0$ is at least $\kappa\Lambda(\rho)/(10\,\varepsilon^2)$. If $\Lambda(\rho)=\infty$, no method is right for all samplers.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:redraw}]
Call a choice $C$ of rows after the change \emph{allowed} if each is a probability law and $\alpha_i C(b\mid h)\le K(b\mid h)$ before step $i$. Write $V_C$ for the expected outcome under these rows starting just after the change. Write $C^{(r)}$ for the rows with $K$ used at step $r$. We claim that the test passes exactly when $V_C=V_{C^{(r)}}$ for all allowed $C$.

Indeed, if $\alpha_r=1$ the caps force the nominal rows at $r$. Otherwise every reached history is possible on a rerun. Where there is just one answer it is forced, and where the child intervals are the same point every answer gives the same mean. Conversely, if the test fails, choose a reached history $h$ with two different possible tokens $b,c$ such that $H(hb)>L(hc)$. Use the nominal rows up to $h$. Attain these two ends in the disjoint subtrees below $hb$ and $hc$, as in Theorem~\ref{thm:step}. At $h$ shift a little mass from $c$ to $b$ in the nominal row. Both have positive mass and $\alpha_r<1$, so the caps allow this. Use nominal rows everywhere else. This increases the expected score by the probability of reaching $h$ times the shifted mass times $H(hb)-L(hc)$, proving the claim.

The conditional rows of any replay are allowed. Since replacing a step by its nominal rows preserves this property, one can replace all passing steps one at a time.

\emph{Measure the move in a replay.} Use the family of samplers above with a fixed choice of leans $\beta_i$. The replay rows are $J(b\mid h)=K(b\mid h)(1+\beta_i\psi_h(b))$ before step $i$. At each step $r$ with $\beta_r=0$, compute $\mu_r$ as in Theorem~\ref{thm:looks}(c) using $J$ throughout, and put $\rho_r=\mu_r^2(1-\alpha_r)/\alpha_r$. At other steps put $\rho_r=0$. For a look $w$ let $u_w(r)$ be the largest number of trials of $r$ on any branch. This is the usual $e_w(r)$ for draws, batches and sweeps.

At each step with zero lean choose the direction $\psi$ from the proof of (c) using the continuation means under $J$. This leaves $J$ unchanged. Compare this one sampler with the sampler obtained by leaning just one such coin, at $r$, by $\lambda_r$. The blames differ by $\lambda_r\mu_r/2$, since all earlier and later replay rows are unchanged. The answers away from the record again have the same law in both samplers. Conditional on these answers and the coins, the hidden draws are independent, and only trials at $r$ contribute to the relative entropy. Each contributes at most $0.61\,\theta_r\lambda_r^2$ as before. Even given that information a look contributes at most $u_w(r)$ trials. Thus for mean counts $m_w$ under the chosen sampler, the same limit in $\lambda_r$ as in (c) gives
\[
 \sum_w m_w u_w(r)\ \ge\ \frac{\kappa\rho_r}{10\varepsilon^2}
 \qquad\text{if }\quad 16\varepsilon<\mu_r\min\{1,(1-\alpha_r)/\alpha_r\},\quad\beta_r=0 .
\]
When these bounds apply at every step of positive demand, the price bound in (c) follows with $u_w$ in place of $e_w$. In the three-bit example give only the last coin a lean of $1/4$, using $\psi_h(b)=2b-1$. This gives $5/8$ for the last bit to be $1$, so $\mu_2=1/8$ and $\rho_2=1/64$.

\emph{Why this detects every failure of the test.} Suppose $V_C\ne V_{C^{(r)}}$. Necessarily $\alpha_r<1$. Compare the rows $(1-x)K+xC$ with $J=(1-x)K+xC^{(r)}$. The difference of the two means is a polynomial in $x$ that is nonzero at $1$, by summing over the finitely many paths. Hence it is nonzero for arbitrarily small positive $x$.

For such an $x$ small enough, $J$ is a replay of the preceding form. Set $\beta_i=0$ at $r$ and at steps with $\alpha_i=1$. Elsewhere take $\beta_i=x/\alpha_i$ and $\psi_h(b)=\alpha_i(C(b\mid h)/K(b\mid h)-1)$ where $K(b\mid h)>0$, and zero otherwise. The caps give $|\psi_h|\le1$, the row sums give mean zero and $4x\le\min\{\alpha_i,1-\alpha_i\}$ suffices for the leans. Now $\mu_r>0$. Indeed, if the move vanished, all supported children of each reached history at $r$ would have the same continuation mean under $J$. The other collection has the same prefix and continuation laws and uses only these children, so the means would agree. The displayed bound therefore gives the claim for single draws with $d=\rho_r/10$.
\end{proof}

\begin{proof}[Proof for an agent that is not known after the change]
Let $\Lambda=\Lambda(1/\alpha)$ be finite and positive, let $y_r$ be the best values for it, and put $o_r=y_r/(2\alpha_r\Lambda)$. These numbers sum to $\frac12$. If $\Lambda=\infty$, some later step is reached by no look. Then put $o_r=\frac12$ at this step and $o_r=0$ at all others.

The recorded tokens are $0$, and the changed run succeeds if all its later tokens are $0$. Put $D=7.48\,\varepsilon<\frac12$. After the change, a noise of step $r$ that fits gives a $1$ with probability $o_r/(1+o_r)$ for the first agent and $(1+D)\,o_r/(1+o_r)$ for the second. A noise that does not fit gives a fair bit for both. All other answers are the same for both. So the blames are $\prod_r\frac1{1+o_r}$ and $\prod_r\frac{1-Do_r}{1+o_r}$. They differ by at least $e^{-1/2}(1-e^{-D/2})>2\varepsilon$.

If a noise fits, the relative entropy of the first law of its answer with respect to the second is at most $o_rD^2/2$. So a noise that is shown to $s_{<r}$ tells at most $\alpha_ro_rD^2/2=y_rD^2/(4\Lambda)$ on average. No look is worth more than its price, so a look of kind $w$ tells at most $D^2c_w/(4\Lambda)$. Hence $\kappa\le D^2P/(4\Lambda)$ for the mean price $P$ under $S_0$, and $4/7.48^2>\frac1{14}$. If $\Lambda=\infty$, no look tells anything, and no method is right for both.
\end{proof}

\subsection{Proof for the point of no return}\label{app:locate-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:cost}]
(a) The rule can only err if all reruns from $t^*-1$ fail. This has probability at most $q^n$ with $n$ reruns there. For the lower bound compare $t^*=j$ and $t^*=j+1$ when reruns before $t^*$ succeed with probability exactly $v$. The two cases differ only at $m=j$. Data in which all $n_j$ reruns from $j$ fail are $q^{n_j}$ times as likely in the second case, and in the first case these reruns always fail. So $\delta\ge\Pr_{j+1}(\text{answer }j)\ge q^{n_j}\Pr_j(\text{answer }j)\ge q^{n_j}(1-\delta)$.

(b) Bisection errs only if one of at most $\lceil\log_2T\rceil$ questions with $t^*>m$ sees $k$ failures.
\end{proof}

\begin{proof}[A search that goes back (Appendix~\ref{sec:cost})]
Let $L=\lceil\log_2T\rceil$, and fix numbers $k$ and $N$. To \emph{ask} at $m$ means to make up to $k$ reruns from $m$ and to stop at the first success. The search keeps the current interval $(a,b]$ and all intervals before it. It starts with $(0,T]$ and has $N$ rounds. In each round it does this. If $b<T$, it asks at $b$. After a success it knows that $t^*>b$. It goes one step back, and the round ends. Otherwise it goes one step forward. For an interval of length $1$ it adds a vote. For a longer one it asks at the middle $m$ and moves to $(m,b]$ after a success and to $(a,m]$ after $k$ failures. If the current interval has votes, a step back takes one of them away. At the end the search names the right end of the current interval.

\emph{The error.} The left end only moves after a success, so $a<t^*$ always. Call a step \emph{good} if it goes in the right direction, that is, forward to an interval that contains $t^*$ or back from one that ends before $t^*$. Call it \emph{bad} otherwise. A step is bad only if $k$ reruns fail that could have succeeded. So whatever happened before, a round is bad with probability at most $r=q^k$. Let $Z$ be the number of good steps minus the number of bad ones. Then $Z$ is the number of steps on the way to $\{t^*\}$, with votes, minus the number of steps away from this way. If $Z\ge L$, the search has reached $\{t^*\}$ and stands there. With $W$ bad steps $Z=N-2W$. So the search errs with probability at most $\Pr(2\operatorname{Bin}(N,r)>N-L)$.

\emph{The number of reruns.} In every round the search asks at most twice. It asks at most once in the first round, before a step back and before a vote. At most $L$ halvings can be in force at the same time, and every other one was undone by a step back. So at most $(N+L)/2$ rounds halve an interval. Together the search makes at most $k(3N+L-2)/2$ reruns.

\emph{The choice of $k$ and $N$.} Let $k$ be the least number with $r=q^k\le\frac1{16}$. The mean of $r^{-\operatorname{Bin}(N,r)}$ is $(2-r)^N\le2^N\le r^{-N/4}$. By Markov's inequality the error is at most $r^{(N-L+1)/2}\,r^{-N/4}=r^{N/4-(L-1)/2}$. So $N=\bigl\lceil2(L-1)+\frac{4\log(1/\delta)}{k\log(1/q)}\bigr\rceil$ rounds bring it down to $\delta$. Since $7L-5\le8\log_2T$ for $T\ge2$, the search then makes at most
\[
4k\log_2T+\frac{6\log(1/\delta)}{\log(1/q)}
\]
reruns. From $\log(1/q)\ge\frac{2v}{2-v}$ one gets $kv\le4\log2$, so this is at most $16M$. For $v\le\frac12$ one has $k\log(1/q)\le5\log2$, which gives the constant $20$. For $T=50$, $v=0.2$ and $\delta=0.05$ take $k=11$ and $N=10$. Then the search errs with probability at most $\Pr(\operatorname{Bin}(10,q^{11})\ge3)<0.0481$ and makes at most $187$ reruns.
\end{proof}

\begin{proof}[Why the order cannot be improved]
For each $j=1,\ldots,T$, let the only chance of success be drawing a $1$ at step $j$ with probability $v$. Every other step returns $0$. Each agent admits the same failed record of zeros and has threshold $j$. A question at $m$ returns the comparison $1\{m<j\}$ times an independent Bernoulli bit of parameter $v$. Fix the internal randomness and all $n$ bits in advance. If $S$ bits are one, even an adaptive search with this budget has at most $2^S$ leaves, so it answers correctly on at most $2^S$ thresholds. Averaging gives $(1-\delta)T\le\E 2^S=(1+v)^n$. Also compare $j$ and $j+1$. Along any transcript under $j$, the same answers under $j+1$ have at least $q^n$ times the probability, since the two agents differ only at question $j$. Thus $\delta\ge(1-\delta)q^n$. For $T\ge2$ and $\delta\le\frac13$ one has $\log((1-\delta)T)\ge0.415\log T$ and $\log\frac{1-\delta}{\delta}\ge0.63\log\frac1\delta$, and $\log(1+v)\le v$. Since $\frac1{0.415}+\frac1{0.63}<4$, this gives $n\ge M/4$.

Now let the search stop when it likes, without a limit. Let $n$ be the number of its reruns. Compare agent $j$ with an imaginary agent whose reruns succeed with probability $\frac v{1+v}$ from every prefix. Every single answer is at most $1+v$ times as likely for agent $j$ as for the imaginary one. So for all answers together this ratio $x$ is at most $(1+v)^n$. Let $P_j$ and $Q_j$ be the probabilities that the search names $j$ for the two agents. For every $\theta>0$ we have $\log x\ge1+\log\theta-\theta/x$. Take the mean of this for agent $j$ over the event that the search names $j$. This gives
\[
\log(1+v)\,\E_jn\ \ge\ (1+\log\theta)P_j-\theta Q_j .
\]
Here $P_j\ge1-\delta$, and the $Q_j$ add up to at most $1$. With $\theta=(1-\delta)T$ the average of the numbers $\E_jn$ over $j$ is at least $\frac{(1-\delta)\log((1-\delta)T)}{\log(1+v)}$. In the same way compare agent $j<T$ with agent $j+1$. Only the reruns from $j$ tell them apart, and each of their answers is at most $\frac1q$ times as likely for agent $j$. With $\theta=\frac{1-\delta}\delta$, agent $j$ needs on average at least $\frac{(1-\delta)\log((1-\delta)/\delta)}{\log(1/q)}$ reruns from $j$ alone. Since $1-\delta\ge\frac23$, one of the agents needs on average at least $M/6$ reruns.
\end{proof}

%% file: parents.tex
\section{Finding direct inputs}\label{app:parents}

The success of a replay depends on which mechanism is held fixed. We now use repeated interventions to discover the inputs of one mechanism. Each unit has its own response table. Calls made on that unit access the same table at different settings. A new unit brings an independent table. Unlike Appendix~\ref{sec:revive}, there is no conditioning on one recorded failure here.

\subsection{The paired observations}\label{sec:parent-intro}

Consider the example of Janzing et al.\ \cite[eqs.~(22)--(23)]{janzing}. Take two independent fair bits $X$ and $U$. One machine reports $Y=U$. Another reports $Y=X\oplus U$. Each produces all four observed pairs $(X,Y)$ equally often. Fix the input $X$ to either value and $Y$ is still fair in both. Fix the output $Y$ and the law of the input is unchanged. Fix both and the result is deterministic. The two machines agree under every hard intervention on what we can see.

Keep $U$ and run each machine twice. The answer is immediate.
\begin{center}
\begin{tabular}{lcc}
\toprule
 & $U=0$ & $U=1$\\
\midrule
$(Y(0),Y(1))$ for $Y=U$ & $(0,0)$ & $(1,1)$\\
$(Y(0),Y(1))$ for $Y=X\oplus U$ & $(0,1)$ & $(1,0)$\\
\bottomrule
\end{tabular}
\end{center}
The first machine never changes its answer. The second always does. In the second machine there is a functional arrow $X\to Y$, although the observed distribution admits the empty graph.

Consider a larger machine. We may set any of $64$ switches, and at most five of them directly affect its output. For each true input, at least half the units have some setting where flipping that input changes the output. The setting can depend on the unit. We want every true input, with at most a $5\%$ chance of any mistake. Counting each evaluation, even on a unit used before, \emph{810 suffice}. Table~\ref{tab:budgets} shows how to get this number by keeping track of the waiting times. When the number of true inputs grows, a different procedure gives the right order of growth. After a disagreement it spends more reads on that particular unit.

\subsection{Which graph and which observations?}\label{sec:parent-setting}

Take a finite acyclic system. To test a target $j$, fix every other observed variable to a chosen setting $x$, leave the equation for $j$ in place and read its output $F(x,U)$. A unit is a draw of the exogenous variables. Evaluations on the same unit keep that draw exactly. Fresh units are independent, identically distributed and give no side information about the response. The exogenous coordinates within a unit may be dependent.

\begin{definition}[Functional parent]\label{def:parent}
An input $i$ is \emph{pivotal} on a unit if two settings differing only at $i$ can give different answers. It is a \emph{functional parent} if it is pivotal with positive probability.
\end{definition}

Let $S$ be the set of functional parents of the target and $m=|S|$. We assume $m\le r\le d$ among $d$ binary inputs, where $r\ge1$ is known. Each member of $S$ is pivotal with probability at least $\gamma$, where $0<\gamma\le1$. With $r=0$ simply return the empty set. Outside one null set, every answer depends only on $x_S$. Indeed, there are finitely many settings and each bit outside $S$ can be flipped without changing the output. This also covers adaptive choices. The outputs need only admit measurable comparisons for equality. Binary outputs suffice for the lower bounds.

The cost is the maximum number of evaluations on any transcript that can occur. Counting impossible transcripts as well does not change the least cost, since a method can stop at the limit. We count all reads on all units. Random bits and offline computation are free. Write $T^*$ for the least cost of a randomized procedure returning $S$ with error probability at most $\delta$ for every admissible population, where $0<\delta\le1/4$. Logarithms are natural unless marked otherwise. To recover a whole graph, repeat the experiment at each target with error budgets summing to the prescribed error.

\paragraph{Direct versus projected effects.}
The test identifies direct inputs if all endogenous inputs to $j$ are observed and can be held at the specified settings, and if fixing them changes neither the mechanism of $j$ nor its exogenous draw. Suppose instead that $X$ acts through an unobserved $H=X$ and $Y=H\oplus U$. The test sees a change but cannot distinguish the path through $H$ from a direct arrow. Even without hidden variables a restriction on edits can destroy identification. At the only two legal settings $00,11$, the functions $x_1$ and $x_2$ agree on every unit yet have different parents. Fixing the seed of a program gives two runs on the same unit only if every mechanism gets the same random numbers in both. One extra draw on one path shifts all later numbers. Human trials rarely permit the required restoration.

\paragraph{A classical baseline.}
A graph minimal for a distribution has no deletable edge while retaining the factorization. A Markov equivalence class consists of graphs implying the same conditional independences by d-separation. Neither object, by itself, lists all functional inputs. The second machine in Appendix~\ref{sec:parent-intro} violates faithfulness to the graph of its equation.

Assume now causal sufficiency and an ideal independence oracle faithful after each randomized hard intervention. In one batch assign all variables except $j$ independently and nondegenerately. In the graph with incoming edges at these variables cut, a candidate $i\ne j$ either has an arrow to $j$ or is isolated. In the first case the one-edge walk is open. In the second there is no walk to $j$. Thus $i$ is a parent precisely when the oracle reports marginal dependence between $i$ and $j$ in this batch. A fixed constant setting of $i$ would generally invalidate this oracle assumption.

For \emph{verification} one checks a proposed graph against the candidate class. For \emph{subset verification} one checks just specified pairs. One batch per requested target suffices for either, as it checks every incoming arrow to that target. The same batches give \emph{search} because they work for every candidate without knowing which is correct. This is a sufficient design. Appendix~\ref{sec:parent-related} discusses results on minimizing the number of interventions under these different assumptions.

\subsection{A basic search and its waiting time}\label{sec:basic}

Keep a set $R$ of certified parents, initially empty. Draw a fresh unit, a uniform setting $x$ and an independent uniform completion $y$ agreeing with $x$ on $R$. Read both. If the answers differ, bisect the list of differing positions. Change just the first half from the first endpoint toward the second and query the intermediate setting on the \emph{same} unit. Keep two differently labelled endpoints on a half where the difference persists. In at most $b=\lceil\log_2 d\rceil$ additional reads one remaining coordinate is certified. Add it to $R$. Stop at $r$ discoveries or at the prescribed attempt limit. No monotonicity is used. For one fixed table this search is known \cite[Lemma~11 and the proof of Theorem~13]{bshouty}.

\begin{proposition}[Waiting time]\label{prop:wait}
Put $p=\gamma 2^{-r}$. After $n$ attempts the probability of missing any input is at most
\[
 \sum_{j=0}^{r-1}\binom nj p^j(1-p)^{n-j}.
\]
A sharper bound is $\Pr(\sum_{k=1}^r W_k>n)$, where the $W_k$ are independent geometric waiting times on $1,2,\ldots$ with parameters $p_k=2p(1-2^{-k})$. It is attained for every $n$, by binary answers that compare $r$ inputs with one fixed pattern on a share $\gamma$ of the units. The cost is at most $2n+rb$.
\end{proposition}

\begin{proof}
Suppose $k=m-|R|>0$. Pick one remaining parent for the analysis. With probability at least $\gamma$ it is pivotal. At least one assignment to $R$ then gives a nonconstant function on the $k$ remaining true bits. Its probability is at least $2^{-|R|}$. For a nonconstant function on $N=2^k$ equiprobable inputs, the disagreement probability is at least $2(N-1)/N^2$. Merging cells and maximizing the sum of squared sizes gives the worst sizes $1,N-1$. Hence the conditional success probability is at least $\gamma 2^{1-m}(1-2^{-k})\ge p_k\ge p$.

So after $n$ attempts the chance that some of $k$ inputs are still missing is at most what it would be if every attempt succeeded with probability exactly $p_k$ while $k$ of them are left. This follows by induction on $n$, because that chance grows with $k$. If every attempt succeeds with exactly these probabilities, the numbers of attempts spent at the stages $k=m,\dots,1$ are independent geometric variables. If $m<r$, the extra waiting times are positive. Replacing all parameters by $p$ gives the binomial bound, since needing more than $n$ trials for $r$ successes means fewer than $r$ successes in $n$ trials. At most $r$ bisections are ever charged.
\end{proof}

\begin{example}[Sixty-four switches]\label{ex:cost}
Take $d=64$, $r=5$, $\gamma=1/2$ and $\delta=0.05$. A simple rule stops after $\lceil p^{-1}\log(s/\delta)\rceil$ consecutive misses in one stage. A union bound suffices with $s=r$ since at most $r$ stages are entered, including a possible terminal timeout. The more conservative budget for $s=r+1$ timeouts is included for comparison. For the sharper bound let $q_n(k)$ be the chance that $k$ of the $r$ waiting times are still running after $n$ attempts. It starts with $q_0(r)=1$. In each attempt a fraction $p_k$ of the mass at $k$ moves to $k-1$, simultaneously for all $k>0$. After 390 attempts the mass above zero is $0.0499583042$ to ten decimal places. This costs $2\cdot390+5\cdot6=810$ evaluations.
\end{example}

\begin{table}[ht]
\centering\small
\begin{tabular}{lrr}
\toprule
procedure & attempt limit & evaluation limit\\
\midrule
Stage timeouts, $s=r+1$ & $6\cdot307$ & 3,714\\
Stage timeouts, $s=r$ & $5\cdot295$ & 2,980\\
Binomial tail & 584 & 1,198\\
Stage-specific waiting times & 390 & 810\\
Exploration, $\eta=1/4$ (Appendix~\ref{sec:explore}) & 540 & 1,315\\
\bottomrule
\end{tabular}
\caption{Hard limits for Example~\ref{ex:cost}. The best order as $r$ grows need not give the smallest bound at $r=5$.}\label{tab:budgets}
\end{table}

\subsection{What to do with a disagreement}\label{sec:explore}

Choose $0<\eta<1$, for example $1/4$. Use
\[
 N=\left\lceil \frac{2^{r+2}\log(2/\delta)}{(2-\eta)\gamma}\right\rceil,\qquad
 L=\left\lceil e r\log(r/\eta)\right\rceil,
\]
with $L=0$ if $r=1$. On each of $N$ attempts first do the two reads and, if the answers differ, the bisection of Appendix~\ref{sec:basic}. After a disagreement also do the following on the same unit, using the original $x$ and its stored answer.

\begin{enumerate}
\item Select each coordinate outside the current $R$ independently with probability $1/r$. Flip all selected bits of $x$ together and query the result. Skip the empty set.
\item If the label differs from that of $x$, bisect and add the new parent to $R$.
\item Make $L$ such probes in total, each with a new random subset. Stop the entire procedure as soon as $|R|=r$.
\end{enumerate}

\begin{theorem}[Exploration after a hit]\label{thm:explore}
This procedure has error at most $\delta$ and costs at most $2N+r(L+b)$ evaluations. In particular
\[
 T^*=O\!\left(2^r\log(1/\delta)/\gamma+r\log d\right).
\]
\end{theorem}

\begin{proof}
\emph{Cost.} Each attempt makes two reads. Every disagreement gives a new parent, so at most $r$ attempts have probes, and each of them has at most $L$. Every bisection finds a new parent, so there are at most $r$ bisections with at most $b$ reads each. At fixed $\eta$, $rL=O(r^2\log(2r))=O(2^r)$.

\emph{Weights on the cube.} Let $A$ be a nonempty set of points of $\{0,1\}^k$. For $x\in A$ let $s_A(x)$ be the number of coordinates whose flip leads from $x$ out of $A$. Then
\begin{equation}\label{eq:weights}
 \sum_{x\in A}2^{s_A(x)}\ge2^k .
\end{equation}
For a single point this is an equality. Otherwise split $A$ by a coordinate that takes both values in $A$. By induction on the size each of the two parts has weight at least $2^k$. A flip that leads out of a part but not out of $A$ must flip the splitting coordinate. So the weight of a point in its part is at most twice its weight in $A$. Adding both parts gives $2\sum_{x\in A}2^{s_A(x)}\ge2\cdot2^k$. The inequality also follows from the edge-isoperimetric inequality on the cube \cite[Theorem~2.1]{ellis2019}, because $2^t$ is a convex function of $t$.

\emph{Missed inputs.} Fix an attempt, the unit and the values on $R$. Suppose that $k=m-|R|>0$ parents are missing. Let $f$ be the answer as a function of their $k$ bits, let $x,y$ be the values of these bits in the two settings, and suppose that $f(x)\ne f(y)$. Let $s(x)$ be the number of missing parents whose flip changes the answer at $x$. We may draw each probe as an independent random set of all coordinates and drop those in the current $R$. A probe contains a given one of the $s(x)$ parents and no other parent that was missing at the start of the attempt with probability at least
\[
 \frac1r\left(1-\frac1r\right)^{r-1}\ge\frac1{er}.
\]
Then the answer changes and the bisection finds this parent, unless it is already known. So after $L$ probes a given one is still missing with probability at most $(1-1/(er))^L\le\eta/r$, and the expected number of missed ones is at most $\eta$. For $r=1$ the first bisection finds the only parent.

\emph{Gain.} Let $\ell$ be the number of parents found in this attempt and $j$ the number of missed ones among the $s(x)$. Then $\ell\ge1$ and $s(x)\le\ell+j$. This gives
\[
 (2-j)\,2^{s(x)}\le4\,(2^\ell-1),
\]
as one checks for $j=0$, for $j=1$ and for $j\ge2$. Take the mean over the probes. The mean of $2^\ell-1$ is at least $(2-\eta)2^{s(x)}/4$. Now fix $y$ and let $x$ be uniform. Let $h$ be the number of values of $f$. The points with $f(x)\ne f(y)$ form $h-1$ nonempty sets, one for each other value, and $s(x)=s_A(x)$ on the set $A$ of $x$. So \eqref{eq:weights} gives
\begin{equation}\label{eq:gainone}
 \E\left[\mathbf1_{\{f(x)\ne f(y)\}}(2^\ell-1)\right]\ge\frac{(2-\eta)(h-1)}4 .
\end{equation}

\emph{Why the time has no extra factor $r$.} Use the potential $\Phi(k)=1-2^{-k}$, where $k$ parents are missing. An attempt that finds $\ell$ of them lowers it by $2^{-k}(2^\ell-1)$. Pick one missing parent. It is pivotal with probability at least $\gamma$, and then $h\ge2$ for at least one of the $2^{|R|}$ equally likely values on $R$. So the expected drop is at least
\[
 2^{-k}\cdot\gamma2^{-|R|}\cdot\frac{2-\eta}4\ \ge\ \frac{(2-\eta)\gamma}{2^{r+2}}=\kappa .
\]
Since $0\le\Phi\le1$ and $\Phi=0$ stays $0$, one attempt multiplies the mean of $\Phi$ by at most $1-\kappa$. A missing parent means $\Phi\ge1/2$. So after $N$ attempts the failure probability is at most $2(1-\kappa)^N\le2e^{-\kappa N}\le\delta$.
\end{proof}

\subsection{What every method must pay}\label{sec:lower}

All lower bounds allow randomized adaptive queries and arbitrary reuse of units. Let $T$ be the cost of the method. Fix its random coins and run it on the identically zero table. This determines at most $T$ queries, grouped by unit. Until the first 1, this \emph{zero transcript} also determines the queries on every binary alternative. On a set of coin draws of probability at least $1-\delta$ the zero transcript must return the empty support. Suppose that, for every fixed list of $T$ queries, a random alternative with a nonempty support answers all of them with $0$ with probability at least $u$. Then with probability at least $(1-\delta)u$ the method returns the empty set although the support is not empty. Hence $(1-\delta)u\le\delta$. Write $\rho=\delta/(1-\delta)$.

\paragraph{A hidden pattern.} Fix $r$ columns and hide a uniform string on them. On each unit activate the string independently with probability $\gamma$. The output is 1 just when that unit is active and the query matches the string. All $r$ inputs are pivotal on every active unit. The union bound on the zero transcript gives a hit probability at most $T\gamma/2^r$. Also, if $z_c$ counts distinct units queried at string $c$, then $\sum_c z_c\le T$, and the average miss probability is at least $(1-\gamma)^{T/2^r}$ by convexity. Hence
\begin{equation}\label{eq:pattern}
T\ge(1-\rho)2^r/\gamma,\qquad
 T\ge \frac{2^r\log(1/\rho)}{-\log(1-\gamma)}\quad(\gamma<1).
\end{equation}
For $\gamma\le1/2$, the denominator is at most $2\gamma$. Counting repeated queries as independent trials of activation on one unit would be incorrect.

\paragraph{Counting supports.} For each support of size at most $r$, use parity on that support on every unit. A binary decision tree of depth $T$ has at most $2^T$ leaves, so for any fixed coins it can be correct on at most that many supports. Averaging over coins gives
\begin{equation}\label{eq:count}
T\ge\log_2\left((1-\delta)\sum_{j=0}^r\binom dj\right).
\end{equation}
Together \eqref{eq:pattern} and \eqref{eq:count} imply $\Omega(2^r/\gamma+r\log d)$ since $\binom dr\ge(d/r)^r$ and $r\log r=O(2^r)$. This argument charges only for finding the support, even if the truth table is never learned.

\paragraph{A confidence bound even at $\gamma=1$.} For $r\ge2$ fix $r-2$ columns and let $D=d-r+2$. Choose uniform bits on the fixed columns and a uniform ordered pair of distinct remaining columns. The hidden pattern on that pair is $01$. Activate it on every unit. If $t$ zero-transcript rows match the fixed bits, the $D$ columns give at most $2^t$ different strings on those rows. By Cauchy--Schwarz the chance the chosen columns are identical there is at least $(D2^{-t}-1)/(D-1)$. In that event no query hits the pattern. Average over the fixed bits using $\mathbb E t\le T/2^{r-2}$ and convexity. We get
\begin{equation}\label{eq:columns}
T\ge 2^{r-2}\log_2\frac{D}{1+(D-1)\rho}.
\end{equation}

\begin{corollary}[An explicit rate]\label{cor:rate}
For $\gamma\le1/2$, or $r\ge2$ and $\delta\ge1/(d-r+2)$, we have
\[
 T^*=\Theta\!\left(2^r\log(1/\delta)/\gamma+r\log d\right).
\]
This order holds also for every fixed confidence level with $0<\delta\le1/4$.
\end{corollary}

\begin{proof}
Use Theorem~\ref{thm:explore} for the upper bound. The hidden pattern and the count of supports give the lower bound when $\gamma\le1/2$ and at fixed confidence. For $\gamma>1/2$ and $\delta\ge1/D$, the ratio in \eqref{eq:columns} is at least $1/(3\delta)$. The first inequality in \eqref{eq:pattern} absorbs the constant term in the logarithm. The formal proof gives the constants $1/12$ and $20$ for the stated ranges.
\end{proof}

\subsection{A matching characterization for all parameters}\label{sec:arrays}

At high confidence, when almost every unit exhibits every effect, a single unit may suffice. For instance, when $d=r$ and $\gamma=1$, evaluating the whole truth table on one unit determines the support with certainty. More generally one must account for how evaluations are grouped. The following quantity is purely combinatorial. It involves no response functions, adaptive policies or estimated parent sets.

For any finite list of binary arrays $M_j$ with $d$ columns, let $\mu_j(A)$ be the number of different projected rows on an $r$-set $A$ divided by $2^r$. Let $C$ be the \emph{least total number of rows} such that
\begin{equation}\label{eq:arrays}
\frac{1}{\binom dr}\sum_{|A|=r}\prod_j(1-\gamma\mu_j(A))\le\rho.
\end{equation}
One may omit empty arrays and repeated rows within each array. A finite list always suffices by repeating the full cube, so a minimum exists. The next theorem is about the number of reads. It does not say how to find a best list of arrays quickly.

\begin{theorem}[Grouped arrays]\label{thm:arrays}
We have $T^*=\Theta(C+r\log d)$, with universal constants.
\end{theorem}

\begin{proof}
\emph{Lower bound.}

Choose the true support uniformly among the $r$-sets. On \emph{each} fresh unit, independently choose a uniform string on that support and activate it with probability $\gamma$. The zero transcript grouped by unit has exactly the miss probability on the left of \eqref{eq:arrays}. If $T<C$, every such schedule has miss probability greater than $\rho$, a contradiction. This example has the required common support even though the exceptional string varies. The bound \eqref{eq:count} supplies the support term as before, since a union bound in \eqref{eq:arrays} gives $C\ge(1-\rho)2^r/\gamma$. Also for $\gamma<1$,
\[
 \prod_j(1-\gamma\mu_j(A))\ \ge\ (1-\gamma)^{\sum_j\mu_j(A)}
 \ \ge\ (1-\gamma)^{C/2^r}
\]
by concavity of $\log(1-\gamma t)$ on $[0,1]$. Thus $C$ obeys both inequalities in \eqref{eq:pattern}.

\medskip\noindent\emph{A list that finds one given parent with high probability.}

If $C\ge 2^r\log(1/\delta)/(16\gamma)$ the procedure of Appendix~\ref{sec:explore} already has the claimed order. In the remaining case $\gamma>1/2$ by \eqref{eq:pattern}. Also $\rho\le\frac43\delta\le\delta^{3/4}$, since $\delta\le\frac14$. Fix a minimizing list. Discard arrays with fewer than $3\cdot2^r/4$ rows. Randomly permute all columns by \emph{one common uniform permutation}. For each retained array use a fresh unit and add an independent uniform binary vector modulo two to every row of that array. This translates all its rows together.

Here is the guarantee for any one true parent. Pad the true support to $r$ columns and call its image under the permutation $A$. On a unit where the parent is pivotal, choose a \emph{witness pair} before the translation, that is, two settings that differ only at this parent and get different answers. Only their patterns on the $r$ padded columns matter. For $\mu=\mu_j(A)\ge3/4$ the two patterns are both represented with probability at least $2\mu-1$ by a union bound. The probability that this array gives no witness is at most
\[
 1-\gamma(2\mu-1)\ \le\ \sqrt{1-\gamma\mu}.
\]
Squaring proves the inequality since $(2\mu-1)^2\le3\mu-2$ on $[3/4,1]$. For smaller $\mu$ use the bound 1. Such small factors in \eqref{eq:arrays}, including discarded arrays, have product at least $\exp(-4\gamma C/2^r)$ because $-\log(1-t)\le4t$ for $t\le3/4$. Conditional on the full permutation, the trials are independent and the bound uses only $A$. Averaging over $A$ and using concavity of the square root, the probability of missing the parent in one list is at most
\begin{equation}\label{eq:witness}
\left(\rho\exp(4\gamma C/2^r)\right)^{1/2}\le\delta^{1/4}.
\end{equation}

Read all rows of an array on its unit. Then bisect on the same unit: choose any two of these rows that agree on $R$ and have different labels, bisect and update $R$. Repeat this with the same rows until no such pair remains. If the two patterns of a witness were both present, the parent must have been certified by the end, or those two rows would still be eligible. Outside the true support the two rows may differ arbitrarily. The bisections cost at most $rb$ over the \emph{entire} procedure. By \eqref{eq:witness}, 64 independent lists suffice if there are at most $\delta^{-12}$ parents left. The union bound is then at most $\delta^4$.

\medskip\noindent\emph{Reducing to few remaining parents without a union bound over $r$.}

We first need a version of \eqref{eq:gainone} with a square root. In the notation there, fix $y$ and for $0<\lambda\le1$ put
\[
 G_\lambda=\E[\mathbf1_{\{f(x)\ne f(y)\}}(2^{\lambda\ell}-1)] .
\]
Let $p_a$ be the share of the points with answer $a$, and put $a_0=f(y)$. The points with answer $a$ have on average at least $\log_2(1/p_a)$ missing parents whose flip changes the answer. Indeed, let $X$ be uniform on them. The conditional entropy in bits $H(X_i\mid X_{-i})$ is the probability that flipping bit $i$ keeps the answer. By the chain rule and conditioning,
\[
 \sum_i H(X_i\mid X_{-i})\le\sum_i H(X_i\mid X_1,\ldots,X_{i-1})=\log_2(2^k p_a).
\]
Subtract from $k$. The mean of $\ell$ over the probes is at least $s(x)-\eta$, and $\ell\ge1$ gives $2^{\lambda\ell}-1\ge(1-2^{-\lambda})2^{\lambda\ell}$. Jensen's inequality, used for the probes and then for the points with answer $a$, gives
\begin{equation}\label{eq:gain}
 G_\lambda\ge (1-2^{-\lambda})2^{-\lambda\eta}
       \sum_{a\ne a_0} p_a^{1-\lambda}.
\end{equation}

At the current $R$, for a fixed unit, partition the $2^m$ settings of the $m$ true inputs according to their values on $R$. In each part choose one most common output, breaking ties by the first occurrence in a fixed ordering of the inputs. Let $E_R(U)$ be the \emph{total number of exceptions} to these chosen labels, summed over the parts. Put
\[
 M(R)=\mathbb E_U\sqrt{E_R(U)},\qquad h_0=\log(16/\delta),\qquad B=\delta^{-12}.
\]
Refining the partition never increases the minimum number of exceptions, so $M$ decreases weakly as $R$ grows. This quantity is only for the proof.

If $r\le B$ go directly to the final 64 lists. For $r>B$, run $4\cdot2^r$ attempts of Appendix~\ref{sec:explore} with $\eta=1/4$. With probability at least $1-\delta/4$ the resulting $R$ satisfies $M(R)\le h_0$. To see this, use $\Psi(k)=1-2^{-k/2}$. In a part with $e$ exceptions among $2^k$ settings, the sum at $\lambda=1/2$ in \eqref{eq:gain} is at least $\sqrt{1-p_{a_0}}\ge\sqrt{e/2^k}$. This holds because the cell of the second endpoint has at most $2^k-e$ points. Hence
\[
 G_{1/2}\ \ge\ (1-2^{-1/2})\,2^{-1/8}\sqrt{e/2^k}
 \ \ge\ \sqrt{e/2^k}/4.
\]
Average $2^{-k/2}G_{1/2}$ over the $2^{|R|}$ parts and then over units. Since $\sum\sqrt e\ge\sqrt{\sum e}$, the expected drop of $\Psi$ is at least $2^{-r}M(R)/4$. On $M(R)>h_0$ this contracts its conditional mean by a factor at most $\exp(-2^{-r}h_0/4)$, as $\Psi\le1$. Apply the same bound to $\Psi\,\mathbf{1}_{\{M(R)>h_0\}}$ by monotonicity of $M$. Where the indicator is one, $\Psi>1/4$. Iteration gives probability at most $4e^{-h_0}=\delta/4$.

Freeze this $R$. Draw the units for 12 independent lists from \eqref{eq:witness} before looking at any answer. The units do not depend on any answer. So the bound below holds for all of them at once, and also for the pair that we pick later. Go through the lists and stop at the \emph{first} pair of observed rows on one unit agreeing on $R$ with different labels. If a parent remains, \eqref{eq:witness} applied to any one of them bounds the probability of no such pair by $\delta^3$. There are at most $16C/2^r<2\log(1/\delta)$ retained units in these lists in total. Conditional on the frozen $R$ with $M(R)\le h_0$, the chance any one of those units has more than $B$ exceptions is at most
\[
 2\log(1/\delta)\,h_0/\sqrt B\le\delta/16.
\]
This is Markov's inequality and a union bound over the units \emph{before} selecting the pair. For the last inequality set $t=\log(1/\delta)\ge\log4$ and use $2t(t+\log16)e^{-5t}\le6t^2e^{-5t}<1/16$.

At least one endpoint of the selected pair is an exception. At that endpoint at most $B-1$ of the $k$ remaining directions can be insensitive. Each would give a different further exception with the same output in the same part. Explore from \emph{both} endpoints on that unit by the subset probes in Appendix~\ref{sec:explore}, using $\lceil er\log(16r/\delta)\rceil$ probes per endpoint. With probability at least $1-\delta/16$ all sensitive directions at the exceptional endpoint are found, by the isolation bound of Appendix~\ref{sec:explore} and a union bound over at most $r$ directions. Here $\log(1/\delta)<(\log r)/12$, so the extra probes cost $O(r\log r)$.

Now at most $B$ parents remain except on the failure events just bounded. Use the 64 independent lists with the online bisections described above. Total error is at most
\[
 \delta/4+\delta^3+\delta/16+\delta/16+\delta^4\le\delta.
\]
The lists cost at most $76C$ row evaluations. The preliminary attempts and all extra probes cost $O(2^r)$ apart from the at most $rb$ bisection reads. Since $C\ge(1-\rho)2^r/\gamma$, the asserted upper bound follows. Neither the true support nor the numbers of exceptions are used by the procedure.
\end{proof}

\subsection{Missing settings and wrong answers}\label{sec:read-errors}

Suppose a replay restores the unit but the reported answer can be wrong. We first ask for the pivotal inputs of \emph{one} unit, for every table with at most $r$ such inputs. There are $d$ binary inputs, $1\le r\le d$, and at least two possible answers. An adversary can replace at most $e$ individual answers, choosing where to do so as the experiment proceeds. Two reads at the same setting need not receive the same report. We require exact recovery and count reads in the worst case.

\begin{proposition}[A fixed list]\label{prop:read-errors}
A given list of legal settings suffices precisely when any two tables with different pivotal sets give different answers on more than $2e$ rows, counting repeats. In particular, if at most $h$ settings are missing and we read every other setting once, recovery is guaranteed for every such deletion exactly when
\[
                        2e+h < 2^{d-r}.
\]
\end{proposition}

\begin{proof}
If two answer lists differ in at most $2e$ places, split the differences into two parts of size at most $e$. Reporting the first table on one part and the second on the other fits both. Conversely any table consistent with the reports up to $e$ errors gives the same pivotal set by the triangle inequality.

Take an input pivotal for the first table and absent from the second, interchanging tables if needed. Pad the first pivotal set to $r$ inputs. A witnessing pair of patterns on these inputs still witnesses the difference under each common completion of the other $d-r$ inputs. The second table has equal answers within each pair. Thus at least $2^{d-r}$ settings separate the tables before deletions. Equality occurs for a constant and a table differing from it just on one specified pattern on $r$ inputs. Delete up to $h$ of these settings.
\end{proof}

For instance, with four inputs and at most two pivotal, one wrong answer and one missing setting are tolerable. Two wrong answers can hide an input even when all settings are present. In the population problem, use a sufficient list on each of $n$ independent units with up to $e$ errors per unit and take the union of the recovered sets. The probability of error is at most $m(1-\gamma)^n$, since one of the $m$ parents must have been pivotal on none of the units. No independence between the errors is needed.

\begin{theorem}[Adaptive reads]\label{thm:adaptive-reads}
An adaptive procedure using $t$ exact reads on a path can reproduce that path's answer with at most $(e+1)t+e$ reads under $e$ errors in total. On one unit with all settings available, any deterministic procedure for exact recovery needs at least $(e+1)2^r+e$ reads in the worst case. For $r=d$ the exact costs are
\[
         (e+1)2^d+e \quad\text{with adaptation},\qquad
         (2e+1)2^d \quad\text{with a fixed list}.
\]
\end{theorem}

\begin{proof}
Repeat each requested read until one answer occurs $e+1$ times. It must be correct. Each extra read beyond $e+1$ in a block charges one wrong report in that block. This works also when reads specify a unit as well as a setting, so the same simulation preserves the error guarantee of a randomized procedure by fixing its coins and units.

Let $T$ be the worst cost and take the first $\max(0,T-e)$ reads of the all-zero transcript, or the entire transcript if shorter. Each pattern on each $r$-set must occur at least $e+1$ times in this prefix. Otherwise answer zero through the prefix and then truthfully for the table that is one exactly on the rare pattern. This fits the latter table with at most $e$ errors in the prefix and the zero table with at most $e$ errors afterwards. Their pivotal sets differ. Counting patterns gives the bound. For $r=d$, apply the simulation to the whole table. A fixed list needs each setting $2e+1$ times by Proposition~\ref{prop:read-errors}, and this many suffice by majority.
\end{proof}

\paragraph{The price for sparse tables on one unit.}
Write $C_{e+1}$ for the shortest length of a list displaying each pattern on each $r$-set at least $e+1$ times. With all settings available the deterministic adaptive cost is
\[
                         \Theta(C_{e+1}+r\log d).
\]
The prefix above costs at least $C_{e+1}\ge(e+1)2^r$. Even without errors, binary outputs require at least $\log_2\binom dr\ge r\log_2(d/r)$ reads to distinguish sets of size $r$. The term $r\log r$ is absorbed by $2^r$.

For the upper bound read two copies of a minimizing list. Keep the set $R$ of inputs certified so far. Seek $e+1$ disjoint pairs of row indices, each pair with distinct settings agreeing on $R$ and different reported answers. If a pivotal input remains undiscovered, pad the pivotal set to $r$ inputs and take a witnessing pair for that input. Each pattern occurs at least $2e+2$ times, with at least $e+2$ truthful reports. Hence the desired pairs exist. If no such collection exists, return $R$.

Try the selected pairs in order. Keep a stack of pairs, initially just the pair being tried. Reread both endpoints of the top pair. If the answers agree, pop it, moving to the next selected pair if the stack empties. If they differ, bisect as in Appendix~\ref{sec:basic}, reading the midpoint and pushing a half with different reported answers. When only one differing input remains, push another copy of that pair instead. With $b=\lceil\log_2 d\rceil$, stop at stack size $b+e+2$. Beyond depth $b$ all pairs are copies of the same single-input pair. The last $e+1$ pushes still on the stack therefore include a truthful comparison. Add that input to $R$ and start the search for pairs again with the stored reports.

Here are the costs and the reason the pairs cannot run out. Discarding a pair whose true answers agree charges a wrong initial report. The selected pairs are disjoint. Discarding one whose true answers differ charges a wrong reread when it is popped. Thus at most $e$ pairs can be discarded in this search. Give each pair on the stack weight $+1$ for unequal true answers and $-1$ otherwise. A truthful operation increases the sum by one, whether it pushes or pops. Each operation with an error can decrease it by at most one. If $a$ reports in the stored list were wrong, at most $a$ starting pairs have weight $-1$. The insertions of starting pairs therefore contribute at least $1-2a$ in total, and at most $e-a$ operations can have errors. Thus after $k$ operations the sum is at least $1-2a+k-2(e-a)=1+k-2e$ and at most $b+e+2$. At most $b+3e+1$ operations of at most three reads each suffice per discovery. The total cost is at most $2C_{e+1}+3r(b+3e+1)$, as required.

\paragraph{Building the list.}
The quantity $C_{e+1}$ is the binary covering array number of index $e+1$ \cite{calbert}. The following construction gives an adaptive read budget within a constant factor of the optimum for fixed $r$, and within a universal constant factor when $e+1\ge\lceil\log_2 M\rceil$, where $M=2^r\binom dr$. Start with
$N=2^{r+1}(e+1+\lceil\log_2 M\rceil)$ independent uniform rows. For each of the $M$ choices of columns and pattern let $K$ count its occurrences. Then
\[
 \E\sum 2^{e-K}=M2^e(1-2^{-r-1})^N\le M2^e\exp(-N/2^{r+1})<1.
\]
Fix one bit at a time without increasing this conditional mean. Each term is $2^e$ times a product over rows of one minus half the conditional probability of a match. Thus the calculation takes polynomial time in $M,d,N$ using dyadic rationals. In the resulting list every $K$ exceeds $e$. Write $k=\lceil\log_2 M\rceil$. In an integer implementation the two scores per bit take $2dNM$ pattern visits altogether and the score sums fit in $N+r+k+1$ bits.

To compare read costs, let $T$ be any feasible worst-case adaptive budget. The constructed tree needs $L=2N+3r(b+3e+1)$ reads at most. Counting possible pivotal sets gives $k\le T+r$, and $T\ge C_{e+1}+e$ gives $e+1+r\le T$. Also $rb\le3T$ by the counting and covering bounds, and $2r(e+1)\le T$. Thus $L\le(2^{r+3}+14)T$. If $k\le e+1$ then $b\le k$ and $N\le4(e+1)2^r\le4C_{e+1}$, giving $L\le14T$. The distinction between list length and read cost matters already for $r=1$. The all-zero and all-one rows repeated $e+1$ times attain $C_{e+1}$ independently of $d$, whereas identifying the pivotal input can require $\lceil\log_2 d\rceil$ reads. When $r$ grows, enumerating the $M$ choices can itself be expensive.

\subsection{Related work}\label{sec:parent-related}

\paragraph{Graphs from ordinary interventions.}
For a proposed directed acyclic graph, Choo, Shiragur and Bhattacharyya \cite[Theorems~9 and~11]{choo22} characterize verification by separating covered edges that remain unoriented in the essential graph. For single-vertex interventions the minimum is a vertex cover number. Their Theorem~15 gives adaptive search within a logarithmic factor of the verification number. Choo and Shiragur \cite[Theorem~15]{choo23} find a minimum atomic verification set for a specified subset of edges. Their Theorem~23 concerns search on an induced subgraph. These results charge for interventions under an ideal graph oracle. Here an evaluation returns an answer on a particular unit. The example in Appendix~\ref{sec:parent-intro} shows why even exact ordinary distributions do not settle this question without faithfulness.

Mazaheri, Zhang and Uhler \cite[Definition~3.7 and Theorem~5.3]{mazaheri} weaken the usual faithfulness assumption. They still require certain direct children to change their marginal distributions when the parent is intervened upon. In the two-bit example the only child remains fair, so this assumption fails as well.

Zhou and Kocaoglu \cite[Theorem~5.8]{zhou26} give a sound and complete procedure for soft interventions with known targets assuming exhaustive enumeration of compatible interventional maximal ancestral graphs. Their enumeration concerns graph completions in the presence of hidden variables. The enumeration implicit in \eqref{eq:arrays} concerns how to place observations on units with an unknown common set of functional parents.

\paragraph{Membership queries.}
For a fixed Boolean function of at most $r$ relevant inputs, Bshouty and Costa \cite[Theorems~10--13]{bshouty} study exact learning of the function. Their adaptive randomized lower bound is $\Omega(r\log d+2^r)$. Theorem~13 of their preprint gives $O(r\log d+2^r\log(1/\delta))$ queries for $\delta\le1/r$, with a $\log r$ term in place of $\log(1/\delta)$ otherwise. They must learn the whole truth table. Here the table may change on every unit, and we want just the common support. Counting truth tables would charge for information we do not need. This is why \eqref{eq:pattern} uses the zero transcript. Conversely, a single function independent of the unit is an admissible special case when $\gamma=1$. Once its support is known one can learn its Boolean table with $2^r$ extra evaluations. At every fixed confidence this gives $O(r\log d+2^r)$ evaluations, which matches their lower bound. Our proof bounds evaluations and does not optimize rounds or running time.

\paragraph{Experiments on circuits.}
Angluin, Aspnes, Chen and Wu \cite{angluin2009} introduced experiments that set any chosen wires of an unknown circuit and leave the others free. Their circuits have no randomness, and only the output wire is seen. Then inputs can stay hidden, because circuits with different arrows can answer every experiment alike \cite[Figure~2]{angluin2009}. Exponentially many experiments can be necessary \cite[Theorem~4.1]{angluin2009}. For logarithmic depth and a bounded number of inputs per gate a fixed list of polynomially many experiments is enough. It shows every pattern on every small set of wires \cite[Lemma~5.12 and Theorem~5.13]{angluin2009}. For large alphabets see \cite[Theorems~5 and~13]{angluin}. If one sees the target itself and sets all its possible inputs, an experiment is a membership query \cite[Section~3.1]{angluin2009}. This is our access. For a table that is the same on every unit our question is therefore the one of the previous paragraph. Here the table changes from unit to unit, and the unit must stay the same across the queries that locate a witness. Both papers leave gates with random outputs open, and a later paper treats acyclic circuits with such gates \cite{angluin2009b}. For a comparison one must ask whether two experiments can share their noise. If every experiment draws fresh noise, only the law of the answer at each setting can be learned, and then the two machines of Appendix~\ref{sec:parent-intro} cannot be told apart.

\paragraph{Partial covering arrays.}
Sarkar et al.\ \cite[Theorem~3]{sarkar} ask for a prescribed number of different projected rows on most column sets. Equation~\eqref{eq:arrays} averages a product over column sets. It allows one array to cover a set of columns that another misses. At $\gamma=1$ with one array it simply limits the mean missing fraction. An array that shows every pattern on every set of $r$ columns is called universal. For one fixed table every deterministic method must ask such an array \cite[Sections~1.1 and~1.2]{bshouty}.

\subsection{Checks and limits}\label{sec:limits}

Our programs enumerate the nine possible hard interventions in Appendix~\ref{sec:parent-intro}, recompute both waiting-time tails in Table~\ref{tab:budgets} with rational arithmetic, and check the sensitivity inequality separately for each second answer. Up to a relabelling of outputs there are $2$, $15$ and $4{,}140$ partitions of the one-, two- and three-bit cubes. All pass, as do all $65{,}536$ binary functions of four bits. Small grouped arrays check the miss formula in \eqref{eq:arrays} and the translation argument in \eqref{eq:witness}.

The population price $T^*$ assumes exact observations, unrestricted settings and several reads per unit. Appendix~\ref{sec:read-errors} gives guarantees for imperfect reports and missing settings, and a matching cost for exact recovery on one unit. The optimal population cost with such restrictions or a cap on reads per unit remains unsettled. The grouped-array characterization leaves open efficient construction of near-optimal lists for all parameters.

%% file: populations.tex
\section{Several histories at once}\label{sec:many}

A collection of runs can ask for the answer at the same history in several comparisons. A common sampler must answer all of them consistently. The same issue arises when the question involves two different edits of one run on the same noise. We put these problems together because both require one joint law.

\subsection{How often would the change have helped?}

Some averages over runs are easy. For any rule that picks the new token at step $t$ from the run up to this step, the mean of $g(\text{replay})-g(\text{run})$ is a difference of two expected outcomes, so it is the same for every sampler. Reruns show whether a change helps \emph{on average}. The share of runs that it would have \emph{rescued} is a different matter, because a change can rescue some runs and ruin others.

Fix the history $s_{\le t}$ of a run after step $t$ and a token $a\ne s_t$. Let $m=T-t$ be the number of later steps, and let outcomes be $0$ and $1$. Let $R$ be the probability, over the noise of the later steps, that the run fails and its replay with $a$ at step $t$ succeeds. For one later step the range of $R$ is classical: from $\max(0,V'-V)$ to $\min(1-V,V')$, where $V=V(s_{\le t})$ and $V'=V(s_{<t}a)$.

With more steps there is a natural recursion. For complete runs $h,h'$ let $W^\pm(h,h')$ be $1$ if $h$ fails and $h'$ succeeds, and $0$ otherwise. For shorter histories of equal length let $W^-(h,h')$ be the smallest mean of $W^-(hb,h'b')$ over all joint laws of $(b,b')$ with the marginals $K(\cdot\mid h)$ and $K(\cdot\mid h')$, and $W^+(h,h')$ the largest mean of $W^+(hb,h'b')$. We write $W^\pm$ for $W^\pm(s_{\le t},s_{<t}a)$.

\begin{theorem}[Many runs]\label{thm:often}
Every sampler with the given kernel has $W^-\le R\le W^+$.
\begin{enumerate}[label=(\alph*)]
\item \emph{Short runs.} If $m\le4$, all values between $W^-$ and $W^+$ occur. If $m=5$, the values that occur can be a strictly smaller interval (Example~\ref{ex:five}).
\item \emph{Equally likely tokens.} If at each later step all histories have the same number of possible tokens, all equally likely, then all values between $W^-$ and $W^+$ occur, for every $m$.
\item \emph{Unlikely tokens.} Suppose that tokens come in $d$ kinds, and that the outcome and the law of the next kind depend only on the kinds of the earlier tokens. If no later token before the last step has a probability above $\eta$, then all values between $W^-+(m-1)(d-1)\eta/2$ and $W^+-(m-1)(d-1)\eta/2$ occur, for every $m\ge1$.
\end{enumerate}
\end{theorem}

Part (c) is about agents that write text. One step of such an agent is a whole message, and unless the temperature is close to zero, every single message is unlikely. As an idealization, suppose that only the kind of a message matters for the rest of the run: which tool it calls, which file it opens, whether it gives up. With 10 kinds, 50 later steps and messages of probability at most $10^{-6}$ the error is then below $0.0003$. Without such an assumption the recursion can be wrong, and by Appendix~\ref{sec:cost-range} no efficient method finds the exact range unless P${}={}$NP.

\paragraph{Why four?} The recursion treats every pair of histories on its own. A sampler has less freedom: one noise per step has to serve all pairs at once. In the last two steps this costs nothing, because one way of drawing is best for all pairs: rank the tokens by the success they lead to and use one uniform number. In the first step after the change there is only one pair of histories. In the second step the pairs that matter form a graph without cycles, and joint laws along such a graph can always be glued together \cite{vorobev1962}. This makes $2+1+1$ steps. With a fifth step the pairs can form a cycle, and the wishes of the pairs around the cycle can contradict each other. The proofs of the bounds and of all three parts are in Appendix~\ref{app:pairs-proofs}.

\begin{example}[Bounds that no sampler attains]\label{ex:five}
All tokens are bits. Step 1 is changed from $0$ to $1$. Without the change, step 2 is a fair bit $i$ and step 3 is $0$. With the change, step 2 is $0$ and step 3 is a fair bit $j$. Steps 4 and 5 are fair bits. Step 4 is called $x$ without and $y$ with the change, and step 5 is called $u$. Step 6 succeeds with these probabilities.
\begin{center}
\begin{tabular}{lcccc}
\toprule
& without, $i=0$ & without, $i=1$ & with, $j=0$ & with, $j=1$\\
\midrule
$u=0$ & $x/2$ & $1/2$ & $y/2$ & $y/2$\\
$u=1$ & $1$ & $(1+x)/2$ & $(1+y)/2$ & $(2-y)/2$\\
\bottomrule
\end{tabular}
\end{center}
Let $x_0,x_1$ be the bits that step 4 gives for $i=0,1$, and $y_0,y_1$ those for $j=0,1$. If $x_i=y_j$, the pair $(i,j)$ need not rescue any run. For the pair $(1,1)$ this is so if $x_1\ne y_1$ instead. Each of the four wishes can be met alone, so $W^-=0$. All four cannot hold together: three of them make all four bits equal, and the last one says that two bits differ. This is also the obstruction behind Bell's inequality \cite{fine1982}. So for every noise at least one wish fails. All bits are fair. So a wish fails as often in the direction that rescues a run as in the other one, and in the first direction it rescues a run with probability at least $\frac14$. Each pair has probability $\frac14$. So every sampler has $R\ge\frac14\cdot\frac12\cdot\frac14=\frac1{32}$. Equal bits $x_0=x_1=y_0=y_1$ attain this.
\end{example}

Success has probability $\frac58$ without the change and $\frac12$ with it. So the change hurts on average, and no pair of histories forces a rescue. Still, every sampler rescues at least $\frac1{12}$ of the failed runs.

\begin{remark}[Other questions about many runs]\label{rem:averages}
The number four in Theorem~\ref{thm:often}(a) belongs to the question how often a change rescues the run. If the runs also differ at step $t$, and whatever was drawn there is changed to $a$, it becomes three if at least two tokens other than $a$ can be drawn there, because step $t$ can play the part of the bit $i$ in Example~\ref{ex:five}. If the history is fixed but the question may depend on both complete runs in any way, it becomes two. For example, let $i,j,x,y$ be as in Example~\ref{ex:five} and ask how often $x\dd y\ne ij$, where $\dd$ is addition of bits. Three steps are drawn, the recursion gives $0$, and every sampler gives at least $\frac14$.

Scores are harder, too, and three later steps are enough for a gap. How likely is it that the replay has a better score than the run? Let the tokens be bits. The run draws a fair bit $i$ in its first later step and $0$ in the second. The replay draws $0$ in the first and a fair bit $j$ in the second. Then the score is drawn. For $i=0$ or $j=1$ it is $1$ or $3$, each with probability $\frac12$. For $i=1$ or $j=0$ it is $2$ with probability $\frac14$ and $0$ otherwise. The recursion takes the best joint law for each of the four pairs $i,j$. It finds $\frac34$ for $i=j=1$ and $0$ for the others, which makes $\frac3{16}$ on average. But a sampler has one score $X_i$ or $Y_j$ after each of the four histories. In all $16$ cases
\[
[Y_0>X_0]+[Y_1>X_0]+[Y_0>X_1]+[Y_1>X_1]\ \ge\ 1+[Y_1=3]-[X_0=3]+[Y_0=2]-[X_1=2],
\]
where a bracket is $1$ if its statement is true and $0$ otherwise. The right side has mean $1$. So every sampler has at least $\frac14$.

How large is the mean gain, if a loss counts as zero? Add one more step before the score, in which the run draws a fair bit $x$ and the replay a fair bit $y$. Let the scores be as follows, with probabilities in brackets.
\begin{center}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
& run, $i=0$ & run, $i=1$ & replay, $j=0$ & replay, $j=1$\\
\midrule
$x=0$ or $y=0$ & $2$ ($\frac14$) or $0$ & $2$ ($\frac34$) or $0$ & $1$ ($\frac14$) or $0$ & $1$\\
$x=1$ or $y=1$ & $1$ & $1$ ($\frac14$) or $0$ & $2$ ($\frac12$) or $1$ & $2$ ($\frac34$) or $0$\\
\bottomrule
\end{tabular}
\end{center}
For $i=j=0$ the mean gain is least if $x=y$, and for the other three pairs if $x\ne y$. The recursion meets all four demands and gives $\frac5{16}$. A sampler has two bits $x_0,x_1$ after the histories of the run and two bits $y_0,y_1$ after those of the replay. They cannot satisfy $x_0=y_0$, $x_0\ne y_1$, $x_1\ne y_0$ and $x_1\ne y_1$ at once. The least mean gain of a sampler is $\frac6{16}$.

If the outcome is a score, it also helps to name the possible changes and not an interval. Let the run and its replay each pass $0$ or $3$ of $3$ tests, each half of the time. Then the change is $-3$, $0$ or $3$, but no interval shorter than from $-3$ to $3$ contains it with a probability above $\frac12$ for every sampler.

Parts (b) and (c) of Theorem~\ref{thm:often} hold for every question about the two complete runs whose answer lies between $0$ and $1$ and, for (c), depends only on the kinds of the tokens. For real tokens, take the infimum and supremum of the expected answer over joint laws under which each side has its prescribed next-token distribution conditional on both histories. Every sampler respects these bounds. For any finite $m$ and bounded continuous question, samplers can approach both ends if the two continuations have densities. In fact it suffices that each next-token law be atomless at almost every history on its own side. This is the case of the density theorem of Beiglb\"ock, Pammer and Schrott \cite[Theorem 1.4]{beiglbock2022} needed here. Appendix~\ref{sec:partners} explains the construction.
\end{remark}

\subsection{Why small probabilities help}\label{sec:partners}

In Example~\ref{ex:five} the replay does not know the bit $i$ of the run, because its own step 2 has only one possible token. Suppose that this token comes in two versions that mean the same, say two wordings of one message, and that both are equally likely. Then a sampler can let the wording repeat the bit $i$. Now $y$ can depend on $i$ and $j$. Let it be equal to $x_i$, except for $i=j=1$, where it is the opposite. All four wishes hold, and $R=0$. Two wordings of one message close the gap.

This works in general. If the possible tokens of two histories are equally likely and equally many, the best joint law is a permutation. So each history of the replay has exactly one \emph{partner}, the history of the run that occurs together with it. Partners never form a cycle, and one sampler can serve them all. This proves (b). If single tokens are only unlikely, the tokens of one kind can be sorted into groups of almost any sizes, and each group gets one partner, up to a small error. This proves (c). It is enough that the tokens of the run or those of the replay are unlikely.

\paragraph{Partners on real paths.}
Replace each token by its rank under its conditional distribution function. Atomlessness makes these ranks independent uniforms on each side. Sequential quantiles recover the path almost surely. Given both rank histories, the two next ranks still have uniform marginals. Divide the unit interval into $N$ equal bins. For each pair of binned histories, subdivide a bin on the first side according to the conditional probabilities of the bins on the second. Do the same in reverse. Corresponding pieces have equal lengths, so translations pair them. This constructs an invertible map of rank paths, determined one step at a time in both directions, with exactly the desired joint law of the binned paths.

The mesh tends to zero, so these rank couplings converge weakly. The quantile maps need only be measurable. To see why, keep each rank path together with its decoded path. The two separate laws of these pairs are fixed, hence the joint laws are tight. Every subsequential limit has the prescribed rank coupling and is supported on the two decoding graphs. This determines the limit and gives convergence for every bounded continuous question about the decoded paths.

The partners determine each other's histories almost surely. At each step sample the prescribed conditional joint row using one fresh uniform. Either history determines which pair of rows to use. On exceptional histories use the prescribed single row. This gives a sampler calibrated even there, with the desired joint law on the two disjoint continuation trees. Appendix~\ref{app:lean} gives the Lean proofs.

\begin{corollary}[Copies]\label{cor:copies}
Let all probabilities of the kernel be multiples of $1/N$. After every history $h$ replace every token $a$ by $N\,K(a\mid h)$ equally likely copies that make no difference for later tokens and for the outcome. Then $W^-$ and $W^+$ do not change, and the values of $R$ that occur are exactly those between them, for every $m$.
\end{corollary}
\begin{proof}
A joint law of two copies gives a joint law of the two tokens, and every joint law of the tokens arises in this way. So the recursion gives the same values. Now use (b).
\end{proof}

\subsection{Two changes in one run}\label{sec:two}

Work on failure attribution asks for the \emph{decisive step} of a failed run. The word has several meanings. For some authors it is the earliest step whose correction makes the run succeed \cite{whowhen2025,agentracer2026,agentlocate2026}. For others it is the first step after which the run can no longer succeed \cite{agentrx2026,survey2026,feng2026}, the step at which the chance of success drops most \cite{shen2026}, or the last step at which it drops measurably \cite[Section~3]{glass2026}. These last three depend on the kernel and the run only. Appendix~\ref{sec:cost} finds the first of them, and Appendix~\ref{sec:split} measures the drops.

The first meaning depends on what happens after a correction. In some papers the later steps are simulated again \cite{agentracer2026,agentlocate2026}, in others they are adjusted until they are right \cite{whowhen2025}. DoVer calls the single decisive step often ill-posed \cite{dover2026}. None of these papers says which random numbers the later steps use. SIRCA runs nothing again. It removes the repaired steps from a graph of the recorded run, and a language model rates the repair \cite[Section 3.4]{sirca2026}. We read the first meaning as a question about replays. In Example~\ref{ex:opposite} the run is lost at step 2 for every sampler. The earliest correction that saves it is at step 2 for one order of the vocabulary and at step 1 for the other.

Step $t'$ is decisive in the first meaning if the correction there saves the run and no earlier correction does. In the simplest case, with one earlier correction, this compares two replays of one run, and the intervals of Theorem~\ref{thm:step} do not answer it. Fix a failed run $s$ and two distinct changes, to $a$ at step $t$ and to $a'$ at step $t'\ge t$. Let $m=T-t$. Let $R_s$ be the probability, given the run, that the replay with the first change fails and the replay with the second succeeds. The recursion before Theorem~\ref{thm:often} again gives bounds, with two differences. The marginals of $(b,b')$ may be any laws that are at most $K(\cdot\mid h)/\alpha_r$ and $K(\cdot\mid h')/\alpha_r$. And the second replay repeats the run before step $t'$ and takes $a'$ there.

\begin{theorem}[Two changes in one run]\label{thm:two}
\begin{enumerate}[label=(\alph*)]
\item For every sampler, $R_s$ lies between the two bounds. All values between them occur if the histories that continue $s_{<t}a$ are ordered from step $t+2$ on, and those that continue $s_{<t'}a'$, too (Appendix~\ref{app:ordered}). For $m\le3$ this is always so.
\item If $m=4$, the values that occur can be a strictly smaller interval (Example~\ref{ex:two}).
\item Fix $m\ge4$. Given the tables of the kernel and of the outcome, the run and the two changes, it is NP-complete to decide whether some sampler has $R_s=0$, even for $t'=t+1$.
\end{enumerate}
\end{theorem}
The threshold is one step lower than for many runs, because the marginals are now a choice too. Two pairs that share a history must agree on the law of its answer, even if the pairs form no cycle. The next example shows this. Part (a) is proved in Appendix~\ref{app:pairs-proofs}, and (c) in Appendix~\ref{app:hard}. As in Theorem~\ref{thm:hard}(b), for fixed $m$ both ends can be approximated in polynomial time.

Unlikely tokens off the run do not help here. The second replay repeats the run before step $t'$, so its tokens there cannot carry a trace of what the first replay drew. If every token off the run in Example~\ref{ex:two} comes in $N$ equally likely copies, the recursion still returns $0$, and every sampler has $R_s\ge\frac18$.

\begin{example}[Is step 2 the decisive one?]\label{ex:two}
All tokens are bits. The run is $(0,0,0,0,0)$. It fails, and the corrections put a $1$ at step 1 or at step 2. After the first correction, step 2 is a fair bit $z$ and step 3 is $0$. After the second, step 3 is a fair bit $z'$. In both cases step 4 is a fair bit $u$. If $z$ (or $z'$) is $0$, step 5 succeeds exactly when $u=1$. If it is $1$, step 5 succeeds with probability $\frac12$. In the run the token at step 3 had probability $\frac12$, and those at steps 2, 4 and 5 had probability $1$.

Each correction alone saves the run with probability $\frac12$. If $z=z'$, the last two steps can be drawn so that the second replay never succeeds where the first fails. If $z\ne z'$, the first fails and the second succeeds with probability at least $\frac14$, however they are drawn. Given the run, $z'$ can have any law, but it is one law, and $z$ is an independent fair bit. So $z\ne z'$ has probability $\frac12$, and every sampler has $R_s\ge\frac18$. The recursion lets $z'$ depend on $z$ and returns $0$.
\end{example}

All this concerns what follows from the kernel. If the noise was stored, one finds the earliest saving correction by replaying the corrections in order. If it is lost but the sampler can be called, one does the same on many copies (Theorem~\ref{thm:revive}) and gets the chance for each step.

\subsection{When better chances stay better}\label{app:ordered}

Fix $t$ and $a$. The first \emph{world} consists of the histories that continue $s_{\le t}$, and the second of those that continue
$s_{<t}a$. After this start every token must have positive probability. The token $a$ itself may have probability $0$. We call a world \emph{ordered from step $q$ on} if for any two of its histories $h,\tilde h$ of equal length $r$ with
$q\le r<T$ and $V(h)\le V(\tilde h)$, and for every number $z$,
\[ \Pr\bigl(V(hb)\ge z\bigr)\le\Pr\bigl(V(\tilde h\tilde b)\ge z\bigr),\qquad b\sim K(\cdot\mid h),\ \tilde b\sim K(\cdot\mid\tilde h). \]
So a better chance of success now makes every better chance after the next step more likely. For $r=T-1$ this always holds,
because then $V(hb)$ is $1$ with probability $V(h)$ and $0$ otherwise. The argument below uses the one-dimensional rearrangement behind monotone transport over time \cite[Proposition 5.3]{backhoff2017}.
Glasserman and Yao \cite[Proposition~2.2 and Theorem~4.1]{glassermanyao1992} give conditions under which sharing random numbers minimizes the variance of a comparison. Sixta and Rosenthal \cite[Theorem~4.8]{sixta2026} optimize a coordinatewise coupling distance for monotone continuous iterated random functions. Without an order, sharing can even increase variance in policy comparisons \cite[Proposition~1]{yadav2026}. Here we ask when ranking by the chance of success attains the two ends of a rescue probability over all samplers. Shahn's sharp bounds for oracle treatment regimes \cite[Theorem~1]{shahn2026} use single-world assumptions without our independence between steps.

\begin{theorem}[Ordered chances]\label{thm:ordered}
\begin{enumerate}[label=(\alph*)]
\item If both worlds are ordered from step $t+3$ on, then all values between $W^-$ and $W^+$ occur. For $m\le4$ this is always so.
\item If the condition holds for any two histories of equal length $r\ge t$, also for one from each world, then
$W^-=\max(0,V'-V)$. Some sampler with one uniform number per step attains it, and with it a change to a position with a better chance never ruins a run.
\item (Two changes in one run.) Let the worlds be those of the two distinct replays. Before step $t'$ the second is the run itself.
If both are ordered from step $t+2$ on, then all values between the two bounds for $R_s$ occur. For $m\le3$ this is always so.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{Decreasing differences.} Let $v(i,j)$ be defined for $i\le n$, $j\le n'$, with
$v(i,j)+v(k,l)\le v(i,l)+v(k,j)$ for $i\le k$, $j\le l$. Put $c_{kl}=v(k-1,l)+v(k,l-1)-v(k,l)-v(k-1,l-1)\ge0$ for $k,l\ge2$. Then
$v(i,j)=v(i,1)+v(1,j)-v(1,1)-\sum_{k\le i,\,l\le j}c_{kl}$. So for random $I,J$ with given laws the mean of $v(I,J)$ is a constant minus
$\sum c_{kl}\Pr(I\ge k,J\ge l)$. This probability is at most $\min(\Pr(I\ge k),\Pr(J\ge l))$ and at least
$\max(0,\Pr(I\ge k)+\Pr(J\ge l)-1)$. If $I$ and $J$ are drawn by inverse CDF from one uniform number $u$, all upper bounds are attained at
once. If $I$ uses $u$ and $J$ uses $1-u$, all lower bounds are. So the first way gives the least mean of $v$, the second the largest.

(a) Lower end. List the histories of length $r$ in each world by $V$, ties in any order. For $x$ in the world of the run and $x'$ in that of the
replay let $v_r(x,x')=W^-(x,x')$. We claim for $r\ge t+3$
\begin{equation}\label{eq:dd} v_r(x,x')+v_r(y,y')\le v_r(x,y')+v_r(y,x')\quad\text{if }V(x)\le V(y),\ V(x')\le V(y').\end{equation}
For $r=T$ we have $v_T(x,x')=(1-g(x))g(x')$, and the right side minus the left side is $(g(y)-g(x))(g(y')-g(x'))\ge0$. Let \eqref{eq:dd} hold for
$r$, and let $Q_h(u)$ be the inverse CDF of the next history $hb$ in the list. By the first paragraph
$v_{r-1}(h,h')=\int_0^1v_r(Q_h(u),Q_{h'}(u))\,du$ for all pairs $h,h'$ of length $r-1$ at once. Let $r-1\ge t+3$ and $V(x)\le V(y)$. The worlds are
ordered, so $V(Q_x(u))\le V(Q_y(u))$ for every $u$. So \eqref{eq:dd} for $r$ holds for $Q_x(u),Q_y(u),Q_{x'}(u),Q_{y'}(u)$, and averaging over $u$ gives it
for $r-1$. Hence in the steps $t+3,\dots,T$ one way of drawing is best for all pairs of histories: list the tokens by $V(hb)$ and use one uniform number.
In step $t+1$ there is only one pair of histories. A vertex of the polytope of joint laws is optimal there, and its positive entries are the edges of a
forest. For each edge take a best joint law for step $t+2$, and glue these laws \cite{vorobev1962}. The upper end is the same with $u$ in the world of the
run and $1-u$ in that of the replay: \eqref{eq:dd} holds again, and now opposite ranks give the largest mean. The values that occur form an interval. Interpolate the two extremal laws on response tables separately at each step and use independence across steps. The objective is continuous along this path. For fewer than two remaining steps use just the available first coupling, or the terminal value if there is no step.

(b) Always $R\ge\max(0,V'-V)$. Let all histories list their tokens by $V(hb)$ and read the same uniform number. If $V\le V'$, then by the
condition the replay has at every step at least the chance of the run. So the replay succeeds whenever the run does, and $R=V'-V$. If $V\ge V'$, the run
has at least the chance of the replay, and $R=0$.

(c) Now $v_r$ is the recursion for the lower bound of $R_s$. We show \eqref{eq:dd} and that $v_r(x,x')$ falls in $V(x)$ and rises in $V(x')$. For $r=T$ this follows
from $v_T(x,x')=(1-g(x))g(x')$. The next token after $h$ may have any law $p\le K(\cdot\mid h)/\alpha$ with $\alpha=\alpha_r$. If $k(z)$ is the chance of
$V(hb)\ge z$ under $K$, then under $p$ it is at most $\min(1,k(z)/\alpha)$ and at least $\max(0,1-(1-k(z))/\alpha)$. The best and the worst part of
mass $\alpha$ attain these for all $z$. So the mean of $v_r$ is least if the first replay draws from its best part, the second from its worst part,
and both use the same $u$. Both tails rise with $k(z)$, so all three properties pass to $r-1$, and one sampler serves all pairs. In step $t+1$ there is
one pair. For the upper bound exchange best and worst and use opposite ranks. While the second replay repeats the run, its world has one history and a forced next token, including the prescribed change at $t'$. This leaves no comparison between two of its histories to check. For each step, realize the chosen joint law conditional on the observed token by the construction in the proof of Theorem~\ref{thm:two}(a). Interpolating those conditional tables gives all intermediate values.
\end{proof}
\begin{proof}[Two cases where the chances are ordered]
First let the agent make progress: the state of the run is a number whose next value depends on the step and the present value only. Let the next value be at least $z$ with a probability that never falls when the present value grows, for every $z$. Let success mean that the last value is at least some number. Going backward, $V$ is a function of the state that never falls when the state grows. Let $V(h)\le V(\tilde h)$. If the state of $h$ is at most that of $\tilde h$, the condition holds. Otherwise the condition holds with $h$ and $\tilde h$ exchanged, and $V(h)=V(\tilde h)$. So $V(hb)$ and $V(\tilde h\tilde b)$ have the same mean, and one of them is at least as likely as the other to reach any $z$. Then they have the same law, and the condition holds, too.

Now let the agent have two states. Then $V(hb)$ takes at most two values, the same for all $h$ of one length. Its mean is $V(h)$. So the larger $V(h)$, the more likely is the larger value.
\end{proof}

\begin{example}[Progress]\label{ex:progress}
Five steps are left, each goes right with probability $\frac12$ whatever happened before, and success needs three right ones. A fix makes one more step
right in advance. Then $V=\frac12$, $V'=\frac{13}{16}$ and $[W^-,W^+]=[\frac5{16},\frac12]$. Thus at least $\frac58$ of the failed runs would have been rescued, and
perhaps all. The same bits on both paths attain the lower end. Complementing all five bits on the changed path attains the upper end. If the change spoils one step instead, then $V'=\frac3{16}$, and using the same bits never rescues a run.
\end{example}

The level at which the order starts cannot be moved. With $t+4$ in place of $t+3$ in (a), or $t+3$ in place of $t+2$ in (c), the condition would hold in Examples~\ref{ex:five} and~\ref{ex:two}, because their histories of this length have only one step left. But there the bounds are not reached.

\subsection{Proofs for simultaneous pairings}\label{app:pairs-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:often}, the bounds and (a)]
At every step the answers of a sampler to two histories have a joint law with the right marginals, and the noise is independent of the past. This gives the bounds by backward induction. The laws of the answers at each step form a convex set and $R$ is continuous. So the values that occur form an interval, and it is enough to attain the two ends.

For $m\le4$ both worlds are automatically ordered from step $t+3$ on, so Theorem~\ref{thm:ordered}(a) attains both ends.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:often}(b)]
Let two histories $h$ and $h'$ have $N$ possible tokens each. A joint law of the two next tokens is $1/N$ times a matrix with row and column sums $1$. By Birkhoff's theorem \cite{birkhoff1946} such matrices are averages of permutation matrices. So the smallest mean in the recursion is attained by a bijection $\sigma$ from the tokens after $h'$ to the tokens after $h$.

Give every history of the replay a partner. The partner of $s_{<t}a$ is $s_{\le t}$. If $h'$ has the partner $h$, then $h'b$ has the partner $h\sigma(b)$, where $\sigma$ is the best bijection for $h$ and $h'$. Let the noise of a step be a uniform number $i$ from $1$ to $N$. After a history of the run, the sampler returns the $i$-th possible token. After a history of the replay, it returns the token $b$ for which $\sigma(b)$ is the $i$-th possible token of the partner. All answers have the right laws. The run is always the partner of the replay, and their next tokens always have the best joint law. So $R=W^-$. The upper end is the same.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:often}(c)]
As in the proof of Corollary~\ref{cor:copies}, $W^-$ and $W^+$ can be computed on kinds. We attain the lower end up to the error. The upper end is the same for the opposite question.

\emph{Boxes.} Let boxes have the sizes $x_1,\dots,x_r>0$, and let tokens with masses at most $\eta$ have the same total mass. Lay both side by side on one line, and assign each token to the box that gets most of it. A token that crosses $j$ of the $r-1$ boundaries leaves at most the part $\frac j{j+1}\le\frac j2$ of its mass in other boxes. So altogether at most the mass $(r-1)\eta/2$ lies outside the assigned boxes.

\emph{Partners.} The partner of a history of the replay is now a list of kinds of the run. The partner of $s_{<t}a$ is the list of the kinds of $s_{\le t}$. Let $h'$ have the partner $\gamma$, and let $J$ be a best joint law in the recursion for the next kinds, $e$ after $\gamma$ and $e'$ after $h'$. We take a vertex of the polytope of joint laws. Its positive entries are the edges of a forest, so there are at most $d-1$ more of them than kinds $e'$ that occur. For each $e'$ sort the tokens of kind $e'$, with their probabilities after $h'$, into boxes of the sizes $J(e,e')$. This gives a joint law $L$ of $e$ and the next token $b$ of the replay, with the right marginals. The partner of $h'b$ is $\gamma$ followed by the kind of the box to which $b$ is assigned. This kind is $e$ except with probability at most $(d-1)\eta/2$.

\emph{The sampler.} The noise of a step chooses a next kind $e$ for every list $\gamma$, with the law of the kernel after $\gamma$. After a history of the run with the kinds $\gamma$, the answer is a token of kind $e$ from the law of this history. After a history of the replay with the partner $\gamma$, it is a token from $L$ given $e$. All answers have the right laws. As long as the kinds of the run are the partner of the replay, the next kinds have the best joint law. Each step but the last breaks this with probability at most $(d-1)\eta/2$. So $R\le W^-+(m-1)(d-1)\eta/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}(a)]
Given the run, the answers of step $r$ to the histories off the run can have any joint law whose marginals are at most $K/\alpha_r$. To see this, draw them from this joint law when the answer to $s_{<r}$ is $s_r$, and independently from the remaining laws when it is not. The bounds follow by backward induction. The common choice that attains each end is the construction in Theorem~\ref{thm:ordered}(c). The sets of conditional laws are convex and independent across steps, so continuity gives every intermediate value.
\end{proof}

%% file: cost.tex
\section{The cost of exact ranges}\label{sec:cost-range}

The distinction between a pair of histories and one common table matters even with exact probabilities. Here the computational input is an explicit finite kernel or a finite-state description as stipulated in each result. We count the work of computing an endpoint. Draws from a sampler were the cost in Appendix~\ref{sec:revive}.

For long runs, tables over all histories are too large. So one describes an agent by \emph{states}: the law of the next token depends on the step and the current state, the token updates the state, and the outcome depends on the last state.

\begin{theorem}[Computing the range]\label{thm:hard}
\begin{enumerate}[label=(\alph*)]
\item \emph{Exactly.} Fix $m\ge5$. Given the tables of the kernel and of the outcome, the history $s_{\le t}$ and the token $a$, it is NP-complete to decide whether some sampler has $R=0$. It is also NP-complete to decide whether some sampler has $R=1-V(s_{\le t})$, that is, whether the change could have rescued all failed runs.
\item \emph{Up to a small error.} Fix $m$ and $\varepsilon>0$. Both ends can be computed up to $\varepsilon$ in polynomial time.
\item \emph{Long runs.} Let $m$ be part of the input, and let the agent be given by a list of states. It is NP-hard to decide whether some sampler has $R=0$. For each $0<\varepsilon_0<\frac1{16}$ it is even NP-hard to tell this case from the case that every sampler has $R\ge\varepsilon_0$.
\end{enumerate}
\end{theorem}

The proofs are in Appendix~\ref{app:hard}. Part (a) turns a graph into an agent with five later steps. The run draws a vertex and a colour for it. The replay draws an edge and two different colours for its ends. The last two steps compare these claims. The least $R$ is
\[
\frac{\text{least number of edges with two ends of one colour, over all colourings with three colours}}{9n^3k}
\]
for a graph with $n$ vertices and $k$ edges, although the recursion returns $0$ for every graph. So $R=0$ is possible exactly when the graph has a proper colouring with three colours. Part (b) is a statement of principle, since the running time of our algorithm is astronomical. It shows that for a fixed number of steps every fixed accuracy can be reached in polynomial time. By (c) this is no longer true for long runs, unless P${}={}$NP.

Five later steps are hard because of the first two of them. If these two have few possible tokens, the exact range can be found. The input is again the list of all histories with their rational probabilities, also for $m>5$. The proof is in Appendix~\ref{app:few}.

\begin{proposition}[Few tokens in the first two later steps]\label{prop:few}
Let $m=5$. Or let $m>5$, and let both worlds be ordered from step $t+4$ on (Appendix~\ref{app:ordered}).
\begin{enumerate}[label=(\alph*)]
\item Suppose that every history has at most $n_1$ possible tokens at step $t+1$ and at most $n_2$ at step $t+2$. Then each end of the range of $R$ is the best value of at most $n_1^{2n_1}n_2^{4n_1n_2}$ linear programs. Their unknowns are joint laws of the tokens that at most $(2n_1-1)n_2$ groups of at most $n_2+1$ histories draw at step $t+3$. For fixed $n_1$ and $n_2$ this takes polynomial time in the tables.
\item Deciding whether some sampler has $R=0$ remains NP-complete under either restriction separately, already for $m=5$. We may require at most two possible tokens at every history at step $t+1$, or impose that requirement at step $t+2$. This includes histories of probability zero and holds with the numbers in binary or unary.
\end{enumerate}
\end{proposition}
In Example~\ref{ex:five} both numbers are two, and groups of three histories are enough.

\subsection{Agents with few states}\label{sec:states}

If the agent has only a few states, the range can be computed for long runs, too.

\begin{proposition}[Few states]\label{prop:states}
Suppose that the agent is given by $k$ states. Consider the samplers that read only the step, the state and the noise. For fixed $k$, the range of $R$ over these samplers can be computed up to an error $\varepsilon$ in time polynomial in $1/\varepsilon$, the number of steps, the number of tokens and the length of the input.
\end{proposition}
The proof is in Appendix~\ref{app:states-proofs}. For two states see \cite[Corollary 1 and (31)]{dawid2024}. Qi and Xiong give the three-state formula for two later steps \cite[Theorem 2]{qixiong2026}, and from it the exact range for any number of later steps if the state has three values after the first of them and two after each of the others \cite[eq.~(12) and Appendix~O]{qixiong2026}. If the number of states is an input, maximizing $R$ over state-based samplers is already weakly NP-hard with two later steps \cite[Appendix V.2]{qixiong2026}.

With two states the chances are always ordered. So Theorem~\ref{thm:ordered} gives the range over all samplers, for any number of steps. Its upper end can be larger than for the samplers that read only the state. Let the change move the run to the other state, let two steps be left, and let each step lead to the good state with probability $\frac9{10}$ from both states. Then the largest $R$ is $\frac1{10}$ over all samplers and $\frac1{50}$ over those that read only the state. With full histories the final failures of the run can all meet successes of the replay. With only the state visible, the two states after the first step can differ with probability at most $2/10$. Equal states give identical last answers. From different states, failure and success in that order have probability at most $1/10$. Both bounds are attained by giving the two states disjoint failure events on each step. For samplers that read only the state, the recursion over pairs of states can overstate the range already with two later steps, by up to $1/6$ \cite[Theorem~6]{qixiong2026}.

Single verdicts stay open, but averages over long runs do not.

\begin{proposition}[Averages over long runs]\label{prop:average}
Suppose that the agent is given by finitely many states and that its step law is the same at every step. Let $Z$ be the set of states that can occur after the change, and suppose that one state $z^*$ can be reached from every state in $Z$. Let $D$ be the largest mean number of steps from a state in $Z$ to $z^*$. Every state has a score between $0$ and $1$, and $\rho$ is the average score of an endless run in $Z$. Let the outcome $g$ be the average score of the first $T$ states after the change.
\begin{enumerate}[label=(\alph*)]
\item Take any sampler and any $c>0$. The blame differs from $\rho$ by at most $D(1+c\sqrt T)/T$, except for runs of total probability at most $2e^{-2c^2}$.
\item There is a constant $C$ that depends only on the agent, such that for every $T\ge2$ the following holds except for runs of total probability at most $1/T$. For all samplers at once that use the same table of answers at every step, the blame differs from $\rho$ by at most $C\sqrt{\log T/T}$.
\item The order $\sqrt{\log T/T}$ in (b) is necessary at exceptional probability $1/T$, even for one fixed sampler. At fixed confidence the order $1/\sqrt T$ in (a) is also necessary in general. Part (b) can fail if samplers may change their table from step to step.
\end{enumerate}
\end{proposition}

For example, let an agent be on track (score $1$) or stuck (score $0$). On track it gets stuck with probability $\frac1{10}$, and stuck it recovers with probability $\frac3{10}$. A long run is on track for $\frac34$ of the time, and $D=\frac{10}3$. Now push the agent off the track at some step and look at the next $10\,000$ states. For every sampler, the blame is between $0.70$ and $0.80$ in at least $97$ of $100$ runs. The average of the run itself is as close to $\frac34$, by the same proof. So in at least $95$ of $100$ runs the push costs less than $0.1$. If a step decides for good between two ways of working, this fails. The states then have no common $z^*$, and the interval of Theorem~\ref{thm:step} can be $[0,1]$ however long the run is.

For the winnings in a casino with two dice, Haugh and Singal show that the average per throw becomes known as the number of throws grows, if the two dice are paired in the same way at every throw \cite[Section~4.3]{haugh2024}. Part (b) says this for agents with states, and gives a rate. If the sampler uses its random inputs in the same way at every step, a run and its replay often even reach the same state at the same time and agree from there on. Let every state be reachable from every other one. If one state takes more than half of the time in the long run, the two meet almost surely under every such sampler \cite[Theorem~3.5(a)]{grimmett2026}. If all transition probabilities are positive, they meet almost surely under every such sampler as well, except for tables of these probabilities in a set of volume zero \cite[Theorem~6.1]{luongo2026}.

\paragraph{Hardness.} Laws on the edges of a cycle need not have a joint law \cite{vorobev1962,fine1982}. Whether given laws on pairs of bits have one is NP-complete under Turing reductions \cite[Theorem 6.1]{avis2004}. Transport with many marginals and pairwise costs is NP-hard \cite[Propositions 5.1 and 6.3]{altschuler2021}. Bounding the effect of an intervention over all noise laws that fit the data, with the equations of the model given, is NP-hard for chains of growing length \cite[Theorem 3]{zaffalon2024}. Whether linear inequalities between probabilities of counterfactuals have a common model is an NP-complete question \cite[Theorem~1]{mosse2024}. There the noises of different variables may depend on each other. The question takes polynomial time if the numbers of variables and of values are fixed \cite[Theorem~5.3]{ganian2026}. The case where only the number of variables is fixed was left open \cite[Section~6]{ganian2026}. It is NP-hard already for two variables $A$ and $B$ with a common finite alphabet whose size is part of the input. The reduction works with all numbers written in unary or in binary. To see this, take a graph with at least one edge. Demand with probability one that $B$ is one of three colours after $A$ is set to a vertex, and that the two ends of an edge do not lead to the same colour. If $A$ comes first, a model of these demands is a random proper colouring. If $B$ comes first, setting $A$ does not change $B$, and the demands contradict each other. If the pairing is known, the best few changes of one run are found in polynomial time for finitely many states \cite{tsirtsis2021}, and for continuous states this is NP-hard \cite[Theorem 4]{tsirtsis2023}. Theorems~\ref{thm:hard} and~\ref{thm:two} concern one or two given changes and full knowledge of the kernel. Except in Theorem~\ref{thm:hard}(c) the number of steps is fixed, and they locate the threshold.

General methods for bounding counterfactual probabilities include polynomial optimization \cite{zhangtian2022} and linear constraints based on independent copies of the noise \cite[Theorem 1]{navascueswolfe2020}. The latter give an $O(1/n)$ compatibility bound with $n$ copies for fixed model size. Neither method guarantees polynomial running time. With succinctly described programs even the recursion for pairs can be PSPACE-complete \cite[Theorems 5.2 and 5.3]{bendaniel2026}. Here the input explicitly lists histories in parts (a) and (b). The difficulty is making one sampler work for all pairs.

\subsection{Proofs for computing the range}\label{app:hard}

\begin{proof}[Proof of Theorem~\ref{thm:hard}(a)]
\emph{In NP.} $R$ is linear in the law of the answers of each step. So some optimal sampler uses at each step a vertex of the polytope of these laws. A vertex has at most as many atoms as there are constraints, which is polynomial for fixed $m$. Its weights are the unique solution of a linear system with entries $0$ and $1$ and the given probabilities on the right side, so their length is polynomial, too. For such a sampler $R$ is computed forward on pairs of histories in polynomial time.

\emph{The reduction.} Let $G$ be a graph with $n$ vertices and $k\ge1$ edges. Give each edge a first and a second end. The agent has five later steps.
\begin{center}\small
\begin{tabular}{cll}
\toprule
later step & without the change & with the change\\
\midrule
1 & a uniform vertex $v$ & one fixed token\\
2 & one fixed token & a uniform edge $e$\\
3 & a uniform colour $x\in\{1,2,3\}$ & a uniform pair $(y_1,y_2)$ of different colours\\
4 & a uniform pair $(w,c)$ of a vertex and a colour & the same\\
5 & success with probability $(r+\varphi)/3n$ & success with probability $(r+\varphi')/3n$\\
\bottomrule
\end{tabular}
\end{center}
Here $r\in\{0,\dots,3n-1\}$ is the number of the pair $(w,c)$ in a fixed list. Let $\varphi=0$ if $w=v$ and $c\ne x$, and $\varphi=1$ otherwise. Let $\varphi'=1$ if $w$ is the first end of $e$ and $c=y_1$, or if $w$ is the second end of $e$ and $c=y_2$, and $\varphi'=0$ otherwise. So the run claims that $v$ has the colour $x$, and the replay claims that the ends of $e$ have the colours $y_1$ and $y_2$.

After every history the chance of success never falls when $r$ grows. So, by the proof of Theorem~\ref{thm:ordered}(a), ranking is optimal in the last two steps for all pairs at once. A run and a replay then give a rescue with probability $1/(3n)^2$ for each $(w,c)$ with $\varphi=0$ and $\varphi'=1$. There is one such pair if $v$ is an end of $e$ and $e$ gives it another colour than $x$. Otherwise there is none.

Let $x_v$ and $y_e$ be the answers of step 3 for a fixed noise. The $x_v$ are a colouring of the vertices. If the two ends of an edge $e$ have the same colour, then $e$ gives another colour to at least one of them, because its two colours differ. Each pair $(v,e)$ has probability $1/nk$. So $R\ge b/(9n^3k)$, where $b$ is the least number of edges with two ends of one colour, over all colourings with three colours. For equality take a best colouring. Let each edge take the colours of its ends if they differ, and otherwise the colour of its first end and any other colour. Then permute the three colours at random, which gives all answers the right laws. Hence
\[
\min R=\frac b{9n^3k}.
\]
In particular some sampler has $R=0$ if and only if $G$ has a proper colouring with three colours, and this is NP-complete to decide \cite{garey1976}. Steps with one token only can be added. For the second question replace the outcome after the change by its opposite. This replaces $R$ by $\Pr(\text{the run fails})-R$.

The problem is as hard for samplers that read only the next-token law and the noise. Let each token of step 3 come in two versions. After the vertex $v$ the first version has the share $\theta_v$, and after the edge $e$ it has the share $\theta_e$. These numbers differ between vertices and between edges, and a vertex and an edge are followed by different tokens. So different histories before step 3 have different next-token laws. The versions do not matter afterwards. In steps 4 and 5 the sampler of this proof reads only the law anyway.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hard}(b)]
\emph{Plans.} Fix numbers $q_1,\dots,q_m$. A plan of depth $0$ is $0$ or $1$. A plan of depth $\ell$ is a list $\alpha=(\alpha_1,\dots,\alpha_{q_\ell})$ of plans of depth $\ell-1$. Let $P_\ell$ be the number of plans of depth $\ell$. It does not depend on the agent. For two plans let $C_0(\alpha,\alpha')=(1-\alpha)\alpha'$ and $C_\ell(\alpha,\alpha')=\frac1{q_\ell}\sum_jC_{\ell-1}(\alpha_j,\alpha'_j)$.

We say when a history $h$ with $\ell$ tokens to come can \emph{follow} a plan $\alpha$ of depth $\ell$ up to $\eta$. For $\ell=0$ this means that $\alpha$ is the outcome of $h$. For $\ell>0$ it means that one can choose for some of the tokens $b$ a plan $\beta(b)$ that $hb$ can follow up to $\eta$, such that
\[
\sum_{\pi}\min\Bigl(\Pr(\beta(b)=\pi),\ \Pr(\alpha_j=\pi)\Bigr)\ge1-\eta .
\]
Here $b$ has the law $K(\cdot\mid h)$, $j$ is uniform on $\{1,\dots,q_\ell\}$, and $\pi$ runs through the plans of depth $\ell-1$. Tokens without a plan do not count in the sum.

\emph{From plans to samplers.} Let $h$ follow $\alpha$ and $h'$ follow $\alpha'$ up to $\eta$, with $\ell$ tokens to come. Then some sampler makes $h$ fail and $h'$ succeed with a probability that differs from $C_\ell(\alpha,\alpha')$ by at most $2\ell\eta$. To see this, let the noise of the step contain a uniform $j$. A history that follows $\alpha$ draws its token $b$ with the right law such that $\beta(b)=\alpha_j$ except with probability at most $\eta$. This is possible by the inequality above. Afterwards $hb$ follows $\beta(b)$. In each step the two histories go on with the plans $\alpha_j$ and $\alpha'_j$ except with probability at most $2\eta$.

\emph{From samplers to plans.} Take any sampler. For each later step draw noises $u_1,\dots,u_{q_\ell}$ independently, where $\ell$ is the number of tokens to come before the step. They give each history a plan: $\pi(h)$ is the outcome for a complete run, and $\pi(h)=(\pi(hf(h,u_1)),\dots,\pi(hf(h,u_{q_\ell})))$ otherwise. The mean of $C_m(\pi(s_{\le t}),\pi(s_{<t}a))$ over the draws is $R$. Call $h$ good if it can follow $\pi(h)$ up to $\eta$, and let $\delta_\ell$ be the largest chance that a history with $\ell$ tokens to come is not good. The plans $\pi(hb)$ depend only on the noises of later steps. Given these, the $\pi(hf(h,u_j))$ are independent draws from the law of $\pi(hb)$, where $b$ has the law $K(\cdot\mid h)$. The mean distance in total variation between a law on $P$ points and the empirical law of $q$ draws is at most $\frac12\sqrt{P/q}$. If this distance and the chance that $hb$ is not good are both at most $\eta/2$, then $h$ is good. So by Markov's inequality
\[
\delta_0=0,\qquad\delta_\ell\le\frac2\eta\Bigl(\frac12\sqrt{P_{\ell-1}/q_\ell}+\delta_{\ell-1}\Bigr).
\]
Choose $q_1,q_2,\dots,q_m$ one after another so large that $\delta_m\le\eta$. Then both histories are good with probability at least $1-2\eta$. So for some draw both are good and $C_m\le R/(1-2\eta)\le R+4\eta$, where we take $\eta\le\frac14$. For some draw both are good and $C_m\ge R-2\eta$.

\emph{The algorithm.} Go backward through the histories, by the number of tokens to come, and find the plans that each of them can follow. There are only $P_{\ell-1}$ plans for the tokens. Round the probabilities $K(b\mid h)$ down to multiples of $\eta/|A|$, go through the tokens one after another, and keep all lists of masses that the plans can have received. There are at most $(|A|/\eta+1)^{P_{\ell-1}}$ of them. Accept $\alpha$ if the sum above, with the rounded masses, can reach $1-2\eta$. This accepts every plan that $h$ can follow up to $\eta$, and only plans that it can follow up to $2\eta$. At the end take the smallest and the largest $C_m(\alpha,\alpha')$ over the accepted plans for $s_{\le t}$ and $s_{<t}a$. They differ from the ends of the range of $R$ by at most $4m\eta$. Take $\eta=\min(\frac14,\frac\varepsilon{4m})$.

For two changes in one run the same proof works. There a history may use any law that is at most $K(\cdot\mid h)/\alpha_r$ in place of $K(\cdot\mid h)$. Replace each bound $K(b\mid h)/\alpha_r$ above $1$ by $1$, and cut all sums of masses at $1$. This changes no minimum in the sum above, because the numbers $\Pr(\alpha_j=\pi)$ are at most $1$. The part of the law that is still missing can go to any tokens, since the bounds add up to at least $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hard}(c)]
\emph{The agent.} Let a graph with $n$ vertices and $k\ge1$ edges be given. Edges may be repeated, and each edge has a first and a second end. Every edge gives two \emph{tests}. A test has two places with a vertex at each of them. The first test has the first end at place $1$ and the second end at place $2$, and it allows two different colours. The second test has the second end at both places, and it allows two equal colours. The agent has $3+6n$ later steps.
\begin{center}\small
\begin{tabular}{cll}
\toprule
later step & without the change & with the change\\
\midrule
1 & a uniform place $i\in\{1,2\}$ & one fixed token\\
2 & the vertex $v$ at place $i$ of a uniform test & a uniform test\\
3 & a uniform colour $x$ & a uniform pair $(y_1,y_2)$ of allowed colours\\
$(j,w,c)$ & a fair coin if $(j,w,c)=(i,v,x)$ & a fair coin if $w$ is the vertex at place $j$ and $c=y_j$\\
\bottomrule
\end{tabular}
\end{center}
The last $6n$ steps are numbered by the triples $(j,w,c)$ of a place, a vertex and a colour. Unspecified tokens are fixed. The run succeeds if its coin shows heads. The replay succeeds if both its coins show heads. The state stores two numbers below $6n+2k+1$, which describe the claims, and whether a coin has shown tails. So there are $2(6n+2k+1)^2$ states and $n+2k+10$ tokens, and all probabilities are multiples of $1/(6k)$. The tables can be written down in polynomial time.

The run claims that at place $i$ the vertex $v$ has the colour $x$. This \emph{fits} the replay if $v$ is the vertex at place $i$ of its test and $x=y_i$. If it fits, sharing the coin at that step makes a rescue impossible. Otherwise the three coins are tossed at different steps, and every sampler gives a rescue with probability $\frac12\cdot\frac14=\frac18$.

\emph{Lower bound.} Fix the noise of step 3. The run then has a colouring $x_1$ for the first places and a colouring $x_2$ for the second places, and every test has two colours that it allows. Suppose that $x_1$ gives both ends of an edge the same colour. If $x_2$ gives the second end this colour, too, the first test of the edge does not allow the colours that the run gives to its places. Otherwise the second test does not. So one of these tests has at one of its places another colour than the run. Hence there are at least $b$ pairs of a place and a test for which no claim of the run fits, with $b$ as in (a). The place is drawn at step 1 and the test at step 2, so each pair has probability $\frac12\cdot\frac1{2k}$. This gives $R\ge b/(32k)$ for every sampler.

\emph{Equality.} Let step 2 draw one uniform test for both, from which the run reads the vertex at its place. Take a best colouring for both places. Each test takes the colours of its two places if it allows them. Otherwise it is a first test, and it takes the colour of its first place and any other colour. Then permute the three colours at random, which gives all answers of step 3 the right laws, and share the coin at each of the last steps. If a test does not allow the colours of its places, the claim of the run fits for $i=1$ and not for $i=2$. For all other tests it fits. This sampler reads only the state, the step and the noise. Hence
\[
\min R=\frac b{32k}.
\]

\emph{Hardness.} So $R=0$ is possible exactly when the graph has a proper colouring with three colours, and this is NP-complete to decide \cite{garey1976}. For the gap let $0<\gamma<\frac1{17}$. Austrin, O'Donnell, Tan and Wright show that it is NP-hard to tell graphs with a proper colouring with three colours from graphs in which every assignment of three colours leaves at least $\gamma k$ of the $k$ edges with two ends of one colour \cite[Theorem~1.1]{austrin2014}. To pass from their weighted edges to lists, start with a gap $\gamma'$ strictly between $\gamma$ and $1/17$ and normalize the weights to sum to one. For $M$ edges take $N=CM$ for a fixed integer $C>1/(\gamma'-\gamma)$ and replace each edge of weight $w$ by $\lceil Nw\rceil$ copies. The list has at most $N+M$ entries and in the negative case at least $N\gamma'$ monochromatic entries, a fraction greater than $\gamma$. This costs polynomial time for fixed gaps. That some $\gamma>0$ has this property is due to Petrank \cite[Theorem~3.3]{petrank1994}.
Thus one test gives a gap $\gamma/32$. To get the larger gap in the statement we need only a fixed graph gap $\beta>0$, however small.

\emph{Repeating the test.} Keep the place $i$ drawn at the start. Repeat steps 2 and 3 for $d\ge 1$ rounds, each with fresh noises. A claim is now a string of $d$ triples $(i,v,x)$. The replay has two such strings, one for each place. At the end, give each possible string its own coin step. As before, the run needs heads at its string, the replay at both its strings, and all other tokens are fixed. With $M=6n+2k+1$, the strings have base-$M$ codes below $M^d$. Two such registers, the two registers of the one-test construction and a bit recording any tails suffice, for a total of $2M^{2d+2}$ states and $1+2d+M^d$ later steps. Even listing all $M^d$ coin steps, including unused codes, takes polynomial time for fixed $d$. A proper colouring gives zero rescue by the same state sampler as before, using a fresh permutation each round.

Suppose instead that every colouring has at least $\beta k$ monochromatic edges. Fix any sampler, even one that reads the entire history. Follow two runs, one for each initial place, and the single replay, with the same noises from step 2 onwards. Call a round a mismatch if at least one run's triple differs from the replay's triple for its place. Once this happens that run's string cannot match either replay string, since each triple includes the place. Its conditional rescue probability at the coin steps is then $1/8$.

Fix the three past histories before a round. To see why the conditional probability of a mismatch is at least $\beta/4$, consider almost any draw of the fresh colour noise. For each place it specifies a colour for every possible vertex, and for the replay it specifies an allowed pair for every test. The one-test counting argument gives at least $\beta k$ bad place-test pairs, hence at least $\beta k/2$ distinct bad tests. On such a test no choice of the two vertices avoids a mismatch. Even given the colour noise, the test is uniform on $2k$ possibilities since its noise is fresh and independent. This reasoning allows both vertex draws to depend on that very test noise. Averaging over the colour noise gives the bound.

Consequently the chance of at least one mismatch is at least $1-(1-\beta/4)^d$, by conditioning successively on the past. On this event the two conditional rescue probabilities sum to at least $1/8$. The actual run uses a fair place independent of all subsequent noises, so
\[
 R\ \ge\ \frac{1-(1-\beta/4)^d}{16}.
\]
For each fixed $0<\varepsilon_0<1/16$ a fixed $d$ suffices. Thus it is hard even to distinguish zero rescue by a state sampler from rescue at least $\varepsilon_0$ for every history sampler. A graph without edges can be replaced by a single edge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:two}(c)]
The problem is in NP as before. Given the run, the probabilities of the answers have upper bounds instead of fixed values, and a vertex is determined by the bounds that it attains. For hardness let $n$ be even and let $M$ be a matrix of zeros and ones with $n$ rows and $n$ columns. It is NP-complete to decide whether $M$ vanishes on some $n/2$ rows and $n/2$ columns. This is a form of the problem of the balanced complete bipartite subgraph \cite[GT24]{gareyjohnson1979}. Here is a short reduction from the clique problem \cite{karp1972}. Let a graph and a number $k\ge2$ be given. Add isolated vertices until the number $\nu$ of vertices is at least $k+\binom k2$. Give every vertex a row and every edge a column, with the entry $1$ if the vertex is an end of the edge, and add $\nu-k-\binom k2$ columns of zeros. This matrix vanishes on some $\nu-k$ rows and $\nu-k$ columns if and only if some $k$ vertices have $\binom k2$ edges among them, that is, if they are all joined to each other. Rows and columns of ones make the matrix square, and no such block can use them. Further rows and columns, all of zeros or all of ones, make the block one half of the matrix.

Let $t'=t+1$ and $m=4$. Given the run, the answer of step $r$ to another history can have any law that is at most $K/\alpha_r$.
\begin{center}\small
\begin{tabular}{ccll}
\toprule
later step & $\alpha_r$ & after the first change & after the second change\\
\midrule
1 & $1/2$ & a uniform row $i$ & the new token\\
2 & $1/2$ & one fixed token & a uniform column $j$\\
3 & $1$ & a uniform column $u$ & a uniform column $u$\\
4 & $1$ & success with prob.\ $(u-1+\varphi)/n$ & success with prob.\ $(u-1+\varphi')/n$\\
\bottomrule
\end{tabular}
\end{center}
Let $\varphi=0$ if $M(i,u)=1$, and $\varphi=1$ otherwise. Let $\varphi'=1$ if $u=j$, and $\varphi'=0$ otherwise. As before, ranking is optimal in the last two steps for all pairs at once. A row $i$ and a column $j$ then contribute the chance $1/n^2$ if $M(i,j)=1$, and $0$ otherwise. Given the run, $i$ and $j$ are independent, and their laws can be any laws with point probabilities at most $2/n$. Such a law gives positive probability to at least $n/2$ points, and it can be uniform on any $n/2$ points. So some sampler has $R_s=0$ if and only if $M$ vanishes on some $n/2$ rows and $n/2$ columns. Steps with one token only can be added.

The upper end is hard in the same way. Replace the outcome after the first change by its opposite. This replaces $R_s$ by $p-R_s$, where $p$ is the chance, given the run, that the second replay succeeds. It is the same for every column $j$, so $p$ does not depend on the sampler. So it is NP-hard, too, to decide whether some sampler has an $R_s$ of at least a given number, and whether for some sampler the first change always fails when the second succeeds.
\end{proof}

\subsection{Proof for two small initial supports}\label{app:few}

\begin{proof}[Proof of Proposition~\ref{prop:few}]
(a) From step $t+4$ on one way of drawing is best for all pairs of histories, by the proof of Theorem~\ref{thm:ordered}. So $R$ is a sum over the pairs of histories of length $t+2$: the probability of the pair, times the mean of the recursion value after the two tokens of step $t+3$. Take a best sampler. $R$ is linear in the joint law at step $t+1$, so this law may be replaced by a vertex of its polytope. Its positive entries form a forest. Now $R$ is linear in the joint law at step $t+2$ of each used pair $(b,b')$, and laws along a forest can be glued. So these laws may be replaced by vertices, too. A vertex has acyclic support, since an alternating perturbation on a cycle would decompose it. Its support extends to a spanning tree of the complete bipartite graph, and the margins fix the flow on this tree by successive removal of leaves. A bipartite tree with sides of size at most $n$ can be specified by rooting it at a fixed vertex and listing the parent on the other side of every nonroot vertex. This gives at most $n^{2n}$ choices. So there are at most $n_1^{2n_1}$ vertices at step $t+1$, at most $2n_1-1$ used pairs, and at most $n_2^{2n_2}$ vertices for each of them. This bounds the number of programs. What is left is the joint law of the answers at step $t+3$, and $R$ depends only on its values for the pairs of histories that occur.

Let $(b,b')$ be a used pair. Let $B$ be the set of the $n_2$ histories of length $t+2$ that continue $b$, and $B'$ the set of those that continue $b'$. If there are fewer, add histories of probability zero. The pairs that occur between $B$ and $B'$ form a forest. Start with the group $B$. When $r\ge1$ members of $B$ are still in the group and $r$ members of $B'$ are not yet in it, there are at most $2r-1$ edges between them. So one of these members of $B$ has at most one neighbour among these members of $B'$. Add this neighbour to the group, or any of them if there is none. Then remove the member of $B$. The last group is $B'$. No group has more than $n_2+1$ members, every pair that occurs is together in one of the groups, and each history is in consecutive groups. The used pairs $(b,b')$ form a forest too, so all these chains together form a forest of groups, in which the groups that contain a given history are connected. So laws of the groups that agree on common members come from one joint law \cite{vorobev1962}. Optimize the sum of pair costs over these group tables, with the given one-dimensional margins and equality on every common part. For fixed $n_1,n_2$ every table has polynomial size. Linear programs with rational data can be solved in polynomial time \cite{khachiyan1979}, and the remaining backward recursions are polynomial in the explicit input.

\emph{Certificates for the endpoints.} One can also form programs whose
coefficients require no recursion values. For fixed $n_1,n_2$, put all the
reachable histories at $t+2$ on both sides in a single group of size at most
$B=2n_1n_2$. Each column assigns one token to every member. The nonnegative
column masses sum to one and give every member its prescribed next-token law.
For each column and each ordered pair of histories, start with the mass of the
column. At each later step split a parent mass $z$ into a nonnegative table of
child masses with margins $z$ times the two prescribed rows. Charge each terminal
mass the rescue indicator times the probability of its initial run--replay pair.
Other pairs have weight zero. Dividing by each positive parent mass gives a
coupling, and a zero mass forces every child to have zero mass. Conversely,
the optimal continuation couplings give such flows. The simultaneous
attainment argument above therefore gives both endpoints from this family.

Let $L$ be one plus the combined bit length of the two explicit continuation
trees, and let $q$ be the alphabet size. Count equality rows, columns and
incidences of columns with history pairs together. Initially this count is at
most $1+Bq+2q^B+B^2q^B$. Each incidence adds $2q$ equations and $q^2$ columns,
with at most one pair per column afterwards. Even retaining the parent columns
at zero cost, the count increases by a factor of at most $2+2q+2q^2\le q^4$
since $q\ge2$. For $j=m-3$ expansions we have $q^j\le L$ by counting leaves.
Thus a bound on the number of rows and columns together is
\[
 A_0=(1+BL+2L^B+B^2 L^B)L^4 .
\]
Let $D$ be the product of the input denominators. The first two sets of coupling
entries come from adding and subtracting margins on trees, so their products
have denominators dividing $D^2$. Clearing this common scale bounds the integer
data in magnitude by $C=(2+B^2)D^2$.

Each program is feasible by independent draws and bounded by conservation of
mass. For $e$ original equations and $p$ variables, use both inequalities for
each equation and include $-x\le0$. Write the scaled system as $Hx\le b$ and
maximize $c^\top x$ for either sign of the scaled objective. By strong duality
there are nonnegative $x,u,y$ with
\[
 Hx+u=b,\qquad H^\top y=c,\qquad c^\top x=b^\top y .
\]
There are $2(e+p)+1\le N-1$ equations, where $N=2A_0+2$. A solution of
minimal support uses independent columns, since otherwise moving along a
dependence can remove a positive coordinate. Restricting to independent rows
on these columns and using Cramer's rule bounds the common denominator and
each numerator in magnitude by $(N-1)!C^{N-1}$. Summing the $p$ cost terms
and dividing by $D^2$ gives a bound $N!C^N$ for the numerator and denominator
of the original optimum. Thus for fixed $n_1,n_2$ each candidate optimum
has a certificate of polynomial bit length. Comparing the certified optima
gives both endpoints. The time bound for finding them uses the linear
programming theorem cited above.

(b) Membership in NP for $m=5$ follows from Theorem~\ref{thm:hard}(a). For a longer explicit table the same certificate works. The verifier checks the support bound on every row, including those at unreachable histories. Each step uses a vertex supported on at most the number of marginal constraints, and the expectation follows by a recursion on pairs of histories. The determinants giving the weights have polynomial bit length, as does a common denominator formed by multiplying one denominator per step. For the order condition it suffices to compare tails at the finitely many supported next chances in each world. The verifier can do this by integer comparisons. Deterministic steps appended after the fifth preserve each hardness example, with the outcome copied forward and hence ordered. For fixed larger $m$ this padding keeps polynomial size. \emph{The last two steps.} Let a nonempty set of pairs, each of a run history and a replay history of length $t+3$, be called incompatible, and number these pairs from $0$ to $N-1$. Step $t+4$ draws such a number $r$, all equally likely. The last step succeeds with probability $(r+\varphi)/N$. In the run $\varphi=0$ if pair $r$ contains the present history, and $\varphi=1$ otherwise. In the replay $\varphi=1$ if pair $r$ contains the present history, and $\varphi=0$ otherwise. After every history the chance never falls when $r$ grows. So it is best to draw the same $r$ in run and replay. The recursion value is then $1/N^2$ for an incompatible pair and $0$ for any other. So $R=0$ means that incompatible histories never meet.

\emph{Two tokens at step $t+2$.} Let a nonempty list of $n$ triples from $X\times Y\times Z$ be given, with $|X|=|Y|=|Z|=q$. It is NP-complete to decide whether $q$ of them contain every element exactly once \cite[problem~17]{karp1972}. Step $t+1$ draws $x\in X$ in the run and $y\in Y\cup Z$ in the replay. Step $t+2$ draws a fair bit $c$ in the run and a blank in the replay. Step $t+3$ draws a number $i$ in the run and $j$ in the replay, both from $0$ to $n-1$. In each case all possible tokens are equally likely. For $c=0$ the histories are compatible if $i=j$. For $c=1$ they are compatible if triple number $i-j$, taken modulo $n$, contains $x$ and $y$. If no pair is incompatible, which happens only for $q=n=1$, let every run fail. Then $R=0$, and the only triple contains every element exactly once. Now let there be incompatible pairs. Let $i_0$ and $i_1$ be the numbers that the run draws after $x$ for $c=0$ and $c=1$. If $R=0$, then after every $y$ that occurs with $x$ the replay draws $j=i_0$, and so triple number $i_1-i_0$ contains $x$ and $y$. The independent noise at step $t+3$ has to work for both bit values and all supported partners at once. So at most one element of $Y$ and one of $Z$ occur with $x$. Together they have the mass $1/q$, which is the mass of $x$. So both occur with $x$ only, and these $q$ triples contain every element exactly once. Conversely, let such triples be given. Let $x$ occur with its two partners, let $j=i_0$ for all of them, and let $i_1-i_0$ be the number of the triple of $x$ modulo $n$. A common uniform $i_0$ gives each required marginal.

\emph{Two tokens at step $t+1$.} Take a graph with at least one edge. Step $t+1$ draws a fair bit in the run and a blank in the replay. Step $t+2$ draws an edge and one of its ends in the replay. In the run it draws an edge after bit $1$, and after bit $0$ a vertex, with probability proportional to its number of edges. Step $t+3$ draws one of three colours in the replay and, in the run, for a vertex. For an edge of the run it draws two different colours, one for each end. Except for the vertices, all possible tokens are equally likely. The replay is compatible with a run that is about the end that it has chosen and gives it the same colour, and with a run that is about its edge and gives the chosen end the same colour. If $R=0$, then almost surely the replay gives each end the colour that the run gives to this vertex, and the run gives each edge the colours of its two ends. These differ. So the colours of the vertices form a proper colouring, and to decide whether there is one is NP-complete \cite{garey1976}. Conversely, at the second step draw a uniform incident edge--vertex pair, using its vertex for bit $0$ and its edge for bit $1$. At the third step apply a uniform permutation to a proper colouring. The vertices then have uniform colours, the edges uniform ordered pairs of distinct colours, and every used pair is compatible.
\end{proof}

\subsection{Proof for a bounded number of states}\label{app:states-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:states}]
Let $v_r(x,x')$ be the probability that a run in state $x$ after step $r$ fails while the replay, in state $x'$, succeeds. At the end it is known. Step $r$ is a law $\pi$ on the maps $\varphi$ from states to tokens, with prescribed marginals $\varphi(x)$. If $x\varphi$ denotes the state after $x$ and the token $\varphi(x)$, then
\[
v_{r-1}(x,x')=\sum_\varphi\pi(\varphi)\,v_r(x\varphi,x'\varphi).
\]
So the entries of $v_{r-1}$ are averages of entries of $v_r$, and an error in $v_r$ does not grow. Make $\varepsilon$ a little smaller so that $m/\varepsilon$ is a whole number, and consider the tables $v$ whose $k^2$ entries are multiples of $\varepsilon/m$ in $[0,1]$. There are at most $(m/\varepsilon+1)^{k^2}$ of them. For each table $v$ and each table $w$, a linear program with $|A|^k$ unknowns, $k|A|$ equations and $2k^2$ inequalities says whether some $\pi$ turns $v$ into a table within $\varepsilon/(2m)$ of $w$. It can be solved in polynomial time \cite{khachiyan1979}. Going backward through the steps, keep the tables that can be reached. After $m$ steps the kept tables are within $\varepsilon/2$ of the exact ones. The range is an interval, since the laws $\pi$ form a convex set.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:average}]
Let $P$ be the step law on $Z$, and let $r(z)$ be the score of $z$. For $z\in Z$ let $\psi(z)$ be the mean of $\sum(r(z_i)-\rho)$ over the states $z=z_0,z_1,\dots$ before the first visit to $z^*$. So $\psi(z^*)=0$. Over a round trip from $z^*$ to $z^*$ the mean of this sum is zero, because $\rho$ is the average score of an endless run. Hence $\psi=r-\rho+P\psi$ on all of $Z$. The number $\psi(z)$ lies between $-\rho D$ and $(1-\rho)D$. So all values of $\psi$ lie in an interval of length $D$.

(a) If $D=0$, then $z^*$ is the only state in $Z$ and the blame is $\rho$. Let $D>0$. Fix the history up to the change. From there on the replay alone is a run with the step law $P$. Let $z_0,\dots,z_{T-1}$ be its first $T$ states. Adding up $r(z_i)-\rho=\psi(z_i)-(P\psi)(z_i)$ gives
\[
\sum_{i<T}\bigl(r(z_i)-\rho\bigr)=\psi(z_0)-(P\psi)(z_{T-1})+M,\qquad M=\sum_{i<T-1}\bigl(\psi(z_{i+1})-(P\psi)(z_i)\bigr).
\]
Given the states up to $z_i$, the $i$-th term of $M$ has mean zero and lies in an interval of length $D$. By Hoeffding's lemma, applied step by step, $\E e^{\lambda M}\le e^{\lambda^2D^2T/8}$ for every real $\lambda$. Let $N$ be the mean of $M$ given the run. By convexity $\E e^{\lambda N}\le\E e^{\lambda M}$. With $\lambda=4c/(D\sqrt T)$ this gives $\Pr(N>cD\sqrt T)\le e^{2c^2-4c^2}$, and the same holds for $-N$. The blame minus $\rho$ is $N/T$ plus the mean of $(\psi(z_0)-(P\psi)(z_{T-1}))/T$ given the run, which is at most $D/T$ in absolute value. This argument uses only that the replay by itself is a run of the agent. So it also holds if the run comes from another agent.

(b) Let there be $k$ states and $n$ tokens, and let $\kappa$ be the smallest positive probability of a token. For a sampler with the table $f(z,U)$ let $q(x,z;b,w)$ be the probability that the answer in state $x$ is $b$ and that the answer in state $z$ leads to the state $w$. These are at most $nk^3$ numbers. Let $\mu_i$ be the law of the state $z_i$ of the replay given the run. The later noise is independent of $z_i$, so
\[
\mu_{i+1}(w)=\sum_z\mu_i(z)\,\frac{q(x_i,z;b_i,w)}{K(b_i\mid x_i)},
\]
where $x_i$ and $b_i$ are state and token of the run. If all entries of two tables $q,q'$ differ by at most $\varepsilon$, then the sum of $|\mu_i-\mu'_i|$ over all states grows by at most $k\varepsilon/\kappa$ per step. So the two blames differ by at most $kT\varepsilon/\kappa$. Let $\varepsilon=T^{-2}$, cut the cube $[0,1]^{nk^3}$ into $T^{2nk^3}$ cubes of side $\varepsilon$, and choose one sampler from each cube that contains any. By (a) with $2c^2=2+(2nk^3+1)\log T$, all chosen samplers obey the bound of (a), except for runs of total probability at most $2e^{-2}/T$. Every other sampler is within $k/(\kappa T)$ of a chosen one. For $T\ge2$ the two errors together are at most a constant times $\sqrt{\log T/T}$.

(c) Let the first token be $A$ or $B$, and let all later tokens be fair coins. Heads has score $1$. The run starts with $A$, the replay with $B$. The outcome is the share of heads in the next $T$ tosses. This leaves out the state right after the change and moves the average by at most $1/T$. Suppose that at each step the coins after $A$ and after $B$ show the same face with probability $\theta$. If the run has $j$ heads, the blame is $\frac12+(2\theta-1)(\frac jT-\frac12)$. For $0\le\theta\le1$ this is an interval of length $|2j-T|/T$. The mean of this length over the runs is between $0.7/\sqrt T$ and $0.8/\sqrt T+1/T$. One sampler is enough. For $\theta=1$ the blame is $j/T$. The mean of $(2j-T)^2$ is $T$, and the mean of $(2j-T)^4$ is $3T^2-2T$. So $j/T$ differs from $\frac12$ by at least $1/(4\sqrt T)$ with probability at least $\frac3{16}$, by the Paley--Zygmund inequality.

To see why (b) needs the logarithm, keep $\theta=1$. For $T\ge16$ split the tosses into $k=\lfloor\log_{16}T\rfloor$ blocks of lengths differing by at most one. In a block of length $n$, the same fourth-moment bound and symmetry give probability at least $3/32$ that heads outnumber tails by at least $\sqrt n/2$. The blocks are independent. This happens in every block with probability at least $(3/32)^k>16^{-k}\ge1/T$. Each length is at least $T/(2k)$. On this event
\[
  \frac jT-\frac12 \ \ge\ \frac{k}{4T}\sqrt{\frac{T}{2k}}
     \ \ge\ \frac1{32}\sqrt{\frac{\log T}{T}},
\]
since $\log T<(k+1)\log 16\le 2k\log 16$. Including the state immediately after the change in place of the last toss costs at most $1/T$, which preserves the order.

If a sampler may choose at every step between equal and opposite faces, then for every run some sampler has blame $1$ and another has blame $0$.

Parts (a) and (b) hold in the same way for any $T$ states in a row after the change, in (b) if the first of them comes at most $T$ steps after it.
\end{proof}

%% file: stable.tex
\section{When blame is stable}\label{sec:unique}

A verdict that changes under refinement can reveal the role of the model \cite[Example~3.6]{halpern15}. It can also be taken as a reason to doubt the test \cite{beckers25}. The joint classification concerns three tests. Could an auditor choose a different definition that is stable under all refinements and still tells a cause from its unused backup? We answer first for rules that spare variables with no influence, then in Appendix~\ref{sec:lamp} for rules that distinguish a cause from its backup in the usual textbook example.

\begin{definition}[Rule]\label{def:rule}
A \emph{rule} $\Delta$ assigns a verdict $\Delta(M,u,C,y)$ to every model $M$, context $u$, group of variables $C$ and outcome variable $y\notin C$. The verdict can be yes or no, or a number such as a degree of blame. The rule \emph{blames} $C$ if the verdict is anything other than ``no'' or $0$. A rule is \emph{stable} if $\Delta(N,u,C,y)=\Delta(M,u,C,y)$ whenever $N$ refines $M$ and $M$ contains $C$ and $y$. It \emph{spares bystanders} if it never blames a bystander.
\end{definition}

Some theories also use a label on each value of a variable, such as normal or deviant (\cite[note~15]{gallow21} lists several). Fix the labels of all variables in advance. For each choice of labels, such a theory is a rule in this sense, and the results below apply to it.

\begin{definition}[But-for]\label{def:butfor}
A group $C$ \emph{could have changed} $y$ if some intervention on members of $C$ alone gives $y$ a different value from its actual one. The \emph{but-for test} says yes to $C$ exactly in this case.
\end{definition}

The but-for test is stable, because it only asks about interventions on variables that both models share.

\begin{theorem}[No blame without but-for]\label{thm:single}
Let $\Delta$ be a rule that spares bystanders. Suppose that $\Delta$ blames $x$ for $y$ in a model $N$, although $x$ alone could not have changed $y$. Then $\Delta$ does not blame $x$ in the projection of $N$ to $x$ and $y$. So $\Delta$ is not stable.
\end{theorem}
\begin{proof}
The but-for test is stable, so $x$ could not have changed $y$ in the projection either. If $y$ is set, it has the set value whatever $x$ is. If $y$ is not set, it has its actual value whatever $x$ is. So $x$ is a bystander in the projection, and is not blamed there.
\end{proof}

The proof uses the premise only for a model that contains nothing but $x$ and $y$ and in which $y$ is constant. So the theorem also covers definitions that do blame some bystanders in larger models, such as those built on the NESS test \cite{wright85,beckersvennekens17,beckers21ness}.\footnote{Let $X=B=0$, $H=X\land B$ and $Y=H\land\lnot B$. Nothing done to $X$ ever changes $Y$. But $X=0$ is enough for $H=0$, and $H=0$ for $Y=0$, so these definitions call $X=0$ a cause of $Y=0$.}

The theorem names the direction of the change. The verdict goes from no to yes as variables are added. So a rule that spares bystanders, and whose causes remain causes when variables are removed, blames a single variable only if the but-for test does. The other half of stability, that a single variable stays a cause when variables are \emph{added}, can be satisfied: Theorem~\ref{thm:oneway}(a) is an example.

\begin{example}[Suzy and Billy]\label{ex:rock}
Suzy and Billy each throw a rock at a bottle. Suzy's arrives first and shatters it. The standard model has five variables:
\[
S=1,\quad B=1,\quad \mathit{SH}=S,\quad \mathit{BH}=B\land\lnot \mathit{SH},\quad Y=\mathit{SH}\lor\mathit{BH}.
\]
Most definitions agree that Suzy's throw is the cause and Billy's is not. But Suzy's throw fails the but-for test, since Billy's rock would have shattered the bottle. In the projection to $S$ and $Y$ (Figure~\ref{fig:rock}), the bottle shatters whatever $S$ is, so Suzy is a bystander. Every rule that spares bystanders and blames Suzy in the five-variable model therefore changes its verdict between two models that agree about every intervention on her throw and the bottle. Blanchard and Schaffer \cite[pp.~198--199]{blanchard17} make this point for a vandal who throws while another stands ready. The small model looks like that of a bystander, and any adequate account of early preemption changes its verdict on adding the second vandal. They reject the small model. Theorem~\ref{thm:single} covers arbitrary models and rules.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={font=\small},v/.style={draw,rounded corners=2pt,minimum width=11mm,minimum height=6.5mm,align=center},e/.style={-{Stealth[length=2mm]}},node distance=6mm and 8mm]
\node[v,fill=orange!25] (s) {$S=1$};
\node[v,right=of s] (sh) {$\mathit{SH}=1$};
\node[v,below=of s] (b) {$B=1$};
\node[v,right=of b] (bh) {$\mathit{BH}=0$};
\node[v,fill=blue!12,right=of sh,yshift=-6.3mm] (y) {$Y=1$};
\draw[e] (s)--(sh);\draw[e] (b)--(bh);\draw[e] (sh)--(bh);\draw[e] (sh)--(y);\draw[e] (bh)--(y);
\node[below=2mm of bh,xshift=0mm] {Full story};
\node[v,fill=orange!25,right=33mm of y] (s2) {$S=1$};
\node[v,fill=blue!12,right=9mm of s2] (y2) {$Y=1$};
\node at ([yshift=-14mm]$(s2)!0.5!(y2)$) {Projection to $S$ and $Y$};
\draw[e,dashed,gray] ([xshift=3mm]y.east) -- node[above,text=black] {substitute out} node[below,text=black] {$B,\mathit{SH},\mathit{BH}$} ([xshift=-3mm]s2.west);
\end{tikzpicture}
\caption{The two models agree about every intervention on Suzy's throw $S$ and the bottle $Y$. In the projection, $Y$ is $1$ whatever $S$ is, so no arrow is left.}
\label{fig:rock}
\end{figure}

\subsection{Only but-for is stable}

When a model contains nothing except a group $C$ and the outcome $y$, there is one natural answer. The group is to blame if it could have changed the outcome. There is no third variable to hold fixed, to preempt $C$, or to act as a backup. Call a yes-or-no rule \emph{plain} if it gives this answer in such models.

\begin{theorem}[Uniqueness]\label{thm:unique}
A stable and plain rule is the but-for test, in every model.
\end{theorem}
\begin{proof}
Let $N$ be any model, and let $M$ be its projection to $C\cup\{y\}$, which $N$ refines by Lemma~\ref{lem:proj}. Then
\begin{align*}
\Delta(N,u,C,y)\text{ is yes} &\iff \Delta(M,u,C,y)\text{ is yes} && \text{$\Delta$ is stable}\\
&\iff C\text{ could have changed }y\text{ in }M && \text{$\Delta$ is plain}\\
&\iff C\text{ could have changed }y\text{ in }N && \text{the but-for test is stable.}\qedhere
\end{align*}
\end{proof}

\begin{corollary}[Three requirements]\label{cor:tri}
No rule has all three of these properties, and any two can be satisfied together.
\begin{enumerate}[label=(\alph*)]
\item It is stable.
\item It spares bystanders.
\item In the model $Y=A\lor B$ with both switches on, it blames at least one of them.
\end{enumerate}
\end{corollary}
\begin{proof}
Neither switch alone could have changed the lamp, so Theorem~\ref{thm:single} applies to both. For the second claim, the but-for test satisfies (a) and (b). ``Being a member of a modified Halpern--Pearl cause'' satisfies (b) and (c). Blaming everything satisfies (a) and (c).
\end{proof}

\begin{corollary}[Nothing stable nearby]\label{cor:nearby}
Take any of the three versions, and consider yes-or-no verdicts about single variables before the outcome.
\begin{enumerate}[label=(\alph*)]
\item If a stable rule blames only what the version blames, it blames only what the but-for test blames.
\item If a stable rule blames everything that the version blames, it blames every variable before the outcome, provided that both have at least two values.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) All three versions spare bystanders, so the rule does, and Theorem~\ref{thm:single} applies. (b) By Theorem~\ref{thm:older}(a), the variable is a cause in some refinement. This part of the theorem needs neither finitely many variables nor distinct ranks, and two values only for $x$ and $y$. The rule blames the variable there, and by stability it does so in the original model.
\end{proof}

\subsection{Quantifying over models does not help}\label{sec:quant}

One way to avoid relativity to a model is to call something a cause outright if it is a cause in at least one appropriate model \cite[p.~287]{hitchcock01}, \cite[pp.~7, 24]{weslake13}, \cite[p.~1097, note~46]{fentonglynn17}. Another option, considered by Hall \cite[extended version, p.~10]{hall07}, is to require all of them to agree. Blanchard and Schaffer \cite[p.~181]{blanchard17} and Gallow \cite[note~26]{gallow21} describe both options. The former ask what to say when there are exactly two good models, one blaming only $X$ and the other only $Y$. The two descriptions of the lamp in Appendix~\ref{sec:lamp} have this form. Suppose first that a model is appropriate whenever it is right about every intervention on $x$ and $y$, that is, whenever it refines the correct model $M$ of $x$ and $y$ alone.

\begin{corollary}\label{cor:quant}
Let $\Delta$ spare bystanders.
\begin{enumerate}[label=(\alph*)]
\item If $\Delta$ blames $x$ for $y$ in every refinement of $M$, then $x$ alone could have changed $y$.
\item If $\Delta$ blames $x$ for $y$ in some refinement of $M$ although $x$ alone could not have changed $y$, then $x$ is a bystander in $M$. So ``blamed in some appropriate model'' does not spare bystanders.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) $M$ refines itself, so the rule blames $x$ in $M$. As $M$ is its own projection to $x$ and $y$, the claim is Theorem~\ref{thm:single}. (b) The proof of that theorem shows that $x$ is a bystander in the projection of the refinement to $x$ and $y$. This projection and $M$ give the same values under every intervention, so $x$ is a bystander in $M$ too.
\end{proof}

For the modified definition, (b) is as bad as it can be: by Theorem~\ref{thm:oneway}, everything before $y$ is a cause of $y$ in some appropriate model. A third option is to ask that the answer is yes in some model and \emph{stays} yes in all its refinements. Regularity theories of causation have a clause of this kind: a factor is a cause only if it stays in a minimal formula for the effect under every expansion of the set of factors \cite{cna26,baumgartner13,baumgartnerfalk23,andreasguenther24}. For the three Halpern--Pearl versions such a clause changes nothing. By Theorem~\ref{thm:older}, one added variable makes $x$ a cause of $y$ that remains one in all further refinements. Regularity theories escape this in another way. They never hold a variable against its law, and they blame a variable for what it does in other contexts. For single events, Baumgartner also asks that the factor stays on an active route under every expansion \cite[p.~98]{baumgartner13}. If every refinement counted as an expansion, neither switch would then be a cause of the light. The first description takes $B$ off every active route, as in \cite[p.~100]{baumgartner13}, and the second does the same to $A$. He assumes that his models are complete, which limits the expansions \cite[pp.~98--99]{baumgartner13}.

\subsection{How much detail can be ignored?}\label{sec:ignore}

Stability asks for the same verdict in every refinement. One could ask for less, and require only that a few harmless kinds of variables make no difference. Say that a variable \emph{reads} another if its equation in the given context depends on it. Gallow \cite[Section~2]{gallow21} proposes to ignore two kinds:\footnote{For the first kind, he also requires that every equation left over still depends on all its inputs and can still produce every value. Later he gives up the second kind \cite[pp.~108--110]{gallow22}. Taking such a variable out may then lose a cause, but putting one in never does. Variables without inputs still make no difference.}
\begin{itemize}
\item a variable without inputs, which is fixed at its actual value and left out,
\item a variable that reads one variable and is read by one, which is substituted out, provided that its reader does not also read its input.
\end{itemize}
He gives a theory that blames Suzy and ignores both kinds \cite[Proposition~A.2]{gallow21}. How far can this weaker demand be taken? Call an added variable $h$ a \emph{detour} if some variable that reads $h$ also reads an input of $h$. In Example~\ref{ex:rock}, $\mathit{BH}$ is a detour, because $Y$ reads both $\mathit{BH}$ and its input $\mathit{SH}$. McDonald \cite[pp.~303--305]{mcdonald25a} calls such variables partially mediating and asks that they always be included. Leaving out any other intermediate variable is harmless in her view, and she expects that no separate demand for stability is then needed \cite[p.~313]{mcdonald25a}. Halpern and Hitchcock \cite[Section~4.1]{hh10} suggested that added variables matter only if they create an additional directed path, as a detour does.

For the Halpern--Pearl definitions this is not so, and not for the test that McDonald uses either \cite[p.~300]{mcdonald25a}. A boulder falls, $F=1$. The hiker ducks if it falls, $D=F$, and lives, $L=\lnot F\lor D$. The fall is not a cause of her survival. Now add $H=F$ and let $L=\lnot H\lor D$. The new variable sits on one arrow and opens no path. But holding $H=1$ and setting $F=0$ gives $L=0$, so the fall is now a cause. The example is Hitchcock's \cite[pp.~295--298]{hitchcock01}. He finds the possibility that $H$ adds too far-fetched for an appropriate model.

For another rule it is. Given a group $C$, call every value of a member of $C$ \emph{possible}, and also every value that an equation gives when its inputs take possible values, chosen independently. Say that $C$ \emph{can reach} $y$ if $y$ has a possible value other than its actual one.

\begin{proposition}[Only detours matter]\label{prop:detour}
Let $N$ refine $M$ by one variable that is not a detour, and suppose that every variable has only finitely many variables before it. Then the same groups can reach $y$ in $M$ and in $N$. This rule blames Suzy and not Billy, never blames a single bystander, and blames every group that passes.
\end{proposition}

For Suzy, let $C=\{S\}$ in Example~\ref{ex:rock}. Then $\mathit{SH}$ can be $0$. So can $Y$, since $\mathit{BH}$ keeps its actual value $0$ when it reads the actual $\mathit{SH}$. For Billy, let $C=\{B\}$. Then $\mathit{SH}=1$ is the only possible value, and $Y=1$.

So a rule can go beyond but-for and ignore every added variable except detours. But it cannot ignore any one kind of detour.

\begin{proposition}[No kind of detour can be ignored]\label{prop:edge}
Let $\Delta$ be a rule that spares bystanders. Suppose that its verdicts do not change when a variable without inputs is fixed at its actual value and left out, or when a variable that nothing reads is left out. Let $m,r\geq 1$, and suppose that they do not change either when a detour with $m$ inputs and $r$ readers is substituted out. Then $\Delta$ does not blame Suzy in Example~\ref{ex:rock}.
\end{proposition}

For $m=r=1$, Gallow's proviso cannot be dropped. Both proofs are in Appendix~\ref{app:stability-proofs}.

\subsection{Proofs about detours}\label{app:stability-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:detour}]
Let $h$ be the new variable and $g$ its equation. We show by induction on rank that the old variables have the same possible values in both models. A member of $C$ can take each of its values in both. A variable outside $C$ that does not read $h$ has the same equation and the same inputs in both. Now let $v\notin C$ read $h$. In $N$, its equation is $f(r,z)$, where $z$ is the value of $h$ and $r$ lists the values of its other inputs. In $M$ it is $f(r,g(q))$, where $q$ lists the values of the inputs of $h$. As $h$ is not a detour, no variable occurs both in $r$ and in $q$. So in $M$ the possible values of $v$ are the values $f(r,g(q))$ for possible $r$ and $q$, chosen independently. In $N$ the possible values of $h$ are the values $g(q)$ for possible $q$. So those of $v$ are the same.

The verdicts on Suzy and Billy are computed after the proposition. That a bystander cannot reach $y$ is Proposition~\ref{prop:arrows}. If $C$ passes, then the values under an intervention that shows it are all possible.
\end{proof}

\begin{proposition}[Changes that travel arrow by arrow]\label{prop:arrows}
Let $x$ be a bystander for $y$ in a model in which every variable has only finitely many variables before it. Give $x$ any value, and recompute the later variables in order. Each time a variable reads another, let it read either the new or the actual value, chosen freely each time. Then the value computed for $y$ is its actual value.
\end{proposition}
\begin{proof}
Only the finitely many variables before $y$ matter, and we may assume that their ranks are distinct. Call every value of $x$ possible, and also every value that an equation gives when all its inputs take possible values. All actual and all recomputed values are possible. We show by induction on $r$, up to the rank of $y$, that two interventions have the same effect on $y$ if they set all variables of rank below $r$ to possible values and agree on all other variables, except possibly at $x$.

For $r=0$ the interventions differ only at $x$, and $x$ is a bystander. For the step from $r$ to $r+1$, let $v$ be the variable of rank $r$. If there is none or it is $x$, there is nothing to show. The first intervention sets $v$ to a value that its equation gives at some possible inputs. By the case $r$, we can reset the variables below $v$ to these inputs without changing $y$. By Lemma~\ref{lem:hold}, we can then leave $v$ free, since it takes the same value anyway. Do this for the second intervention too. Now both leave $v$ free and agree on all variables of higher rank, so the case $r$ applies again.

For $r$ equal to the rank of $y$, this says that the equation of $y$ gives the same value at all possible inputs, and the actual inputs are among them.
\end{proof}

In Gallow's theory \cite{gallow21}, every change travels in this way. His further conditions, about what is normal and about minimality, only make blame rarer. So the theory never blames a bystander on its own.

\begin{proof}[Proof of Proposition~\ref{prop:edge}]
Fix $B=1$ and leave it out, so that $\mathit{BH}=\lnot\mathit{SH}$. Add variables $I_2=\dots=I_m=1$ without inputs, and let $\mathit{BH}=\lnot\mathit{SH}\land I_2\land\dots\land I_m$. Add variables $O_2=\dots=O_r=\mathit{BH}$ that nothing reads. None of this changes a verdict. Now $\mathit{BH}$ is a detour with $m$ inputs and $r$ readers. Substitute it out, then leave out all $I$ and $O$. What remains is $S=1$, $\mathit{SH}=S$ and $Y=\mathit{SH}\lor\lnot\mathit{SH}=1$. There $S$ is a bystander.
\end{proof}

%% file: combine.tex
\section{Combining descriptions}\label{sec:lamp}

A declaration of the intervention targets can resolve a dispute between analysts. Before doing that, it helps to ask whether their models could both be accurate descriptions of one system. The lamp in Appendix~\ref{sec:models} makes the question concrete.

\subsection{Both descriptions are true}\label{sec:both}

Return to the two switches, both on, with the entries $H_1$ for ``only $B$'', $H_2$ for ``only $A$'' and $H_3$ for ``both''. The full log has two variables more than each description. One is enough. Keep $H_1$ and $H_2$, and let the lamp follow the majority of three votes: the equation of the first description, the equation of the second, and ``both switches are off''. We call this the \emph{vote model}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Model & Added variables & Equation of the lamp\\
\midrule
first description & $H_1=B\land\lnot A$ & $Y=A\lor H_1$\\
second description & $H_2=A\land\lnot B$ & $Y=B\lor H_2$\\
full log & $H_1$, $H_2$, $H_3=A\land B$ & $Y=H_1\lor H_2\lor H_3$\\
vote model & $H_1$, $H_2$ & $Y=\operatorname{majority}(A\lor H_1,\;B\lor H_2,\;\lnot(A\lor B))$\\
\bottomrule
\end{tabular}
\end{center}
A rule \emph{ignores names} if its verdict stays the same when the variables get new names.

\begin{theorem}[One lamp, two descriptions]\label{thm:lamp}
\begin{enumerate}[label=(\alph*)]
\item The full log refines both descriptions. So does the vote model, which has only one variable more than each of them.
\item If a rule gives $A$ different verdicts in the two descriptions, then its verdict on $A$ changes when $H_2$ is added to the first description or when $H_1$ is added to the second. The same holds for $B$.
\item If a rule ignores names and gives $A$ and $B$ different verdicts in the first description, then its verdict on $A$ or its verdict on $B$ changes when $H_2$ is added to that description.
\end{enumerate}
In (b) and (c), the added variable leads to the vote model.
\end{theorem}
\begin{proof}
(a) Set only variables of the first description. Then $H_2$ and $H_3$ follow their equations. Exactly one of them is $1$ if $A$ is on, and none if $A$ is off. So the full log gives $Y=A\lor H_1$. In the vote model, the second vote is $B\lor H_2=A\lor B$. It is the opposite of the third, so the majority is the first vote $A\lor H_1$. For the second description, exchange $A$ with $B$ and $H_1$ with $H_2$.

(b) In the vote model the rule has one verdict on $A$. It cannot agree with two different ones.

(c) In the vote model let $A$ and $B$ have the same rank, and also $H_1$ and $H_2$. If we exchange $A$ with $B$ and $H_1$ with $H_2$, the vote model then stays the same. So a rule that ignores names gives both switches the same verdict there. In the first description it gives them different verdicts, so one of the two changes.
\end{proof}

In plain words, textbooks say of the first description that $A$ is a cause and $B$ is an unused backup. Whoever agrees, and does not judge by names, says the opposite of the second description. But both describe one lamp. One added variable leads from each of them to the same model, and there the two verdicts meet. No common refinement can do with fewer variables. For $H_1$ and $H_2$ must be different ones, since turning off $B$ makes one of them $0$ and the other $1$.

Clarke's argument \cite{clarke23} has the same form: two cases, and a model that refines both. It needs two judgments about two different cases. Here the second case is the first one with other names, so one judgment is enough.

What can a defender of the textbook verdict answer? One answer is that the first description is not a correct model of this lamp. Then two devices can have the same variables, the same equations and only true predictions, and the model is correct for one of them and not for the other. Hu \cite[Section~5]{hu25} would reject both descriptions, because each places a direct arrow beside a path through an added variable even though there is only one process. The other answer is to accept the change. This is Halpern's view: adding a variable says that we care about the mechanism that it describes \cite[Example~3.6]{halpern15}. Then a verdict is about what we care about, as well as about the lamp.

Table~\ref{tab:verdicts} in Appendix~\ref{sec:existing} lists what existing definitions and our own proposal say in these models.

\subsection{Combining descriptions}\label{sec:merge}

When do several correct descriptions fit into one model? An \emph{order} gives every variable a rank in $\{0,1,2,\dots\}$. It \emph{fits} a model if the equation of each variable depends only on variables of smaller rank. Two models \emph{agree} if every intervention on variables that both contain gives these variables the same values in both, in every context.

\begin{theorem}[Combining descriptions]\label{thm:merge}
Take any number of models, and let $V$ be the set of all their variables. Some model with the variables $V$ refines all of them if and only if
\begin{enumerate}[label=(\roman*)]
\item any two of them agree, and
\item one order fits all of them.
\end{enumerate}
Further variables do not help: if some larger model refines all of them, so does one with the variables $V$.
\end{theorem}

The proof is in Appendix~\ref{app:merge-proofs}. For two models, (ii) holds by itself if both rank their shared variables in the same way. Both descriptions of the lamp have the switches before the lamp, and they agree about these three variables. So they had to have a common refinement with the variables $A$, $B$, $H_1$, $H_2$ and $Y$.

Neither condition can be dropped. For (ii), let $X$ and $Z$ be $0$ unless they are set. One refinement adds $H=X$ and lets $Z=X\land\lnot H$. Another adds $K=Z$ and lets $X=Z\land\lnot K$. They agree, but the first needs $X$ before $Z$, and the second $Z$ before $X$. For (i), equal probabilities are not enough. Let the context be a fair coin and $X=0$. In one model $Y$ is the coin, and in another it is the coin turned over if $X=1$. Every intervention gives the same distribution in both, but in each single context they disagree about $Y$ when $X$ is set to $1$.

Alrajeh, Chockler and Halpern \cite{alrajeh20} combine the causal models of several experts. They ask that at each shared variable one of the models dominates the other in a precise sense, and the two descriptions of the lamp violate this at $Y$. Friedenberg and Halpern \cite{friedenberg20} ask when a combined model is the least upper bound of the given ones. Pazem, Briegel and Fiderer \cite[Proposition~1]{pazem26} combine several refinements of one model in a case where both conditions hold: the refinements add different variables, change the equations of different old variables, and respect one given order. Theorem~\ref{thm:merge} asks for any common refinement, and its condition is exact.

\subsection{What a final verdict can say}\label{sec:final}

Suppose that we add detail until a verdict can change no more, as Halpern and Hitchcock suggest. What does the verdict then say? Call the verdict of a rule \emph{final} in a model if it is the same in every refinement of the model. Here the contexts are given, so samplers play no role. If the rule looks at names, it must also stay the same when the variables of a refinement get new names. For a variable $x$ before $y$, the \emph{response} of $y$ to $x$ consists of the possible values of both and, for every context, of two things: the actual value of $x$, and the value that $y$ takes when $x$ alone is set to $v$, for every value $v$ of $x$.

\begin{theorem}[What a final verdict depends on]\label{thm:response}
Let $x$ be before $y$ in two models in which $y$ has the same response to $x$. If the verdict of a rule on $x$ and $y$ is final in both models, then it is the same in both.
\end{theorem}
\begin{proof}
Give the other variables different names, so that the two models share only $x$ and $y$. They agree about these: if $y$ is not set, then its value is given by the response at the value of $x$, and $x$ has its actual value unless it is set. Both have $x$ before $y$, so one order fits both. By Theorem~\ref{thm:merge} some model refines both. The rule has one verdict on $x$ and $y$ there, and it equals both final verdicts.
\end{proof}

The mechanism between $x$ and $y$ does not appear in the response, and neither do the other candidates. For the lamp, turning off $A$ alone changes nothing. The same is true of $B$, and of a third switch $Z$ that is connected to nothing and comes before the lamp. So the lamp has the same response to all three. A rule that ignores names may tell the cause from the backup in some model. But once its verdicts are final, it gives the cause, the backup and the idle switch the same verdict. This is what waiting for stable verdicts leads to.

The actual value of $x$ has to be part of the response. The rule ``$y$ is on'' is stable, and for $y=x$ its verdict depends on whether $x$ is on. The order of $x$ and $y$ matters as well. Two models can agree about all interventions on $x$ and $y$ and still have opposite final verdicts under the Halpern--Pearl versions, if $x$ is before $y$ in one of them and after $y$ in every refinement of the other.

Some verdicts never become final.

\begin{theorem}[Three fates]\label{thm:fates}
Take a yes-or-no rule, a context, and one possible response of $y$ to $x$. Consider all models in which $x$ is before $y$ and $y$ has this response. Exactly one of the following holds.
\begin{enumerate}[label=(\alph*)]
\item Every such model has a refinement in which ``yes'' is final.
\item Every such model has a refinement in which ``no'' is final.
\item The verdict on $x$ and $y$ is final in no such model.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:merge-proofs}. The but-for test always gives a final answer. For each of the three Halpern--Pearl versions the fate is (a), whatever the response, if $x$ and $y$ have at least two values. For (c), productive actual causation works for every response on finite models with at least two values each for $x$ and $y$ (Proposition~\ref{prop:lee}). Active routes do so for every response, too. Counterfactual NESS does so if no value of $x$ alone changes $y$. So does Gallow's theory, if a refinement may choose which of its added values are deviant (Proposition~\ref{prop:unsettled}). Another example, again with at least two values each for $x$ and $y$, is the question whether the equation of $y$ reads $x$ directly. If $y$ copies an added variable that computes its old equation, then $y$ no longer reads $x$. If we then add a copy of $x$ as in the copied model, it does so again. Both theorems stay true if only models and refinements with finitely many variables are considered.

\subsection{Proofs for combining and settling descriptions}\label{app:merge-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:merge}]
\emph{Necessary.} Suppose that $N$ refines all the models. Then they agree, since each of them agrees with $N$. In $N$, set all variables of a given model except $k$. Then $k$ takes the value that its equation in the given model returns, and this value depends only on variables of smaller rank in $N$. So the order of $N$ fits every model. If $N$ has variables outside $V$, project it to $V$.

\emph{Sufficient.} Take an order that fits all the models. We define the new equations in this order. In a state $s$, let $D$ be the set of variables before $j$ that disagree with their own new equations. If one of the given models contains $j$ and all of $D$, then the new equation returns the value that $j$ has in this model when exactly the members of $D$ are set, to their values in $s$. By (i) it does not matter which such model we take. If there is none, the equation returns any fixed value.

Let $M$ be one of the models, take an intervention on variables of $M$, and let $s$ be the state that it leads to in the new model. We show that every variable $j$ of $M$ that is not set satisfies its equation in $M$. Let $D$ be as above. All members of $D$ have been set, so they are variables of $M$. Hence $s_j$ is the value of $j$ in $M$ when exactly $D$ is set as in $s$. Any other variable $i$ of $M$ before $j$ agrees with its new equation. So $s_i$ is the value of $i$ in $M$ when the members of $D$ before $i$ are set as in $s$. Setting the other members of $D$ as well does not change $i$, because the order fits $M$. So with $D$ set as in $s$, the model $M$ gives the value $s_i$ to every variable $i$ before $j$, and $s_j$ to $j$. So $s_j$ is what the equation of $j$ in $M$ gives in the state $s$. Since the equations of $M$ have only one solution, the new model refines $M$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fates}]
Suppose that the verdict is final in one such model $M_0$, say ``yes''. Let $M$ be any other. As in the proof of Theorem~\ref{thm:response}, some $N$ refines both. The verdict ``yes'' is final in $N$, because every refinement of $N$ refines $M_0$. So (a) holds. Then (b) fails, since no refinement of $M_0$ says ``no''. In the same way, a final ``no'' gives (b) and excludes (a).

It remains to see that (a) and (b) both exclude (c). If $x$ and $y$ have at least two values each, take a model of this kind in which $x$ alone passes for $y$. There is one by Theorem~\ref{thm:older}(a). In every refinement of it $x$ still passes, so $x$ is still before $y$, and the response is the same. So the refinement in which the verdict is final is itself a model of this kind. If $x$ or $y$ has only one value, no equation depends on this variable. So it can be moved to another place in the order of the refinement, and the verdict stays final.
\end{proof}

%% file: credit.tex
\section{Credit assigned to each step}\label{sec:split}

We have seen how much actual-cause lists can change. Reruns do determine another number for each step, even where the blame stays unknown: by how much this step changed the expected outcome. These numbers add up over the steps, and they can be negative.

Now ask for numbers $\Phi_1,\dots,\Phi_T$ that split the surprise $g(s)-\E\,g$ of a run among its steps. The outcome may be any real function. A \emph{credit rule} assigns such numbers to every choice of kernel, outcome, sampler and noise. Consider five properties.
\begin{description}[leftmargin=1.5em]
\item[Total.] The credits add up to the surprise: $\sum_t\Phi_t=g(s)-\E\,g$.
\item[Linear.] $\Phi_t$ is linear in $g$. If the outcome is a sum of two scores, so is the credit.
\item[Null.] If, under the sampler, the outcome does not depend on the noise of step $t$, then $\Phi_t=0$.
\item[Pairing-free.] $\Phi_t$ depends only on the kernel, the outcome and the run. So reruns can find it.
\item[Copies.] If a token is split into copies with the same continuations and the same outcomes, no credit changes. The copies can share the probability of the token in any way, and differently after different histories. The sampler keeps its noise. Where it drew the token before, it now draws one of its copies. It does not matter whether the vocabulary lists a word once or twice.
\end{description}

\begin{theorem}[Fair credit]\label{thm:split}
Among kernels with rational probabilities there is, for runs of positive probability, exactly one credit rule with these five properties. It is the change of the expected outcome at each step,
\[
\Phi_t(s)=V(s_{\le t})-V(s_{<t}).
\]
None of the five properties can be dropped, already for runs of two steps.
\end{theorem}
Probabilities that a computer stores are rational. The formula is known as the advantage of the sampled token. We do not assume that credit ignores the future of the run or that it averages to zero. Both follow. The proof is in Appendix~\ref{app:split-proofs}.

\begin{remark}[Weaker demands]\label{rem:weaker}
Linear, null and pairing-free can be replaced by three weaker demands. A constant outcome gives no credit. Take another outcome that does not depend on the noise of step $t$ under at least one sampler with this kernel. Adding it to $g$ does not change the credit of step $t$. And no credit changes when every step gets further noise that the sampler does not read. The proof in Appendix~\ref{app:split-proofs} needs no more. The copies can be chosen with the further noise. For $r\ne t$ the outcome $D_r$ is there a sum of outcomes that do not depend on the noise of step $t$ under some sampler with this kernel. So adding it does not change the credit of step $t$, and $\Phi_t(g)=\Phi_t(D_t)$. For the outcome $D_t$ every other step has the credit that it has for the outcome $0$, which is $0$. So $\Phi_t(D_t)=D_t$, because the credits add up to the surprise.
\end{remark}

\begin{example}[No credit for a step that matters half of the time]\label{ex:timing}
Take three fair bits. If $s_1=0$ the outcome is $s_2$. If $s_1=1$ the outcome is $s_3$. The expected outcome is $\frac12$ after either value of $s_1$. So step 1 gets credit zero in every run. But under every sampler, changing step 1 of a random run changes the outcome with probability exactly $\frac12$: it replaces an answer of step 2 by an answer of step 3, and these are independent fair bits. By Theorem~\ref{thm:split}, every rule with the five properties ignores step 1. So credit and blame are different things, and no fair rule can reward every step that matters.
\end{example}

In Example~\ref{ex:opposite} the credits of the run are $-\frac18$, $-\frac14$ and $0$. Step 2 carries most of the loss. For the vocabulary in the order $x,F,y$, it is step 1 alone whose change would have saved the run.

\paragraph{Credit.} The formula of Theorem~\ref{thm:split} is in use as a step credit \cite{he2026,shen2026}. It is the asymmetric Shapley value of Frye, Rowat and Feige for the order of time \cite{frye2020}, where the order is an input. PACT derives it from three demands: credit adds up to the surprise, it is known when the token is drawn, and it averages to zero given the past \cite[Theorem 1]{pact2026}. We share only the first, and the other two follow. A related characterization demands that every prefix is paid exactly \cite[Theorem 2]{goyal2026}. That credit for noise depends on the structural model, and that the order of time avoids this, was observed in \cite[Sections 4.4 and 5]{janzing}.

For a continuous-time counterpart, Christiansen characterizes a split of profits among risks that balances at every time \cite[Theorem 5.1 and p.~13]{christiansen2023}. In games one can subtract terms of the same form to reduce variance \cite{zinkevich2006,burch2018}. Indeed, replace $V$ by any fixed estimate and subtract its new value minus its conditional mean at each step. The adjustment has mean zero. With the true $V$ the sum telescopes and the adjusted outcome is the constant $V(\emptyset)$.

\subsection{Action credit on a shared replay}

\begin{remark}[Shapley credit of the actions in one run]\label{rem:shapley}
Let some steps belong to the agent and the others to the world, and let the run $s$ have positive probability. For a set $S$ of agent steps let $v(S)$ be the mean of $g$, given that the run was $s$, when the steps in $S$ keep their tokens of $s$ even after a change to the history, the other agent steps draw new ones, and the world answers with the noise of the run. The Shapley value $\varphi_t$ of $v$, with the agent steps as players, is a natural credit for the action at step $t$, and it can depend on the pairing. How much it depends on the pairing can be computed. For a complete
history $h$ let
\[W_t(h)=\bigl(1\{h_t=s_t\}-K(h_t\mid h_{<t})\bigr)\int_0^1\prod_{r\ne t}\bigl(x\,1\{h_r=s_r\}+(1-x)K(h_r\mid h_{<r})\bigr)\,dx,\]
where the product is over the other steps of the agent. Put $G(h)=g(h)W_t(h)$ and go backward. At an agent step let $G(h)=\sum_bG(hb)$. At a step $r$ of the world let $G(h)=G(hs_r)$ if $h=s_{<r}$, and
$G(h)=\low_{\alpha_r}(K(\cdot\mid h),b\mapsto G(hb))$ otherwise, with $\alpha_r$ and $\low$ as in Theorem~\ref{thm:step}. Then the value at the empty history is the least $\varphi_t$ over all samplers with this kernel. With $\high$ it is the largest, and all values between occur.

To see this, let $n$ be the number of agent steps. A coalition of $k$ other steps has weight $k!(n-1-k)!/n!=\int_0^1x^k(1-x)^{n-1-k}dx$. So $\varphi_t=\sum_hg(h)W_t(h)\prod_rc_r(h_r\mid h_{<r})$, with the product over the steps of the world. Here $c_r(\cdot\mid h_{<r})$ is the law
of the answer given the run. It is $s_r$ for sure on the run, and any law $\le K/\alpha_r$ elsewhere, chosen freely for each history (proof of Theorem~\ref{thm:step}). Each such law enters linearly, so the best choice can be made backward.

For example, let action 1, the answer $x$ of the world and action 2 be fair bits, and let success mean that action 2 equals $x$. The run $(0,0,1)$ failed. Theorem~\ref{thm:split} puts all of $-\frac12$ on action 2. The Shapley credits are $-\frac c4$ for
action 1 and $-\frac12+\frac c4$ for action 2, where $c$ is the chance, given the run, that the world would have answered $1$ after the other action. With this kernel $c$ can be any number in $[0,1]$.
\end{remark}

The credits here add up to $g(s)$ minus the mean with all actions drawn anew and the original world noise kept. Li, Lee and Bareinboim \cite[eq.~(7)]{lileebareinboim2026} also give credit for trajectory actions. Their rule keeps an unedited action at the recorded state and resamples it if that state has changed. Their Assumption~3.3 makes answers at different states independent. This would set $c=\frac12$ in the example above when the world distinguishes the two histories. Here a fixed action stays fixed even at a new state.

The CausalSmith research archive \cite{bgcs} includes a machine-generated draft on shared coupling bounds. It already optimizes one common posterior law across all coalitions, gives an example in which optimizing coalitions separately enlarges the interval strictly, and uses the same beta integral to reduce the coalition sum. Its Markov description can merge histories into one state. In Remark~\ref{rem:shapley}, every history can have its own row. This lets one signed backward calculation choose an extremal common sampler for the selected credit. Each credit may require a different sampler. The proof here is independent of the archived draft.

\subsection{Proof for chronological credit}\label{app:split-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:split}]
\emph{The rule has the properties.} It is total because the sum telescopes, it is linear and pairing-free, and copies do not change it. It is null because $V(s_{\le t})=\E[g(s)\mid U_1,\dots,U_t]$, and this equals $\E[g(s)\mid U_1,\dots,U_{t-1}]$ when $g(s)$ does not depend on $U_t$.

\emph{It is the only one.} Let $\Phi$ be any rule with the five properties. Write $g=\E\,g+\sum_rD_r$ with $D_r(s)=V(s_{\le r})-V(s_{<r})$. We show that, as an outcome of its own, $D_r$ gives zero credit to every step $t\ne r$. The constant $\E\,g$ gives no credit to any step. So linearity gives $\Phi_t(g)=\Phi_t(D_t)$, and totality for the outcome $D_t$, whose mean is zero, gives $\Phi_t(D_t)=D_t$.

Fix $r$. Let $1/N$ divide all probabilities at step $r$. Split every token $a$ after every history $h$ with step $r$ next into $N\,K(a\mid h)$ copies of probability $1/N$. Choose one copy $B(h)$ after each $h$, and consider the outcome that is $1$ if $s_r=B(s_{<r})$ and $0$ otherwise. Some sampler with this kernel picks $B(h)$ exactly when a uniform number is below $1/N$, for all $h$. Under it the outcome depends on $U_r$ only. By the null and pairing-free properties, every step $t\ne r$ gets zero credit, for every sampler. Compare two choices $B$ and $B'$ that differ only at one history $h$, where they pick the copies $i$ and $j$. By linearity the outcome $\mathbf 1\{s_{<r}=h\}(\mathbf 1\{s_r=i\}-\mathbf 1\{s_r=j\})$ also gives zero credit to every step $t\ne r$. Let $D'$ be the linear combination of such outcomes that has the same values as $D_r$ on the $N$ copies after each $h$. There is one, because these values add up to $N\sum_aK(a\mid h)D_r(h,a)=0$. The difference $D_r-D'$ is $0$ on every run of positive probability. Under a sampler that never draws a token of probability $0$ it is constant, so it gives no credit either, again by the null and pairing-free properties. So on the copies, $D_r$ gives zero credit to every step $t\ne r$. If the sampler reads one uniform number at every step, its draws can be split into these copies, and by the copies property the same holds for $D_r$ itself. By the pairing-free property it then holds for every sampler.

\emph{No property can be dropped.} Zero credits violate only totality. Giving the whole surprise to the last step violates only the null property. The Shapley value, in which the players are the noises, violates only the pairing-free property. For the other two let runs have two steps. Start from the rule of the theorem, and move an amount $e$ of credit from step 2 to step 1. If $e=D_1D_2$, only linearity fails. When the outcome does not depend on the noise of one step, then one factor is $0$, so the null property holds.

For the copies property let $e$ be $0$ for all kernels but one. This one has two tokens. The first draw is fair, the second one is fair after $0$, and after $1$ the token $1$ has probability $\frac23$. For it let $e=g(01)-g(00)$. This is linear in $g$. It is $0$ if the outcome does not depend on the noise of step 2, as both tokens are possible after $0$. Now let the outcome not depend on the noise of step 1. Then $g(0b)=g(1c)$ whenever the sampler can answer $b$ after $0$ and $c$ after $1$ with the same noise. As $\frac12+\frac23>1$, this can happen for $c=1$ and both values of $b$. So $g(00)=g(11)=g(01)$, and $e=0$ again. But if a token of this kernel is split into copies, nothing is moved any more. So only the copies property fails.
\end{proof}

%% file: pairing.tex
\section{One sampler for all laws}\label{sec:pairing}

The joint test quantifies over all samplers implementing one kernel. This appendix instead asks what happens if we impose consistency on a single sampling rule as the probability law varies. These assumptions concern how the engine implements a draw and cannot be inferred from fresh samples alone.

So far a sampler could treat every history in its own way. A library routine is one function $S(p,\omega)$ for all laws $p$ on $A$ and all noises $\omega$. It is \emph{exact} if $S_p=S(p,\cdot)$ has the law $p$ for every $p$. Write $p|M$ for the law $p$ conditioned on a set $M$ of tokens with $p(M)>0$. Consider four properties.
\begin{description}[leftmargin=1.5em]
\item[Removal.] Removing unchosen tokens changes nothing: almost surely $S_{p|M}=S_p$ if $S_p\in M$.
\item[Stability.] The token does not change from $i$ to $j$ unless the odds of $j$ against $i$ rise: if $i\ne j$ and $q_jp_i\le q_ip_j$, then $\Pr(S_p=i,\,S_q=j)=0$ \cite{oberst2019}.
\item[Order.] For one fixed order of $A$, moving mass upward never lowers the token: if $p(\{\ge k\})\le q(\{\ge k\})$ for all $k$, then $S_p\le S_q$ almost surely.
\item[Maximal agreement.] $\Pr(S_p=S_q)=\sum_a\min(p_a,q_a)$ for all $p,q$.
\end{description}

\begin{theorem}[Which pairing]\label{thm:pairing}
Let $|A|\ge3$ and let $S$ be exact.
\begin{enumerate}[label=(\alph*)]
\item Removal, stability, and the joint law of Gumbel-max for every finite list of laws are equivalent.
\item $S$ has the order property if and only if it is the inverse CDF in this order: there is one uniform $U$ such that, for every $p$, almost surely $S_p$ is the inverse CDF of $p$ at $U$.
\item $S$ does not have maximal agreement, and not both stability and the order property.
\end{enumerate}
\end{theorem}
The proofs for this section are in Appendix~\ref{app:pairing}. With two tokens the question does not arise: every exact stable sampler then has the law of the inverse CDF, and Gumbel-max has the same.

\begin{remark}[Nearly]\label{rem:nearly}
The theorem does not hang on exact equalities. Fix at least three tokens and two laws $p$ and $q$. For every $\eta>0$ there are an $\varepsilon>0$ and finitely many laws and sets with this property: if a sampler is exact up to $\varepsilon$ for these laws, and removal fails with probability at most $\varepsilon$ for these laws and sets, then its joint law of $S_p$ and $S_q$ is that of Gumbel-max up to $\eta$. Distances are in total variation. For laws on three tokens there is a rate. Take $0<\eta\le1$. If an exact sampler has probability at most $\eta$ of choosing a retained token and changing it upon removal of another, for every law on three tokens and every removal of one token leaving positive mass, then the joint law of two answers has at most the distance $154\eta+16\sqrt{6\eta\log(1/\eta)}$ from that of Gumbel-max. A square root is needed, since for every $0<w\le\frac18$ some exact sampler changes its choice with probability at most $12w^2$ and has the distance $2w$ for two laws. Appendix~\ref{app:pairing} gives proofs. Lean verifies the same constants, using a different sampler for the lower bound.
\end{remark}

So if there are at least three tokens and the agent's sampler is known to survive the removal of tokens, for all laws, then all blames are functions of the kernel. In Example~\ref{ex:opposite} Gumbel-max keeps $F$ with probability $\frac34$ and moves to $y$ with probability $\frac14$. Its blames are $\frac14$ for step 1 and $\frac34$ for step 2.

\paragraph{The question of Oberst and Sontag.} They introduced stability and wrote that it would be interesting to ``prove that no other such SCM exists for $k>2$'' tokens, that is, no other stable mechanism that can model every law \cite[Section 6]{oberst2019}. By (a) there is none, if one mechanism with one noise serves all laws. The opposite answer is in print, too: Haugh and Singal found that Gumbel-max is not the only stable mechanism \cite{haugh2023}. They look at the finitely many laws of one model, and there it is true. Both orders in Example~\ref{ex:opposite} are stable on the two laws of step 3, and they blame opposite steps. So it matters which laws the sampler can ever be asked for.

\paragraph{Which lists of laws are enough?} Let $\mathcal P$ be a finite list of laws on at least three tokens, in which every token has positive probability. We now ask $S$ to be exact and stable for the laws in $\mathcal P$ only. We say that $\mathcal P$ \emph{forces} the joint law of some answers if it is the same for all such samplers. It is then the one of Gumbel-max. For two laws $p$ and $q$ this happens exactly if all ratios $q_a/p_a$ are equal, except for at most one larger and at most one smaller one, and $\mathcal P$ contains the law in the middle. To \emph{raise} a token in a law means to increase its weight, or to leave it as it is, and to divide all weights by their new total. To \emph{lower} it means to decrease its weight, or to leave it as it is, and to divide in the same way.

\begin{theorem}[Finite lists of laws]\label{thm:lists}
Let $\mathcal P$ be a nonempty finite list as above.
\begin{enumerate}[label=(\alph*)]
\item For $p,q\in \mathcal P$, the list forces the joint law of $S_p$ and $S_q$ if and only if it contains a law $m$ such that raising one token in $p$ gives $m$, and lowering another token in $m$ gives $q$.
\item $\mathcal P$ forces the joint law of all answers if and only if it does so for every two of them. If there are at least four tokens, this holds if and only if $\mathcal P$ contains a law from which every law of $\mathcal P$ arises by lowering at most one token.
\end{enumerate}
\end{theorem}

A decoder can exclude different tokens at different histories. We can still test whether its list determines how it pairs the answers. In lowering a weight we may now take it all the way to zero, provided the remaining weights have positive sum.

\begin{proposition}[Lists with excluded tokens]\label{prop:lists-zeros}
Let $\mathcal P$ be any finite list of laws on at least three tokens. Discard the laws that give one token probability one. For any two remaining laws $p,q$, their answers have a forced joint law exactly when some $m$ on the list gives $p$ and $q$ by lowering at most one token apiece. The list forces the joint law of all answers exactly when every remaining pair passes this test.
\end{proposition}

Thus if neither law gives a sure answer and no such $m$ exists even among all laws, no finite list is enough, however long it is. Two things can still be said for positive $p,q$. First, a short list settles how often the answer stays. For a token $a$ let $m^a$ be the law with weights proportional to $\max(p_b/p_a,\,q_b/q_a)$, which Moulton and Jiang use in a proof \cite[Lemma IV.3]{moulton2018}. If the list contains it, then almost surely $S_p$ and $S_q$ are both $a$ if and only if $S_{m^a}=a$. For no token gains odds against $a$ from $m^a$ to $p$ or to $q$. And if $S_{m^a}=b\ne a$, then the odds of $b$ against $a$ are the same in $m^a$ as in $p$ or as in $q$, so there the answer is not $a$. For the token with the smallest ratio $q_a/p_a$ the law $m^a$ is $q$, and for the one with the largest ratio it is $p$. So with $n$ tokens, $n-2$ further laws force the probability that the answer is $a$ both times, for every token $a$. Only where a changed answer goes stays open.

Second, long lists come close there, too. Let $L$ be a multiple of a number $h>0$, and let all log-odds of $p$ and $q$ be multiples of $h$ and at most $L$ in size. A list with all laws, also on fewer tokens, whose log-odds are multiples of $h$ and at most $2L$ in size forces the joint law of $S_p$ and $S_q$ up to a total variation distance of $\frac12(n-1)(n-2)h+(n-1)e^{-L}$ (Appendix~\ref{app:pairing}). For example, let $p=\frac19(4,3,1,1)$ and $q=\frac19(1,1,3,4)$. The following numbers are checked in Lean. The list $p,q$ allows every probability from $0$ to $\frac13$ for a change from the first token to the third. With $m^2$ and $m^3$ the interval is $[\frac1{84},\frac{19}{84}]$. If we add the $14$ further laws that give each token its weight from $p$ or from $q$, it is $[\frac3{28},\frac{13}{84}]$. Gumbel-max has $\frac{79}{588}$.

For step 3 of Example~\ref{ex:opposite}, let $p=\frac16(1,4,1)$ and $q=\frac16(1,2,3)$ be the laws of $(F,x,y)$ before and after a change. Raise $y$ in $p$ from $1$ to $3$, then lower $x$ from $4$ to $2$. The law in the middle is $m=\frac18(1,4,3)$. The list $p,q$ leaves the blame open, and the list $p,q,m$ forces it. Between $p$ and $m$ only $y$ gains, and between $m$ and $q$ only $x$ loses. So $S_p$ and $S_q$ are both $F$ exactly if $S_m$ is $F$, which has probability $\frac18$. So $F$ stays with probability $\frac18/\frac16=\frac34$, as for Gumbel-max.

The long list above also contains laws on fewer tokens. The uniform laws on all sets alone do not force the answers. Rank four tokens by a random even permutation and return the first token of the given set. This is exact and has the removal property for these laws, but its joint law is not that of Gumbel-max. The first part is \cite[Theorem 4]{broder2001}, for any number of tokens from four on. In economics it is known that the chances of each choice from every set do not fix the law of the ranking behind them \cite[p.~711]{barbera1986}, \cite{fishburn1998}, \cite[Example 1]{turansick2022}. Later work describes all joint laws with the same answers on every set \cite[Theorem 5]{caradonna2026} and how large the sets must be to predict joint answers \cite[Theorem 1]{nunley2026}.

\paragraph{An unlimited family.} A rule used at every length may serve infinitely many laws. We compare the joint laws of its answers on the product $\sigma$-algebra. Comparing the probabilities of individual complete tables would miss differences when each table has probability zero.

\begin{theorem}[Finite tests for an arbitrary family]\label{thm:lists-infinite}
Let $\mathcal P$ be any family of laws on at least three tokens, allowing zeros. It forces the joint law of all answers if and only if the following holds. Specify answers $a_p$ for finitely many laws $p\in G\subseteq\mathcal P$, and choose $\varepsilon>0$. There is a finite list $H$ with $G\subseteq H\subseteq\mathcal P$ such that any two samplers exact and stable on $H$ assign probabilities differing by less than $\varepsilon$ to the event
\[
                   S_p=a_p\quad\text{for every }p\in G .
\]
\end{theorem}

For given $G,H$ the largest difference comes from two linear programs. Give each table on $H$ a nonnegative mass, make these sum to one, impose the marginals and give mass zero to every table violating stability. Maximize and minimize the mass of the tables with the specified answers. Any feasible choice is realized by drawing a table. The theorem gives no bound on the size of $H$.

Sometimes we can get difference zero. If every law arises from a common law in the family by lowering at most one token, add that law to $G$ and apply Proposition~\ref{prop:lists-zeros}. For a decoder, the test is exact with $H$ restricted to the laws up to a finite horizon. Indeed, any finite list of its laws fits inside some horizon. Adding laws only restricts the feasible samplers. In particular, it suffices that arbitrarily long finite horizons force their answers. In general the tolerance matters. The family of all laws forces all answers by Theorem~\ref{thm:pairing}, yet for the four-token pair above no finite list forces the pair. Indeed the ratios $1/4,1/3,3,4$ have two distinct interior values, ruling out a common $m$.

\paragraph{How often can two parties agree?} Two parties read the same noise, and each draws a token from a law of its own. If both use Gumbel-max, they often draw the same token. Is there a method that agrees at least as often for every pair of laws, and more often for one? Daliri, Musco and Suresh ask this \cite[page 4]{daliri2025}. If both parties use the same sampler, the answer is no by a theorem of Moulton and Jiang \cite[Theorem IV.4]{moulton2018}. We allow two samplers, and show that only Gumbel-max reaches its own numbers. It is enough to look at close laws, such as those of a small and a large model for the same text.

\begin{corollary}[Only Gumbel-max agrees as often]\label{cor:g-agree}
Let $|A|\ge3$ and $\tau>0$, and let $S$ and $S'$ be exact samplers that read the same noise. Suppose that, for all laws $p$ and $q$ with total variation distance at most $\tau$, they give $S_p=S'_q$ at least as often as two Gumbel-max samplers with one noise agree. Then $S_p=S'_p$ almost surely for every $p$, and $S$ has the joint law of Gumbel-max.
\end{corollary}

So any other method agrees less often than Gumbel-max on some pair of laws that are as close as we like. A guarantee for the worst pair does not single it out. The least probability of disagreement that a method can guarantee at distance $d$ tends to $2d/(1+d)$ as the vocabulary grows, for all pairs up to this distance \cite[Theorem 1.3]{bavarian2020} and for those at exactly this distance \cite[Theorem 1]{chen2026}. Gumbel-max reaches it, and so does a sampler that goes through a common list of random pairs $(a,u)$, with $u$ uniform in $[0,1]$, and takes the first $a$ with $u<p_a$. For uniform laws on sets of given sizes Gumbel-max is not always best \cite{kang2026}.

A similar conclusion holds for one common map whose values need not even be tokens, if all probabilities of agreement are exactly those of Gumbel-max. Let $f(p,\omega)$ have any values, and for all laws $p$ and $q$ let $f_p=f_q$ have the probability with which two Gumbel-max samplers agree. For distinct point masses $\delta_a,\delta_b$ these probabilities are $0$, so $f_{\delta_a}$ is a name of the token $a$. Also $f_p=f_{\delta_a}$ has probability $p_a$. So $f_p$ is always one of these names, and the named token has the law $p$. By the corollary the named tokens have the joint law of Gumbel-max. For uniform laws on sets this is the theorem of Broder and Mitzenmacher \cite[Theorem 1]{broder2001}, but there many rankings remain possible.

If the assumption holds for all laws and not only for close ones, the pairs $(p,p)$ and $(p,p|M)$ are enough for the proof. For $q=p$ two Gumbel-max samplers always agree, so $S_p=S'_p$ almost surely. Let $q=p|M$. Then $S'_q$ lies in $M$, so it can agree with $S_p$ only if $S_p\in M$, and this has probability $p(M)$. Gumbel-max reaches this value, because it has the removal property. So $S_p=S'_q=S_q$ almost surely whenever $S_p\in M$. This is removal, and Theorem~\ref{thm:pairing}(a) applies. For close laws the proof in Appendix~\ref{app:pairing} goes from $p$ to $p|M$ in small steps.

\paragraph{How far does a replay move?} With Gumbel-max a replayed step keeps its token or draws from a restricted law that depends on the two laws and an auxiliary threshold (Appendix~\ref{app:pairing}). So a replay should stay closer to the run than a rerun. The next statement says for which measures of distance this is true.

\begin{proposition}[Gumbel-max keeps replays close]\label{prop:close}
Let $S$ be Gumbel-max, and let $\rho$ be a real function of two tokens with $\rho(a,a)=0$ for every $a$. Then
\[
\E\,\rho(S_p,S_q)\ \le\ \sum_{a,b}p_a\,q_b\,\rho(a,b)\qquad\text{for all laws }p\text{ and }q
\]
if and only if $\rho(a,c)\le\rho(a,b)+\rho(b,c)$ for all $a,b,c$. If this holds, and if the law of the next token depends only on the last token, then for every number of later steps the expected distance between the two final tokens is at most that for a rerun. Both sides are averages over fresh noises. They are not conditioned on the tokens that the run recorded.
\end{proposition}
Here $p$ is the law of a step in the run and $q$ its law after the change. The left side belongs to the replay and the right side to a rerun. Let tokens have scores, and let $\rho(a,b)$ be $1$ if $b$ has a lower score than $a$, and $0$ otherwise. Then a replay is worse than the run at most as often as a rerun, and the same holds for better. So if one step is left and success depends on its token only, then $R\le(1-V)V'$: a change saves at most the share $V'$ of the failed runs.

For example, let the scores be $0,1,2$. Let the run draw $1$ or $2$ and the replay $0$ or $1$, each with probability $\frac12$. Then the replay is worse with probability $\frac23$ under Gumbel-max and $\frac34$ for a rerun. Under the inverse CDF, also stable on these two laws, it is worse for sure.

\paragraph{One sampler.} Let a sampler add independent noises with one common law to the scores of the tokens and take the largest sum. If for all scores it has the softmax probabilities on all sets of two and three tokens, then the noises are Gumbel variables, under a mild condition on their law \cite[Theorem 5]{yellott1977}, \cite{ravfogel2025}. With two tokens other noises do it, too \cite[Section 3.2]{yellott1977}. Such a sampler has the removal property for free. Theorem~\ref{thm:pairing}(a) assumes only removal, and it gives the joint law of the answers. For uniform laws on sets, Broder and Mitzenmacher start from agreement: a method whose answers for all sets $A$ and $B$ agree with probability $|A\cap B|/|A\cup B|$ has the removal property and returns the first token of the set in a random ranking \cite[Theorem 1]{broder2001}. There the ranking is not unique \cite[Theorem 4]{broder2001}. A mechanism that is monotone in its noise has the joint law of the inverse CDF \cite[Lemma 4.4]{triantafyllou2024}. In (b) it is monotone in the law. The first claim of (c) is \cite[Proposition 2]{lorberbom2021} and, for uniform laws, \cite[Theorem IV.1]{moulton2018}. Vlontzos and others derive stability from an order property that concerns only pairs of laws in which mass moves from the lowest to the highest token \cite{vlontzos2023}. So this does not contradict (c).

\subsection{Proofs for a common sampler}\label{app:pairing}

\begin{proof}[Proof of Theorem~\ref{thm:pairing}]
\emph{(a), Gumbel-max is stable.} If $i$ wins under $p$ and $j$ wins under $q$, then $E_i/p_i<E_j/p_j$ and $E_j/q_j<E_i/q_i$ almost surely. Hence $q_j/q_i>E_j/E_i>p_j/p_i$, that is, $q_jp_i>q_ip_j$.

\emph{Stability gives removal.} Let $q=p|M$ and $S_p=i\in M$. For $j\in M$ we have $q_jp_i=q_ip_j$, and for $j\notin M$ we have $q_j=0$. So $S_q=j\ne i$ has probability zero.

\emph{Removal gives Gumbel-max.} For $i\ne j$ and real $x$ let $B_{ij}(x)$ be the event that $S$ picks $i$ from the law on $\{i,j\}$ with $\log(p_i/p_j)=x$. We say: $i$ beats $j$ at $x$. This has probability $\sigma(x)=1/(1+e^{-x})$, and $B_{ji}(-x)$ is the complement.

Step 1. $B_{ij}(x)\cap B_{jk}(y)\subset B_{ik}(x+y)$ almost surely. Take $p$ on $\{i,j,k\}$ with these log-odds. By removal, the token $S_p$ beats each of the other two in their pair. If $i$ beats $j$ and $j$ beats $k$, then $S_p$ is neither $j$ nor $k$. So $S_p=i$, and $i$ beats $k$.

Step 2. $B_{ij}(x)\subset B_{ij}(x+d)$ almost surely for $d>0$. Let $N$ be the event that $i$ beats $j$ at $x$ but not at $x+d$. Take a third token $k$. On $N\cap B_{jk}(y)$, Step 1 shows that $i$ beats $k$ at $x+y$. Also $j$ beats $i$ at $-x-d$. Step 1 again shows that $j$ beats $k$ at $y-d$. Repeating this, token $j$ beats $k$ there at $y-\ell d$ for every $\ell$. As $\sigma(y-\ell d)\to0$, the event $N\cap B_{jk}(y)$ has probability zero. As $\sigma(y)\to1$ for $y\to\infty$, so has $N$.

Step 3. Let $X_{ij}=\inf\{x\in\mathbb Q: i\text{ beats }j\text{ at }x\}$. By Step 2, $B_{ij}(x)=\{X_{ij}<x\}$ up to probability zero for every $x$, and $X_{ji}=-X_{ij}$. Step 1 gives $X_{ik}\le X_{ij}+X_{jk}$. Applied to the reversed triple it gives $X_{ki}\le X_{kj}+X_{ji}$, which is the opposite inequality. So $X_{ik}=X_{ij}+X_{jk}$. Fix a token $1$ and put $G_1=0$ and $G_i=-X_{i1}$. Then $X_{ij}=G_j-G_i$, so $i$ beats $j$ under $p$ exactly when $\log p_i+G_i>\log p_j+G_j$.

Step 4. If all $p_i>0$, then by removal $S_p$ beats every other token, so $S_p$ maximizes $\log p_i+G_i$. If $p$ has support $M\ne A$, apply this to $p^\varepsilon=(1-\varepsilon)p+\varepsilon\,\mathrm{unif}(A\setminus M)$. With probability $1-\varepsilon$ the token $S_{p^\varepsilon}$ lies in $M$ and then equals $S_p$. Let $\varepsilon\to0$.

Step 5. For real $x_j$ choose $p$ with $\log(p_1/p_j)=x_j$. Then $\Pr(G_j<x_j\text{ for all }j\ne1)=\Pr(S_p=1)=1/(1+\sum_{j\neq 1}e^{-x_j})$. So exactness determines the law of $G$. Gumbel-max is exact and has this form with $G_i=\log E_1-\log E_i$. So $S$ has the joint law of Gumbel-max.

\emph{(b).} The inverse CDF has the order property. Conversely, name the tokens $1<\dots<n$. For $k\ge2$ let $r_k(a)$ put mass $a$ on $k$ and $1-a$ on $1$, and let $A_k(a)=\{S_{r_k(a)}=k\}$. If $p(\{\ge k\})=a$, then $r_k(a)$ is below $p$, so $A_k(a)\subset\{S_p\ge k\}$. Both have probability $a$, so they agree. With $p=r_l(a)$ and $l>k$ this gives $A_k(a)=A_l(a)$, so write $A(a)$ for them. Since $r_k(a)$ is below $r_k(a')$ for $a\le a'$, the events $A(a)$ increase. Put $U=\inf\{a\in\mathbb Q\cap[0,1]:A(a)\}$. Then $\Pr(U<a)=a$ and $A(a)=\{U<a\}$ up to probability zero. So $\{S_p\ge k\}=A(p(\{\ge k\}))=\{U<p(\{\ge k\})\}$. So $1-U$ is the uniform number of the inverse CDF.

\emph{(c).} Take the uniform laws on $\{2,3\}$, $\{1,3\}$ and $\{1,2\}$. Each two of them share one token and could agree with probability $\frac12$. The three agreement events name different tokens, so they are disjoint. Three disjoint events cannot each have probability $\frac12$. For the second claim let $p=(\frac12,0,\frac12)$ and $q=(0,\frac12,\frac12)$ on the three lowest tokens. Then $p$ is below $q$. By (a), stability forces Gumbel-max, and there $\Pr(S_p=3,S_q=2)=\Pr(E_2<E_3<E_1)=\frac16$. So the token moves down with positive probability.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lists}]
\emph{(a), the condition is enough.} Let $m$ arise from $p$ by raising $i$, and $q$ from $m$ by lowering $j\ne i$. From $p$ to $m$ only $i$ gains odds. So by stability $S_m=a\ne i$ gives $S_p=a$. From $m$ to $q$ only $j$ loses odds, so $S_m=a\ne j$ gives $S_q=a$. Hence $S_p=S_q=S_m$ unless $S_m\in\{i,j\}$. On $S_m=i$ we have $S_q=i$, and $\Pr(S_m=i,S_p=a)=p_a-m_a$ for $a\ne i$. On $S_m=j$ we have $S_p=j$, and $\Pr(S_m=j,S_q=a)=q_a-m_a$ for $a\ne j$. So the three laws fix the joint law of $S_p$ and $S_q$.

\emph{(a), the condition is necessary.} Gumbel-max returns the token with the largest $\log r_a+G_a$. We change the law of $G$ a little. The result is still a best token, so it stays stable.

First let $m$ exist but not lie in $\mathcal P$. Look at noises $G$ for which the numbers $\log m_a+G_a$ are almost equal, and rank the tokens by these numbers. For $r\in \mathcal P$ the answer $S_r$ is then the first token in this ranking among those with the largest $r_a/m_a$. They form a set $M_r$, which does not contain all tokens because $r\ne m$. For $p$ it is all tokens but $i$, and for $q$ all but $j$. So $S_p=j$ and $S_q=i$ if and only if $i$ and $j$ are the first two in the ranking. Choose numbers $c_a$ with sum $0$ such that the sum $c(M)$ over any other nonempty set $M$ is not $0$. Give the ranking $(\pi_1,\dots,\pi_n)$ the mass $c_{\pi_1}\prod_{l\ge2}c_{\pi_l}/(c_{\pi_l}+\dots+c_{\pi_n})$, which can be negative. For positive numbers this is $c(A)$ times the law of the ranking of independent exponential clocks with the rates $c_a$. So the rankings in which $a$ comes first among $M$ have the total mass $c(A)\,c_a/c(M)$, as long as no denominator vanishes. In our case this is $0$ for every $M\ne A$. But the rankings that begin with $i$ and $j$, in any order, have the total mass $-(c_i+c_j)\ne0$. Add a small multiple of these masses to its law. This changes the law of no $S_r$ with $r\in\mathcal P$, but it changes $\Pr(S_p=j,\,S_q=i)$.

Now let no law $m$ at all fit. Then for some number $c$ at least two tokens $i,j$ have a ratio $q_a/p_a$ below $c$ and at least two, $k,l$, have one above $c$. Let these be the two smallest and the two largest ratios. Look at noises near a point where $i$ and $j$ tie for the first place under $p$, $k$ and $l$ tie for the first place under $q$, and all other tokens are far behind. The distance between the two pairs is free within an interval. For each $r\in \mathcal P$ avoid the one value for which they tie under $r$. Then near this point every $S_r$ depends on at most one of two signs: which of $i,j$ is ahead, and which of $k,l$. Add a small multiple of the product of the signs to the density there. Each sign keeps its law, so no $S_r$ changes its law. But $\Pr(S_p=i,\,S_q=k)$ changes.

\emph{(b).} If the list forces the joint law of all answers, it forces that of every two. From now on let it force every two. A \emph{table} gives one answer for each law in $\mathcal P$.

\emph{Tables with at most two tokens.} Let $p,q\in\mathcal P$, and let $m\in\mathcal P$, $i$ and $j$ be as in the proof of (a). We saw there that $S_p=S_q=S_m$ unless $S_m\in\{i,j\}$, that $S_m=i$ gives $S_q=i$, and that $S_m=j$ gives $S_p=j$. So $S_p=S_q=a$ holds exactly if $S_m=a$ for a token $a\notin\{i,j\}$, exactly if $S_p=i$ for $a=i$, and exactly if $S_q=j$ for $a=j$. In each case it says that one law of $\mathcal P$ has the answer $a$. By induction the same is true if any number of laws in $\mathcal P$ all have the answer $a$. So a table that uses at most two tokens is an event about two laws, and its probability is forced.

\emph{Three tokens in all.} A table that uses all three is an event $\{S_u=1,S_v=2,S_w=3\}$. This is $\{S_u=1,S_v=2\}$ without the parts where $S_w$ is $1$ or $2$. These parts use two tokens, so all probabilities are forced.

\emph{At least four tokens.} We look for a law $c$ in $\mathcal P$ from which all others arise by lowering one token. Write a law $p$ as the vector of the numbers $\log p_a$, up to one number that is added to all entries. To raise token $i$ is to add $\alpha e_i$ with $\alpha\ge0$, where $e_i$ is a unit vector. The list does not contain three laws $p$, $p+\alpha e_i$ and $p+\alpha e_i+\beta e_k$ with $\alpha,\beta>0$ and $i\ne k$. For otherwise (a), applied to the first and the last one, gives
\[
\alpha e_i+\beta e_k=\alpha'e_{i'}-\beta'e_{j'}+t\,(1,\dots,1)\qquad\text{with }\alpha',\beta'\ge0\text{ and }i'\ne j'.
\]
The left side is $0$ for at least two tokens. If one of them is neither $i'$ nor $j'$, then $t=0$. Otherwise they are $i'$ and $j'$, so $\alpha'+t=0=t-\beta'$, and $t=0$ again. But then the right side is positive for at most one token, and the left side for two.

If no token of some law in $\mathcal P$ can be raised within $\mathcal P$, let $c$ be this law. Otherwise start at any law and raise a token as far as $\mathcal P$ allows. By what we have just shown, no token of the new law can be raised within $\mathcal P$, and we call it $c$. For every $q\in\mathcal P$ the law in the middle between $c$ and $q$ is in $\mathcal P$. It arises from $c$ by raising a token, so it is $c$. Hence lowering at most one token in $c$ gives $q$.

Conversely, let $\mathcal P$ contain such a law $c$, and let $p$ and $q$ arise from it by lowering $i$ and $j$. If $i\ne j$, then $c$ is the law in the middle. If $i=j$, then it is $p$ or $q$, whichever gives $i$ the larger weight. So the list forces every two answers. It remains to look at tables with three tokens or more. Let $S_c=a$. A law in which another token was lowered then has the answer $a$, too. The laws in which $a$ was lowered form a chain, and along it the answer changes at most once, from $a$ to another token. So a table with three tokens or more has probability $0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:lists-zeros}]
Sure answers impose no constraints. A switch from a sure token to any other token of positive probability always satisfies the odds test, and likewise with the two laws exchanged. We therefore remove all point masses.

\emph{Two laws.} The sufficiency proof of Theorem~\ref{thm:lists}(a) uses only the odds inequalities, so it allows zeros. If both laws lower the same token, one arises from the other by lowering that token. Use the other law as $m$ and leave a different token unchanged.

For necessity take $U=\{a:p_a+q_a>0\}$. In the perturbations of the Gumbel noises in the preceding proof, give the tokens outside $U$ such large, generic noises that every law with mass outside $U$ has a fixed winner there. There are only finitely many laws and we perturb in a bounded region. On $U$ interpret a zero weight as score $-\infty$. Sort the tokens by $q_a/(p_a+q_a)$. If there are just two, one law arises from the other by lowering one token. Otherwise let $i$ be last and $j$ first.

If the interior entries all equal $d$, then $0<d<1$ since both laws use at least two tokens. Let $m$ have weights $\max\{d p_a/(1-d),q_a\}$. After normalization this law gives $p$ by lowering $i$ and $q$ by lowering $j$. If it is absent, both changes are strict. The ranking perturbation in the preceding proof applies on $U$. Every law supported there has a proper subset of $U$ as its set of maximizers of $r_a/m_a$, since equality on all of $U$ would give $r=m$. The perturbation thus preserves all marginals while changing the pairing.

If the interior entries differ, a cut strictly between two such entries leaves two tokens on each side. Below the cut both selected tokens have positive $p$-mass and above it both have positive $q$-mass. The two ties in the preceding proof are therefore possible, with a strict gap between the two pairs under each law $p,q$. The same perturbation works. More explicitly, take four small regions, one for each pair of signs, on which every other law's winner depends on at most one sign. Transfer equal probability from each region with opposite signs to each region with like signs, preserving the conditional distribution within each region. This preserves every marginal and changes the joint law of the two winners.

\emph{The whole list.} Suppose every remaining pair passes the test. If at most three tokens occur among the remaining laws, the argument for tables with at most two tokens and the subtraction for three in Theorem~\ref{thm:lists}(b) apply unchanged. Otherwise some law on the list uses every token that occurs. Indeed a common $m$ for two laws contains the union of their supports, so we can combine the laws one by one. Starting at such a law, raise a token strictly within the list as often as possible. All laws so reached have full support on this union. The log-weight argument of (b) shows that two successive strict raises must concern the same token. Its probability strictly increases, so we stop. The final law has to be a common centre for the list. For any other law, a common $m$ with the final law would otherwise raise a token of the final law strictly. The chain argument of (b) now applies, including a last lowering to zero. Conversely, the joint law determines every pair.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lists-infinite}]
If the tests hold, the probabilities of all finite answer patterns agree to every precision, hence agree exactly. These events determine the law on the product $\sigma$-algebra.

Conversely, suppose the test fails for one pattern on $G$ and some $\varepsilon>0$. Give the finite alphabet $A$ the discrete topology. The space $A^{\mathcal P}$ of tables is compact Hausdorff, and its Borel probability measures form a compact space for weak convergence. For each finite $H$ containing $G$, take the pairs of such measures satisfying the marginal and stability conditions on $H$ whose probabilities of the pattern differ by at least $\varepsilon$. These sets are nonempty. Take two witnessing laws of finite tables and fill every entry outside $H$ with a fixed token. The sets are closed since each constraint uses probabilities of events on finitely many coordinates, whose indicators are continuous.

The set for a finite union of lists lies inside each of their sets. Compactness gives a pair in the intersection. Drawing a whole table under either measure and reading its entries gives two samplers exact and stable on $\mathcal P$ that disagree on the pattern. This contradicts uniqueness even on the product $\sigma$-algebra.
\end{proof}

\begin{proof}[Proof of the claim on long lists]
Let $S$ be exact and stable on the list, and fix token $1$. Let $H$ be the set of multiples of $h$ from $-L$ to $L$. For $t\in H$ say that $a$ beats $1$ at $t$ if $S$ picks $a$ from the law on $\{1,a\}$ with $\log(r_1/r_a)=t$. By stability the $t$ with this property form an initial part of $H$. Let $s_a$ be the largest of them, or $-\infty$ if there is none, and let $s_a^+$ be the next number of $H$. It is $-L$ if $s_a=-\infty$, and $\infty$ if $s_a=L$.

\emph{The law of $(s_2,\dots,s_n)$ is forced where all $s_a<L$.} Let $r$ be a law with $\log(r_1/r_a)=t_a\in H$ for all $a$. By stability the token $S_r$ beats every other token $b$ in the law $r|\{S_r,b\}$. So $S_r=1$ if and only if $s_a<t_a$ for all $a$, and this has probability $r_1$. These probabilities determine the law of $(s_a)$ on the event that all $s_a<L$. The other event has probability at most $(n-1)/(1+e^L)$. Gumbel-max is exact and stable, too. For it $s_a\le X_a<s_a^+$ with $X_a=G_a-G_1$, where the $G_a$ are independent Gumbel variables.

\emph{Two other tokens.} Let $a,b\ge2$ be different, $s_a>-\infty$ and $s_b<L$. Take the law on $\{1,a,b\}$ with $\log(r_1/r_a)=s_a$ and $\log(r_1/r_b)=s_b^+$. There $a$ beats $1$, and $1$ beats $b$. So the answer is $a$, and $a$ beats $b$ at $\log(r_a/r_b)=s_b^+-s_a$. By stability it does so at every larger value.

\emph{The answer to $q$.} Let $t_a=\log(q_1/q_a)$, and let all $s_a<L$. If $s_a<t_a$ for all $a$, then $S_q=1$. Otherwise $S_q$ is one of the tokens $a$ with $s_a\ge t_a$, and it beats the others among them. For two such tokens $a$ and $b$ the last step decides who wins unless $s_b-s_a^+<t_b-t_a<s_b^+-s_a$, that is, unless $t_b-t_a=s_b-s_a$. If this happens for no pair, then $S_q$ is a function of $(s_a)$, the same one for all such samplers. The exception depends on $(s_a)$ only, so we may compute its probability for Gumbel-max. There it implies $|X_b-X_a-(t_b-t_a)|<h$. The law of $X_b-X_a$ is logistic and has a density of at most $\frac14$. So a pair is an exception with probability at most $\frac h2$. The same holds for $p$, and there are $\frac12(n-1)(n-2)$ pairs.
\end{proof}

\begin{proof}[Proof of the first claim in Remark~\ref{rem:nearly}]
Let $D$ be a countable group of real numbers that contains the rational numbers and all log-odds of $p$ and $q$. Suppose that the claim fails for some $\eta$. List all laws with log-odds in $D$ and all sets. Then for each $k$ there is a sampler that is exact up to $\frac1k$ on the first $k$ laws, fails removal with probability at most $\frac1k$ for the first $k$ laws and sets, and has a distance of more than $\eta$ for $p$ and $q$. The answers lie in a finite set. So along a subsequence the joint laws of any finitely many answers converge, and the limits are the joint laws of one sampler for the laws with log-odds in $D$. It is exact there and has the removal property there, because each condition concerns at most two answers. The proof of Theorem~\ref{thm:pairing}(a) works with such laws alone if its numbers $x$, $y$ and $d$ are taken from $D$, and this is checked in Lean. So the limit has the joint law of Gumbel-max, against the distance $\eta$.
\end{proof}

\begin{proof}[Proof of the second claim in Remark~\ref{rem:nearly}]
This is the rate for three tokens. No distance exceeds $1$, so let $\eta<1$, and put $\lambda=\log(1/\eta)$. We show the bound $154\eta+16\sqrt{6\eta\lambda}$. Until the last step all laws give all three tokens positive probability. Say that $a$ \emph{beats} $b$ in a law $r$ if $S$ picks $a$ from $r|\{a,b\}$. This depends on $r$ only through $x=\log(r_a/r_b)$, so we also say that $a$ beats $b$ at $x$. It has probability $\sigma(x)=1/(1+e^{-x})$. A pair of tokens \emph{fails} in $r$ if $S_r$ is one of them and the other one beats it. By assumption each pair does so with probability at most $\eta$.

\emph{Cycles are rare.} If the three tokens beat each other in a cycle in $r$, then one of them beats $S_r$, and this pair fails. So $r$ has a cycle with probability at most $3\eta$.

\emph{Better odds rarely hurt.} Let $i,j,k$ be the three tokens and $d>0$, and let $N$ be the event that $i$ beats $j$ at $x$ but not at $x+d$. For a number $y$ take two laws. In the first, $i$ has log-odds $x$ against $j$, and $j$ has $y$ against $k$. In the second these are $x+d$ and $y-d$. In both, $i$ has $x+y$ against $k$. Suppose that $N$ happens, that $j$ beats $k$ at $y$, and that neither law has a cycle. By the first law $i$ beats $k$ at $x+y$. In the second, $j$ beats $i$ and $i$ beats $k$, so $j$ beats $k$ at $y-d$, too. Repeat this $n$ times, beginning with $y=nd/2$. This takes $2n$ laws. If none of them has a cycle, then on $N$ either $j$ does not beat $k$ at $nd/2$, or $j$ beats $k$ at $-nd/2$. Each of the two has probability $\sigma(-nd/2)\le e^{-nd/2}$. For the smallest integer $n\ge2\lambda/d$ this gives
\[
\Pr(N)\ \le\ 6n\eta+2e^{-nd/2}\ \le\ 8\eta+\frac{12\eta\lambda}{d}.
\]
For small $d$ we do better. Let $\delta>0$ and $z=x+d+\delta$. On $N$, either $i$ does not beat $j$ at $z$, or $i$ beats $j$ at $z$ but not at $x+d$. The first has probability at most $\mu=8\eta+12\eta\lambda/\delta$, because $z-x\ge\delta$. The second is at most $\delta/4$ more likely than the reverse, that $i$ beats $j$ at $x+d$ but not at $z$, because $\sigma'\le\frac14$. The reverse has probability at most $\mu$, too. So $\Pr(N)\le2\mu+\delta/4$. For $\delta=4\sqrt{6\eta\lambda}$ this is $\gamma:=16\eta+2\sqrt{6\eta\lambda}$.

\emph{Lowering one token.} Let $r$ arise from $m$ by lowering the token $c$. We claim that $S_m\ne c$ and $S_r\ne S_m$ hold together with probability at most $f:=6\eta+2\gamma$. Suppose that no pair fails in $m$ or in $r$, and that each of the two other tokens beats $c$ in $r$ if it does so in $m$. Their odds against $c$ are at least as good in $r$, so this leaves out a probability of at most $6\eta+2\gamma$. Now let $S_m=a\ne c$. No pair fails in $m$, so $a$ beats the two other tokens there. It also beats them in $r$, because the odds between the two tokens other than $c$ are the same in both laws. No pair fails in $r$, so $S_r=a$.

\emph{Two laws.} Name the tokens such that $q_1/p_1\le q_2/p_2\le q_3/p_3$, and let $m$ have weights proportional to $p_1/p_2$, $1$, $q_3/q_2$. Lowering $3$ in $m$ gives $p$, and lowering $1$ gives $q$. Let $T$ be Gumbel-max. It is exact and stable, so $T_p=T_m$ if $T_m\ne3$, and $T_q=T_m$ if $T_m\ne1$. We change $S$ such that it does the same. Let $S'_p=S_m$ if $S_m\ne3$, and otherwise $S'_p=S_p$. Let $S'_q=S_m$ if $S_m\ne1$, and otherwise $S'_q=S_q$. By the last step this changes an answer with probability at most $2f$. If $S_m=2$, then $S'_p=S'_q=2$. If $S_m=3$, then $S'_q=3$, and if $S_m=1$, then $S'_p=1$. So the joint law of $S'_p$ and $S'_q$ is a sum of three parts: the mass $m_2$ on $(2,2)$, the masses $\Pr(S_p=a,\,S_m=3)$ on $(a,3)$, and the masses $\Pr(S_q=a,\,S_m=1)$ on $(1,a)$, for all $a$. The same holds for $T$. As $S_p$ and $T_p$ have the law $p$, the masses of the second part are $p_a-\Pr(S_p=a,\,S_m\ne3)$ for $S$ and $p_a-\Pr(T_m=a,\,T_m\ne3)$ for $T$. On the event $S_m\ne3$ we have $S_p=S_m$ up to probability $f$, and $S_m$ and $T_m$ have the same law. So half the sum over $a$ of the absolute differences is at most $f$. The same holds for the third part. So the distance of these joint laws is at most $2f$, and that of $(S_p,S_q)$ and $(T_p,T_q)$ at most $4f=152\eta+16\sqrt{6\eta\lambda}$.

\emph{Zeros.} If $p$ has support $M\ne A$, replace it by $p^t=(1-t)p+t\,\mathrm{unif}(A\setminus M)$ with $0<t<1$. With probability $1-t$ the token $S_{p^t}$ lies in $M$. Then it equals $S_p$ up to probability $\eta$, because $p^t|M=p$. (If $M$ has only one token, this is clear.) For Gumbel-max it always does. Treat $q$ in the same way, and let $t\to0$. This adds at most $2\eta$, so the distance is at most $154\eta+16\sqrt{6\eta\lambda}$.
\end{proof}

\begin{proof}[Proof of the third claim in Remark~\ref{rem:nearly}]
Here is a sampler with removal error at most $12w^2$. The sampler is Gumbel-max, but it swaps the tokens $1$ and $2$ if they come first and are nearly tied. Let $E_1,E_2,E_3$ be independent exponential variables with mean $1$. For a law $p$ let token $i$ ring at the time $t_i=E_i/p_i$, and never if $p_i=0$. Gumbel-max returns the first token to ring. Let $\kappa=1/(10w)$. Let $a$ ring first and $b$ second. If $\{a,b\}=\{1,2\}$ and $t_a\ge(\kappa+p_a)(t_b-t_a)$, let $S_p=b$, and say that $p$ \emph{swaps}. Otherwise let $S_p=a$.

\emph{Exact.} Let $\{a,b\}=\{1,2\}$. The density that $a$ rings first, at time $u$, and $b$ second, at time $u+g$, is $p_ae^{-p_au}\,p_be^{-p_b(u+g)}\,e^{-p_3(u+g)}=p_ap_b\,e^{-u-(1-p_a)g}$. Its integral over $u\ge(\kappa+p_a)g$ is $p_ap_b\,e^{-(1+\kappa)g}$. So $a$ is replaced by $b$ with probability $p_ap_b/(1+\kappa)$. This is the same if we exchange $a$ and $b$. So $S_p$ has the law of the first token to ring, and this is $p$.

\emph{Removal.} In $p|M$ the times of all tokens in $M$ are multiplied by $p(M)$, so their order and their ratios stay the same. Let $S_p\in M$. First let $M=\{i,3\}$ with $i\in\{1,2\}$. Then $p|M$ does not swap, and $S_p$ rings before the other token of $M$, also if $p$ swaps, because $3$ then rings last. So nothing changes. Now let $M=\{1,2\}$ and $p'=p|M$. Then a token $a\in M$ rings first. Let $b$ be the other token of $M$, and let $u=t_a$ and $g=t_b-t_a$. For fixed $a$ the density of $u$ and $g$ is $p_ap_b\,e^{-u-p_bg}\le p_ap_b\,e^{-u}$. Since $p'_a\ge p_a$, there are two ways to get $S_{p'}\ne S_p$. Either $p'$ swaps, but $3$ rings between $a$ and $b$. Then $u\ge\kappa g$, and given $u$ and $g$ token $3$ rings there with probability $1-e^{-p_3g}\le p_3g$. So this has probability at most $p_ap_bp_3\int_0^\infty g\,e^{-\kappa g}\,dg=p_ap_bp_3/\kappa^2$. Or $3$ rings after $b$, and only $p$ swaps. Then $u$ lies between $(\kappa+p_a)g$ and $(\kappa+p'_a)g$. This interval has the length $(p'_a-p_a)g=p'_ap_3\,g$, so this has probability at most $p'_a\,p_ap_bp_3/\kappa^2$. As $p'_1+p'_2=1$, both cases for $a=1$ and $a=2$ together have probability at most $3p_1p_2p_3/\kappa^2\le1/(9\kappa^2)\le12w^2$.

\emph{Distance.} Let $p$ give the tokens $1,2,3$ the probabilities $1-c$, $c$, $0$. The number $V=E_2/(E_1+E_2)$ is uniform on $[0,1]$, and $t_2-t_1=(E_1+E_2)(V-c)/(c(1-c))$. So $2$ rings first if $V<c$. As $p_1t_1+p_2t_2=E_1+E_2$, the law swaps if $(1+\kappa)|t_2-t_1|\le E_1+E_2$, that is, if $|V-c|\le\beta(c):=c(1-c)/(1+\kappa)$. So the answer is $2$ if $V<c-\beta(c)$ or $c\le V\le c+\beta(c)$, and $1$ otherwise. Now let $p$ have $c=\frac12$ and $q$ have $c=\frac12+w$. As $(1+\kappa)w=w+\frac1{10}\le\frac14-w^2$, we have $w\le\beta(\frac12+w)\le\beta(\frac12)\le\beta(\frac12+w)+w$. So, up to probability zero, $S_p=2$ and $S_q=1$ exactly if $\frac12\le V<\frac12+w$. This has probability $w$, and for Gumbel-max it has probability $0$. Both joint laws live on the tokens $1$ and $2$ and have the same marginals. So all four entries differ by $w$, and the distance is $2w$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:g-agree}]
Two Gumbel-max samplers always agree if $q=p$. So $S_p=S'_p$ almost surely for every $p$. Let $0<p_i<1$ and $0<\varepsilon\le\min(\tau,p_i)$. Lower token $i$ in $p$: let $q_i=p_i-\varepsilon$, and multiply all other probabilities by one factor. The distance between $p$ and $q$ is $\varepsilon$. Only $i$ loses odds. So by stability, if Gumbel-max draws $j\ne i$ from $p$, then it draws $j$ from $q$, and if it draws $i$ from $q$, then it draws $i$ from $p$. So it agrees with probability $(1-p_i)+(p_i-\varepsilon)=1-\varepsilon$. No two draws from $p$ and $q$ agree more often. So $\Pr(S_p=S_q)=1-\varepsilon=\sum_a\min(p_a,q_a)$, too. But $\Pr(S_p=S_q=a)\le\min(p_a,q_a)$ for every $a$, so all these are equalities. For $j\ne i$ this says $\Pr(S_p=S_q=j)=p_j$. Hence $S_p=j\ne i$ implies $S_q=j$ almost surely. Repeat this in steps of size at most $\tau$ until token $i$ has probability $0$. Then the law has become $p|A\setminus\{i\}$, and almost surely $S_{p|A\setminus\{i\}}=S_p$ if $S_p\ne i$. For a set $M$ with $p(M)>0$ remove the tokens outside $M$ one after another. This is removal, and Theorem~\ref{thm:pairing}(a) applies.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:close}]
\emph{Keep or redraw.} For $\theta>0$ let $M_\theta=\{c:q_c>0,\ p_c\le\theta q_c\}$ and $\Lambda(\theta)=\sum_c\max(p_c,\theta q_c)$. Let $I$ have the law $p$, and let $\Theta>0$ be independent of $I$ with $\Pr(\Theta>\theta)=1/\Lambda(\theta)$. If $I\in M_\Theta$ let $J=I$. Otherwise draw $J$ from $q|M_\Theta$. We claim that $(I,J)$ has the law of $(S_p,S_q)$. Gumbel-max picks the token with the smallest $E_c/p_c$. Let $a\ne b$. Then $S_p=a$ and $S_q=b$ if $E_a=xp_a$, $E_b=yq_b$ and $E_c\ge\max(xp_c,yq_c)$ for all $c$. With $y=\theta x$ this has the probability
\[
p_a\,q_b\int\!\int_0^\infty x\,e^{-x\Lambda(\theta)}\,dx\,d\theta=p_a\,q_b\int\frac{d\theta}{\Lambda(\theta)^2},
\]
where $\theta$ runs over the numbers with $b\in M_\theta$ and $a\notin M_\theta$. The slope of $\Lambda$ at $\theta$ is $q(M_\theta)$. So $\Theta$ has the density $q(M_\theta)/\Lambda(\theta)^2$, and $(I,J)=(a,b)$ has the same probability. The first tokens have the law $p$, so the cases $a=b$ agree, too.

\emph{If.} Let $\rho$ satisfy the inequality for all $a,b,c$. Fix $\Theta$, and let $M=M_\Theta$ and $\gamma=1-p(M)$. Ignore terms with zero coefficients, assigning any dummy draw when a conditioning set has probability zero. Let $X$ and $X'$ have the law $p|M$, let $Y$ have the law $p$ conditioned on the other tokens, and let $Z$ have the law $q|M$, all independent. The replay has the mean $\gamma\,\E\,\rho(Y,Z)$. To construct an independent rerun, use the same threshold but start the recipe for $J$ with an independent copy of $I$ and fresh auxiliary randomness. This output is independent of $I$ and has law $q$ after averaging over $\Theta$. Given $\Theta$ its law is a mixture with weights $1-\gamma$ and $\gamma$ of $p|M$ and $q|M$. Thus the conditional rerun mean is
\[
(1-\gamma)^2\,\E\,\rho(X,X')+\gamma(1-\gamma)\,\E\bigl(\rho(Y,X)+\rho(X,Z)\bigr)+\gamma^2\,\E\,\rho(Y,Z).
\]
The first term is not negative, because $\rho(a,b)+\rho(b,a)\ge\rho(a,a)=0$. The second is at least $\gamma(1-\gamma)\,\E\,\rho(Y,Z)$. So the sum is at least $\gamma\,\E\,\rho(Y,Z)$. Average over $\Theta$.

\emph{Only if.} For $a\ne b$ let $p=q$ be $\frac12$ on $a$ and on $b$. The replay repeats the run, so $0\le\frac14(\rho(a,b)+\rho(b,a))$. For three different tokens let $p$ be $\frac12$ on $a$ and $b$, and $q$ be $\frac12$ on $b$ and $c$. Gumbel-max then looks at which of three equal clocks rings first. So $(S_p,S_q)$ is $(a,c)$ or $(b,b)$ with probability $\frac13$ each, and $(a,b)$ or $(b,c)$ with probability $\frac16$ each. The right side minus the left side is $\frac1{12}\bigl(\rho(a,b)+\rho(b,c)-\rho(a,c)\bigr)$. If two of the three tokens are equal, the inequality is trivial or that of the first case.

\emph{Several steps.} Put $\rho_T=\rho$, and let $\rho_{r-1}(a,b)$ be the mean of $\rho_r(S_p,S_q)$, where $p$ and $q$ are the laws of token $r$ after the last tokens $a$ and $b$. One noise can answer after three tokens at once. So $\rho_{r-1}$ satisfies the inequality, and $\rho_{r-1}(a,a)=0$. Let $\bar\rho_r$ be the same numbers for independent draws, with $\bar\rho_T=\rho$. By the first part, and by induction from the end, $\rho_{r-1}(a,b)\le\sum_{i,j}p_iq_j\,\rho_r(i,j)\le\sum_{i,j}p_iq_j\,\bar\rho_r(i,j)=\bar\rho_{r-1}(a,b)$.
\end{proof}

\subsection{Which question needs what}\label{sec:practice}

Table~\ref{tab:needs} goes through the questions about a change that this paper treats.

\begin{table}[!ht]
\centering\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.345\textwidth}>{\raggedright\arraybackslash}p{0.595\textwidth}}
\toprule
Question about a change at step $t$ & What the probabilities say\\
\midrule
How far did success move at step $t$? & Exactly: $V(s_{\le t})-V(s_{<t})$.\\
\addlinespace[2pt]
Does the change help on average? & Exactly, for every sampler.\\
\addlinespace[2pt]
Was the run lost at step $t$? & Exactly: $V(s_{<t})>0$ and $V(s_{\le t})=0$.\\
\addlinespace[2pt]
Would the change have saved this run? & Settled if reruns after it always or never succeed. Otherwise a chance in $[L(h),H(h)]$ (Theorem~\ref{thm:step}), usually a wide interval (Theorem~\ref{thm:wide}).\\
\addlinespace[2pt]
Is it more to blame than another change? & Settled if one interval lies above the other. Unless the later tokens of the run were nearly certain, the rerun rates have to be far apart for this (Corollary~\ref{cor:gap}).\\
\addlinespace[2pt]
How many failed runs would it have saved? & A range. One recursion finds it for up to four later steps, and for any number if the chances are ordered (Theorem~\ref{thm:ordered}). It nearly finds it if single tokens are unlikely and only their kind matters (Theorem~\ref{thm:often}). In general, from five steps on this is NP-hard (Theorem~\ref{thm:hard}).\\
\addlinespace[2pt]
Is $t$ the earliest step whose correction saves the run? & A range. With one earlier correction in question, one recursion finds it if at most three steps follow that earlier step, and for any number of steps if the chances are ordered. In general, from four such steps on this is NP-hard (Theorem~\ref{thm:two}).\\
\addlinespace[2pt]
How well do the next $T$ steps go on average after the change? & Settled for long runs, if the agent can always get back to one state. Except on rare runs, the answer is the average of an endless run up to an error of order $1/\sqrt T$, for every sampler (Proposition~\ref{prop:average}).\\
\midrule
The same questions, with one sampler that is stable on all laws & All chances are functions of the kernel, because the sampler is Gumbel-max (Theorem~\ref{thm:pairing}).\\
\addlinespace[2pt]
The same, with the noise lost, if the sampler can be called & All can be estimated as closely as we like. One copy of the lost noise costs $\sum_{r>t}1/\alpha_r$ draws on average (Theorem~\ref{thm:revive}).\\
\addlinespace[2pt]
The same, with the noise stored & All answered by one replay for each run and change, if the replay is exact. If the engine errs with probability $\varepsilon_r$ at step $r$, a replay is wrong with probability at most $\sum_{r>t}\varepsilon_r/\alpha_r$ (Proposition~\ref{prop:inexact}).\\
\bottomrule
\end{tabular}
\caption{What the next-token probabilities settle about a change, and what else is needed.}
\label{tab:needs}
\end{table}

\subsection{What independence buys}\label{app:linked}

For the numerical replay questions we have assumed independent noises at different steps. The next test of observed behavior is weaker. It includes ordinary runs and runs on which some tokens are overwritten. It tests a single chain of histories. It says nothing about two different courses of events on the same noise.

\begin{proposition}[Linked noises]\label{prop:linked}
Allow dependence among steps. Suppose only that runs look right, also when tokens are overwritten: whenever $h_1,\dots,h_T$ are histories of the lengths $0,\dots,T-1$ and each is a beginning of the next, the answers $f(h_r,U_r)$ are independent with the laws $K(\cdot\mid h_r)$. Let outcomes be $0$ and $1$, and let there be a later step. With $V$ and $V'$ as in Appendix~\ref{sec:many}, the values of $R$ that occur are exactly those between $\max(0,V'-V)$ and $\min(1-V,V')$. Those of the blame $b_t(a)$ are those between $\max(0,1-(1-V')/\Pi)$ and $\min(1,V'/\Pi)$.
\end{proposition}
The second pair of bounds is that of Corollary~\ref{cor:quick}. So the better interval of Theorem~\ref{thm:step} is what the independence of the steps buys.

For example, let two later steps be left. Without the change, the first is a fair bit that decides, and the second has only one possible token. With the change, both are fair bits, and the second one decides. If the steps are independent, every failed run has the blame $\frac12$, for every sampler. Now let $x$ and $x'$ be two independent fair bits, which the first step gives without and with the change. After the changed history that shows the bit $b$, let the second step give $x\dd x'\dd b$. This is still a fair bit, and it is independent of $x$ and of $x'$. But the replay has $b=x'$, so its second step gives $x$, and it fails whenever the run failed. Every failed run has the blame $0$. If the second step gives the opposite bit, every failed run has the blame $1$. The method of Theorem~\ref{thm:revive} returns $\frac12$ in both cases, because it draws the steps one by one. With stored noise the population comparison in Appendix~\ref{sec:revive} detects this link. The inability to test independence between two different courses of events with ordinary single-path experiments is familiar in statistics \cite{robinsrichardson2011,andrewsdidelez2021}.

\begin{proof}[Proof of Proposition~\ref{prop:linked}]
By assumption, the later tokens of the run, and those of the replay, have the laws given by $K$. So $R$ is the chance that one event fails and another holds, and these have the probabilities $V$ and $V'$. This gives the bounds for $R$. Given $s_{\le t}$, the later tokens of the run have probability $\Pi$. So given the run, every continuation of the replay has at most $1/\Pi$ times its probability under $K$, and the bounds for the blame follow.

\emph{All values occur.} Let the noises up to step $t$ be independent of each other and of the later ones. Take any joint law of two continuations, one with the law of the later tokens after $s_{\le t}$ and one with the law after $s_{<t}a$. Draw one pair of continuations from it, and for every history $h$ of length at least $t$ a spare token from $K(\cdot\mid h)$, all independent. Let the noise of every later step consist of all these draws. After $s_{\le t}$ and a beginning of the first continuation, the sampler gives the next token of this continuation. It treats $s_{<t}a$ and the second continuation in the same way. After any other history it gives the spare token.

Take histories $h_{t+1},\dots,h_T$ of the lengths $t,\dots,T-1$, each a beginning of the next. If they continue neither $s_{\le t}$ nor $s_{<t}a$, all answers are spare tokens. Otherwise only one of the two continuations matters. The answers to $h_{t+1},\dots,h_{r-1}$ show whether it begins as $h_r$ says. If it does, its next token has the law $K(\cdot\mid h_r)$. If not, the answer is a spare token with this law. So the answers are as required.

The joint law of the two continuations was arbitrary. So the two outcomes can have every joint law with the means $V$ and $V'$, and $R$ takes every value between its bounds. Given that the first continuation is that of the run, the second can have every law that is at most $1/\Pi$ times its own. By~\eqref{eq:tail} this gives all values of the blame.
\end{proof}

\paragraph{Limits.} The sharp numerical bounds concern exact probabilities and require restoring all sources of randomness. The stepwise calculations assume independent noises unless we explicitly allow links, as in Proposition~\ref{prop:linked} and Appendix~\ref{app:linked-tests}. They say what follows from the kernel alone. If something is known about the sampler, the range is smaller, and for a fully known sampler every blame can be computed. If agents see only a part of the history, the bounds stay valid, but the interval of Theorem~\ref{thm:step} can be too wide. For example, let one agent flip a fair coin after the change, and let a second agent, who does not see it, flip another. Success means that the coins agree. In the run the first agent had no choice, and the token of the second had probability $\frac12$. The interval is $[0,1]$. But the first coin is fair and independent of the second, also given the run, so the blame is $\frac12$. This is the diamond of Zhou and Sun \cite[Section 4.2]{zhousun2026}. Their Proposition 2 characterizes the interval for restricted views. Their Theorem 4 and Propositions 3 and 4 also address estimated probabilities for numerical attribution over a fixed list of histories. These bounds and the exact support requirement for the yes or no verdicts answer different questions.

%% file: other.tex
\section{Alternative tests and scores}\label{sec:existing}

For the same lamp we can now compare tests with very different semantics. The last column of Table~\ref{tab:verdicts} says which verdict remains when more and more variables are added. The context stays the same.

By Theorems~\ref{thm:single} and~\ref{thm:lamp}, every definition that goes beyond but-for gives something up. Table~\ref{tab:verdicts} shows what existing definitions say about the two switches.

\begin{table}[!ht]
\centering\small
\begin{tabular}{@{}lccccccl@{}}
\toprule
& \multicolumn{2}{c}{first} & \multicolumn{2}{c}{second} & \multicolumn{2}{c}{full log} & final verdict if $x$ alone\\
Definition & $A$ & $B$ & $A$ & $B$ & $A$ & $B$ & could not have changed $y$\\
\midrule
But-for test & no & no & no & no & no & no & no\\
Halpern--Pearl, all three versions & yes & no & no & yes & yes & yes & yes\\
NESS test & yes & no & no & yes & yes & yes & yes\\
Beckers and Vennekens 2017 & no & no & no & no & no & no & no\\
Degree of responsibility & $1/2$ & $0$ & $0$ & $1/2$ & $1/2$ & $1/2$ & $1/2$\\
Counterfactual NESS \cite{beckers21ness} & yes & no & no & yes & yes & yes & none\\
Active routes \cite{hitchcock01} & yes & no & no & yes & yes & yes & none\\
Gallow 2021 & yes & no & no & yes & yes & yes & none\\
Productive, printed C2(b) \cite{lee26} & yes & no & no & yes & no & no & none\\
Productive, algorithms \cite{lee26} & yes & no & no & yes & yes & yes & none\\
Declared causes (Appendix~\ref{sec:declare}) & yes & no & no & yes & no & no & see Theorem~\ref{thm:final}(d)\\
\bottomrule
\end{tabular}
\caption{Verdicts on ``this switch alone is a cause of the light'' in the first description, in the second one and in the full log. All rows are proved in Lean. In Gallow's theory, $1$ is more deviant than $0$. For productive actual causation see Appendix~\ref{sec:productive}. The last column is about any $x$ before $y$, both with at least two values, in models with finitely many variables. The entry ``none'' means that both verdicts remain possible in further refinements. For counterfactual NESS, active routes and Gallow's theory this is Proposition~\ref{prop:unsettled}.}
\label{tab:verdicts}
\end{table}

\paragraph{Halpern--Pearl definitions.} All three versions blame a switch. They also spare bystanders: if a witness for a group works with $x$ in it, and $x$ never affects $y$, the same witness works without $x$, so $x$ is never in a minimal cause. So they are unstable. For all three versions, Halpern gave refinements along which the verdict that $x$ belongs to a cause alternates forever \cite[Theorem~4.4.1]{halpern16}. For the 2005 version this is already in \cite[Theorem~6.1]{halpern16stab}. Under the modified definition, the verdict that $x$ alone is a cause changes at most once.

\paragraph{The NESS test.} Wright's test asks whether an event was a necessary element of a set of conditions that was sufficient for the outcome \cite{wright85}. We use the structural form of \cite{beckers21ness}. Weslake had it in 2013 under the name ``strand'' \cite[pp.~22--23]{weslake13}, and Beckers and Vennekens in 2017 under the name ``actual contributing cause'' \cite[Definitions~4 and~5]{beckersvennekens17}. It depends only on the functions in the equations. The first structural form is due to Baldwin and Neufeld \cite[Section~6]{baldwinneufeld04}. It follows one route from $x$ to $y$ through equations written as disjunctions of terms, and it can give different verdicts for two ways of writing the same functions \cite[Section~7.3]{baldwinneufeld04}. In another form by Halpern \cite[Definition~5.2]{halpern08}, the set has to be sufficient in every context, and a but-for cause need not be a NESS cause. A set of variables before $v$ \emph{suffices} for $v$ if the equation of $v$ gives $a_v$ whenever the members of the set have their actual values, whatever the other variables are. A \emph{direct NESS cause} of $v$ is a member of a set that suffices for $v$ and does not suffice without it. A \emph{NESS cause} of $y$ is a variable from which a chain of direct NESS causes leads to $y$. Which verdicts are possible?

\begin{theorem}[The range of the NESS test]\label{thm:ness}
Let $M$ have finitely many variables with at least two values each. For every context $u$ and every variable $y$ choose a set $\mathcal C_{u,y}$ of variables before $y$. Some refinement with finitely many variables has, for all $u$ and $y$ at once, exactly the members of $\mathcal C_{u,y}$ as the old NESS causes of $y$, if and only if
\begin{enumerate}
\item[\textup{(P)}] every group of variables before $y$ that passes for $y$ in $M$ has a member in $\mathcal C_{u,y}$, and
\item[\textup{(T)}] if $z\in\mathcal C_{u,y}$, then $\mathcal C_{u,z}\subseteq\mathcal C_{u,y}$.
\end{enumerate}
One added variable for each old one is enough.
\end{theorem}

The proof is in Appendix~\ref{app:ness}. Condition (P) is the one of Theorem~\ref{thm:range3}. So the only difference to the Halpern--Pearl range is (T): causes of causes are causes. It decides who can be cleared. For a group $X$ let $X^+$ be the smallest set with this property: if the members of $X$ and of $X^+$ before $y$ together pass for $y$, then $y$ is in $X^+$.

\begin{corollary}[Who can be cleared under NESS]\label{cor:ness}
Some refinement of $M$ with finitely many variables has no member of $X$ as a NESS cause of $y$ if and only if $y\notin X^+$.
\end{corollary}

For example, take the boulder of Appendix~\ref{sec:ignore}, with $F=1$, $D=F$ and $L=\lnot F\lor D$. The fall $F$ does not pass for the survival $L$, and no Halpern--Pearl version blames it. But it passes for the ducking $D$, and $D$ passes for $L$. So $D$ and $L$ are in $\{F\}^+$. Under NESS the falling boulder is a cause of the hiker's survival, and no added detail can take this verdict back.

The word ``finitely'' is needed. Refine $y=x$ with $x=0$ by infinitely many copies of $x$, and let $y$ be $0$ exactly if infinitely many copies are $0$. A set of copies suffices for $y$ exactly if it is infinite, so none of its members is ever necessary, and the but-for cause $x$ is no NESS cause of $y$.

\paragraph{Beckers and Vennekens, and degrees of responsibility.} Beckers and Vennekens \cite{beckersvennekens17} call $x$ a cause of $y$ if it is a NESS cause of $y$ and some other value $x'$ has this property: once $x$ is set to $x'$, either $y$ has another value, or $x=x'$ is no NESS cause of $y$. This is the form in \cite[Definition~7]{beckers21ness}. The definition does not blame Suzy in Example~\ref{ex:rock}. It blames each switch in the original model of the lamp and neither in the two descriptions, so its verdicts change as well. The authors call this definition too simple, because it does not treat late preemption \cite[p.~21]{beckersvennekens17}. In their timed account \cite[Example~3 and Definitions~7 and~17]{beckersvennekens18}, Suzy's throw counts as a cause. The degree of responsibility \cite[Definition~2.2]{alechina17} is a number. For the modified definition it is $1/k$. Here $k$ is the least number of variables that have to be set, to new or to their actual values, so that the members of some cause that contains $x$ change $y$. It is $0$ if $x$ belongs to no cause. The copied model of Theorem~\ref{thm:oneway} settles all these definitions at once.

\begin{proposition}[Settled verdicts]\label{prop:settled}
Let $M$ have finitely many variables with at least two values each, and let $x$ be before $y$. In the copied model of $M$, and in every refinement of it with finitely many variables, the following holds.
\begin{enumerate}[label=(\alph*)]
\item $x$ is a cause of $y$ in all three Halpern--Pearl versions, and a NESS cause.
\item Under the definition of Beckers and Vennekens, $x$ is a cause of $y$ if and only if $x$ alone could have changed $y$.
\item The degree of responsibility of $x$ is $1$ if $x$ alone could have changed $y$, and $1/2$ otherwise.
\end{enumerate}
\end{proposition}

By Theorem~\ref{thm:response}, these verdicts cannot settle in any other way while $x$ stays before $y$. The proof is in Appendix~\ref{app:other-proofs}.

Other definitions never settle, unless $x$ alone could have changed $y$, and active routes not even then. Hitchcock's \emph{active routes} \cite[pp.~286--287]{hitchcock01} follow one directed path from $x$ to $y$. All variables that lie on other paths from $x$ to $y$, and not on this one, are held at their actual values, and then a change of $x$ has to change $y$. \emph{Counterfactual NESS} \cite[Definition~9]{beckers21ness} asks for a chain of direct NESS causes from $x$ to $y$ and for a value $x'$ that would not have done the same: once $x$ is set to $x'$, no chain whose inner variables all belong to the first one makes $x=x'$ a NESS cause of $y=a_y$. \emph{Gallow's theory} of 2021 traces contrasts along a network of paths \cite[pp.~77, 87--88]{gallow21}. We state it in the proof.

\begin{proposition}[Three definitions that never settle]\label{prop:unsettled}
Let $M$ have finitely many variables with at least two values each, and let $y$ be one of them.
\begin{enumerate}[label=(\alph*)]
\item \emph{Active routes.} One added variable makes every variable before $y$ a cause of $y$. Two added variables can instead clear all of them, even those that alone could have changed $y$.
\item \emph{Counterfactual NESS.} Two added variables make every variable before $y$ a cause of $y$. One added variable can instead leave exactly those that alone could have changed $y$.
\item \emph{Gallow 2021.} In one refinement, the deviance of added values decides. One choice makes every variable before $y$ a cause of $y$. Another leaves exactly those that alone could have changed $y$.
\end{enumerate}
\end{proposition}

So if $x$ alone could not have changed $y$, all three definitions can say yes and no again in further refinements, whatever they say now. The proof is in Appendix~\ref{app:other-proofs}, too. Gallow also describes a narrower notion, in which the values of $x$ and $y$ have to be more deviant than their contrasts \cite[p.~83]{gallow21}. For it, the first choice works if $x$ and $y$ each have a value that is less deviant than the actual one. One added variable that lists all earlier values is then enough, whatever counts as deviant for it. Otherwise the answer is no in every refinement. The second choice still leaves only variables that alone could have changed $y$.

\paragraph{When the actual values of new variables have prescribed grades.}
Keep Gallow's wide definition, fix the context and keep the comparisons of deviance for the old variables. Take $x\ne y$ and only models with finitely many variables. We call an added variable \emph{at rest} if its actual value is less deviant than every other value, and \emph{remarkable} if it is more deviant than every other value. For example, a log that records only alarms that went off might add only remarkable values. In each case we ask whether the original verdict stays the same in every allowed refinement.

To test the first rule, use any recursive presentation of the old intervention table. That is, keep just the old variables and reproduce $M_u[d]$ for every $u,d$. The ranks can change. Look for an assignment $s$ in such a presentation with $s_y\ne a_y$. At each $i\ne x$ whose equation gives a value different from $s_i$ on this assignment, require both of the following.
\begin{enumerate}[label=(\roman*)]
\item $a_i$ is more deviant than $s_i$.
\item Some earlier variable $j$, possibly $x$, changes to a less deviant value, so $s_j\ne a_j$ and $a_j$ is more deviant than $s_j$.
\end{enumerate}
Call such a presentation and assignment a \emph{witness}.

\begin{proposition}[Added variables at rest]\label{prop:gallow-rest}
A yes is possible exactly when there is a witness. A no is possible exactly when $x$ alone could not have changed $y$. Thus the verdict is final exactly when $x$ alone could have changed $y$ or there is no witness.
\end{proposition}

For the other rule we can join interventions. Write $(i,v)\leadsto(j,w)$ for $i\ne j$ if setting $i$ to $v$, with some other variables held at their actual values, gives $j$ the value $w\ne a_j$, and every variable that changes takes a less deviant value. In a chain the value produced by each intervention must be the one set by the next.

\begin{proposition}[Remarkable additions]\label{prop:gallow-remarkable}
\begin{enumerate}[label=(\alph*)]
\item A nonempty chain from $(x,v)$ to $(y,w)$ for any $v,w$ makes $x$ a cause of $y$ in every refinement with only remarkable additions.
\item Suppose $x$ comes before $y$ and both have at least two values. Suppose at most one old variable lies strictly between $x$ and $y$ on any directed path, counting all paths together. If there is such a variable, let its actual value be more deviant than every alternative. Then the verdict is final under remarkable additions exactly when the original verdict is yes.
\item Keep the order and value assumptions on $x,y$ in (b). The same conclusion holds with any number of paths of any length from $x$ to $y$, provided there is no direct arrow $x\to y$ and no two paths share an internal variable. Every internal variable must have an actual value more deviant than every alternative.
\end{enumerate}
\end{proposition}

For example, let $X=1$, $Z=X$ and $Y=\lnot X\lor Z$, with $1$ more deviant than $0$. Setting $X$ to $0$ leaves $Y=1$ even if $Z$ is held. Yet $(X,0)\leadsto(Z,0)\leadsto(Y,0)$. The second intervention starts again from the actual state, so $X=1$. Both proofs are in Appendix~\ref{app:other-proofs}.

\paragraph{Graded scores.} Numbers are no way out. The earlier degree of Chockler and Halpern \cite{chocklerhalpern04} is $1/(k+1)$, where $k$ is the least number of other variables that must be changed before $y$ depends on $x$, and $0$ if $x$ is no cause. If $x$ does not pass alone, one added variable can make this degree $1$, and a different one can make it $0$ instead, by Theorem~\ref{thm:older}. Burnat \cite{burnat26} gives examples in which one added variable raises it from $0$ to $1/2$. Other scores average over what is held \cite{urbaniak26}. For example, draw how many of the variables other than $x$ and $y$ are held, each number with the same chance, and then draw which ones. Hold them at their actual values and give $x$ another value. The score of $x$ is the chance that $y$ changes. For the lamp with the idle switch $Z$ and $H=\lnot Z$ from Appendix~\ref{sec:range}, the score of $Z$ is $1/2$, because $H$ is held in half of the cases. The scores of $A$ and $B$ are $0$. Now replace $H$ by $k$ copies, and let the lamp need $Z$ or all of them. Holding any one copy is then enough, and the score of $Z$ is $k/(k+1)$.

\paragraph{Normality.} Halpern also uses an ordering that says which states are normal. Suppose that new variables leave the ordering of the old states as it was, and that states count as abnormal if they violate the equations of new variables. Then no verdict changes under the modified definition, for groups too \cite[Theorem~4.4.4]{halpern16}. Under the 2005 version, a single variable that is not a cause does not become one \cite[Corollary~6.4]{halpern16stab}. He calls the second assumption ``clearly quite a strong one'' \cite[p.~97]{halpern16stab}. It is a decision, made in advance, about which variables may be held, and it makes the verdict depend on what was noticed first. Start with the first description, add $H_2$ and $H_3$, and let only these two be bound to their equations. In the full log, $A$ is then a cause under the modified definition, by holding $H_1=0$, and $B$ is not. Start with the second description, and for the same full log it is the other way round.

\paragraph{Gallow's model-invariant theory} \cite{gallow21} follows a change arrow by arrow. Each variable is recomputed with some inputs changed and the others at their actual values. The theory still never blames a bystander on its own (Proposition~\ref{prop:arrows} in Appendix~\ref{app:stability-proofs}).\footnote{It can blame one as part of a group. Let $A=X\land\lnot J$ and $Y=A\land J$, with $X=0$ and $J=1$. Then $X$ is a bystander for $Y$. If $0$ is the deviant value of $X$ and $Y$, and $1$ that of $J$, then $X$ and $J$ jointly cause $Y=0$ in his theory.} So its verdicts cannot agree in all models with the same interventions, and Gallow does not claim that they do. He considers the projection in Figure~\ref{fig:rock}, for a case of the same form, and rejects it as incorrect \cite[p.~57]{gallow21}. All its predictions are true, he says, but it treats the throw and the bottle as causally independent. Theorem~\ref{thm:single} shows that he has no choice. Whether a model is correct must then depend on more than what it predicts about interventions on its variables.

\subsection{Productive actual causation}\label{sec:productive}

Lee and Bareinboim \cite[Proposition~B.2]{lee26} prove that a no persists in a particular case. The candidate has two values and acts directly on the outcome in both models. In the old model its other value would give the same outcome and pass their dependence test C1. Their Appendix~F leaves open what an arbitrary conservative extension can do. Proposition~\ref{prop:lee} gives the answer. No verdict is final, not even for a step that alone would have saved the run.

\begin{proposition}[Two added variables are necessary and sufficient]\label{prop:lee}
Take a model with finitely many variables, a context and an outcome $y$ with at least two values.
\begin{enumerate}[label=(\alph*)]
\item Two new variables suffice to clear every variable of the model before $y$ at once under productive actual causation.
\item For a given $x$ before $y$ with at least two values, at most two new variables suffice to make $x$ a productive actual cause of the value of $y$.
\end{enumerate}
In either direction one new variable can be insufficient, even for a single verdict. Consequently no such verdict is final, and one can make it alternate any number of times.
\end{proposition}

Here are the clauses we use \cite[Definition~3.3]{lee26}. Write $a$ for the actual values. A cause $x=a_x$ of $y=a_y$ must admit another value $x'$ and a setting $w$ of other variables $W$ excluding $x,y$. Each member of $W$ must keep its actual value when $x$ alone is set to $x'$.
\begin{enumerate}[label=C\arabic*.,leftmargin=2.4em]
\item Setting $x$ to $x'$ and $W$ to $w$ changes $y$. No proper subset of $\{x\}\cup W$ does so at any settings, with $x$ still set to $x'$ if included.
\item For some directed path from $x$ to $y$, every intermediate variable is outside $W$, changes under the setting, and is itself a cause of $y=a_y$.
\item In the model with $x$ fixed at $x'$, it is not true that $y$ still has the value $a_y$ and that $x=x'$ meets C1 and C2 for $y=a_y$.
\end{enumerate}
The printed C2(b) requires each intermediate to use its induced alternative and the same $W,w$. Algorithms~1 and~2 let it have its own witness. For instance, take the captain in Example~C.1 of \cite{lee26}. The algorithms call him a cause, and so does the report itself. The printed test does not. Table~\ref{tab:verdicts} separates the readings. The proposition holds for both.

\begin{proof}
Let $f$ stand for the value returned by the old equation of $y$ on its current inputs, and put $d=a_y$. Insert all new variables immediately before $y$.

\emph{Clearing.} Put $T=f$ and $U=*$ if $T=f$, with $U=f$ otherwise. Put $y=T$ if $U=*$, with $y=U$ otherwise. Here $*$ is a fresh symbol. On every old intervention with $y$ free, $y=f$. This proves refinement in every context.

Every path from an old variable to $y$ now ends through $T$ or $U$. No alternative for $T$ can pass C1. Changing $T$ alone moves $U$, so $U$ cannot be held, and with $U$ free the outcome is $f$ whatever $T$ is. Any successful witness would work without $T$. Nor can a path end through a changed, free $U$ in a minimal witness for an old variable. A change of $U$ requires $T$ to be held unequal to $f$. Dropping $T$ still gives $y=f$, contrary to C1.

\emph{Blaming.} If $x'$ alone changes $y$, a direct arrow suffices. When needed, add a root $R=0$ and let $y=d$ if $R=1$ and $x=x'$, with $y=f$ otherwise. This creates a direct arrow. Take the inputs of $y$ produced by $x'$ alone, where $f\ne d$, and put $x$ back to $a_x$. If $f$ is now $d$, then $y$ reads $x$ at $R=0$. If $f$ is still not $d$, then $y$ reads $x$ at $R=1$. C1 uses the empty witness, C2 the direct path and C3 follows from the change in $y$.

Suppose now that no value of $x$ alone changes $y$. Let $a_x=c$, choose $b\ne d$ in the domain of $y$, and use two fresh symbols $*,+$. Write $T=(p,q)$ and set
\[
 T=(f,x),\qquad
 U=\begin{cases} *&p=f,\\ f&p\ne f,\end{cases}
 \qquad
 y=\begin{cases}
 p&U=*,\\
 d&U\ne *,\ q=c,\\
 b&U=+,\ q\ne c,\\
 U&U\notin\{*,+\},\ q\ne c .
 \end{cases}
\]
Again the free equations give $y=f$ on all old interventions. For any $x'\ne c$, set $x=x'$ and $U=+$. While $x$ is left alone, $q=c$ and $p=d$, so $y=d$ for every value of $U$. While $U$ is left alone, it stays at $*$ and $y=f=d$. Together the two settings give $b$. On the path $x,T,y$, $T$ moves from $(d,c)$ to $(d,x')$. Its new value passes C1 with the very same witness $U=+$, and there is a direct arrow from $T$ to $y$.

For C3 of $x$ we look at the model with $x=x'$ fixed, and for C3 of $T$ at the model with $T=(d,x')$ fixed. In both the actual pair is now $(d,x')$, so $U=+$ alone changes $y$. Hence $U$ cannot belong to a minimal joint witness for $T$ or $x$. With $U$ free, any change in $y$ gives $y=f\ne d$. In both models dropping an intervention on $T$ still gives $y=f$, since either $p=f$ or the pair returns to $(d,x')$ with $x'\ne c$. Thus $T$ fails C1. A path from $x$ ending through $U$ would require $U$ to move, hence $T$ to be held. Dropping that hold still gives $f$, as above. This rules out C1--C2 for $x$ too.

\emph{Sharpness.} First take just two binary variables $x=0$ and $y=x$. With at most one added variable, either $x$ still acts directly or its change travels through a single intermediate variable. In the latter case changing that variable to its induced value alone changes $y$, by holding and the absence of a direct arrow. The empty witness therefore works for the whole path in both readings.

For the opposite direction let $z$ take values $0,1,2$ and set
\[
 z=0,\qquad x=\mathbf 1_{\{z=2\}},\qquad
 y=\mathbf 1_{\{z=1,\ x=0\}} .
\]
The old interventions force the order $z,x,y$ in every refinement. If $x$ still acts directly, in the model with $x=1$ fixed the reverse change $x=0$ together with $z=1$ meets C1--C2. Neither intervention alone changes $y$ there. Hence C3 fails for the original $x=0$. Without a direct arrow every path must go through the single new variable, so C2 forbids using it in $W$. Also $z=1$ alone changes the original outcome, excluding $z$ from $W$ by C1. But $x=1$ alone leaves $y=0$.
\end{proof}

The construction changes which inputs the equation of $y$ reads. It can therefore remove the direct arrow required in \cite[Proposition~B.2]{lee26} and need not follow the particular sequence considered in their Corollary~B.3.

\subsection{Related work}\label{sec:related}

\paragraph{Stability under added variables.} Halpern and Hitchcock \cite{hh10} raised the question for actual causes, and their proposal is now listed among the conditions on good models \cite[Section~5.3]{sep}. Halpern \cite{halpern16stab,halpern16} introduced conservative extensions, gave the alternating examples and proved stability under assumptions about normality. Three of his results are the closest forerunners of ours that we know. First, he removed the causes under the original version that are not causes under the updated one. He added one variable for each witness and had no bound on their number \cite[Theorem~4.3 and p.~93]{halpern16stab}. By Theorem~\ref{thm:older}(b) one added variable is enough to clear any single variable that does not pass alone, and no other variable can be cleared. Second, he showed how one added variable turns a given non-cause into a cause under the 2005 version \cite[p.~94]{halpern16stab}. This is close to Theorems~\ref{thm:oneway}(b) and~\ref{thm:older}(a). Third, he proved that under the modified definition some part of every cause is a cause in the refinement \cite[Theorem~4.4.2]{halpern16}. This contains Theorem~\ref{thm:oneway}(a), and it is one half of Corollary~\ref{cor:survive}. He also asked whether added variables can always do the work of normality \cite[pp.~93--94]{halpern16stab}. They cannot: a variable that passes alone stays a cause in every refinement. For the modified definition, Bochman \cite[Example~3]{bochman18} gives an example in which an intermediate step makes the first event a cause. For the NESS relation, Weslake \cite[pp.~30--31]{weslake13} has an example. Three switches have three positions each, and a lamp is on if two of them are in the same position. If only the switches are described, no chain leads from the odd switch to the light. Now add one detector for each position, which is on if no switch is there. Then there is such a chain. Hitchcock \cite[pp.~395--398]{hitchcock09} describes how added background variables make Hall's account \cite{hall07} say yes wherever holding a variable at its actual value gives a yes. Meliou et al.\ \cite[Section~3.2]{meliou10} gave an example in which repeating a variable is enough. They propose a definition that blames input variables only. Under it, added variables can remove causes but not create them. Albantakis et al.\ \cite{albantakis19}, whose measure gives both inputs of an OR gate an actual effect, leave open under which conditions their verdicts ``generalize across possible levels of description''. By Theorem~\ref{thm:single}, no rule that spares bystanders can keep this verdict when the other input is left out. Eiter and Lukasiewicz \cite{eiter02}, extending Hopkins, identify variables that can be left out without changing a given verdict under the original definition. Beckers \cite{beckers21} defines when models with different variables are equivalent and leaves the preservation of actual causes to future work.

\paragraph{The conflict.} Clarke's argument \cite{clarke23} is the closest to Appendices~\ref{sec:unique} and~\ref{sec:lamp}. In one of his cases, a mint triggers both a threat to the outcome and its antidote. In the other, a pill preempts a second pill. The model of a third case refines the models of both. In his informal survey, people judge the mint not to be a cause in the first case and the pill to be a cause in the second. So a theory that agrees with both judgments must reverse one of them when variables are added. The modified definition escapes this argument, because it says yes in all three models. It does not escape Theorems~\ref{thm:single} and~\ref{thm:lamp}. Clarke argues for preserving verdicts when variables are added \cite[p.~1075]{clarke23} and asks which facts about the additions matter \cite[p.~1089]{clarke23}. He leaves the classification of stable rules open. The algorithms in \cite{lee26} agree with the two judgments and say yes in the third case. The printed C2(b) gives three negative answers. Gallow \cite[pp.~68--69]{gallow21} notes that theories which find a cause by holding a backup variable fixed cannot meet even his more modest demands. G\"ossler, Sokolsky and Stefani \cite{gossler17} require that causes in an abstract model remain causes in a refinement, and the converse. For single variables, Theorem~\ref{thm:single} shows that the converse, together with sparing bystanders, leaves nothing beyond but-for. Dyrkolbotn \cite{dyrkolbotn17} singles out but-for in a different way, as the smallest theory in a class defined by similarity between situations. G\"ossler and Stefani \cite[Theorem~3]{gossler20} give conditions under which refining the behavioural model of a component-based system preserves necessary causes. Beckers and Halpern \cite{beckers19} study when one causal model abstracts another. There, a group of new variables can take the place of an old one and determine its value. Kerkhove, Alechina and Dastani \cite[Theorem~16]{kerkhove26} show that causes under the modified definition persist in this setting: if a group is a cause in the abstract model, some part of its detailed counterpart is a cause in the detailed one, provided that every intervention on the detailed model is allowed. By Theorem~\ref{thm:older}(b), this fails for the two older versions. Theorem~\ref{thm:free} stays true in this setting if both models only have to agree whenever whole groups are set. Say that a group passes if some setting of all its counterparts, with other variables held at their actual values, changes the old value of $y$. Then a group that passes in the abstract model also passes in the detailed one, because all counterparts of a variable can be held together. And every family of groups that Theorem~\ref{thm:free} allows already occurs in a refinement.

\paragraph{Relativity to a model.} Hu \cite{hu25} observes that virtually all model-based theories give different verdicts for different models of the same case, and examines the search for conditions that rule models out. For one story she gives four models that make only true predictions and realize all four verdict patterns on two candidates under a definition of Hitchcock \cite[Sections~3.1 and~4]{hu25}. Two are the descriptions of the lamp, one of them with the two values of its added variable exchanged. Her argument about free choice of intermediate variables applies by Theorem~\ref{thm:single} to every rule that spares bystanders and goes beyond but-for. But-for itself is stable.

Hu \cite[Section~5]{hu25} allows a direct arrow beside an indirect path only when two separate processes are at work. This excludes both lamp descriptions and the standard model of Suzy and Billy. It admits the backup $S=1$, $B=\lnot S$, $Y=S\lor B$ and its projection to $S,Y$. Every rule that spares bystanders and blames $S$ in the first must change its verdict, so this condition alone leaves the problem open.

Other conditions come from Hitchcock \cite{hitchcock01}, Blanchard and Schaffer \cite{blanchard17}, Gallow \cite{gallow21,gallow22} and McDonald \cite{mcdonald25a}. Blanchard and Schaffer \cite[p.~183]{blanchard17} treat stability under added variables as a heuristic. Made mandatory and applied to the modified definition, it would allow only models in which every earlier variable is a cause of every later one, assuming each has at least two values. Indeed Theorem~\ref{thm:oneway} supplies the positive verdicts. For Hitchcock's active routes it would allow no model at all in which one variable is before another one, by Proposition~\ref{prop:unsettled}(a). Xiao and Xiong \cite[Definition~13]{xiao26} further require the counterfactual world to be available. Odenwald \cite[Sections~3 and~4]{odenwald26} provides a collection of fixed scenarios for comparing actual-cause tests. Here we vary the description while preserving the old interventions. McDonald \cite{mcdonald25b} concludes that actual causation holds only relative to a background of possibilities. She also notes that a model with all possibilities would make almost every earlier event a direct cause of every later one \cite[pp.~17--18]{mcdonald25b}. There new values do what new variables do in Theorem~\ref{thm:oneway}(b). Our results say how much work such conditions have to do. In a study of faults in quantum circuits, Jin and Cha \cite[Section~3.2]{jincha26} note that splitting one rotation into two halves ``leaves the circuit's channel unchanged but changes which interventions exist, so one cause can become two or none''.

\paragraph{Epidemiology.} In the sufficient-cause models of epidemiology, some groups of factors work together in every model of how the outcome responds. VanderWeele and Richardson \cite[Theorem~3.2]{vanderweele12} characterize these groups by but-for conditions. They also give an example, after Corollary~3.8, in which a group loses this property when a variable that it influences is added.

\paragraph{Models without negation.} Say that a model is \emph{without negation} if it has finitely many yes/no variables and all its equations are increasing. Then holding variables at their actual values makes no difference to which groups pass \cite[footnote~4]{alechina17}. So the modified definition agrees with but-for about groups, and a refinement without negation changes none of its verdicts about groups of old variables. Still, the problem does not disappear. Let $A=B=1$ and $Y=A$. Add $G=A$ and let $Y=G\lor(A\land B)$. Nothing changes for $A$, $B$ and $Y$, and $B$ has no influence on $Y$. But with $G$ set to $0$, the outcome depends on $B$. So both older versions now blame $B$, and under the modified one $B$ belongs to the cause $\{B,G\}$. The NESS test blames $B$ as well, since $A$ and $B$ together suffice for $Y$, and $A$ alone does not. Up to one gate, this is the second model in Figure~7 of Caltais, Lopuha\"a-Zwakenberg and Stoelinga \cite{caltais26}, who classify the causes in networks of AND and OR gates for all three Halpern--Pearl versions. Burnat \cite{burnat26} gives five more examples. How much can descriptions without negation disagree?

\begin{proposition}[Blame without negation]\label{prop:negation}
Let $M$ be a model without negation that consists of $y$ and of \emph{inputs}, which only the context sets. In a refinement an input may depend on added variables. Fix a context in which $y=1$, and let $S_0$ be the set of NESS causes of $y$ in $M$. Say that an input is blamed if it belongs to a cause of $y$ or, for the NESS test, if it is a NESS cause of $y$. For each of the three Halpern--Pearl versions and for the NESS test, a set $C$ of inputs is the set of all blamed inputs in some refinement of $M$ without negation if and only if $C$ contains $S_0$ and all members of $C$ are $1$. For each such $C$, one refinement with three added variables does this for all four definitions at once.
\end{proposition}

One refinement can even do this in all contexts at once, with a set $C$ for each context. The members of $S_0$ are the inputs that belong to a set that is just enough for $y=1$: all its members are on, this gives $y=1$ whatever the other inputs do, and no member can be left out. In plain words, these inputs are blamed in every description without negation, an input that is off is blamed in none, and about the others descriptions can disagree. For the lamp, each switch alone is just enough. So without negation all four definitions always blame both switches. For the loader of Example~\ref{ex:loader}, let $x_1=1$ say that the first soldier has loaded, $x_2=0$ that the second has not shot, and $x_3=1$ that the third has. The third is always blamed, and the second never. If we add $U=x_1\land x_2$ and let $y=x_3\lor U$, all four definitions clear the first. If we also add $T=x_3$ and $K=x_1\land x_3$ and let $y=T\lor U\lor K$, all four blame him, since for $T=U=0$ the death depends on his loading.

Burnat \cite[Theorem~1]{burnat26} studies the model $M$ itself. An input is an action of a person, and $1$ is the unsafe action. He proves that somebody is blamed in $M$ if and only if $y$ would be $0$ with all inputs off, and that then one of the $m$ inputs that are on has a degree of responsibility of at least $1/m$, under both older versions. For votes and the NESS test, the first part is in Braham and van Hees \cite[p.~10]{braham11}. Burnat states this only for models without added variables. If $y$ would be $0$ with all inputs off, then $S_0$ is not empty, and both parts survive every refinement without negation: change the other inputs in the same way, and added variables at their actual values can only keep $y$ at $1$. If $y$ would still be $1$, nobody is blamed in $M$. But then $S_0$ is empty, and by the proposition some refinement blames everybody whose input is on.

For $y=0$, exchange $0$ and $1$. The NESS test needs the restriction to two values. Let $V=2$ if $B$ is on and $V=A$ otherwise, and let the lamp be lit if $V\geq1$. These equations are increasing, but $B$ alone suffices for $V=2$, so $A$ is no NESS cause of the light. That the two older versions always blame the members of $S_0$ is Theorem~9 of \cite{caltais26} for networks of AND and OR gates. The exact range we have not found in earlier work. The proof is in Appendix~\ref{app:other-proofs}.

\paragraph{Scope of the search.} On 21 and 22 December 2026 we looked through the works that cite \cite{halpern16stab}, \cite{gallow21} and \cite{clarke23} in OpenAlex, those that cite \cite{hh10} in Semantic Scholar, the works since 2024 that cite thirteen other papers and books listed here, and recent arXiv papers on actual causation. We also searched the web in the vocabulary of philosophy, law, databases, program verification, multi-agent systems, statistics and economics, the literature of epidemiology by keywords, and Hexagon, an index of recent, largely machine-assisted mathematics. On 23 December we also compared the theorems with \cite{hitchcock01,baldwinneufeld04,hitchcock09,braham11,baumgartner13,weslake13,halpern16stab,beckersvennekens17,gallow22,andreasguenther24,mcdonald25a,mcdonald25b} and with Chapter~4 of \cite{halpern16}, and searched arXiv, OpenAlex, Crossref and Hexagon once more for all parts of this paper. Numbers of theorems, sections and pages of a cited work are those of the version that its entry names first. Some comparisons use author manuscripts, including the working paper for \cite{robinsrichardson2011}. For the example attributed to Fishburn \cite{fishburn1998} we rely on \cite[Example~1]{turansick2022}. For the independence assumptions in \cite{dawid2000,robinsgreenland2000} we rely on the quotations and interpretation in \cite[Sections~7.3.1--7.3.2]{beckers2025}. For \cite{robinsgreenland1989} we consulted the abstract. We use the standard Birkhoff theorem \cite{birkhoff1946} as formalized in Mathlib. Like the form in \cite{baldwinneufeld04}, Bochman's causal logic \cite{bochman18} makes the verdict depend on how an equation is written. His relation can clear a but-for cause and fails transitivity \cite[Examples~8 and~9]{bochman18}, so it differs from the relation in Theorem~\ref{thm:ness}. Gallow's manuscript on model variance, which he cites in \cite{gallow21}, we could not find. We found no earlier statement of Theorems~\ref{thm:free}, \ref{thm:oneway}(b), \ref{thm:clear}, \ref{thm:range3}, \ref{thm:groups}, \ref{thm:unique}, \ref{thm:lamp}, \ref{thm:merge}, \ref{thm:response}, \ref{thm:fates}, \ref{thm:ness}, \ref{thm:final} or~\ref{thm:class}, or of Theorem~\ref{thm:single} for arbitrary rules. Blanchard and Schaffer \cite[pp.~198--199]{blanchard17} give the argument for one case of preemption. The proofs in Appendices~\ref{sec:unique} and~\ref{sec:lamp} are short, and their content may be known informally.

\subsection{The range of the NESS test}\label{app:ness}

For a single but-for cause, the next lemma is due to Beckers and Vennekens \cite[Theorem~1]{beckersvennekens17}. For more than two values it is in \cite[Theorem~1]{beckers21ness}.

\begin{lemma}\label{lem:ness}
In a model with finitely many variables, every group that passes for $y$ and does not contain $y$ has a member that is a NESS cause of $y$.
\end{lemma}
\begin{proof}
Let $V$ consist of $y$ and its NESS causes. We show that the members of $V$ keep their actual values under every intervention that changes no member of $V$. Go through them by rank. Let $v\in V$. If $v$ is set, it is set to its actual value. If not, take a smallest set of variables before $v$ that suffices for $v$. There is one, because all variables before $v$ together suffice. Each of its members is a direct NESS cause of $v$, so it is in $V$, and by induction it has its actual value. So $v$ gets its actual value too. Hence a group without a member in $V$ does not pass for $y$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ness}]
\emph{Necessary.} Suppose that a refinement with finitely many variables has the sets $\mathcal C_{u,y}$ as its verdicts. A group of variables before $y$ that passes for $y$ in $M$ also passes in the refinement. By Lemma~\ref{lem:ness} it has a member that is a NESS cause of $y$, and this is (P). Chains can be joined, and this is (T).

\emph{Sufficient.} Fix a context $u$ and write $\mathcal C_y$ for $\mathcal C_{u,y}$. For each old variable $y$ let $f_y$ be its equation and $b_y$ a value other than $a_y$. Directly before $y$ add a variable $H_y$, with the same values as $y$. Say that $y$ is \emph{calm} if all members of $\mathcal C_y$ have their actual values. The new equations are
\[
H_y=\begin{cases}b_y&\text{if $y$ is calm,}\\ f_y&\text{otherwise,}\end{cases}\qquad\qquad
y=\begin{cases}a_y&\text{if $y$ is calm,}\\ H_y&\text{otherwise.}\end{cases}
\]
In the actual state every $y$ is calm, so $H_y$ is $b_y$ there.

\emph{It is a refinement.} Suppose that only old variables are set, and that $y$ is not set. If $y$ is not calm, it gets the value that $f_y$ gives. If $y$ is calm, it gets $a_y$. We have to show that $f_y$ gives $a_y$ as well. The original model reaches the same values before $y$ if we set the variables before $y$ outside $\mathcal C_y$ to these values and hold $\mathcal C_y$ at its actual values. By (P), the variables before $y$ outside $\mathcal C_y$ do not pass for $y$. So $f_y$ gives $a_y$.

\emph{The NESS causes of $y$ are the members of $\mathcal C_y$.} The set $\mathcal C_y$ suffices for $y$. Conversely, let some set suffice for $y$, and suppose that it lacks a member $v$ of $\mathcal C_y$. Give $v$ a nonactual value and all other variables, including $H_y$, their actual values. All members of the set have their actual values, but $y$ is not calm, so its equation gives $H_y=b_y$, a contradiction. So exactly the sets that contain $\mathcal C_y$ suffice for $y$, and the direct NESS causes of $y$ are the members of $\mathcal C_y$. By (T), a chain of direct NESS causes that ends at $y$ starts in $\mathcal C_y$.
\end{proof}

In this refinement, the causes of $y$ in all three Halpern--Pearl versions are also the members of $\mathcal C_y$, each on its own. First, every $z\in\mathcal C_y$ passes alone. Change $z$ and hold all other variables except $y$ at their actual values. Then $y$ is not calm, so $y=H_y=b_y$. By Lemma~\ref{lem:hold} the restoration tests of the two older versions hold as well. Second, a group without a member of $\mathcal C_y$ does not pass even the original test, which is the weakest of the three. Suppose that such a group $C$ passes with the contingency $W$. In (i) of Definition~\ref{def:old} $y$ has another value than $a_y$, so it is not calm. In (ii) restore $H_y$ as well, unless it is in $W$. If $y$ were not calm there, it would have the value of $H_y$. This is $b_y$, or, if $H_y\in W$, the value that $y$ has in (i), and neither is $a_y$. So $y$ is calm in (ii). Now let $z$ be a variable of smallest rank among the members of $\mathcal C_y$ that do not have their actual values in (i). It is not in $C$. It is not in $W$ either, because it has its actual value in (ii). So $z$ follows its equation in (i). By (T) the members of $\mathcal C_z$ are in $\mathcal C_y$, and by the choice of $z$ they have their actual values in (i). So $z$ is calm there and has its actual value, a contradiction.

\begin{proof}[Proof of Corollary~\ref{cor:ness}]
Let $y\in X^+$, and take a refinement with finitely many variables. We show by induction on rank that some member of $X$ is a NESS cause of $y$ there. The members of $X$ and $X^+$ before $y$ together pass for $y$, since otherwise $y$ could be left out of $X^+$. By Lemma~\ref{lem:ness}, one of them is a NESS cause of $y$. If it is not in $X$, it is in $X^+$, and by induction it has a NESS cause in $X$. This one is then a NESS cause of $y$ as well.

Now let $y\notin X^+$. For every variable $z$ let $\mathcal C_z$ consist of all variables before $z$ if $z\in X^+$, and of those outside $X$ and $X^+$ if $z\notin X^+$. We check the two conditions. (P): suppose that a group of variables before $z$ passes for $z$. It is not empty. If $z\in X^+$, all its members are in $\mathcal C_z$. If $z\notin X^+$, then not all of its members are in $X$ or $X^+$, since otherwise $z$ would be in $X^+$. (T): let $v\in\mathcal C_z$. If $z\in X^+$, then $\mathcal C_v\subseteq\mathcal C_z$, because $\mathcal C_z$ contains everything before $z$. If $z\notin X^+$, then $v\notin X^+$, and again $\mathcal C_v\subseteq\mathcal C_z$. By Theorem~\ref{thm:ness}, some refinement has these sets as its verdicts. As $y\notin X^+$, no member of $X$ is in $\mathcal C_y$.
\end{proof}

\subsection{Proofs for scores and monotone models}\label{app:other-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:settled}]
Take a refinement of the copied model with finitely many variables. It contains the copy $h_x$, and $y$ takes a value $b_y\neq a_y$ whenever $x$ and $h_x$ differ.

(a) Hold $h_x$ and change $x$. Then $y=b_y$, so $x$ passes for $y$ on its own, and it is a cause in all three versions. By Lemma~\ref{lem:ness} it is a NESS cause.

(b) If $x$ alone could have changed $y$, choose a value $x'$ that changes $y$. By (a), the definition says yes. Otherwise set $x$ to any other value $x'$. Then $y$ still has the value $a_y$. In this new situation $h_x$ has the value $x'$. If we hold it there and change $x$, then $y$ takes the value $b_y$. So $x$ passes for $y$ on its own in the new situation as well, and by Lemma~\ref{lem:ness} it is a NESS cause of $y$ there. This holds for every $x'$, so the definition says no.

(c) In (a), two variables are changed or held. So the degree is at least $1/2$. It is $1$ if and only if one variable is enough. That variable must be $x$, and nothing is held. This means that $x$ alone could have changed $y$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:unsettled}]
Fix a context and a value $b\neq a_y$, and let $f$ be the old equation of $y$. A \emph{snapshot} is an added variable, directly before $y$, that lists the values of all old variables before $y$. It is \emph{right} if the list is right, and \emph{actual} if it lists the actual values.

(a) For the yes, add one snapshot. Let $y=f$ if it is right, and $y=b$ otherwise. Take the arrow from $x$ to $y$ as the path. All other variables between $x$ and $y$ are held, and so is the snapshot. A change of $x$ then makes it wrong, and $y=b$. For the no, add two snapshots. If they agree, let $y$ be the value that $f$ gives for what they list, and let $y=a_y$ otherwise. A path from $x$ to $y$ contains at most one of them. If $y$ reads the snapshots at all, the other one is held and lists the actual values. So $y=a_y$, whatever the snapshot on the path lists.

(b) For the no, take the one snapshot of (a), and set $x$ to any value for which still $y=a_y$. All variables before $y$ together suffice for this. Without $x$ they do not, because a change of $x$ alone makes the snapshot wrong. So this value of $x$ is a direct NESS cause of $y=a_y$, and a direct chain has no inner variables. So $x$ is a cause only if some value of $x$ changes $y$. Conversely, such an $x$ is a NESS cause of $y$ by Lemma~\ref{lem:ness}, and the value that changes $y$ does not do the same. For the yes, add two snapshots $r$ and $r'$. Let $y=b$ if $r'$ is actual and $r$ is not. Otherwise let $y$ be the value that $f$ gives for what $r'$ lists. In the actual state, $r$ and $r'$ together suffice for $y=a_y$, and $r'$ alone does not. So $x,r,y$ is a chain of direct NESS causes. Now set $x$ to another value, and let still $y=a_y$. Neither snapshot is actual any more. A set that suffices for $y=a_y$ then contains $r'$, because $y=b$ if only $r'$ is actual. But then it suffices without $r$, too. So $r$ is no direct NESS cause of $y=a_y$. Neither is $x$, which $y$ no longer reads.

(c) In Gallow's theory, some values of a variable are more deviant than others. For added variables we can choose which. A \emph{network} from $x$ to $y$ is a set of arrows, the union of some directed paths from $x$ to $y$. It is \emph{causal} if its variables have contrasts with three properties. The contrast of $y$ is not $a_y$. Each variable of the network after $x$ gets its contrast from its equation if its inputs along arrows of the network take their contrasts and all other inputs their actual values. And if a path without arrows of the network leads from one of its variables to another one, then the actual values of both are more deviant than their contrasts. Now $x$ is a cause of $y$ if there is a causal network from $x$ to $y$. (Gallow asks for a minimal one. If there is a causal network from $x$ to $y$, there is a minimal one.)

Add a copy directly after every old variable before $y$, and let all other variables read the copies instead. Directly before $y$ add a snapshot and then $R$. Let $R=f$ if the snapshot is right, and $R=b$ otherwise. Let $y=R$. For the no, let the actual added values be less deviant than all others. Then no path from $x$ to $y$ leaves a causal network from $x$ to $y$ at an added variable. None leaves it at an old one before $y$, which only its copy reads. So the network contains every arrow on every path from $x$ to $y$, and the contrasts are the values after $x$ is set to its contrast. So $x$ alone could have changed $y$. Conversely, if it could, all paths from $x$ to $y$ together are a causal network \cite[Proposition~A.1]{gallow21}. For the yes, let the actual added values be more deviant than all others. Take the network from $x$ through its copy, the snapshot and $R$ to $y$. Give $x$ and its copy a contrast $x'\neq a_x$, let the snapshot list $x'$ for $x$, and give $R$ and $y$ the contrast $b$. This fits the equations, because $R$ compares this snapshot with the actual copies. Paths outside the network leave it only at the copy and come back at the snapshot or $R$. For the narrower notion, let $x'$ and $b$ be less deviant than $a_x$ and $a_y$.

We do not even need this choice if all variables are yes/no variables and $1$ is always more deviant than $0$. Write the snapshot with one yes/no variable for each entry, and replace an added variable by its negation where needed, so that all added variables have the actual value $0$ for the no, and all have the actual value $1$ for the yes. So one refinement leaves exactly the variables that alone could have changed $y$, and another one makes every variable before $y$ a cause of $y$. Propositions~\ref{prop:gallow-rest} and~\ref{prop:gallow-remarkable} give cases in which prescribing the grades makes a verdict final.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gallow-rest}]
Take a causal network in a refinement. Set all its variables to their contrasts and let everything else run. Call the result $t$. If $i\ne x$ violates its equation in $t$, it belongs to the network. Its contrast was computed using the actual value of some input whose value in $t$ differs. The arrow from this input was omitted. If the input lies outside the network, trace its change back through changed inputs until reaching a network variable $j$. Thus a path of omitted arrows runs from a changed network variable $j$ to $i$. Both actual values are more deviant than their contrasts. Both variables must therefore be old.

Consequently all added variables obey their equations in $t$. Project to the old variables by Lemma~\ref{lem:proj}. The result presents the old intervention table and keeps the ranks of the old variables in the refinement. Since the eliminated variables obeyed their equations, every violation in the projection was a violation in $t$. Hence the restriction of $t$ is a witness.

Conversely, take a witness. If there are no violations except possibly at $x$, setting $x$ alone to $s_x$ gives $s$. Otherwise choose a changed $j$ as in (ii) for a first violation other than $x$. This same $j$ precedes every such violation. Immediately after $j$ add a copy $C$ of $j$. At each violation $i\ne x$, let the equation return $s_i$ if $C$ disagrees with $j$ and use the usual equation otherwise. This refines the original model since an intervention on old variables never makes them disagree.

Hold $C$ at $a_j$ and set $x$ to $s_x$. The old variables take the values $s$ by induction on rank. In the model with the equation of $C$ replaced by the constant $a_j$, take all paths from $x$ to $y$. As in Proposition~\ref{prop:unsettled}(c), they give the required contrasts. Restore the equation of $C$. The contrasts still fit since the network omits the copy. Each reader $i$ of $C$ also reads $j$ directly. Indeed, start with the old values $s$ and $C=s_j$. Changing only $j$ to $a_j$ switches the answer at $i$ from the usual value, different from $s_i$, to $s_i$. So on any path between network variables we can replace a visit to $C$ by the direct arrow. Every other arrow of the path must then belong to the network. A path of omitted arrows can therefore only be $j\to C\to i$. Its endpoints meet the deviance condition by (ii) and (i).

Finally, changing $x$ alone suffices for a yes in every refinement. If it does not change $y$ for any choice of value, the copy and snapshot construction for the no in Proposition~\ref{prop:unsettled}(c) works with all additions at rest. The very same construction works for any distinct $x,y$ by using $b=a_y$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gallow-remarkable}]
(a) Perform the intervention for one link in the refinement. Every changed variable takes a less deviant value, by the link on old variables and by remarkability on new ones. Each changed variable other than the starting one is free and has a changed input. Thus a path of changed variables runs from the start to the end of the link. Use all such paths, with the resulting values as contrasts. Every changed input of a vertex after the start belongs to such a path and its arrow is included. Hence the contrasts fit.

Join these networks in order. All ranks along each path increase, so successive networks meet only at the common endpoint and agree on its contrast. The incoming arrows at this endpoint are those of the first network. All other contrast equations also stay valid. Every network variable has a less deviant contrast, which handles even paths of omitted arrows across several links.

(b) A yes can always be obtained by the remarkable choice in Proposition~\ref{prop:unsettled}(c). Suppose now that the old model already says yes. Choose a causal network. If no path of omitted arrows joins two of its vertices, it contains all paths from $x$ to $y$, so changing $x$ alone suffices. Otherwise the omitted path must run from $x$ to $y$. Indeed, any path through the sole possible intermediate variable $z$ consists of just $x\to z\to y$. If $z$ belongs to the network, both arrows belong to it.

Thus the network uses just the direct arrow and omits the path through $z$, or uses just the path through $z$ and omits the direct arrow. In either case $x$ and $y$ have less deviant contrasts. Following the chosen path back from $y$, every contrast differs from the actual value, since there is only one incoming network arrow at each step. For each arrow set its source to its contrast and hold every other variable except the target at its actual value. The target takes its contrast. By the hypothesis on $z$ these interventions form a chain as in (a).

(c) Again only an old yes needs a proof, and we may suppose there is a path of omitted arrows between network vertices. The network is a union of whole paths, each with its own internal variables. Any omitted path between its vertices must therefore start at $x$ and end at $y$, so both endpoints have less deviant contrasts. Set $x$ to its contrast and hold every variable outside the network at its actual value. Every arrow between network vertices belongs to the network, since the paths have disjoint interiors and there is no direct arrow. Thus by induction all network vertices take their contrasts. Every variable that changes takes a less deviant value. This gives one link in (a).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:negation}]
Let $N$ be a refinement of $M$ without negation.

\emph{An input $x$ that is $0$ is not blamed.} Suppose that a group $G$ with $x\in G$ passes in one of the three versions. In the setting that shows this, give $x$ its actual value $0$. Then $y$ is still $0$, since no variable goes up. Condition (ii) still holds, because if $x$ is left alone, no variable is smaller than with $x=0$. So $G$ without $x$ passes, and $G$ is not a cause. Under NESS, a set that suffices for a variable with value $1$ still does so without its members that are $0$. So in a chain of direct NESS causes that leads to $y$, every variable is $1$.

\emph{A criterion.} Suppose that $y$ stays $1$ if a set $W$ of other variables is set to $0$, and becomes $0$ if $x$ is set to $0$ as well. Then $x$ is actually $1$, and it is blamed in all three versions. To see this, set only a part of $W$ to $0$, set $x$ to $1$, and hold some other variables at their actual values. Then no variable is smaller than with $W$ set to $0$, so $y=1$. So in the older versions, setting $W$ to $0$ is a contingency for $x$. In the modified version, $x$ and $W$ pass together and no group inside $W$ passes, so some minimal passing group contains $x$.

\emph{An input $x\in S_0$ is blamed.} There is a minimal set $S$ of inputs that suffices for $y$ and contains $x$. All its members are $1$, since one that is $0$ could be left out. Let $s$ be the state of $N$ if all inputs outside $S$ are set to $0$, and $s'$ the state if $x$ is set to $0$ as well. As $N$ refines $M$, $y$ is $1$ in $s$ and $0$ in $s'$. So $x$ meets the criterion. Under NESS, let $D$ be the set of variables that are $1$ in $s$ and $0$ in $s'$. It contains $x$ and $y$, and no other input. Let $v\in D$ with $v\neq x$. The variables before $v$ that are $1$ in $s$ suffice for $v$, and those of them outside $D$ do not, as $s'$ shows. So if we leave out those in $D$ one by one, at some point the next one is needed. It is a direct NESS cause of $v$ in $D$. Going back from $y$ in this way, we arrive at $x$.

\emph{Every $C$ occurs that contains $S_0$ and has only members that are $1$.} Let $P_1,\dots,P_k$ be the minimal sets of inputs such that $y=1$ whenever all their members are $1$. As the equation of $y$ is increasing, $y$ is $1$ exactly if all members of some $P_i$ are $1$. If they are actually $1$, then $P_i\subseteq S_0$, and there is such a $P_i$. Just before $y$ add three variables. Let $T=1$ if all members of some $P_i\subseteq S_0$ are $1$, let $U=1$ if all members of some $P_i\not\subseteq S_0$ are $1$, let $K=1$ if all members of $C$ are $1$, and let $y=T\lor U\lor K$. If only old variables are set, $K=1$ implies $T=1$, since $S_0\subseteq C$. So this is a refinement. Actually $T=K=1$ and $U=0$.

Let $x\in C$. If $T$ and $U$ are set to $0$, then $y=K$, so $x$ meets the criterion. Under NESS, $K$ suffices for $y$ and the empty set does not, $C$ suffices for $K$, and $C$ without $x$ does not. So all four definitions blame $x$.

Let $x\notin C$ be an input that is $1$. Only the equation of $U$ depends on it. Suppose that a group $G$ with $x\in G$ passes in one of the three versions. In the setting that shows this, $U$ has its actual value $0$, because $y=0$. Hold it there. Then $x$ has no effect on $y$, so give it its actual value too. This adds only actual values, so (ii) still holds. So $G$ without $x$ passes, and $G$ is not a cause. Under NESS, a chain from $x$ to $y$ would lead through $U$, which is $0$.
\end{proof}

%% file: declare.tex
\section{Declaring the variables}\label{sec:declare}

Declaring an interface first restricts what an investigation may count as a cause. This provides a way to control the first source of variation in the paper. It does not restore the random inputs to the declared interface. For that, Appendix~\ref{sec:revive} is still needed.

Stability asks for the same verdict whatever variables are added. A weaker goal is reachable. Fix a set $P$ of \emph{declared} variables in advance, for example the people under review and the outcome, and ask only that undeclared variables make no difference. The rule may treat different declared sets differently.

The \emph{table} of a model on $P$ lists, for every context and every intervention on variables in $P$, the resulting values of the variables in $P$.

\begin{theorem}[Tables]\label{thm:table}
Fix $P$. For a rule that gives verdicts about members of $P$ in models that contain $P$, these are equivalent.
\begin{enumerate}[label=(\alph*)]
\item The verdict never changes when undeclared variables are substituted out: if $N$ refines a model $M$ with exactly the variables $P$, then $N$ and $M$ get the same verdict.
\item The verdict depends only on the table on $P$.
\end{enumerate}
\end{theorem}
\begin{proof}
If (b) holds, then (a) does, since $N$ and $M$ have the same table if $N$ refines $M$. Suppose (a) holds, and let $N$ and $N'$ have the same table. Let $M$ be the projection of $N$ to $P$ (Lemma~\ref{lem:proj}). Both $N$ and $N'$ refine $M$, because refining $M$ only depends on the table. So both have the verdict of $M$.
\end{proof}

This gives a repair for any definition: first project to the declared variables, then apply the definition. The result satisfies (a). It leaves the definition unchanged if it satisfied (a) already.\footnote{We assume here that the definition does not distinguish two models that have only declared variables and the same table. Such models differ at most in the ranks assigned to variables.} A case of the theorem is known for database queries: if only input facts count, programs that react in the same way to every change of them have the same causes and responsibilities \cite[Corollary~4]{thapastaab26}.

Corollary~\ref{cor:tri} no longer applies, because bystanders and backups among the declared variables stay visible. Suppose that the declared variables are three switches and the lamp, and that the third switch does nothing. Then such a rule can blame the first two by one half each and the third by $0$. One systematic choice is the Shapley value of the game in which a group wins if it could have changed the outcome. This is the causal backward responsibility of Baier, Funke and Majumdar \cite{baier21}. Similar shares have been studied for groups of agents \cite{friedenberg19} and for dividing damages in tort law \cite{dehezferey13,fereydehez16}. The price is that the verdict depends on $P$. By Theorem~\ref{thm:unique}, every plain rule that goes beyond but-for has to pay it.

\paragraph{Keeping the mechanism.} Projecting to the declared variables loses the difference between Suzy and Billy, because the table for $S$, $B$ and $Y$ treats the two throws alike. Gallow \cite[p.~57]{gallow21} points to this symmetry. If we give up one half of stability, we can keep the difference. Let $y\in P$ be the outcome, and call the other members of $P$ \emph{candidates}. Let $x$ be a candidate. Take a set $G$ of other candidates and a value $s_v$ for each $v\in G$. Call a value \emph{open} if it is the actual value of $x$, or one of the values $s_v$ for $v\in G$, or if the equation of a variable other than $x$ gives it when its inputs take open values, chosen independently. Each reader of a variable may use a different open value of it, and nothing else is open. Say that $x$ is a \emph{declared cause} of $y$ if, for some such $G$ and $s$,
\begin{enumerate}[label=(\roman*)]
\item $y$ does not have its actual value when $G$ is set to $s$ and $x$ to a suitable value, and
\item the actual value of $y$ is its only open value.
\end{enumerate}
In words: had the members of $G$ acted according to $s$, the outcome would have depended on $x$. But as long as $x$ acts as it did, $y$ stays as it is, whether or not they act that way and whichever parts of the mechanism notice.

\begin{theorem}[A final no]\label{thm:final}
Fix a context and a set $P$ that contains $y$. All models below contain $P$.
\begin{enumerate}[label=(\alph*)]
\item Every candidate that could have changed $y$ alone is a declared cause of $y$. No bystander is.
\item If $N$ refines $M$, every declared cause in $N$ is one in $M$.
\item Adding one undeclared variable that is not a detour changes no verdict, if every variable has only finitely many variables before it.
\item A declared cause $x$ in $M$ remains one in every refinement if and only if, in $M$, $y$ changes when $x$ is changed and some other candidates are held at their actual values. If all variables have at least two values, the copied model of Theorem~\ref{thm:oneway}(b) removes all other declared causes at once.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:declared-proofs}. The condition in (d) says that $x$ is a cause of $y$ on its own in the projection of $M$ to $P$, in the sense of Definition~\ref{def:hp}. So the yes verdicts that no further detail can overturn are those of the modified definition, repaired by projecting first. A no is never overturned, by (b).

With $P=\{S,B,Y\}$, Suzy is a declared cause in Example~\ref{ex:rock} and Billy is not. With the two switches and the lamp declared, each switch is a declared cause of the light in the original model. The first description of the lamp in Appendix~\ref{sec:both} clears $B$ for good, the second clears $A$, and no further detail can bring either back. This does not conflict with Theorem~\ref{thm:single}. That theorem leaves out the other candidates, and here they stay in every model that is compared.

\paragraph{The rule can end by blaming nobody.} The full log refines both descriptions, so by (b) it clears both switches. The same can happen to Suzy. Take the story with the two roles exchanged, and give its two hits other names. The two stories then share only $S$, $B$ and $Y$, and they agree about these. By Theorem~\ref{thm:merge} some model refines both, and there neither of the two is a declared cause. So Billy's no is safe, and Suzy's yes is not. This is the price of a rule that never takes back a no. Each of two true descriptions clears one of them.

\subsection{What this means for finding out who is to blame}\label{sec:blame}

Two switches and a lamp stand for a common situation. Two reviewers each approve a faulty change when one approval is enough. Such overdetermination has been proposed as a source of gaps in human responsibility for harms caused by artificial intelligence \cite{oidermaa26}. A related example comes from \emph{Saunders System Birmingham Co.\ v.\ Adams} \cite{saunders28}. A rented car struck a woman. The evidence about the condition of the brakes conflicted, and there was testimony that the driver never tried to brake. For the example suppose that the brakes were defective, that the driver did not use them and that the collision would have been avoided exactly if the brakes had been good and the driver had used them. Wright \cite[p.~1801]{wright85} treats the driver's negligence as a preemptive cause and says that the company's ``did not contribute to the injury''. Metz \cite[notes~8 and~16]{metz24} gives priority to the failure to repair the brakes. Both can be modelled. Baldwin and Neufeld \cite[Section~7.3]{baldwinneufeld04} wrote three sets of equations for this case. All three predict the same for every intervention on the two omissions and the accident. Under their form of the NESS test, the first blames both, the second nobody, and the third only the driver. Under the form of Appendix~\ref{sec:existing}, all three blame both. Baldwin and Neufeld do not compare the interventions. For our definitions, add ``the brakes fail when pressed'', and all three Halpern--Pearl versions blame the driver alone. Add ``good brakes stay unused'', and they blame the company alone. In discussing multiple omissions Fischer \cite[p.~1359]{fischer92} argues that the NESS test ``can be manipulated to produce differing results''.

The answer of an investigation that goes beyond but-for depends on which details of the mechanism it treats as things that could have been held fixed. The results above suggest three steps.
\begin{enumerate}
\item \textbf{Declare the candidates and the outcome before the inquiry}, along with any mechanism that is agreed to matter.
\item \textbf{Establish the table}: what would have happened under each combination of choices by the candidates. This part is a question of fact, and further detail cannot change it, as long as the choices fix the outcome. If later steps are drawn at random, the table of a single case also depends on how they are drawn.
\item \textbf{Apply an agreed rule to the table.} But-for for groups needs no further agreement. Any division of blame within a group does.
\end{enumerate}
A dispute about a verdict in an overdetermined case is then a dispute about step 1 or step 3. It should be argued there, and not by adding variables afterwards.

\paragraph{Declare few variables.} So far the added variables left the table as it was. In practice the table itself has errors, and more variables mean a longer table. Suppose that the true model has the same variables as our model $M$. For each intervention, including the one that sets nothing, let the probability be at most $\varepsilon$ that the two models give different results.

\begin{proposition}[Small errors]\label{prop:errors}
Let $M$ have finitely many variables, let $x$ and $y$ be two of them, and fix a context. Under the modified definition, the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $x$ alone is a cause of $y$ in $M$, it is one in the true model with probability at least $1-2\varepsilon$.
\item If $x$ alone is not a cause of $y$ in $M$, the same is true in the true model with probability at least $1-(1+(m-1)2^c)\varepsilon$. Here $m$ is the number of values of $x$, and $c$ is the number of variables other than $x$ and $y$ of which $x$ alone is a cause in $M$.
\end{enumerate}
\end{proposition}

So a yes rests on two runs of the system, and a no rests on many. For example, let $x$ be a yes/no variable with ten copies, and let the equation of $y$ take these copies as inputs and return $1$ in every case. Suppose that each of its $2^{10}$ entries is wrong with probability $0.001$, independently of the others. Then $x$ becomes a cause of $y$ with probability $0.641$, since it is enough that one entry differs from the actual one. The but-for verdict changes with probability $0.002$. The proof is in Appendix~\ref{app:declared-proofs}.

\paragraph{Scope.} The models are recursive, and deterministic given the context. The proofs of Theorems~\ref{thm:single}, \ref{thm:unique} and~\ref{thm:table} only use that a variable that is set has its set value, and that projections exist and preserve interventions. So these theorems also hold for other classes of models with these properties, such as the simple cyclic models of \cite{bongers21} (up to contexts of probability zero). The Lean development proves them for every such class. It also shows that the systems with exactly one solution in every context after every intervention form one. The refinements in Appendix~\ref{sec:range} are mathematical constructions. Whether a given added variable describes something real, and could really have been held fixed, is a separate question, and Theorem~\ref{thm:free} shows how much depends on it.

\subsection{Proofs for error and exclusion}\label{app:declared-proofs}

\begin{proof}[Proof of Proposition~\ref{prop:errors}]
Call an intervention \emph{right} if both models give the same result for it. By assumption, each one is right with probability at least $1-\varepsilon$.

(a) Some intervention shows that $x$ passes for $y$ in $M$. It changes $x$ and holds some variables at their actual values. If this intervention and the one that sets nothing are both right, then it shows the same in the true model. This has probability at least $1-2\varepsilon$.

(b) Let $D$ be the set of the $c$ variables other than $x$ and $y$ of which $x$ alone is a cause in $M$. Consider the intervention that sets nothing, and all interventions that give $x$ a nonactual value and hold a subset of $D$ at its actual values. These are at most $1+(m-1)2^c$. With at least the stated probability all of them are right. Suppose that they are, and let some intervention in the true model change $x$ and hold a set $W$ at actual values. We show that $y$ keeps its actual value. Hold only $W\cap D$ first. In $M$, the variables in $W\setminus D$ then keep their actual values, because $x$ alone is a cause of none of them. So does $y$. This intervention is right, so the same is true in the true model. By Lemma~\ref{lem:hold}, holding the rest of $W$ as well changes nothing there. So $y$ keeps its actual value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:final}]
Actual values are always open. If some members of $G$ are set to $s$ and $x$ has its actual value, all resulting values are open too.

(a) If $x$ alone could have changed $y$, take $G=\varnothing$. Then only actual values are open. Now let $x$ be a bystander, and suppose that (i) holds. Then $y$ has the same nonactual value when $G$ is set to $s$ and $x$ has its actual value. That value is open, so (ii) fails.

(b) Setting $G$ and $x$ has the same effect in both models. It remains to see that every value that is open in $M$ is open in $N$. Go through the variables of $M$ in the order of $N$. The equation of $v$ in $M$ depends only on variables that come before $v$ in $N$, because the models agree about interventions. Let it give $z$ at some open inputs. In $N$, set the variables of $M$ before $v$ to these inputs, or to their actual values, and let the new variables run. The new variables are not candidates, so the values they take are open in $N$. By refinement, the equation of $v$ in $N$ now gives $z$.

(c) This is the proof of Proposition~\ref{prop:detour}, with the values $s_v$ added.

(d) If $y$ changes when $x$ is changed and the members of $G$ are held, let $s$ consist of their actual values. Then only actual values are open, in every refinement. For the converse, suppose that this never happens, and that $G$, $s$ and a value of $x$ satisfy (i) in the copied model. There every variable $v$ has a copy $h_v$, and $y$ takes a fixed nonactual value if $h_v\neq v$ for some $v$ before it. By assumption, $s_v\neq a_v$ for some $v\in G$ before $y$. Both values are open for $v$, so both are open for $h_v$. The equation of $y$ reads $v$ and $h_v$ independently, so $y$ has a nonactual open value. Hence $x$ is not a declared cause there. If some variables have only one value, no copies of these are needed. If $y$ has only one value, (i) never holds.
\end{proof}

%% file: verification.tex
\section{What the formal checks establish}\label{app:lean}

The formal checks use Lean 4.36.0 and Mathlib. The tables give the names of the declarations in the separate \texttt{WhichStep} project. The proofs use propositional extensionality, classical choice and quotient soundness.

{\emergencystretch=3em In the standalone project, \mbox{\small\texttt{Challenge.lean}} states the main results and \mbox{\small\texttt{Solution.lean}} proves them in \mbox{\small\texttt{WhichStep.Main}}. Theorems~\ref{thm:single-joint} and~\ref{thm:joint} and Corollary~\ref{cor:certain-group} are \mbox{\small\texttt{one\_step}}, \mbox{\small\texttt{every\_group}} and \mbox{\small\texttt{at\_least\_one}}. The suffix \mbox{\small\texttt{\_finite}} gives their finite versions. Appendix~\ref{sec:models} uses \mbox{\small\texttt{finite\_agreement}} for finite models and \mbox{\small\texttt{countable\_separation}} for the switch example. The comparison in Appendix~\ref{app:finite-verdicts} is \mbox{\small\texttt{finite\_verdicts}}. Lean uses outer measure for positive mass. The witnesses specify measurable events of positive probability by fixing a response table.\par}

\paragraph{Scope of the formal results.}
\begin{itemize}
\item \emph{Decision problems.} Lean checks the finite reductions in Theorems~\ref{thm:hard}(a), \ref{thm:two}(c) and~\ref{thm:ind-hard}, Propositions~\ref{prop:view-hard}(b) and~\ref{prop:few}(b), and the two-variable example of Appendix~\ref{sec:cost-range}. It proves the short certificate bounds for the three theorems. The text gives the arguments about Turing machines, input encodings and NP-completeness.
\item \emph{Long runs.} For Theorem~\ref{thm:hard}(c), Lean gives the one-test minimum and the bound for repeated tests. The paper gives the complexity argument, using only a fixed positive graph gap for the threshold $0<\varepsilon_0<1/16$.
\item \emph{Algorithms.} Lean verifies the approximation and operation counts for Theorem~\ref{thm:hard}(b), the finite search and short certificates for Proposition~\ref{prop:few}(a), and the state reduction and grid bounds for Proposition~\ref{prop:states}. The text gives the polynomial running times, including the cost of arithmetic on the encoded inputs.
\item \emph{Pass probabilities.} Lean verifies the three-depth integer elimination method and its arithmetic count from the coverage table, the relative guarantee, the weighted construction for binary inputs, and the additive bound with few uncertain early histories. It bounds the number of guesses and verifies the linear constraints. The text gives the hardness and running-time arguments.
\item \emph{Sparse reads.} The bounds in Appendix~\ref{sec:read-errors} count queries on a fixed unit, allowing unrestricted computation between reads. The list construction also counts pattern visits and bounds the length of the scores.
\item \emph{Continuous tokens.} Lean proves the density and sampler statements used in Remark~\ref{rem:averages} for real paths with atomless conditional rows almost everywhere. The extrema are limits.
\item \emph{Data and enumerations.} Programs supply the counts in Appendix~\ref{sec:recorded-tests}, the rows of the decoder in Appendix~\ref{app:decoder-test} and the counts over all its records.
\end{itemize}

\paragraph{Programs as a second check.} Independent programs, written from the definitions, recompute the numbers and small examples of this paper. For the joint conclusions they check all $81$ old interventions in the three-bit example and $196{,}992$ comparisons of the backward budgets in three-step binary systems. A separate enumeration checks $82{,}944$ cases for lists in Theorems~\ref{thm:joint-lists} and~\ref{thm:ness-lists} and as many NESS group cases. It also checks $1{,}024$ list and $1{,}024$ group maxima for a kernel with $2{,}187$ possible samplers on three equiprobable inputs. For Theorem~\ref{thm:honest}, another program compares reachable transcripts for $16{,}384$ group and table choices on all $648$ three-step binary support trees admitting $000$. For two binary steps we compute, for $10{,}240$ yes-or-no questions about the list, which probabilities can occur, and we check $1{,}344$ choices of sampler and group. For the two recursions in Theorem~\ref{thm:whole-list} we compare each against direct enumeration on $196{,}992$ choices of family, support and grader. For Theorem~\ref{thm:linked-paths}, a program also compares $1{,}584$ endpoint pairs with direct linear optimization over all $128$ three-bit tables under the chain constraints. We compare the test for arbitrary views in Appendix~\ref{app:joint} with direct enumeration in $1{,}054{,}720$ cases, and the simpler marks of Theorem~\ref{thm:view} in the $321{,}760$ cases to which they apply. The test for causes that contain steps and added variables (Theorem~\ref{thm:honest-groups}) agrees with enumeration in $864$ binary cases and in Example~\ref{ex:only-mixed}. In $299$ finite cases with rational probabilities we check all noises with which the proof of Theorem~\ref{thm:countable} makes the auditor lose.

For the structural results, one program computes the rows of Table~\ref{tab:verdicts} apart from productive actual causation, and the standard verdicts for Suzy and Billy and for majority voting. It tests Proposition~\ref{prop:negation} for all increasing equations with at most three inputs and, on random models, the refinement in the proof of Theorem~\ref{thm:free}, Theorems~\ref{thm:merge} and~\ref{thm:ness}, and Propositions~\ref{prop:settled} and~\ref{prop:errors}. Three programs go through all cases with three yes/no variables in a fixed order. They confirm Theorem~\ref{thm:free} for all refinements with one bit before each variable except the first, and the refinements of Appendix~\ref{app:older} for Theorem~\ref{thm:range3} and for the updated version in Theorem~\ref{thm:groups}. Others confirm the claims about Clarke's cases, test Theorems~\ref{thm:older} and~\ref{thm:final} and Proposition~\ref{prop:detour} on 72{,}539 models, reproduce 15 of Gallow's verdicts on his own examples, and check the footnote in Appendix~\ref{sec:existing} and small cases of Proposition~\ref{prop:arrows}. A separate implementation of both readings of C2(b) supplies the productive rows. We also checked the two constructions of Proposition~\ref{prop:lee} for 6{,}928 candidates in 3{,}464 small models, including all interventions on the old variables.

\subsection{Joint conclusions}

These theorems are in the namespace \lean{WhichStep.\allowbreak Joint}. They use the definitions of structural models, of the three versions of actual cause, of compatible samplers and of runs from the other parts.

{\linespread{0.96}\footnotesize\renewcommand{\lean}[1]{\texttt{#1}}\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}\renewcommand{\arraystretch}{0.97}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.735\textwidth}@{}}
\toprule
Result & Lean names\\
\midrule
\endhead
\bottomrule
\endlastfoot
Sections~\ref{sec:intro} and~\ref{sec:questions} & \lean{Tool.tool\_logging}, \lean{Tool.request\_verdict}, \lean{Tool.tool\_replays}; all marks, lists and families of this example \lean{Tool.step\_marks}, \lean{Tool.group\_marks}, \lean{Tool.possible\_lists}, \lean{Tool.flat\_list}, \lean{Tool.possible\_families}, \lean{Tool.checker\_causes}, \lean{Tool.gate\_turns\_verdict}, \lean{Tool.request\_frequencies}\\
Theorem~\ref{thm:single-joint} & \lean{single\_step}, \lean{single\_open}, \lean{joint\_single}\\
Theorem~\ref{thm:joint} & \lean{joint\_verdicts}, \lean{modified\_no}, \lean{updated\_no}, \lean{original\_no}; its last sentence \lean{group\_open}\\
Corollaries~\ref{cor:certain-group}, \ref{cor:all-possible}, Lemma~\ref{lem:edited} & \lean{hitsEveryList\_iff}, \lean{certain\_group}, \lean{pass\_iff\_edited}, \lean{edit\_test}; smallest certain groups \lean{cause\_is\_minimal}, \lean{minimal\_certain}; no common list of holds \lean{no\_common\_holds}\\
Section~\ref{sec:replay-main}, the example & \lean{Tool.tool\_intervals}\\
Appendix~\ref{sec:recorded-tests} and Appendix~\ref{app:tools} & \lean{priority\_audit}, \lean{staged\_example}, \lean{checker\_audit}, \lean{passive\_copy}, \lean{repair\_group}, \lean{relay\_grade}, \lean{preempted}; a successful repair as a certificate \lean{repair\_certificate}\\
Section~\ref{sec:practice-main} & small errors in positive probabilities and tokens that are wrongly ruled out \lean{support\_only}, \lean{rare\_token}\\
Lemma~\ref{lem:support} & \lean{full\_sampler}, \lean{sure\_iff}, \lean{sure\_fixed\_iff}; fresh calls that depend on earlier answers \lean{fresh\_calls}; several contexts and one more coin \lean{any\_contexts}, \lean{lists\_at\_contexts}, \lean{coin\_rates}\\
Remark~\ref{rem:shared} & \lean{shared\_support}, \lean{rows\_are\_not\_enough}\\
Proposition~\ref{prop:passive} & \lean{Passive.cause}; fields that no old step reads \lean{unread\_passive}, \lean{Tool.passive\_log}\\
Replays and fresh reruns & \lean{same\_edit}, \lean{same\_mean}, \lean{same\_result}, \lean{fresh\_mean}\\
Lemma~\ref{lem:path} & \lean{play\_iff\_completes}, \lean{pass\_iff}, \lean{play\_iff\_within}\\
Theorem~\ref{thm:budget} & \lean{budget\_test}, \lean{group\_test}; the work of the backward pass \lean{array\_correct}, \lean{looks\_suffice}, \lean{pass\_cost}, \lean{one\_pass}, \lean{edited\_sets}, \lean{tree\_size}\\
Theorem~\ref{thm:view} & \lean{View.full}, \lean{view\_support}, \lean{View.spoiler}, \lean{View.helper}, \lean{view\_budget}; why both conditions are needed \lean{tie\_matters}; the finite test for every view \lean{Forward.forward\_pass}, \lean{many\_layers}\\
Proposition~\ref{prop:view-hard} & \lean{view\_can}, \lean{view\_hard}\\
Theorem~\ref{thm:joint-lists} & \lean{list\_excludes}, \lean{list\_refinement}, \lean{joint\_lists}; the largest probability \lean{list\_maximum}\\
Proposition~\ref{prop:one-field} & \lean{Field.refines}, \lean{Field.singleton}, \lean{Field.required}, \lean{one\_field}; earlier and later fields \lean{draft\_fields}, \lean{late\_fields}\\
Theorem~\ref{thm:whole-list} & \lean{family\_range}; both backward tests \lean{family\_tests}, \lean{family\_backward}; the largest probability \lean{family\_maximum}\\
Remark~\ref{rem:parts} & \lean{one\_edit\_part}, \lean{fixed\_part}, \lean{part\_varies}\\
Proposition~\ref{prop:repairs}, Table~\ref{tab:final} & \lean{repair\_invariant}, \lean{group\_repair\_test}; the table and the text after it \lean{certain\_repair}, \lean{certain\_cause}, \lean{never\_spared}, \lean{Tool.pairs\_vary}\\
Theorem~\ref{thm:rates}, Corollary~\ref{cor:group-rates} & \lean{list\_event}, \lean{list\_rates}, \lean{group\_event}, \lean{group\_rates}, \lean{step\_event}, \lean{step\_rates}; the finite calculation over samplers \lean{rowLaws}, \lean{rowRange}\\
Proposition~\ref{prop:frequency-bound} & \lean{frequencyBound}\\
Theorem~\ref{thm:ind-pass} & \lean{backwardPass}, \lean{leastBlame}, \lean{smallerPass}; why single minima are not enough \lean{separateMinima}, \lean{equalChildren}\\
Theorem~\ref{thm:ind-quantile} & \lean{quantilePass}, \lean{lowestPart}, \lean{threeSteps}; the example after it \lean{quantileExample}\\
Example~\ref{ex:frequency-gap} & \lean{frequencyGap}, \lean{twoLabels}, \lean{frequencyGapLimit}, \lean{largeGap}\\
Theorem~\ref{thm:ind-hard} & \lean{frequency\_hard}, \lean{frequency\_colouring}, \lean{blame\_hard}; short certificates \lean{frequencyCertificate}, \lean{blameCertificate}\\
Corollary~\ref{cor:ind-gap} & The text deduces the gap from the colouring construction of Theorem~\ref{thm:ind-hard} and the cited hardness theorem.\\
Proposition~\ref{prop:ind-grid} & One pair of later laws for every incoming set \lean{passSuffix}. Grid size and error \lean{PassGrid.card\_le}, \lean{PassGrid.bounds}. The linear program \lean{passEnvelope}, \lean{passEnvelopeGrid}, \lean{passEnvelopeThree}. Deterministic steps \lean{successVector\_propagate}. Scope \lean{threeVariableDepths}, \lean{fourSteps}\\
Integer grids & \lean{passGridCosts}, \lean{PassGridBits.additive\_binary}, \lean{PassGridBits.additive\_iff}, \lean{PassGridBits.geometric\_iff}. Projection to subset constraints \lean{passHall}, \lean{envelopeCosts\_eq\_hall}. Threshold search \lean{hallProgramTest}, \lean{passHallSolve}, \lean{passHallPrepared}\\
Relative accuracy & \lean{GeometricGrid.bounds}, \lean{passRelative}, \lean{passRelative\_fourSteps}, \lean{passRelative\_unary}. Binary inputs \lean{weightedFrequency}\\
Few uncertain histories & \lean{EarlyDefaults.earlyDefaultPass}, \lean{EarlyProfiles.profilePass}, \lean{EarlyGrid.transfers}, \lean{EarlySlots.frozenMinima}, \lean{EarlySlots.chargeProgram}, \lean{EarlyPass.schedulePass}. Finite search \lean{EarlyLabels.guess\_card\_pow}, \lean{EarlyLabels.finiteSearch}, \lean{EarlyLabels.guessPrograms}, \lean{EarlyLabels.guessTests}, \lean{EarlyPass.boundedPass}. Projected charges \lean{EarlySlots.chargeCode\_eq}, \lean{EarlySlots.prepareCode\_spec}, \lean{EarlySlots.Penalty.matchesLabels}, \lean{EarlyLabels.PrefixInput.prepare\_eq\_depthData}\\
Theorem~\ref{thm:linked-paths}, Corollary~\ref{cor:linked-clear} & \lean{linked\_paths}, \lean{linked\_masses}, \lean{shared\_table}, \lean{linked\_clear}, \lean{linked\_budget}, \lean{linked\_family}, \lean{linked\_states}\\
Example~\ref{ex:linked-half} & \lean{linked\_half}\\
Propositions~\ref{prop:linked-cuts} and~\ref{prop:linked-samples} & In \lean{LinkedExperiment}, \lean{cut\_budget}, \lean{rollout\_plan}, \lean{transcript\_sample\_bound}, \lean{conditional\_sample\_bound}, \lean{retained\_cost}\\
Theorem~\ref{thm:countable} & \lean{countable\_certainty}, \lean{chain\_failure\_given\_run}; the examples before and after it \lean{endless\_edits}, \lean{chance\_is\_no\_posterior}\\
Theorem~\ref{thm:atomic-edits} & \lean{atomicCertainty}, \lean{regularPossibility}, \lean{openMisses\_of\_continuous}\\
Example~\ref{ex:diagonal-edits} & \lean{realEditRange}, \lean{openEditsFail}\\
Proposition~\ref{prop:null-record} & \lean{verdictAtRecord}, \lean{verdict\_eq\_at\_support}\\
Proposition~\ref{prop:stopped} & In \lean{Stopped}, \lean{stoppedPass}, \lean{stoppedMinimum}, \lean{conditionalMinimum}, \lean{strictCertificate}, \lean{blockEquations}, \lean{stepEquations}, \lean{chainEquations}, \lean{finiteReduction}, \lean{finitePooling}, \lean{FirstHead.firstHead}\\
Theorem~\ref{thm:ness-lists}, Example~\ref{ex:ness-product} & \lean{nessList\_closed}, \lean{ness\_list\_refinement}, \lean{joint\_ness\_lists}, \lean{ness\_maximum}; \lean{ness\_product}\\
Theorems~\ref{thm:ness-groups}, \ref{thm:ness-group-rate}, Example~\ref{ex:ness-gain} & \lean{clear\_necessary}, \lean{clear\_refinement}, \lean{ness\_group\_test}, \lean{scan\_probability}, \lean{group\_clear\_eq}, \lean{ness\_group\_maximum}; one sampler for all lists and groups \lean{one\_ness\_sampler}; lists and free sets \lean{fixed\_list}, \lean{free\_set}; comparison with the modified test \lean{ness\_against\_modified}, \lean{query\_alone}; the example \lean{ness\_gain}, \lean{no\_common\_refinement}\\
Lemma~\ref{lem:chronological}, Theorem~\ref{thm:honest} & \lean{chronological}, \lean{can\_route}, \lean{honest\_passes}; single steps \lean{honest\_singles}, \lean{single\_verdicts}; the paragraphs after the theorem \lean{one\_target}, \lean{HonestExamples.three\_bits}, \lean{HonestExamples.order\_matters}, \lean{HonestExamples.older\_escape}\\
Theorem~\ref{thm:honest-groups}, Example~\ref{ex:only-mixed} & \lean{Mixed.table\_step}, \lean{Mixed.read\_minimum}, \lean{Mixed.Switch.build\_cause}, \lean{honest\_groups}; larger causes \lean{honest\_larger}; minimal groups \lean{minimalAt\_iff}, \lean{spectrum\_test}; the example \lean{only\_mixed}\\
Proposition~\ref{prop:conforming} & \lean{conforming\_iff}, \lean{contingency\_test}; possible tokens are not enough \lean{HonestExamples.support\_not\_enough}\\
Appendix~\ref{app:price-example} & \lean{price\_table}, \lean{price\_engines}, \lean{price\_rates}, \lean{price\_lists}, \lean{price\_families}, \lean{review\_step}\\
Decoders & the certificates for any compatible sampling rule \lean{decoder\_sure}, \lean{decoder\_yes}, \lean{decoder\_no}; equal rows \lean{equal\_rows}; the record in Appendix~\ref{app:decoder-test} \lean{decoder\_record}\\
Proposition~\ref{prop:errors} & \lean{small\_errors}; its example \lean{ten\_copies}\\
Scores in Appendices~\ref{sec:existing} and~\ref{sec:declare} & \lean{sharesOfBlame}, \lean{averageScore\_newNames}, \lean{copies\_scores}, \lean{one\_copy\_scores}\\
\end{longtable}}

\subsection{Structural results}\label{sec:lean}

These theorems are in the namespace \lean{WhichStep.\allowbreak Structural}.

{\linespread{0.96}\footnotesize\renewcommand{\lean}[1]{\texttt{#1}}\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}\renewcommand{\arraystretch}{0.97}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.735\textwidth}@{}}
\toprule
Result & Lean names\\
\midrule
\endhead
\bottomrule
\endlastfoot
Lemmas~\ref{lem:hold}, \ref{lem:proj} & \lean{Model.hold}, \lean{Model.refines\_project}\\
Theorem~\ref{thm:free} & \lean{freedom}, \lean{passes\_persists}, as one equivalence \lean{total\_freedom}; one bit for each variable is enough \lean{one\_bit\_enough}; the third switch and the four families of the lamp \lean{third\_switch}, \lean{four\_families}\\
Theorem~\ref{thm:oneway} & \lean{single\_cause\_persists}, \lean{everything\_a\_cause}\\
Theorem~\ref{thm:clear}, Corollary~\ref{cor:survive} & \lean{clearance}, \lean{what\_survives}; cleared wherever it is possible \lean{cleared\_wherever\_possible}; two people of whom each could be replaced \lean{never\_both\_cleared}; joint causes \lean{joint\_cause\_undone}\\
Definition~\ref{def:old}, Theorem~\ref{thm:older} & \lean{updated\_of\_modified}, \lean{original\_of\_updated}; \lean{one\_variable\_blames}, \lean{passing\_variable\_persists}, \lean{one\_variable\_clears}; \lean{older\_causes\_lost}\\
Theorem~\ref{thm:range3}, Corollary~\ref{cor:agree} & \lean{one\_range}, \lean{range\_iff\_all}, \lean{versions\_agree}\\
Example~\ref{ex:loader} & \lean{loader\_verdicts}, \lean{loader\_cleared}, \lean{loader\_later\_versions}\\
Theorem~\ref{thm:groups} & \lean{modified\_range\_iff}, \lean{updated\_range\_iff}, \lean{original\_range\_iff}, \lean{original\_cause\_single}, \lean{updated\_member\_of\_modified\_cause}; the examples after it \lean{updated\_group}, \lean{lamp\_both}, \lean{bell\_pair}\\
Theorem~\ref{thm:class}, Proposition~\ref{prop:count} & \lean{classification}, \lean{new\_idle}; \lean{count\_needed}\\
Theorem~\ref{thm:single} & \lean{verdict\_flips}, \lean{no\_blame}, \lean{no\_blame\_of\_noNew}, \lean{no\_blame\_of\_constant}; for rules that look at names \lean{NamedRule.no\_blame}; for theories that use labels \lean{LabelTheory.no\_blame}, \lean{LabelTheory.unique}\\
Example~\ref{ex:rock} & \lean{suzy\_is\_cause\_in\_all}, \lean{suzy\_flip}, \lean{billy\_not\_blamed}\\
Theorem~\ref{thm:unique}, Corollary~\ref{cor:tri} & \lean{unique}, \lean{trilemma}, \lean{tight}; for rules that look at names \lean{NamedRule.unique}, \lean{NamedRule.trilemma}, \lean{NamedRule.tight}\\
Corollaries~\ref{cor:nearby}, \ref{cor:quant} & \lean{stable\_below}, \lean{stable\_above}, \lean{NamedRule.stable\_below}, \lean{NamedRule.stable\_above}; \lean{every\_model\_butFor}, \lean{some\_model\_blames\_bystander}\\
Appendix~\ref{sec:ignore}, stories & the boulder \lean{falls\_not\_cause}, \lean{falls\_cause}, \lean{falls\_is\_cause\_in\_all}\\
Propositions~\ref{prop:detour}, \ref{prop:edge} & \lean{only\_detours\_matter}, \lean{suzy\_can\_reach}, \lean{billy\_cannot\_reach}, \lean{bystander\_cannot\_reach}, \lean{passes\_canReach}; \lean{no\_detour\_ignored}, \lean{NamedRule.no\_detour\_ignored}, \lean{suzy\_cleared}; the sentence between them \lean{ignores\_all\_but\_detours}; many variables without inputs or readers at once \lean{NamedRule.ignores\_many}\\
Proposition~\ref{prop:arrows} & \lean{recomputed\_actual}, \lean{bystander\_possible}, \lean{no\_network}, \lean{no\_network\_of\_finiteBefore}\\
Theorem~\ref{thm:lamp} & \lean{both\_descriptions\_right}, \lean{one\_variable\_joins}, \lean{backup\_verdict\_changes}, \lean{cause\_or\_backup\_changes}, \lean{lamp\_textbook}, \lean{added\_variables\_differ}; a cause, its backup and an idle switch \lean{cause\_backup\_idle}\\
Theorem~\ref{thm:merge} & \lean{merge\_iff}, \lean{merge\_needs\_no\_more}, \lean{merge\_two}, \lean{merge\_of\_same\_order}; its examples \lean{no\_common\_order}, \lean{distributions\_not\_enough}\\
Theorem~\ref{thm:response} & \lean{final\_verdict\_of\_response}, \lean{final\_verdicts\_agree}; both parts are needed \lean{actual\_value\_matters}, \lean{order\_matters}\\
Theorem~\ref{thm:fates} & \lean{three\_fates}, \lean{order\_stays}, \lean{allSettle\_iff}; after it \lean{versions\_settle}, \lean{direct\_never\_final}\\
Table~\ref{tab:verdicts} & \lean{table\_rows}, \lean{productive\_rows}, \lean{tests\_on\_the\_lamp}, \lean{gallow\_on\_the\_lamp}, \lean{nobody\_declared}; what can be final \lean{definitions\_settle}, \lean{AllSettle.only}\\
Proposition~\ref{prop:gallow-rest} & \lean{gallow\_at\_rest\_criterion}, \lean{gallow\_at\_rest\_final}\\
Proposition~\ref{prop:gallow-remarkable} & \lean{gallow\_remarkable\_chain}, \lean{gallow\_remarkable\_mediator}, \lean{gallow\_remarkable\_parallel}\\
Theorem~\ref{thm:ness}, Lemma~\ref{lem:ness} & \lean{ness\_range}, \lean{ness\_realized}, \lean{ness\_versions\_agree}, \lean{ness\_range\_finite}; \lean{ness\_of\_passes}; the test blames a bystander \lean{ness\_blames\_bystander} and is not stable \lean{ness\_not\_stable}\\
Corollary~\ref{cor:ness} & \lean{ness\_clearable}; after it \lean{boulder\_never\_cleared}, \lean{ness\_needs\_finite}, \lean{one\_backup}, \lean{many\_copies}\\
Proposition~\ref{prop:settled} & (a) \lean{copies\_settle}, \lean{ness\_of\_passes\_alone}; (b) \lean{settled\_verdicts}; (c) \lean{settled\_in\_copies}\\
Proposition~\ref{prop:unsettled} & \lean{one\_record}, \lean{two\_records}, \lean{when\_final}, \lean{tests\_never\_final}, \lean{grades\_decide}, \lean{gallow\_final}, \lean{verdicts\_stay\_open}, \lean{productive\_stays\_open}, \lean{productive\_without\_choice}; given deviant values \lean{on\_is\_always\_deviant}, \lean{no\_stays\_at\_rest}, \lean{yes\_stays\_remarkable}\\
Scores, normality, abstractions & \lean{earlier\_degree\_moves}, \lean{lamp\_earlierDegree}; \lean{normalPasses\_iff}, \lean{normalCause\_iff}, \lean{normal\_iff\_old}, \lean{normal\_depends\_on\_order}; \lean{refines\_iff\_abstracts}, \lean{freedom\_in\_blocks}, \lean{Abstracts.cause}, \lean{older\_causes\_vanish}\\
Proposition~\ref{prop:lee} & \lean{two\_variables\_clear}, \lean{two\_variables\_blame}, \lean{one\_variable\_too\_few}, \lean{productive\_never\_final}, \lean{productive\_alternates}; the captain and Clarke's cases \lean{captain}, \lean{clarke\_cases}\\
Proposition~\ref{prop:negation} & \lean{blame\_without\_negation}, \lean{surely\_blamed}; the text around it \lean{holding\_is\_useless}, \lean{bystander\_is\_blamed}, \lean{lamp\_without\_negation}, \lean{loader\_without\_negation}, \lean{three\_values\_clear}, \lean{somebody\_is\_blamed}\\
Theorem~\ref{thm:table} & \lean{stable\_iff\_table}, \lean{repair}, \lean{DeclaredRule.smallest}, \lean{price}; the text after it \lean{same\_equations}, \lean{table\_treats\_throws\_alike}; other classes of models \lean{ModelClass.unique}, \lean{ModelClass.no\_blame}, \lean{ModelClass.stable\_iff\_table}, \lean{Model.system\_simple}, \lean{loop\_not\_recursive}\\
Theorem~\ref{thm:final} & (a) \lean{butFor\_declared}, \lean{bystander\_not\_declared}; (b), (c) \lean{declared\_of\_refinement}, \lean{declared\_iff\_of\_not\_detour}; (d) \lean{declared\_in\_every\_refinement}, \lean{final\_iff\_projected\_cause}; the examples after it \lean{suzy\_not\_billy\_declared}, \lean{switch\_declared}, \lean{direct\_declared}, \lean{backup\_not\_declared}, \lean{backup\_never\_declared}\\
Appendices~\ref{sec:declare} and~\ref{sec:blame}, stories & Suzy and Billy both cleared \lean{both\_cleared}; the court case \lean{court\_case}, and its three models under NESS \lean{brake\_case}\\
\end{longtable}}

\subsection{Reruns, replays and pairing}

These theorems use Mathlib. If no other namespace is given, they are in \lean{WhichStep.\allowbreak Replay}, \lean{WhichStep.\allowbreak Basic} or \lean{WhichStep.\allowbreak Basic.\allowbreak Gumbel}.

{\linespread{0.96}\footnotesize\renewcommand{\lean}[1]{\texttt{#1}}\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}\renewcommand{\arraystretch}{0.97}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.735\textwidth}@{}}
\toprule
Result & Lean names\\
\midrule
\endhead
\bottomrule
\endlastfoot
Appendix~\ref{sec:setting} & a noise that answers every history independently, and what it gives \lean{ownNoiseGivesIndependence}, \lean{independentAnswersGiveReruns}, \lean{blame\_eq\_rerunBlame\_of\_independent}; one shared number \lean{sharedNumberDepends}; one law for all noises is enough \lean{oneNoiseLawIsEnough}; what fresh experiments show \lean{transcriptLaw}, \lean{experimentsShowKernel}, \lean{rollout\_experimentStep\_changed}\\
Example~\ref{ex:opposite}, Section~\ref{sec:replay-main} & \lean{Examples.oppositeBlame}, \lean{Examples.orderExample\_intervals}; two runs that share a part of their trees \lean{Examples.separateRuns}\\
Theorem~\ref{thm:step} & \lean{blameRange}, \lean{blameRangeAttained}, \lean{blameRangeAttainedByLaw}, \lean{blameCases}, \lean{blameFullRange}, \lean{blameCertainty}, \lean{blameRanking}; the mean gain of a rule \lean{gainOfARule}\\
Example~\ref{ex:rank} & \lean{Examples.rankedSteps}, \lean{Examples.rankedSteps\_third\_lt}; the two intervals \lean{Examples.rankedSteps\_first}, \lean{Examples.rankedSteps\_second}; the values are open \lean{Examples.rankedSteps\_values}\\
Theorem~\ref{thm:wide}, Remark~\ref{rem:small} & \lean{blameIsWide}, \lean{blameIsFar}, \lean{blameIsFarAttained}; likely tokens and steps with little effect \lean{blameIsFarInSmallSteps}, \lean{flatStepsDoNotCount}\\
Corollary~\ref{cor:gap}, Example~\ref{ex:fixes} & \lean{worstBlame\_lt\_bestBlame}, \lean{exists\_blame\_lt}; \lean{oppositeEndsAtOnce}, \lean{Examples.twoFixes}\\
Corollary~\ref{cor:quick} & \lean{prod\_mul\_blame\_le\_rerunBlame}, \lean{blameRerunError}, \lean{quickBoundAttained}, \lean{quickBoundBothEnds}; with the numbers $D_r$ \lean{blameFewSteps}\\
Corollary~\ref{cor:softmax} & \lean{settled\_iff\_of\_pos}, \lean{rerunBlame\_strictly\_between\_of\_pos}\\
Theorem~\ref{thm:revive}, Example~\ref{ex:seeds} & \lean{keptNoiseLaw}, \lean{revivedBlame}, \lean{meanDraws}, \lean{revivalError}; collecting needs no fewer draws \lean{collectingDraws}; draws per step on average over runs \lean{sum\_mul\_one\_div\_eq\_card}; \lean{Examples.threeSeeds}, with Gumbel-max \lean{Examples.gumbelSeeds}\\
Theorem~\ref{thm:price} & \lean{revivalPrice}\\
Theorem~\ref{thm:looks}, Example~\ref{ex:looks} & the usual looks \lean{lookMeans}; the best values $y_r$ \lean{Feasibility.\allowbreak coveringDuality}; (a) \lean{looksEnough}, \lean{collectingPrice}; (b) \lean{neededForSomeAgent}; (c) \lean{neededForEveryAgent}, \lean{rerunsOrMoves}, \lean{neededForLawSamplers}; how far apart the prices are \lean{pricesClose}; an unknown agent \lean{neededIfUnknown}; one sweep and single draws \lean{leastPrice\_sweepMenu}; the examples \lean{Examples.sweepsOnly}, \lean{Examples.drawsOnly}, \lean{Examples.cheapestMix}, \lean{Examples.sweepsThenDraws}, \lean{Examples.examplePrice\_mem}, \lean{Examples.leastPrice\_two\_tokens}, \lean{Examples.oneCopy\_le}, \lean{Examples.oneCopy\_attained}\\
Theorem~\ref{thm:partly}, Example~\ref{ex:parity} & (a) \lean{partlyMeasuredRange\_of\_recorded}, with joint laws \lean{partlyMeasuredRange}; (b) \lean{partlyMeasuredError}; for any number of changes \lean{manyChanges}, \lean{someChangeSaves}, \lean{someChangeSaves\_three}\\
Appendix~\ref{sec:revive}, practice & sample sizes \lean{enoughCopies}, \lean{copyNumbers}, \lean{enoughRuns}, \lean{runNumbers}; the whole continuation at once \lean{integral\_attempts}, \lean{attempts\_and\_draws\_twenty}; draws per step over all runs \lean{integral\_draws\_over\_runs\_eq\_card}; the numbers in the text \lean{Examples.revivalPrice\_numbers}, \lean{Examples.blame\_of\_idle\_steps}, \lean{Examples.leave\_out\_likely\_token}, \lean{Examples.leave\_out\_attained}, \lean{Examples.leave\_out\_rare\_token}, \lean{Examples.stillStep\_needs\_noise}, \lean{Examples.orderedBlames}, \lean{Examples.hundredTokens}; less noise in reruns \lean{mean\_corrected}, \lean{variance\_corrected\_le}, \lean{corrected\_of\_exact}, \lean{integral\_pair\_sub\_guessedLuck}, \lean{corrected\_kept}; the test for independent noises \lean{map\_mixed\_eq\_iff}, \lean{rescueShare\_mixed}, \lean{not\_iIndepFun\_of\_rescueShare\_ne}, \lean{Examples.select\_after\_mixing}; giving up in other words \lean{gumbel\_giving\_up\_max}, \lean{gumbel\_giving\_up\_replay}, \lean{decideFirst\_giving\_up\_replay}; the point of no return \lean{isLeast\_noReturn\_iff}, \lean{existsUnique\_noReturn}, \lean{ae\_rerun\_fails\_iff}, \lean{lt\_noReturn\_of\_success}, \lean{Examples.noReturn\_after\_two}\\
Proposition~\ref{prop:redraw} & \lean{replayPrice}, \lean{replayPriceExact}, \lean{replayPriceIntervalTest}, \lean{Examples.stillStep\_draws}\\
Proposition~\ref{prop:inexact} & \lean{inexactReplay}, \lean{inexactReplayOnAverage}, \lean{inexactReplayAttained}; what it needs \lean{Examples.independentFaults\_not\_enough}, \lean{Examples.change\_must\_not\_look\_ahead}\\
Proposition~\ref{prop:cost}, Appendix~\ref{sec:cost} & \lean{isCorrectPlan\_lastSuccess}, \lean{le\_reruns\_of\_isCorrectPlan}, \lean{isCorrectPlan\_bisect}; the search with random reruns \lean{searchGoesBack}, \lean{enoughRounds}, \lean{searchNeeds}, \lean{searchNeedsWithoutLimit}, \lean{searchOrder}, \lean{searchOrderSmall}, \lean{searchByBisection}, \lean{searchNumbers}; real reruns of any agent \lean{searchForAgents}; the agents of the lower bounds \lean{searchAgents}\\
Theorem~\ref{thm:often}, Example~\ref{ex:five} & the bounds \lean{pairRange}; (a) \lean{rescueRangeAttained}, \lean{Examples.rescueRange\_needs\_four\_steps}; (b) \lean{equallyLikelyRangeAttained}; (c) \lean{unlikelyTokensRange}, \lean{unlikelyTokensRangeAttained}; \lean{Examples.fiveSteps}, \lean{Examples.fiveSteps\_recursion}, \lean{Examples.fiveSteps\_chances}, \lean{Examples.fiveSteps\_programs}\\
Remark~\ref{rem:averages} & any question \lean{pairRangeAttained}, \lean{Examples.threeSteps}, \lean{Examples.noShortInterval}; better score \lean{Examples.isBetter\_recursion}, \lean{Examples.le\_isBetter}, \lean{Examples.isBetter\_attained}; mean gain \lean{Examples.improvement\_recursion}, \lean{Examples.le\_improvement}, \lean{Examples.improvement\_attained}; runs that also differ at step $t$ \lean{rescueRateRange}, \lean{rescueRateRange\_of\_one\_other}, \lean{Examples.rescueRateNeedsThreeSteps}; two wordings of one message (Appendix~\ref{sec:partners}) \lean{Examples.wordings\_close\_the\_gap}\\
Real continuations & In \lean{ContinuousPartners}, \lean{pairLaw\_bicausal}, \lean{partnerRealization}, \lean{pathRanks}, \lean{partnerPath}, \lean{realPartnerDensity}, \lean{realSamplerBounds}, \lean{atomlessSamplerExtrema}, \lean{realSamplerExtrema}\\
Corollary~\ref{cor:copies} & \lean{copiesMakeExact}\\
Theorem~\ref{thm:two}, Example~\ref{ex:two} & the bounds \lean{twoChangesRange}; (a) \lean{twoChangesRangeOfOrderedChances}, for $m\le3$ \lean{twoChangesRangeAttained}; (b) \lean{Examples.twoChangesRange\_needs\_three\_steps}; (c) the reductions \lean{exists\_sampler\_iff\_half\_zero\_block}, \lean{twoChangesEncodeBlocks}; short certificates \lean{exists\_least\_twoChanges\_certificate}, \lean{exists\_greatest\_twoChanges\_certificate}; \lean{Examples.fourSteps}, \lean{Examples.fourSteps\_recursion}, \lean{Examples.fourSteps\_each}; unlikely tokens off the run do not help \lean{Examples.twoChangesWithUnlikelyTokens}\\
Theorem~\ref{thm:ordered}, Example~\ref{ex:progress} & (a) \lean{rescueRangeOfOrderedChances}, for $m\le4$ \lean{rescueRangeAttained}; (b) \lean{leastRescueOfOrderedChances}; (c) \lean{twoChangesRangeOfOrderedChances}; agents that make progress \lean{OrderedBy.orderedChances}, two states \lean{orderedChances\_of\_two\_values}; the order has to start at this level \lean{Examples.rescueRange\_needs\_third\_level}, \lean{Examples.twoChangesRange\_needs\_third\_level}; \lean{Examples.progress}, \lean{Examples.progress\_chances}, \lean{Examples.progress\_spoiled}, \lean{Examples.progress\_same\_bits}, \lean{Examples.progress\_complemented\_bits}, \lean{Examples.sameBits\_never\_rescue}\\
Appendix~\ref{sec:cost-range}, hardness & demands on two variables that have a common model exactly if a graph has a colouring \lean{twoVariablesEncodeColourings}, \lean{twoVariablesOrder}\\
Theorem~\ref{thm:hard}(a) & the reductions \lean{rescueEncodesColourings}, \lean{le\_rescue\_of\_le\_badEdges}, \lean{exists\_sampler\_rescue\_eq\_badEdges}, \lean{exists\_sampler\_iff\_colorable\_three}, \lean{exists\_sampler\_saves\_all\_iff\_colorable}; short certificates \lean{exists\_least\_certificate}, \lean{exists\_greatest\_certificate}\\
Theorem~\ref{thm:hard}(b) & \lean{plansGiveTheRange}, \lean{acceptedPlansCorrect}, \lean{rescueEndsCorrect}; the number of steps of the program \lean{rescueEndsCount}, \lean{rescueEndsCountByLength}; two changes \lean{plansGiveTheReplayRange}, \lean{replayEndsCorrect}, \lean{replayEndsCount}\\
Theorem~\ref{thm:hard}(c) & the least probability \lean{roleRescueMinimum}, from \lean{roleColouringMinimum}. Repeated tests \lean{Amplify.Tests.lower}, \lean{Amplified.rounds}, \lean{Amplify.zero\_mem}, \lean{Amplify.lower}\\
Appendix~\ref{app:hard}, the remarks & samplers that read only the law \lean{lawRescueEncodesColourings}; the upper end for two changes \lean{twoChangesUpperEncodesBlocks}\\
Proposition~\ref{prop:few} & (a) \lean{rescueFewTokens}, \lean{rescueFewTokensSearch}, \lean{rescueFewTokensEndpoints}, \lean{RescueTime.thirdStepProgramBits}, \lean{CouplingSearch.integerSearchTime}, \lean{CouplingSearch.pairBitWork\_le}, \lean{RescueTime.rescueOptimalityCertificates}, \lean{RescueTime.rescueSearchCertificates}, \lean{FewTime.exactFlow}, \lean{FewTime.flowRatio}; (b), the finite reduction \lean{rescueChecksPairs}, \lean{rescueEncodesMatching}, \lean{rescueEncodesColouring}, \lean{matchingKernelSize}, \lean{endsKernelSize}. Zero cost exactly for satisfiable formulas \lean{LiteralBins.zero\_iff}\\
Proposition~\ref{prop:states} & \lean{stateRange}, \lean{gridTablesAreClose}, \lean{stateRangeOnGrid}, \lean{gridPassSize}; the example \lean{Examples.twoStates\_ranges}. Collapse to successor states \lean{rescueStateTransitions}. Counted pass \lean{StateAgent.rescueGridCount}. Integer feasibility in \lean{StateElimination}, \lean{solve\_program}\\
Proposition~\ref{prop:average} & \lean{longAverages}, \lean{longAveragesAnyReplay}, \lean{longAveragesOneTable}, \lean{longAveragesCoins}, \lean{longAverageRate}. The examples \lean{Examples.track\_blame}, \lean{Examples.track\_average}, \lean{Examples.track\_cost}, \lean{Examples.decision\_blame}\\
Theorem~\ref{thm:split}, Remark~\ref{rem:weaker}, Example~\ref{ex:timing} & \lean{uniqueFairSplit}, \lean{Examples.fairSplitNeedsEveryProperty}, for the Shapley value of the noises \lean{Examples.noiseShapley\_only\_pairingFree\_fails}; credits in Example~\ref{ex:opposite} \lean{Examples.credits\_orderRun}; \lean{isFairSplit\_iff}, \lean{Examples.weaker\_properties\_independent}; \lean{Examples.zero\_credit\_matters\_half}; how the parts behave \lean{Sensitivity.\allowbreak Luck.\allowbreak ChanceTree.\allowbreak credit\_mean\_zero}, \lean{Sensitivity.\allowbreak Luck.\allowbreak ChanceTree.\allowbreak estimate\_unbiased}, \lean{Sensitivity.\allowbreak Luck.\allowbreak proposerChronologicalCredit\_eq\_credit}\\
Remark~\ref{rem:shapley} & \lean{actionCreditFormula}, \lean{actionCreditRange}, \lean{actionCreditTotal}; its example \lean{Examples.credit\_three\_bits}, \lean{Examples.exists\_otherAnswer\_eq}, \lean{Examples.chronological\_three\_bits}; independent answers \lean{Examples.otherAnswer\_of\_indepFun}; two samplers \lean{Examples.least\_credits\_need\_two\_samplers}\\
Theorem~\ref{thm:pairing}, Remark~\ref{rem:nearly} & \lean{whichPairing}; same blame for all stable samplers \lean{blame\_eq\_of\_stable}; two tokens \lean{twoTokens}; nearly stable samplers \lean{BanInvariance.nearlyGumbel}, with rates \lean{Stability.Ternary.nearRemoval}, \lean{Stability.Jitter.ternaryRemovalLower}; samplers for countably many laws \lean{BanInvariance.exact\_grid\_ban\_identifies\_sampler}\\
Theorem~\ref{thm:lists} & (a) \lean{pairIsForcedIff}, with zeros \lean{pairIsForcedIffLowersOne}; (b) \lean{jointIsForced\_iff\_forall\_pair}, \lean{jointIsForcedIffStar}, \lean{jointIsForcedIffMiddle}; its example \lean{Examples.two\_stable\_pairings}, \lean{Examples.joint\_laws\_differ}, \lean{Examples.third\_law\_forces\_pairing}, \lean{Examples.both\_zero\_of\_third\_law}; point masses \lean{Examples.pointMass\_pairIsForced}\\
Proposition~\ref{prop:lists-zeros} & \lean{pairIsForcedIffLowersOne}, \lean{jointIsForcedIffPairs}, \lean{jointIsForced\_iff\_lowersOne}. Decoder laws \lean{servedLaws\_jointIsForced\_iff\_lowersOne}\\
Theorem~\ref{thm:lists-infinite} & \lean{jointLawIsForcedIffTests}, \lean{JointInfinite.finiteAnswerTable}, \lean{servedLaws\_jointLawIsForced\_iff\_tests}, \lean{jointLawFromFiniteLists}, \lean{servedLaws\_jointLawIsForced\_of\_unbounded}\\
Short and long lists & short lists \lean{stayingIsForced}, \lean{fewLawsForceStaying}, \lean{noFiniteListIsEnough}; long lists \lean{longListsComeClose}, \lean{longLists\_gumbel}; the linear program for a finite list \lean{allowedChancesAreAProgram}; four tokens \lean{Examples.fourToken\_two\_laws}, \lean{Examples.fourToken\_stay\_laws}, \lean{Examples.fourToken\_mixed\_laws}, \lean{Examples.fourToken\_gumbel}; even permutations \lean{BanInvariance.Examples.even\_rankings}\\
Corollary~\ref{cor:g-agree} & \lean{onlyGumbelNearby}; if all pairs of laws are compared \lean{onlyGumbel}; answers with any names \lean{labelsAreTokens}; a common list of random pairs \lean{commonListKeepsClose}\\
Proposition~\ref{prop:close} & \lean{gumbel\_close\_iff}, \lean{gumbel\_close\_rollout}; for changes \lean{gumbel\_worse\_le}, \lean{gumbel\_rescue\_le\_mul}; its numerical example \lean{Examples.worse\_replay}; keep or redraw \lean{keepOrRedrawIsGumbel}\\
Proposition~\ref{prop:linked}, Appendix~\ref{app:linked} & \lean{looksRight\_rescue\_iff}, \lean{looksRight\_blame\_iff}; its example \lean{Examples.linkedNoises}, \lean{Examples.independentNoises}; two agents and two coins \lean{Examples.privateViews\_interval}, \lean{Examples.privateViews}, \lean{Examples.exists\_privateViews}; the same two ranges if all steps may share randomness, in the namespace \lean{WhichStep.\allowbreak Joint} \lean{linked\_blame}; recovery step by step misses the link \lean{Examples.revival\_misses\_link}\\
\end{longtable}}

The printed theorem of Moulton and Jiang \cite[Theorem IV.4]{moulton2018} also says which pair of laws loses. This is false for four tokens, as the Lean example \lean{OraclePrediction.\allowbreak Examples.\allowbreak exists\_sampler\_improving\_endpoint\_agreement} shows. The part used in Appendix~\ref{sec:pairing} is right.

\subsection{Recovering functional parents}

These theorems are in the namespaces \lean{WhichStep.\allowbreak Parents} and \lean{WhichStep.\allowbreak Parents.\allowbreak Examples}. Lean defines $T^*$ with finite unit laws and proves that all laws with measurable comparisons of the answers give the same $T^*$.

{\linespread{0.96}\footnotesize\renewcommand{\lean}[1]{\texttt{#1}}\setlength{\LTpre}{6pt}\setlength{\LTpost}{6pt}\renewcommand{\arraystretch}{0.97}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.235\textwidth}>{\raggedright\arraybackslash}p{0.735\textwidth}@{}}
\toprule
Result & Lean names\\
\midrule
\endhead
\bottomrule
\endlastfoot
Definition~\ref{def:parent} & \lean{mem\_iff\_pivotal}, \lean{mem\_functionalParents}, \lean{parentSignal\_iff}, \lean{exists\_parentSignal}, \lean{parentSignal\_const}; reading one mechanism \lean{answer\_eq\_mech}, \lean{perform\_eq\_table}, \lean{trial\_record\_iff}\\
Proposition~\ref{prop:read-errors} & \lean{readCorrects\_iff}, \lean{readCorrects\_all\_deletions}. Finite populations \lean{ReadCorrects.population}. Decoder switches \lean{switches\_of\_missing}\\
Theorem~\ref{thm:adaptive-reads} & \lean{adaptiveReadSimulation}, \lean{adaptiveReadCover}, \lean{adaptiveReadPrice}, \lean{adaptiveReadList}, \lean{switches\_of\_confirmed\_reads}. Sparse trees \lean{sparseAdaptiveReads}, \lean{sparseAdaptiveRate}, \lean{switches\_of\_sparse\_reads}. List construction \lean{groupedConstruction}, \lean{groupedConstructionRate}, \lean{switches\_of\_constructed\_list}\\
The least number of reads $T^*$ & \lean{recovers\_leastReads}, \lean{recovers\_of\_random\_tree}; laws with measurable comparisons \lean{ParentLaw.ae\_dependsOn}, \lean{finitePopulationsSuffice}, \lean{leastReads\_everyLaw}, \lean{failure\_attempt\_le}, \lean{failure\_timeouts\_le}, \lean{failure\_exploreStage\_le}\\
Classical baseline, whole graphs & \lean{search\_program\_parents}, \lean{verifiesPairs\_of\_targets}; \lean{wholeGraph}, \lean{wholeGraph\_program}, \lean{wholeGraph\_everyLaw}; \lean{recovers\_table}, \lean{learnFunction}\\
Examples in Appendices~\ref{sec:parent-intro} and~\ref{sec:parent-setting} & two fair bits \lean{Examples.cancelling\_hard\_laws}, \lean{Examples.cancelling\_same\_unit}, \lean{Examples.cancelling\_parent}, \lean{Examples.cancelling\_uniform}, \lean{Examples.cancelling\_marginal}, \lean{Examples.cancelling\_set\_all}, \lean{Examples.cancelling\_empty\_graph}, \lean{Examples.cancelling\_unfaithful}, \lean{Examples.cancelling\_not\_faithfulRead}, \lean{Examples.cancelling\_child\_unchanged}; restricted edits \lean{Examples.diagonal\_edits\_fail}; a hidden path \lean{Examples.hidden\_link\_reads}, \lean{Examples.hidden\_link\_runs}, \lean{Examples.hidden\_link\_not\_direct}\\
Proposition~\ref{prop:wait} & bisection \lean{locate\_correct}, \lean{locate\_depth}; \lean{le\_discoveryMass}, \lean{miss\_le\_binomial}, \lean{pairedDiscovery}; \lean{stageWaiting}, \lean{waitingRecursion}, \lean{waitingCost}, \lean{isGreatest\_miss}; pairs of units \lean{le\_pairDisagreement\_uniform}, \lean{pairDisagreement\_single}\\
Example~\ref{ex:cost}, Table~\ref{tab:budgets} & \lean{sum\_openStages}, \lean{Examples.mass\_390}, \lean{Examples.shortfall\_390}, \lean{Examples.isLeast\_waiting}, \lean{Examples.isLeast\_miss}, \lean{Examples.reads\_timeouts\_six}, \lean{Examples.reads\_timeouts\_five}, \lean{Examples.reads\_binomial}, \lean{Examples.reads\_waiting}, \lean{Examples.reads\_exploration}\\
Theorem~\ref{thm:explore} & \lean{sameUnitGain}, \lean{full\_sensitivity\_gain}, \lean{explorationCost}, \lean{explore\_failure\_le}, \lean{leastReads\_le\_rate}; the inequality \eqref{eq:weights} on the cube \lean{WhichStep.\allowbreak Basic.\allowbreak Combinatorics.\allowbreak cube\_boundary\_sum}\\
Lower bounds \eqref{eq:pattern}, \eqref{eq:count}, \eqref{eq:columns} & \lean{hiddenPatternBound}, \lean{le\_arrayCost}, \lean{everyMethodPays}; \lean{correct\_supports\_le}, \lean{count\_supports}; \lean{columns\_look\_alike}\\
Corollary~\ref{cor:rate} & \lean{explicitRate}, \lean{fixedConfidenceRate}\\
Theorem~\ref{thm:arrays}, \eqref{eq:arrays} & \lean{exists\_arrays}, \lean{groupedArrays}, \lean{arrayCost\_le}, \lean{grouped\_lower}, \lean{grouped\_upper}, \lean{mean\_unsettled\_le}, \lean{few\_insensitive}, \lean{mean\_crowded\_le}, \lean{arrayMiss\_single}\\
Equations~\eqref{eq:witness}, \eqref{eq:gain} & \lean{list\_miss}, \lean{list\_bound}; \lean{powerGain}, with the mean number of flips that leave a set \lean{WhichStep.\allowbreak Basic.\allowbreak Combinatorics.\allowbreak sum\_inner\_directions\_le}, \lean{WhichStep.\allowbreak Basic.\allowbreak Combinatorics.\allowbreak le\_sum\_boundaryDirections}\\
\end{longtable}}

%% file: experiment.tex
\section{Empirical illustrations}\label{app:illustrations}

The following studies illustrate two distinctions in the proofs. The first holds the old intervention table fixed and changes the description of a decision. The second holds a decoder's conditional probabilities fixed and varies the joint law of its answers. The theorems use neither set of observations.

\subsection{Which edit accounts for a successful repair?}\label{sec:recorded-tests}

A debugging tool tries changes at several steps of a failed run. If two edits both work, does it matter whether the report records which one was needed first?

We used the released CausalFlow records for MBPP \cite{bgflow,bgflowdata}. The authors' results file specifies one run with $971$ distinct tasks. Of $448$ initial failures, $201$ had at least one successful repair. A trace counts once even when several proposals worked. These are the counts in the released data. The MBPP row of Table~1 in the preprint has inconsistent totals.

For each failed run let $A,B,C$ indicate that some successful repair was recorded at the reasoning step, the first tool call, or the model response, respectively. All recorded successes were at these three steps. We audit the tool's decision to count the run as fixed, $Y=A\lor B\lor C$. The inputs are the three recorded opportunities for repair. Changing one removes or supplies that opportunity while leaving the other two fixed. This question differs from which original mistake caused the failure.

Add one bit $L$ saying that a later repair worked and was needed because the first step had no successful repair. In the staged audit
\[
             L=(1-A)(B\lor C),\qquad Y=A\lor L .
\]
This staged audit is our own description. The records do not say that any tool decided in this way. The decision is unchanged under every intervention on the three old inputs. A passive copy of $L$, ignored by the decision, leaves all three definitions unchanged too. The difference appears when the decision reads $L$ and the auditor can hold it fixed.

Take $(A,B,C)=(1,0,1)$. Under the modified definition neither step alone was a cause in the \emph{flat} audit, the one without $L$. In the staged audit hold $L$ at its actual zero and change $A$ to zero. Now $A$ is a cause on its own. Under the original and updated definitions both successful steps qualified separately in the flat audit. In the staged audit $C$ loses that status. A contingency removing the first success fails the restoration test when $L$ is held at zero.

\begin{center}
\small
\begin{tabular}{lrr}
\toprule
Which repair gets priority? & Successful traces & Changed sets of single causes among $A,B,C$\\
\midrule
Passive recording & 201 & 0\\
Reasoning first & 201 & 69\\
Tool call first & 201 & 17\\
Model response first & 201 & 71\\
\bottomrule
\end{tabular}
\end{center}

For each definition the set of those among $A$, $B$ and $C$ that are causes on their own changes precisely when the priority step and at least one other step both had a successful repair. The added bit $L$ is not counted. It is a cause on its own exactly when the priority step had no successful repair. The records need no assumed order of execution. The order is a choice of the auditor. The $69$ cases include $56$ like the example, two with the first two steps and $11$ with all three.

The same distinction matters inside the checker. On $34{,}789$ rejected submissions with three recorded binary test outcomes \cite{bgdata}, letting the second test reject only after the first passes changed which of the three tests are causes on their own on $27{,}802$ under the original and updated definitions and $1{,}734$ under the modified one. These are separate records. The programs and counts for this section, and for the two vetoes of \cite{bgaudit}, are collected separately in the evidence archive. Its \texttt{README.md} describes the data sources. The script \texttt{run\_all.py} reproduces the comparisons from the stored counts and logits.

\paragraph{Which conclusions survive every refinement?}
For a disjunction of recorded bits the smallest group certain to include a blamed input consists of all the ones. Turning them all off is necessary and sufficient to reverse the decision with the other inputs fixed (Theorem~\ref{thm:range3}). Among the $201$ repaired traces this group is a singleton on $128$, a pair on $62$ and all three on $11$. A report picking one step on those last $73$ traces depends on additional choices about the model. Among the $34{,}789$ rejected submissions the counts are respectively $3{,}822$, $4{,}899$ and $26{,}068$.

\subsection{Checking every edit on a pretrained decoder}\label{app:decoder-test}

We can ask a small language model which tokens are possible even after an edit that its sampler could never make. We used the released weights of Pythia-14M \cite{bgpythia,bgpythia14}, a six-layer decoder with the GPT-NeoX design \cite{bgneox}. We tested a constrained numerical task so that we could query every history.

\paragraph{The task.}
For each $j=0,\ldots,9$ start with the three numbers $j,j+1,j+2$ and allow the next four numbers as the vocabulary at \emph{each} remaining step. For each $j=6,\ldots,15$ do the same counting down. The prompt starts with the first number. A space precedes each subsequent number and is part of its token. The model emits three tokens and succeeds if they continue in the specified direction, with skips allowed. For example, after $6\ 5\ 4$ the allowed tokens are $3,2,1,0$. Both $3\ 2\ 1$ and $2\ 1\ 0$ succeed. The record $0\ 0\ 0$ fails.

\paragraph{The sampling rule.}
At every history retain the two allowed tokens with largest logits. Round logits to eight decimal places, apply softmax to those two and round the higher probability to the nearest millionth, using the remainder for the other. We evaluated $1+4+16=21$ prefixes per prompt, including the prefixes ruled out by the truncation. Two programs, one with a full causal attention matrix and one with a cache of past keys and values, agreed on all $1{,}680$ allowed logits to within $10^{-8}$. The smallest gap between the second and third logits was over $0.00127$. These numerical checks concern this implementation. The enumeration below is exact for the published rounded rows.

\paragraph{The effect of seeing the whole kernel.}
There are eight positive-probability records per prompt. We counted each once, regardless of its probability. Of the $160$ records, $154$ failed. We used the two backward tests and checked them against all $2{,}992$ restrictions of legal tables to the prefixes of successful transcripts, summed over the failures. Every restriction extends to a legal table since the omitted rows are unconstrained apart from individual support and the record. All verdicts agreed.

Among the $462$ single steps in failed records, $61$ were certain to pass before refinement, $330$ could never pass and $71$ had both possibilities. The $61$ remain causes on their own under all three definitions and all refinements. The $330$ are excluded as singleton modified causes under the promise of Theorem~\ref{thm:honest}. With unrestricted refinements every one of them could still be a cause.

For comparison, with just the grammar and record we allowed all four replies after an unobserved prefix. Consulting the decoder ruled out $150$ additional singleton passes. It also certified two more groups. After $15\ 14\ 13$ the two records were $10\ 10\ 12$ and $9\ 10\ 12$. Force the first two positions to $12\ 11$. The model can only finish with $10$ or $9$, so at least one of the first two positions is blamed in every refinement. Allowing every response after $12\ 11$ loses this certificate.

\paragraph{The effect of independent inputs.}
For every failed record and each of the eight groups, we computed the minimum in Theorem~\ref{thm:ind-quantile}. We also enumerated the vertices of both nontrivial conditional row polytopes, projecting away rows outside successful paths. Such rows can be extended independently. All $1{,}232$ pairs of calculations agreed exactly. The minimum lay strictly between zero and one in $42$ cases. Allowing linked inputs as in Theorem~\ref{thm:linked-paths} reduced the minimum in $29$ cases over $21$ records, including $13$ singleton cases. In $27$ of the $29$ the new minimum was zero.

Take again $6\ 5\ 4$ with record $0\ 0\ 0$. Changing the first output succeeds if a first output of $3$ would be followed by $2$, or one of $2$ by $1$. In either case hold the final zero. There are no other ways to pass with only the first position editable. The two response probabilities are $0.366195$ and $0.402694$. The recorded second zero has probability $0.726722$ at its own prefix. With independent step inputs, align both responses as far outside that event as possible. The minimum probability of blaming the first output is therefore
\[
        \frac{0.402694+0.726722-1}{0.726722}
         =\frac{64708}{363361}\simeq0.1781 .
\]
With linked inputs the event of both later zeros has mass $0.726722\cdot0.783432$. Its complement can accommodate both responses together, even while each individual chain retains its product law. The minimum is now zero. These are bounds over implementations of the specified decoder. They describe neither the frequency of mistakes in an unrestricted language model nor the behavior of one particular random-number generator.

%% file: paper.bbl
\begin{thebibliography}{218}
\bibitem{albantakis19} L.~Albantakis, W.~Marshall, E.~Hoel and G.~Tononi. What caused what? A quantitative account of actual causation using dynamical causal networks. \href{https://doi.org/10.3390/e21050459}{\emph{Entropy}} 21(5):459, 2019. \href{https://arxiv.org/abs/1708.06716}{arXiv:1708.06716}.
\bibitem{alechina17} N.~Alechina, J.~Y. Halpern and B.~Logan. Causality, responsibility and blame in team plans. \href{https://arxiv.org/abs/2005.10297}{arXiv:2005.10297}, 2020. In print: \emph{AAMAS}, pages 1091--1099, 2017.
\bibitem{pact2026} AllSpark Team. PACT: from credit assignment to critic alignment. \href{https://arxiv.org/abs/2609.26355}{arXiv:2609.26355}, 2026.
\bibitem{alrajeh20} D.~Alrajeh, H.~Chockler and J.~Y. Halpern. Combining experts' causal judgments. \href{https://doi.org/10.1016/j.artint.2020.103355}{\emph{Artificial Intelligence}} 288:103355, 2020. \href{https://arxiv.org/abs/2005.10180}{arXiv:2005.10180}.
\bibitem{altschuler2021} J.~M. Altschuler and E.~Boix-Adser\`a. Hardness results for multimarginal optimal transport problems. \href{https://arxiv.org/abs/2012.05398}{arXiv:2012.05398}, 2020. In print: \href{https://doi.org/10.1016/j.disopt.2021.100669}{\emph{Discrete Optimization}} 42:100669, 2021.
\bibitem{andreasguenther24} H.~Andreas and M.~G\"unther. A regularity theory of causation. \href{https://doi.org/10.1111/papq.12447}{\emph{Pacific Philosophical Quarterly}} 105(1):2--32, 2024.
\bibitem{andrewsdidelez2021} R.~M. Andrews and V.~Didelez. Insights into the cross-world independence assumption of causal mediation analysis. \href{https://doi.org/10.1097/EDE.0000000000001313}{\emph{Epidemiology}} 32(2):209--219, 2021. \href{https://arxiv.org/abs/2003.10341}{arXiv:2003.10341}.
\bibitem{angelspinka2021} O.~Angel and Y.~Spinka. Pairwise optimal coupling of multiple random variables. \href{https://arxiv.org/abs/1903.00632v2}{arXiv:1903.00632v2}, 2021.
\bibitem{angluin2009b} D.~Angluin, J.~Aspnes, J.~Chen, D.~Eisenstat and L.~Reyzin. Learning acyclic probabilistic circuits using test paths. \href{https://jmlr.org/papers/v10/angluin09a.html}{\emph{Journal of Machine Learning Research}} 10:1881--1911, 2009.
\bibitem{angluin} D.~Angluin, J.~Aspnes, J.~Chen and L.~Reyzin. Learning large-alphabet and analog circuits with value injection queries. \href{https://doi.org/10.1007/s10994-008-5048-8}{\emph{Machine Learning}} 72(1--2):113--138, 2008.
\bibitem{angluin2009} D.~Angluin, J.~Aspnes, J.~Chen and Y.~Wu. Learning a circuit by injecting values. \href{https://doi.org/10.1016/j.jcss.2008.07.004}{\emph{Journal of Computer and System Sciences}} 75(1):60--77, 2009.
\bibitem{anne2026trace} C.~Anne, D.~S. Anantaneni and S.~Chalavadi. When redaction breaks debugging: measuring and mitigating diagnostic information loss in LLM agent traces. \href{https://arxiv.org/abs/2612.23685v1}{arXiv:2612.23685v1}, 2026.
\bibitem{austrin2014} P.~Austrin, R.~O'Donnell, L.-Y. Tan and J.~Wright. New NP-hardness results for 3-coloring and 2-to-1 label cover. \href{https://arxiv.org/abs/1210.5648}{arXiv:1210.5648}, 2012. In print: \href{https://doi.org/10.1145/2537800}{\emph{ACM Transactions on Computation Theory}} 6(1):1--20, 2014.
\bibitem{avis2004} D.~Avis, H.~Imai, T.~Ito and Y.~Sasaki. Deriving tight Bell inequalities for 2 parties with many 2-valued observables from facets of cut polytopes. \href{https://arxiv.org/abs/quant-ph/0404014}{arXiv:quant-ph/0404014}, 2004.
\bibitem{azar1992} Y.~Azar, A.~Z. Broder, A.~R. Karlin, N.~Linial and S.~Phillips. Biased random walks. \href{https://doi.org/10.1145/129712.129713}{\emph{STOC}}, pages 1--9, 1992.
\bibitem{backhoff2017} J.~Backhoff, M.~Beiglb\"ock, Y.~Lin and A.~Zalashko. Causal transport in discrete time and applications. \href{https://arxiv.org/abs/1606.04062}{arXiv:1606.04062}, 2016. In print: \href{https://doi.org/10.1137/16M1080197}{\emph{SIAM Journal on Optimization}} 27(4):2528--2562, 2017.
\bibitem{baier21} C.~Baier, F.~Funke and R.~Majumdar. A game-theoretic account of responsibility allocation. \href{https://doi.org/10.24963/ijcai.2021/244}{\emph{IJCAI}}, pages 1773--1779, 2021. \href{https://arxiv.org/abs/2105.09129}{arXiv:2105.09129}.
\bibitem{baldwinneufeld04} R.~A. Baldwin and E.~Neufeld. The structural model interpretation of the NESS test. \href{https://doi.org/10.1007/978-3-540-24840-8_21}{\emph{Canadian AI}}, LNAI 3060:292--307, 2004.
\bibitem{barbera1986} S.~Barber\`a and P.~K. Pattanaik. Falmagne and the rationalizability of stochastic choices in terms of random orderings. \href{https://doi.org/10.2307/1911317}{\emph{Econometrica}} 54(3):707--715, 1986.
\bibitem{agentrx2026} S.~Barke, A.~Goyal, A.~Khare, A.~Singh, S.~Nath and C.~Bansal. AgentRx: diagnosing AI agent failures from execution trajectories. \href{https://doi.org/10.18653/2026.findings-emnlp.598}{\emph{Findings of EMNLP}}, pages 12610--12639, 2026. \href{https://arxiv.org/abs/2602.02475}{arXiv:2602.02475}.
\bibitem{baumgartner13} M.~Baumgartner. A regularity theoretic approach to actual causation. \href{https://doi.org/10.1007/s10670-013-9438-3}{\emph{Erkenntnis}} 78(S1):85--109, 2013.
\bibitem{cna26} M.~Baumgartner and M.~Amb\"uhl. cna: an R package for configurational causal inference and modeling. Vignette of the \href{https://CRAN.R-project.org/package=cna}{R package cna}, version 4.1.0, 2026.
\bibitem{baumgartnerfalk23} M.~Baumgartner and C.~Falk. Boolean difference-making: a modern regularity theory of causation. \href{https://doi.org/10.1093/bjps/axz047}{\emph{British Journal for the Philosophy of Science}} 74(1):171--197, 2023.
\bibitem{bavarian2020} M.~Bavarian, B.~Ghazi, E.~Haramaty, P.~Kamath, R.~L. Rivest and M.~Sudan. Optimality of correlated sampling strategies. \href{https://arxiv.org/abs/1612.01041}{arXiv:1612.01041}, 2016. In print: \href{https://doi.org/10.4086/toc.2020.v016a012}{\emph{Theory of Computing}} 16(12):1--18, 2020.
\bibitem{beckers21} S.~Beckers. Equivalent causal models. \href{https://doi.org/10.1609/aaai.v35i7.16771}{\emph{AAAI}} 35(7):6202--6209, 2021. \href{https://arxiv.org/abs/2012.05603}{arXiv:2012.05603}.
\bibitem{beckers21ness} S.~Beckers. The counterfactual NESS definition of causation. \href{https://arxiv.org/abs/2012.05123}{arXiv:2012.05123}, 2020. In print: \href{https://doi.org/10.1609/aaai.v35i7.16772}{\emph{AAAI}} 35(7):6210--6217, 2021.
\bibitem{beckers25} S.~Beckers. Actual causation and nondeterministic causal models. \href{https://proceedings.mlr.press/v275/beckers25a.html}{\emph{CLeaR}}, PMLR 275:514--532, 2025. \href{https://arxiv.org/abs/2503.07849}{arXiv:2503.07849}.
\bibitem{beckers2025} S.~Beckers. Causal counterfactuals reconsidered. \href{https://arxiv.org/abs/2512.12804}{arXiv:2512.12804}, 2025.
\bibitem{beckers2026} S.~Beckers. Large language models as nondeterministic causal models. \href{https://doi.org/10.24963/kr.2026/80}{\emph{KR}}, pages 849--859, 2026. \href{https://arxiv.org/abs/2509.22297}{arXiv:2509.22297}.
\bibitem{beckers19} S.~Beckers and J.~Y. Halpern. Abstracting causal models. \href{https://doi.org/10.1609/aaai.v33i01.33012678}{\emph{AAAI}} 33(1):2678--2685, 2019. \href{https://arxiv.org/abs/1812.03789}{arXiv:1812.03789}.
\bibitem{beckersvennekens17} S.~Beckers and J.~Vennekens. The transitivity and asymmetry of actual causation. \href{https://doi.org/10.3998/ergo.12405314.0004.001}{\emph{Ergo}} 4(1):1--27, 2017.
\bibitem{beckersvennekens18} S.~Beckers and J.~Vennekens. A principled approach to defining actual causation. \href{https://doi.org/10.1007/s11229-016-1247-1}{\emph{Synthese}} 195(2):835--862, 2018.
\bibitem{beiglbock2022} M.~Beiglb\"ock, G.~Pammer and S.~Schrott. Denseness of biadapted Monge mappings. \href{https://arxiv.org/abs/2210.15554}{arXiv:2210.15554}, 2022. In print: \href{https://doi.org/10.1214/23-AIHP1431}{\emph{Annales de l'Institut Henri Poincar\'e, Probabilit\'es et Statistiques}} 61(1):329--349, 2025.
\bibitem{bendaniel2026} S.~Ben Daniel. Causal distance: comparing randomized computations that must be matched in time. \href{https://arxiv.org/abs/2612.12703}{arXiv:2612.12703}, 2026.
\bibitem{bgpythia} S.~Biderman et al. Pythia: a suite for analyzing large language models across training and scaling. \href{https://proceedings.mlr.press/v202/biderman23a.html}{\emph{ICML}}, PMLR 202:2397--2430, 2023. \href{https://arxiv.org/abs/2304.01373}{arXiv:2304.01373}.
\bibitem{birkhoff1946} G.~Birkhoff. Tres observaciones sobre el \'algebra lineal. \emph{Universidad Nacional de Tucum\'an, Revista, Serie A} 5:147--151, 1946.
\bibitem{bgneox} S.~Black et al. GPT-NeoX-20B: an open-source autoregressive language model. \href{https://doi.org/10.18653/v1/2022.bigscience-1.9}{\emph{BigScience Workshop}}, pages 95--136, 2022. \href{https://arxiv.org/abs/2204.06745v1}{arXiv:2204.06745v1}.
\bibitem{blanchard17} T.~Blanchard and J.~Schaffer. Cause without default. In H.~Beebee, C.~Hitchcock and H.~Price (eds.), \href{https://doi.org/10.1093/oso/9780198746911.003.0010}{\emph{Making a Difference: Essays on the Philosophy of Causation}}, pages 175--214. Oxford University Press, 2017.
\bibitem{bochman18} A.~Bochman. Actual causality in a logical setting. \href{https://doi.org/10.24963/ijcai.2018/239}{\emph{IJCAI}}, pages 1730--1736, 2018.
\bibitem{bgflow} A.~Bonagiri, D.~Borkar, G.~J. Anderias, S.~Rafatirad and H.~Homayoun. CausalFlow: causal attribution and counterfactual repair for LLM agent failures. \href{https://arxiv.org/abs/2605.25338v1}{arXiv:2605.25338v1}, 2026.
\bibitem{bgflowdata} A.~Bonagiri et al. \emph{CausalFlow Results Snapshot}. \href{https://github.com/BSAkash/CausalFlow/blob/b6fff1ff6b460f984b7aa486b0a71c6a4aca501e/RESULTS.md}{Run selection and revised counts} for runs of December 2025, revision \texttt{b6fff1ff6}.
\bibitem{bongers21} S.~Bongers, P.~Forr\'e, J.~Peters and J.~M. Mooij. Foundations of structural causal models with cycles and latent variables. \href{https://doi.org/10.1214/21-AOS2064}{\emph{Annals of Statistics}} 49(5):2885--2915, 2021. \href{https://arxiv.org/abs/1611.06221}{arXiv:1611.06221}.
\bibitem{braham11} M.~Braham and M.~van Hees. Responsibility voids. \href{https://doi.org/10.1111/j.1467-9213.2010.677.x}{\emph{Philosophical Quarterly}} 61(242):6--15, 2011.
\bibitem{broder2001} A.~Z. Broder and M.~Mitzenmacher. Completeness and robustness properties of min-wise independent permutations. \href{https://doi.org/10.1002/1098-2418(200101)18:1\%3C18::AID-RSA2\%3E3.0.CO;2-M}{\emph{Random Structures \& Algorithms}} 18(1):18--30, 2001.
\bibitem{bshouty} N.~H. Bshouty and A.~Costa. Exact learning of juntas from membership queries. \href{https://arxiv.org/abs/1706.06934}{arXiv:1706.06934}, 2017. In print: \href{https://doi.org/10.1016/j.tcs.2017.12.032}{\emph{Theoretical Computer Science}} 742:82--97, 2018.
\bibitem{buffalo2026} V.~Buffalo, C.~A.~B. Pearson and D.~Klein. Realizing common random numbers: event-keyed hashing for causally valid stochastic models. \href{https://arxiv.org/abs/2603.11084}{arXiv:2603.11084}, 2026.
\bibitem{burch2018} N.~Burch, M.~Schmid, M.~Morav\v{c}\'{\i}k, D.~Morrill and M.~Bowling. AIVAT: a new variance reduction technique for agent evaluation in imperfect information games. \href{https://doi.org/10.1609/aaai.v32i1.11481}{\emph{AAAI}} 32(1):949--956, 2018. \href{https://arxiv.org/abs/1612.06915}{arXiv:1612.06915}.
\bibitem{burnat26} F.~A.~D. Burnat. Responsibility bounds and representation sensitivity in monotone collusion models. \href{https://doi.org/10.1007/978-3-032-46902-1_24}{\emph{PRIMA 2026}}, LNAI 17237:412--428, 2027. Replication archive: \href{https://doi.org/10.5281/zenodo.23280353}{Zenodo}.
\bibitem{calbert} M.~R. Calbert and R.~E. Dougherty. Upper bounds for covering arrays of higher index. \href{https://arxiv.org/abs/2211.01209v2}{arXiv:2211.01209v2}, 2023.
\bibitem{caltais26} G.~Caltais, M.~Lopuha\"a-Zwakenberg and M.~Stoelinga. Actual causality in fault trees. \href{https://arxiv.org/abs/2607.01840}{arXiv:2607.01840}, 2026.
\bibitem{caradonna2026} P.~Caradonna and C.~Turansick. Identification in stochastic choice. \href{https://arxiv.org/abs/2602.19950}{arXiv:2602.19950}, 2026.
\bibitem{bgcs} CausalSmith. \lean{scm\_shapley\_sharedcoupling\_bounds\_v1}. Machine-generated research draft in the \href{https://github.com/Jiyuan-Tan/CausalSmith/tree/cf971ab5b76aa4202073c54a22a20c810a886aff}{CausalSmith research archive}, revision \texttt{cf971ab5b}, 2026.
\bibitem{chatzi2025} I.~Chatzi, N.~L. Corvelo Benz, E.~Straitouri, S.~Tsirtsis and M.~Gomez-Rodriguez. Counterfactual token generation in large language models. \href{https://proceedings.mlr.press/v275/chatzi25a.html}{\emph{CLeaR}}, PMLR 275:1291--1315, 2025. \href{https://arxiv.org/abs/2409.17027}{arXiv:2409.17027}.
\bibitem{bgaudit} V.~Chaughule, Y.~Zhang, M.~A. Tajwar, S.~A. Menta, S.~Vats, V.~Jain, A.~Chadha and D.~Chaudhary. Who makes the decision? Auditing an agentic LLM pipeline for illicit cryptocurrency transaction monitoring. \href{https://arxiv.org/abs/2611.29829v1}{arXiv:2611.29829v1}, 2026.
\bibitem{chen2026} R.~Chen. Pointwise optimality of the Angel--Spinka disagreement bound. \href{https://hexagonmath.org/abs/2612.00238v1}{Hexagon, research draft 2612.00238v1}, 2026.
\bibitem{chocklerhalpern04} H.~Chockler and J.~Y. Halpern. Responsibility and blame: a structural-model approach. \href{https://doi.org/10.1613/jair.1391}{\emph{Journal of Artificial Intelligence Research}} 22:93--115, 2004. \href{https://arxiv.org/abs/cs/0312038}{arXiv:cs/0312038}.
\bibitem{choo23} D.~Choo and K.~Shiragur. Subset verification and search algorithms for causal DAGs. \href{https://proceedings.mlr.press/v206/choo23a.html}{\emph{AISTATS}}, PMLR 206:4409--4442, 2023. \href{https://arxiv.org/abs/2301.03180}{arXiv:2301.03180}.
\bibitem{choo22} D.~Choo, K.~Shiragur and A.~Bhattacharyya. Verification and search algorithms for causal DAGs. \href{https://doi.org/10.52202/068431-0929}{\emph{NeurIPS}} 35:12787--12799, 2022. \href{https://arxiv.org/abs/2206.15374}{arXiv:2206.15374}.
\bibitem{christiansen2023} M.~C. Christiansen. On the decomposition of an insurer's profits and losses. \href{https://arxiv.org/abs/2112.11265}{arXiv:2112.11265}, 2021. In print: \href{https://doi.org/10.1080/03461238.2022.2079996}{\emph{Scandinavian Actuarial Journal}} 2023(1):51--70, 2023.
\bibitem{clarke23} C.~Clarke. Why your causal intuitions are corrupt: intermediate and enabling variables. \href{https://doi.org/10.1007/s10670-022-00570-6}{\emph{Erkenntnis}} 89(3):1065--1093, 2024.
\bibitem{cleve2004} R.~Cleve, P.~H{\o}yer, B.~Toner and J.~Watrous. Consequences and limits of nonlocal strategies. \href{https://arxiv.org/abs/quant-ph/0404076v2}{arXiv:quant-ph/0404076v2}, 2010. In print: \href{https://doi.org/10.1109/CCC.2004.1313847}{\emph{CCC}}, pages 236--249, 2004.
\bibitem{daliri2025} M.~Daliri, C.~Musco and A.~T. Suresh. Coupling without communication and drafter-invariant speculative decoding. \href{https://arxiv.org/abs/2408.07978v4}{arXiv:2408.07978v4}, 2025. In print: \href{https://doi.org/10.1109/ISIT63088.2025.11195663}{\emph{ISIT}}, pages 1--6, 2025.
\bibitem{davidov2026} H.~Davidov, B.-S. Einbinder, Y.~Gal, Y.~Romano, Y.~W. Teh and P.~Rebeschini. Q-filtered decoding: tuning LLMs while retaining their strengths. \href{https://arxiv.org/abs/2612.11172}{arXiv:2612.11172}, 2026.
\bibitem{dawid2000} A.~P. Dawid. Causal inference without counterfactuals. \href{https://doi.org/10.1080/01621459.2000.10474210}{\emph{Journal of the American Statistical Association}} 95(450):407--424, 2000.
\bibitem{dawid2024} P.~Dawid, M.~Humphreys and M.~Musio. Bounding causes of effects with mediators. \href{https://arxiv.org/abs/1907.00399}{arXiv:1907.00399}, 2019. In print: \href{https://doi.org/10.1177/00491241211036161}{\emph{Sociological Methods \& Research}} 53(1):28--56, 2024.
\bibitem{dehezferey13} P.~Dehez and S.~Ferey. How to share joint liability: a cooperative game approach. \href{https://doi.org/10.1016/j.mathsocsci.2013.02.003}{\emph{Mathematical Social Sciences}} 66(1):44--50, 2013.
\bibitem{demuru2026} G.~Demuru, M.~Musio and A.~P. Dawid. Bounding the probability of causation for general outcomes, with covariates and mediators. \href{https://arxiv.org/abs/2612.13511}{arXiv:2612.13511}, 2026.
\bibitem{dereniowski2025} D.~Dereniowski, A.~{\L}ukasiewicz and P.~Uzna\'nski. Noisy (binary) searching: simple, fast and correct. \href{https://doi.org/10.4230/LIPIcs.STACS.2025.29}{\emph{STACS}}, LIPIcs 327, pages 29:1--29:18, 2025. \href{https://arxiv.org/abs/2107.05753}{arXiv:2107.05753}.
\bibitem{bgaudita} Z.~Du and Y.~Chen. AUDITA: certified auditing and causal attribution of adverse outcomes in autonomous multi-agent systems. \href{https://arxiv.org/abs/2608.22160v2}{arXiv:2608.22160v2}, 2026.
\bibitem{dyrkolbotn17} S.~K. Dyrkolbotn. On preemption and overdetermination in formal theories of causality. \href{https://doi.org/10.4204/EPTCS.259.1}{\emph{CREST}}, EPTCS 259:1--15, 2017. \href{https://arxiv.org/abs/1710.03390}{arXiv:1710.03390}.
\bibitem{eiter02} T.~Eiter and T.~Lukasiewicz. Causes and explanations in the structural-model approach: tractable cases. \emph{UAI}, pages 146--153, 2002. \href{https://arxiv.org/abs/1301.0566}{arXiv:1301.0566}.
\bibitem{bgpythia14} EleutherAI. \emph{Pythia-14M}, step 143000. \href{https://huggingface.co/EleutherAI/pythia-14m/tree/cf967c0a9a04383db6f7b1108d86b2962634b4ac}{Weights, tokenizer and configuration}, revision \texttt{cf967c0a9}, 2026. The model of this name was replaced on 27 February 2026. We use the new one. The earlier one was trained on deduplicated data.
\bibitem{ellis2019} D.~Ellis, N.~Keller and N.~Lifshitz. Stability versions of Erd\H{o}s--Ko--Rado type theorems via isoperimetry. \href{https://arxiv.org/abs/1604.02160v4}{arXiv:1604.02160v4}, 2018. In print: \href{https://doi.org/10.4171/jems/915}{\emph{Journal of the European Mathematical Society}} 21(12):3857--3902, 2019.
\bibitem{farzaneh2026} A.~Farzaneh, S.~D'Oro and O.~Simeone. Should I have expressed a different intent? Counterfactual generation for LLM-based autonomous control. \href{https://proceedings.mlr.press/v306/farzaneh26a.html}{\emph{ICML}}, PMLR 306:29657--29673, 2026. \href{https://arxiv.org/abs/2601.20090}{arXiv:2601.20090}.
\bibitem{feige1994} U.~Feige, P.~Raghavan, D.~Peleg and E.~Upfal. Computing with noisy information. \href{https://doi.org/10.1137/S0097539791195877}{\emph{SIAM Journal on Computing}} 23(5):1001--1018, 1994.
\bibitem{feng2026} N.~Feng, Y.~Sui, S.~Hou, G.~Wu and J.~C. Cresswell. Conformal agent error attribution. \href{https://arxiv.org/abs/2605.06788}{arXiv:2605.06788}, 2026.
\bibitem{fentonglynn17} L.~Fenton-Glynn. A proposed probabilistic extension of the Halpern and Pearl definition of `actual cause'. \href{https://doi.org/10.1093/bjps/axv056}{\emph{British Journal for the Philosophy of Science}} 68(4):1061--1124, 2017.
\bibitem{fereydehez16} S.~Ferey and P.~Dehez. Overdetermined causation cases, contribution and the Shapley value. \emph{Chicago-Kent Law Review} 91(2):637--658, 2016.
\bibitem{fine1982} A.~Fine. Hidden variables, joint probability, and the Bell inequalities. \href{https://doi.org/10.1103/PhysRevLett.48.291}{\emph{Physical Review Letters}} 48(5):291--295, 1982.
\bibitem{fischer92} D.~A. Fischer. Causation in fact in omission cases. \href{https://doi.org/10.63140/ng7orv28of}{\emph{Utah Law Review}} 1992(4):1335--1384, 1992.
\bibitem{fishburn1998} P.~C. Fishburn. Stochastic utility. In S.~Barber\`a, P.~J. Hammond and C.~Seidl (eds.), \emph{Handbook of Utility Theory, Volume 1: Principles}, Chapter~7. Kluwer, 1998.
\bibitem{friedenberg20} M.~Friedenberg and J.~Y. Halpern. Combining the causal judgments of experts with possibly different focus areas. \emph{KR}, pages 504--513, 2018. \href{https://arxiv.org/abs/2005.10131}{arXiv:2005.10131}.
\bibitem{friedenberg19} M.~Friedenberg and J.~Y. Halpern. Blameworthiness in multi-agent settings. \href{https://doi.org/10.1609/aaai.v33i01.3301525}{\emph{AAAI}} 33(1):525--532, 2019. \href{https://arxiv.org/abs/1903.04102}{arXiv:1903.04102}.
\bibitem{frye2020} C.~Frye, C.~Rowat and I.~Feige. Asymmetric Shapley values: incorporating causal knowledge into model-agnostic explainability. \href{https://proceedings.neurips.cc/paper_files/paper/2020/hash/0d770c496aa3da6d2c3f2bd19e7b9d6b-Abstract.html}{\emph{NeurIPS}} 33:1229--1239, 2020. \href{https://arxiv.org/abs/1910.06358}{arXiv:1910.06358}.
\bibitem{galhotra2024} S.~Galhotra and J.~Y. Halpern. Intervention and conditioning in causal Bayesian networks. \href{https://doi.org/10.52202/079017-2824}{\emph{NeurIPS}} 37:89019--89041, 2024. \href{https://arxiv.org/abs/2405.14728}{arXiv:2405.14728}.
\bibitem{gallow21} J.~D. Gallow. A model-invariant theory of causation. \href{https://doi.org/10.1215/00318108-8699682}{\emph{Philosophical Review}} 130(1):45--96, 2021.
\bibitem{gallow22} J.~D. Gallow. How to trace a causal process. \href{https://doi.org/10.1111/phpe.12174}{\emph{Philosophical Perspectives}} 36(1):95--117, 2022.
\bibitem{ganian2026} R.~Ganian, M.~Gr\"undel and S.~Wietheger. Gateways to tractability for satisfiability in Pearl's causal hierarchy. \href{https://proceedings.mlr.press/v306/ganian26a.html}{\emph{ICML}}, PMLR 306:32958--32968, 2026. \href{https://arxiv.org/abs/2511.08091}{arXiv:2511.08091}.
\bibitem{gareyjohnson1979} M.~R. Garey and D.~S. Johnson. \emph{Computers and Intractability: A Guide to the Theory of NP-Completeness}. W.~H. Freeman, 1979.
\bibitem{garey1976} M.~R. Garey, D.~S. Johnson and L.~Stockmeyer. Some simplified NP-complete graph problems. \href{https://doi.org/10.1016/0304-3975(76)90059-1}{\emph{Theoretical Computer Science}} 1(3):237--267, 1976.
\bibitem{georgakopoulos2022} A.~Georgakopoulos, J.~Haslegrave, T.~Sauerwald and J.~Sylvester. The power of two choices for random walks. \href{https://arxiv.org/abs/1911.05170}{arXiv:1911.05170}, 2019. In print: \href{https://doi.org/10.1017/S0963548321000183}{\emph{Combinatorics, Probability and Computing}} 31(1):73--100, 2022.
\bibitem{glass2026} M.~Glass, S.~Subramanian, G.~Rossiello, K.~Srinivas and M.~Katz. Counterfactual ground truth for credit assignment in agent trajectories. \href{https://arxiv.org/abs/2612.35807v1}{arXiv:2612.35807v1}, 2026.
\bibitem{glassermanyao1992} P.~Glasserman and D.~D. Yao. Some guidelines and guarantees for common random numbers. \href{https://doi.org/10.1287/mnsc.38.6.884}{\emph{Management Science}} 38(6):884--908, 1992.
\bibitem{gocflamich2024} D.~Goc and G.~Flamich. On channel simulation with causal rejection samplers. \href{https://arxiv.org/abs/2401.16579}{arXiv:2401.16579}, 2024. In print: \href{https://doi.org/10.1109/ISIT57864.2024.10619339}{\emph{ISIT}}, pages 1682--1687, 2024.
\bibitem{gossler17} G.~G\"ossler, O.~Sokolsky and J.-B. Stefani. Counterfactual causality from first principles? \href{https://doi.org/10.4204/EPTCS.259.5}{\emph{CREST}}, EPTCS 259:47--53, 2017. \href{https://arxiv.org/abs/1710.03393}{arXiv:1710.03393}.
\bibitem{gossler20} G.~G\"ossler and J.-B. Stefani. Causality analysis and fault ascription in component-based systems. \href{https://doi.org/10.1016/j.tcs.2020.06.010}{\emph{Theoretical Computer Science}} 837:158--180, 2020.
\bibitem{goyal2026} A.~Goyal, D.~Doshi and S.~Nath. Sequential solution concepts in cooperative games with generalized characteristic functions. \emph{NeurIPS}, 2026. \href{https://arxiv.org/abs/2510.11255}{arXiv:2510.11255}.
\bibitem{gretta2024} L.~Gretta and E.~Price. Sharp noisy binary search with monotonic probabilities. \href{https://doi.org/10.4230/LIPIcs.ICALP.2024.75}{\emph{ICALP}}, LIPIcs 297, pages 75:1--75:19, 2024. \href{https://arxiv.org/abs/2311.00840}{arXiv:2311.00840}.
\bibitem{grimmett2026} G.~R. Grimmett and M.~Holmes. Coalescence in Markov chains. \href{https://arxiv.org/abs/2510.13572v2}{arXiv:2510.13572v2}, 2026. In print: \href{https://doi.org/10.1007/s10959-026-01500-w}{\emph{Journal of Theoretical Probability}} 39(3):49, 2026.
\bibitem{hall07} N.~Hall. Structural equations and causation. \href{https://doi.org/10.1007/s11098-006-9057-9}{\emph{Philosophical Studies}} 132(1):109--136, 2007. Also an \href{https://www.academia.edu/53381011/Structural_equations_and_causation}{extended version}.
\bibitem{halpern08} J.~Y. Halpern. Defaults and normality in causal structures. \href{https://arxiv.org/abs/0806.2140}{arXiv:0806.2140}, 2008. In print: \emph{KR}, pages 198--208, 2008.
\bibitem{halpern15} J.~Y. Halpern. A modification of the Halpern--Pearl definition of causality. \href{https://arxiv.org/abs/1505.00162}{arXiv:1505.00162}, 2015. In print: \emph{IJCAI}, pages 3022--3033, 2015.
\bibitem{halpern16} J.~Y. Halpern. \href{https://doi.org/10.7551/mitpress/10809.001.0001}{\emph{Actual Causality}}. MIT Press, 2016.
\bibitem{halpern16stab} J.~Y. Halpern. Appropriate causal models and the stability of causation. \href{https://doi.org/10.1017/S1755020315000246}{\emph{Review of Symbolic Logic}} 9(1):76--102, 2016. Theorem~4.3 is Theorem~4.4 in \href{https://arxiv.org/abs/1412.3518}{arXiv:1412.3518}.
\bibitem{hh10} J.~Y. Halpern and C.~Hitchcock. Actual causation and the art of modeling. \href{https://arxiv.org/abs/1106.2652}{arXiv:1106.2652}, 2011. In print in R.~Dechter, H.~Geffner and J.~Y. Halpern (eds.), \emph{Heuristics, Probability and Causality: A Tribute to Judea Pearl}, pages 383--406. College Publications, 2010.
\bibitem{hp01} J.~Y. Halpern and J.~Pearl. Causes and explanations: a structural-model approach. Part I: Causes. \emph{UAI}, pages 194--202, 2001. \href{https://arxiv.org/abs/1301.2275}{arXiv:1301.2275}.
\bibitem{hp05} J.~Y. Halpern and J.~Pearl. Causes and explanations: a structural-model approach. Part I: Causes. \href{https://doi.org/10.1093/bjps/axi147}{\emph{British Journal for the Philosophy of Science}} 56(4):843--887, 2005. \href{https://arxiv.org/abs/cs/0011012}{arXiv:cs/0011012}.
\bibitem{haugh2023} M.~B. Haugh and R.~Singal. Counterfactual analysis in dynamic latent state models. \href{https://proceedings.mlr.press/v202/haugh23a.html}{\emph{ICML}}, PMLR 202:12647--12677, 2023. \href{https://arxiv.org/abs/2205.13832}{arXiv:2205.13832}.
\bibitem{haugh2024} M.~B. Haugh and R.~Singal. A counterfactual analysis of the dishonest casino. \href{https://arxiv.org/abs/2405.15120}{arXiv:2405.15120}, 2024. In print: \href{https://doi.org/10.1515/jci-2024-0023}{\emph{Journal of Causal Inference}} 14(1):20240023, 2026.
\bibitem{he2026} J.~He, M.~Shi, J.~Jia, X.~Yang and D.~Sun. What process evaluation of coding agents actually measures: action, task, and step are three different levels. \href{https://arxiv.org/abs/2608.22960}{arXiv:2608.22960}, 2026.
\bibitem{hinrichsen1997} H.~Hinrichsen, J.~S. Weitz and E.~Domany. An algorithm-independent definition of damage spreading: application to directed percolation. \href{https://doi.org/10.1023/B:JOSS.0000015165.83255.b7}{\emph{Journal of Statistical Physics}} 88(3--4):617--636, 1997. \href{https://arxiv.org/abs/cond-mat/9611085}{arXiv:cond-mat/9611085}.
\bibitem{hitchcock01} C.~Hitchcock. The intransitivity of causation revealed in equations and graphs. \href{https://doi.org/10.2307/2678432}{\emph{Journal of Philosophy}} 98(6):273--299, 2001.
\bibitem{hitchcock09} C.~Hitchcock. Structural equations and causation: six counterexamples. \href{https://doi.org/10.1007/s11098-008-9216-2}{\emph{Philosophical Studies}} 144(3):391--401, 2009.
\bibitem{hoeffding1963} W.~Hoeffding. Probability inequalities for sums of bounded random variables. \href{https://doi.org/10.1080/01621459.1963.10500830}{\emph{Journal of the American Statistical Association}} 58(301):13--30, 1963.
\bibitem{hopkinspearl03} M.~Hopkins and J.~Pearl. Clarifying the usage of structural models for commonsense causal reasoning. \emph{AAAI Spring Symposium on Logical Formalizations of Commonsense Reasoning}, Technical Report SS-03-05, pages 83--89, 2003.
\bibitem{hu25} L.~Hu. Making models up. \href{https://doi.org/10.1111/phpr.70059}{\emph{Philosophy and Phenomenological Research}} 111(3):1105--1135, 2025.
\bibitem{iancu2015} D.~A. Iancu, M.~Petrik and D.~Subramanian. Tight approximations of dynamic risk measures. \href{https://arxiv.org/abs/1106.6102}{arXiv:1106.6102}, 2011. In print: \href{https://doi.org/10.1287/moor.2014.0689}{\emph{Mathematics of Operations Research}} 40(3):655--682, 2015.
\bibitem{janzing} D.~Janzing, P.~Bl\"obaum, A.~A. Mastakouri, P.~M. Faller, L.~Minorics and K.~Budhathoki. Quantifying intrinsic causal contributions via structure preserving interventions. \href{https://proceedings.mlr.press/v238/janzing24a.html}{\emph{AISTATS}}, PMLR 238:2188--2196, 2024. \href{https://arxiv.org/abs/2007.00714}{arXiv:2007.00714}.
\bibitem{bgdata} JetBrains Research. \emph{MBPP with stacktraces}. \href{https://huggingface.co/datasets/JetBrains-Research/mbpp_w_stacktraces/tree/9e3e3fc9c07a466f20ce2e48d61cb7122708b7cd}{Public execution records}, revision \texttt{9e3e3fc9c}, 2025.
\bibitem{sirca2026} K.~Jiang et al. SIRCA: root cause attribution in LLM agent trajectories via static interventions. \href{https://arxiv.org/abs/2611.38588v1}{arXiv:2611.38588v1}, 2026.
\bibitem{jiao2026} J.~Jiao. Blame laundering: log deletion attacks on multi-agent failure attribution. \href{https://arxiv.org/abs/2612.32947v1}{arXiv:2612.32947v1}, 2026.
\bibitem{jincha26} K.~Jin and G.~Cha. Counterfactual attribution of surface-code failures under non-Pauli noise: dependence on trajectory pairing. \href{https://arxiv.org/abs/2611.25397}{arXiv:2611.25397}, 2026.
\bibitem{kang2026} S.~Kang. Rivest's conjecture on correlated sampling is false. \href{https://doi.org/10.5281/zenodo.23977516}{\emph{Zenodo}}, 2026.
\bibitem{karp1972} R.~M. Karp. Reducibility among combinatorial problems. In R.~E. Miller, J.~W. Thatcher and J.~D. Bohlinger (eds.), \href{https://doi.org/10.1007/978-1-4684-2001-2_9}{\emph{Complexity of Computer Computations}}, pages 85--103. Plenum Press, 1972.
\bibitem{karpkleinberg2007} R.~M. Karp and R.~Kleinberg. Noisy binary search and its applications. \emph{SODA}, pages 881--890, 2007.
\bibitem{karvonen2025} A.~Karvonen, D.~Reuter, R.~Rinberg, L.~Marks, A.~Garriga-Alonso and K.~Warr. DiFR: inference verification despite nondeterminism. \href{https://arxiv.org/abs/2511.20621}{arXiv:2511.20621}, 2025.
\bibitem{kaufmann2016} E.~Kaufmann, O.~Capp\'e and A.~Garivier. On the complexity of best-arm identification in multi-armed bandit models. \href{https://www.jmlr.org/papers/v17/kaufman16a.html}{\emph{Journal of Machine Learning Research}} 17(1):1--42, 2016. \href{https://arxiv.org/abs/1407.4443v2}{arXiv:1407.4443v2}.
\bibitem{kerkhove26} S.~S. Kerkhove, N.~Alechina and M.~Dastani. Abstractions in causal models and game structures. \href{https://proceedings.mlr.press/v323/kerkhove26a.html}{\emph{CLeaR}}, PMLR 323:932--948, 2026.
\bibitem{khachiyan1979} L.~G. Khachiyan. A polynomial algorithm in linear programming. \emph{Soviet Mathematics Doklady} 20:191--194, 1979. \href{https://www.mathnet.ru/eng/dan42319}{Russian original}, \emph{Doklady Akademii Nauk SSSR} 244(5):1093--1096, 1979.
\bibitem{khan2025} S.~M. Khan, Y.~Lesp\'erance and M.~Rostamigiv. Reasoning about actual causes in nondeterministic domains. \href{https://arxiv.org/abs/2412.16728}{arXiv:2412.16728}, 2024. Extended version of \href{https://doi.org/10.1609/aaai.v39i14.33647}{\emph{AAAI}} 39(14):15024--15032, 2025.
\bibitem{khan2025knowledge} S.~M. Khan, Y.~Lesp\'erance and M.~Rostamigiv. Reasoning about causal knowledge in nondeterministic domains. \href{https://doi.org/10.24963/ijcai.2025/507}{\emph{IJCAI}}, pages 4553--4561, 2025.
\bibitem{lally2026} J.~Lally, M.~Kazemi and N.~Paoletti. Robust counterfactual inference in Markov decision processes. \href{https://arxiv.org/abs/2502.13731}{arXiv:2502.13731}, 2025. In print: \href{https://doi.org/10.65109/txuq4572}{\emph{AAMAS}}, pages 1527--1535, 2026.
\bibitem{latala1994} R.~Lata{\l}a and K.~Oleszkiewicz. On the best constant in the Khinchin--Kahane inequality. \href{https://matwbn.icm.edu.pl/ksiazki/sm/sm109/sm10918.pdf}{\emph{Studia Mathematica}} 109(1):101--104, 1994.
\bibitem{lee26} K.-Z. Lee and E.~Bareinboim. Productive actual causation. \href{https://causalai.net/r142.pdf}{Technical Report R-142}, Causal AI Lab, Columbia University, 2026.
\bibitem{liguo2026} J.~Li, X.~Chen, S.~Guo, Y.~Zhang, W.~Song, Y.~Tang and H.~Luo. Same noise, different step: coupled counterfactual probes for choosing where language models branch. \href{https://arxiv.org/abs/2612.10605}{arXiv:2612.10605}, 2026.
\bibitem{lileebareinboim2026} M.~Li, K.-Z. Lee and E.~Bareinboim. Counterfactual Shapley credit assignment. \href{https://arxiv.org/abs/2607.16999v2}{arXiv:2607.16999v2}, 2026. In print: \href{https://rlj.cs.umass.edu/2026/papers/Paper45.html}{\emph{Reinforcement Learning Journal}} 7, 2026.
\bibitem{lipearl2024} A.~Li and J.~Pearl. Probabilities of causation with nonbinary treatment and effect. \href{https://doi.org/10.1609/aaai.v38i18.30030}{\emph{AAAI}} 38(18):20465--20472, 2024. \href{https://arxiv.org/abs/2208.09568}{arXiv:2208.09568}.
\bibitem{li2026} B.~Li, Y.~Song, Z.~Yao and T.~Li. Localizing emergent failures in agentic AI: recovering minimal repair families via counterfactual replay. \href{https://arxiv.org/abs/2608.29228v2}{arXiv:2608.29228v2}, 2026.
\bibitem{liang2026} Q.~Liang, Y.~Zhu, C.~Ge, L.~Yang, Y.~Shen, B.~Zheng and S.~Guo. Learning from the irrecoverable: error-localized policy optimization for tool-integrated LLM reasoning. \href{https://doi.org/10.18653/v1/2026.acl-long.504}{\emph{ACL}}, pages 11008--11028, 2026. \href{https://arxiv.org/abs/2602.09598}{arXiv:2602.09598}.
\bibitem{lin2026} H.~Lin. Never too LATE: a fully stochastic update to the potential outcome framework. \href{https://arxiv.org/abs/2605.12847}{arXiv:2605.12847}, 2026.
\bibitem{liucause26} D.~Liu, S.~M. Khan, V.~Belle and Y.~Lesp\'erance. An epistemic first-order modal logic for actual causality. \href{https://arxiv.org/abs/2612.18425v1}{arXiv:2612.18425v1}, 2026. Extended version of a paper at \emph{AAAI}, 2027.
\bibitem{liulu2026} Y.~Liu and Q.~Lu. Replay fidelity in LLM agent evaluation: randomness, hidden state, and test oracles in AppWorld. \href{https://arxiv.org/abs/2611.11216v1}{arXiv:2611.11216v1}, 2026.
\bibitem{lorberbom2021} G.~Lorberbom, D.~D. Johnson, C.~J. Maddison, D.~Tarlow and T.~Hazan. Learning generalized Gumbel-max causal mechanisms. \href{https://proceedings.neurips.cc/paper_files/paper/2021/hash/e143c01e314f7b950daca31188cb5d0f-Abstract.html}{\emph{NeurIPS}} 34:26792--26803, 2021. \href{https://arxiv.org/abs/2111.06888}{arXiv:2111.06888}.
\bibitem{luan2026} Z.~Luan, X.~Zhang, M.~Hu, Y.~Yang, J.~Yu and X.~Chen. Repair or resample? Rethinking failure debugging in LLM multi-agent systems. \href{https://arxiv.org/abs/2608.25920v2}{arXiv:2608.25920v2}, 2026.
\bibitem{luo2024} L.~Luo et al. Improve mathematical reasoning in language models by automated process supervision. \href{https://arxiv.org/abs/2406.06592}{arXiv:2406.06592}, 2024.
\bibitem{luongo2026} P.~Luongo. On the number and sizes of coalescence classes in finite Markov chains. \href{https://arxiv.org/abs/2612.29619v1}{arXiv:2612.29619v1}, 2026.
\bibitem{dover2026} M.~Ma, J.~Zhang, F.~Yang, Y.~Kang, Q.~Lin, S.~Rajmohan and D.~Zhang. DoVer: intervention-driven auto debugging for LLM multi-agent systems. \href{https://proceedings.iclr.cc/paper_files/paper/2026/hash/2f5fdce256ff0d7fb774da76e5e63209-Abstract-Conference.html}{\emph{ICLR}}, pages 28059--28087, 2026. \href{https://arxiv.org/abs/2512.06749}{arXiv:2512.06749}.
\bibitem{mahale2026} A.~P. Mahale. Causal attribution for agentic decisions: estimators, coupling, and a traceability specification. \href{https://arxiv.org/abs/2609.06445v1}{arXiv:2609.06445v1}, 2026.
\bibitem{mazaheri} B.~H.~S. Mazaheri, J.~Zhang and C.~Uhler. Relaxing faithfulness with intervention-only causal discovery. \href{https://proceedings.mlr.press/v337/mazaheri26b.html}{\emph{UAI}}, PMLR 337:4441--4456, 2026. \href{https://arxiv.org/abs/2607.11816}{arXiv:2607.11816}.
\bibitem{mcdonald25b} J.~McDonald. Causal models and causal relativism. \href{https://doi.org/10.1007/s11229-024-04893-5}{\emph{Synthese}} 205(3):108, 2025.
\bibitem{mcdonald25a} J.~McDonald. Essential structure for causal models. \href{https://doi.org/10.1080/00048402.2024.2410848}{\emph{Australasian Journal of Philosophy}} 103(2):293--315, 2025.
\bibitem{meliou10} A.~Meliou, W.~Gatterbauer, K.~F. Moore and D.~Suciu. Why so? or why no? Functional causality for explaining query answers. \href{https://arxiv.org/abs/0912.5340}{arXiv:0912.5340}, 2009. In print: \emph{VLDB Workshop on Management of Uncertain Data}, pages 3--17, 2010.
\bibitem{sep} P.~Menzies and H.~Beebee. Counterfactual theories of causation. \href{https://plato.stanford.edu/entries/causation-counterfactual/}{\emph{Stanford Encyclopedia of Philosophy}}, first published 2001, revised 2024.
\bibitem{metz24} J.~Metz. Preemptive omissions. \href{https://doi.org/10.1007/s10670-022-00572-4}{\emph{Erkenntnis}} 89(3):1117--1138, 2024.
\bibitem{moghaddasi2026} A.~Moghaddasi. Measuring counterfactual credit in a replayable wildfire-suppression benchmark. \href{https://arxiv.org/abs/2611.31499v1}{arXiv:2611.31499v1}, 2026.
\bibitem{mosse2024} M.~Moss\'e, D.~Ibeling and T.~Icard. Is causal reasoning harder than probabilistic reasoning? \href{https://arxiv.org/abs/2111.13936v3}{arXiv:2111.13936v3}, 2023. In print: \href{https://doi.org/10.1017/S1755020322000211}{\emph{Review of Symbolic Logic}} 17(1):106--131, 2024.
\bibitem{moulton2018} R.~Moulton and Y.~Jiang. Maximally consistent sampling and the Jaccard index of probability distributions. \href{https://arxiv.org/abs/1809.04052}{arXiv:1809.04052}, 2018. In print: \href{https://doi.org/10.1109/ICDMW.2018.00158}{\emph{ICDM Workshops}}, pages 1094--1103, 2018.
\bibitem{navascueswolfe2020} M.~Navascu\'es and E.~Wolfe. The inflation technique completely solves the causal compatibility problem. \href{https://arxiv.org/abs/1707.06476}{arXiv:1707.06476}, 2017. In print: \href{https://doi.org/10.1515/jci-2018-0008}{\emph{Journal of Causal Inference}} 8(1):70--91, 2020.
\bibitem{nunley2026} J.~Nunley. Predicting linked choices from small menus. \href{https://hexagonmath.org/abs/2612.05513v1}{Hexagon, research draft 2612.05513v1}, 2026.
\bibitem{oberst2019} M.~Oberst and D.~Sontag. Counterfactual off-policy evaluation with Gumbel-max structural causal models. \href{https://proceedings.mlr.press/v97/oberst19a.html}{\emph{ICML}}, PMLR 97:4881--4890, 2019. \href{https://arxiv.org/abs/1905.05824}{arXiv:1905.05824}.
\bibitem{odenwald26} C.~Odenwald. A comprehensive collection of vignettes for actual causation. \href{https://proceedings.mlr.press/v323/odenwald26a.html}{\emph{CLeaR}}, PMLR 323:911--931, 2026.
\bibitem{oidermaa26} M.~K. Oidermaa and I.~Taylor. AI and overdetermination: the real source of responsibility gaps. \href{https://doi.org/10.1007/s13347-026-01239-6}{\emph{Philosophy \& Technology}} 39(4):234, 2026.
\bibitem{oleskertaylor2026} S.~Olesker-Taylor, T.~Sauerwald and J.~Sylvester. Time-biased random walks and robustness of expanders. \href{https://arxiv.org/abs/2412.13109}{arXiv:2412.13109}, 2024. In print: \href{https://doi.org/10.1137/1.9781611978971.109}{\emph{SODA}}, pages 2928--2941, 2026.
\bibitem{bgreplay} E.~Pakhomov and E.~Nijkamp. Attributing agent failures to their history needs an executed counterfactual: toward a reporting standard. \href{https://arxiv.org/abs/2611.05650}{arXiv:2611.05650}, 2026.
\bibitem{parafita2020} \'A.~Parafita and J.~Vitri\`a. Causal inference with deep causal graphs. \href{https://arxiv.org/abs/2006.08380}{arXiv:2006.08380}, 2020.
\bibitem{pazem26} J.~Pazem, H.~J. Briegel and L.~J. Fiderer. From actions to agents: constructing canonical percept-action loops from causal models. \href{https://arxiv.org/abs/2612.27078}{arXiv:2612.27078}, 2026.
\bibitem{petrank1994} E.~Petrank. The hardness of approximation: gap location. \href{https://doi.org/10.1007/BF01202286}{\emph{Computational Complexity}} 4(2):133--157, 1994. \href{https://csaws.cs.technion.ac.il/~erez/Papers/gap.pdf}{Author's copy}.
\bibitem{pflugpichler2012} G.~Ch. Pflug and A.~Pichler. A distance for multistage stochastic optimization models. \href{https://doi.org/10.1137/110825054}{\emph{SIAM Journal on Optimization}} 22(1):1--23, 2012.
\bibitem{puccetti2015} G.~Puccetti and R.~Wang. Extremal dependence concepts. \href{https://arxiv.org/abs/1512.03232v3}{arXiv:1512.03232v3}, 2025. In print: \href{https://doi.org/10.1214/15-STS525}{\emph{Statistical Science}} 30(4):485--517, 2015.
\bibitem{qixiong2026} Y.~Qi and X.~Xiong. Same predictions, different harms: causal auditing of patient world models. \href{https://arxiv.org/abs/2610.05198}{arXiv:2610.05198}, 2026.
\bibitem{raghavan2025} A.~Raghavan and E.~Bareinboim. Counterfactual realizability. \href{https://proceedings.iclr.cc/paper_files/paper/2025/hash/e59c4efcaed615db8911fecb84c1d51b-Abstract-Conference.html}{\emph{ICLR}}, pages 91976--91992, 2025. \href{https://arxiv.org/abs/2503.11870}{arXiv:2503.11870}.
\bibitem{ravfogel2025} S.~Ravfogel, A.~Svete, V.~Sn{\ae}bjarnarson and R.~Cotterell. Gumbel counterfactual generation from language models. \href{https://proceedings.iclr.cc/paper_files/paper/2025/hash/e15790966a4a9d85d688635c88ee6d8a-Abstract-Conference.html}{\emph{ICLR}}, pages 90486--90512, 2025. \href{https://arxiv.org/abs/2411.07180}{arXiv:2411.07180}.
\bibitem{renyi1961} A.~R\'enyi. On random generating elements of a finite Boolean algebra. \href{https://acta.bibl.u-szeged.hu/13920/}{\emph{Acta Scientiarum Mathematicarum}} 22(1--2):75--81, 1961.
\bibitem{robinsgreenland1989} J.~M. Robins and S.~Greenland. Estimability and estimation of excess and etiologic fractions. \href{https://doi.org/10.1002/sim.4780080709}{\emph{Statistics in Medicine}} 8(7):845--859, 1989.
\bibitem{robinsgreenland2000} J.~M. Robins and S.~Greenland. Comment on ``Causal inference without counterfactuals''. \href{https://doi.org/10.1080/01621459.2000.10474214}{\emph{Journal of the American Statistical Association}} 95(450):431--435, 2000.
\bibitem{robinsrichardson2011} J.~M. Robins and T.~S. Richardson. Alternative graphical causal models and the identification of direct effects. In P.~E. Shrout, K.~M. Keyes and K.~Ornstein (eds.), \href{https://doi.org/10.1093/oso/9780199754649.003.0011}{\emph{Causality and Psychopathology: Finding the Determinants of Disorders and Their Cures}}, pages 103--158. Oxford University Press, 2011. Also \href{https://csss.uw.edu/Papers/wp100.pdf}{CSSS Working Paper~100}.
\bibitem{russo2025} A.~Russo, Y.~Song and A.~Pacchiano. Pure exploration with feedback graphs. \href{https://proceedings.mlr.press/v258/russo25a.html}{\emph{AISTATS}}, PMLR 258:1810--1818, 2025. \href{https://arxiv.org/abs/2503.07824v1}{arXiv:2503.07824v1}.
\bibitem{sarkar} K.~Sarkar, C.~J. Colbourn, A.~De Bonis and U.~Vaccaro. Partial covering arrays: algorithms and asymptotics. \href{https://arxiv.org/abs/1605.02131}{arXiv:1605.02131}, 2016. In print: \href{https://doi.org/10.1007/s00224-017-9782-9}{\emph{Theory of Computing Systems}} 62(6):1470--1489, 2018.
\bibitem{saunders28} \emph{Saunders System Birmingham Co.\ v.\ Adams}. 217 Ala.\ 621, 117 So.\ 72, 1928.
\bibitem{shah2026} J.~Shah. Causal agent replay: counterfactual attribution for LLM-agent failures. \href{https://arxiv.org/abs/2606.08275v1}{arXiv:2606.08275v1}, 2026.
\bibitem{shahn2026} Z.~Shahn. As good as it gets: bounds for oracle time-varying treatment strategies. \href{https://arxiv.org/abs/2608.03133}{arXiv:2608.03133}, 2026.
\bibitem{shen2026} B.~Shen, J.~Tang, L.~Wei, Y.~Sheng, J.~J. Li and B.~Li. Executable prefix values for locating agent failures. \href{https://arxiv.org/abs/2610.17633}{arXiv:2610.17633}, 2026.
\bibitem{shuli2026} X.~Shu and A.~Li. Unified sharp bounds on probabilities of causation. \href{https://arxiv.org/abs/2610.27398}{arXiv:2610.27398}, 2026.
\bibitem{sixta2026} S.~Sixta and J.~S. Rosenthal. Common random number simulation as the optimal coordinatewise coupling for iterated random functions. \href{https://arxiv.org/abs/2611.01787v1}{arXiv:2611.01787v1}, 2026.
\bibitem{strevens08} M.~Strevens. Comments on Woodward, \emph{Making Things Happen}. \href{https://doi.org/10.1111/j.1933-1592.2008.00180.x}{\emph{Philosophy and Phenomenological Research}} 77(1):171--192, 2008.
\bibitem{strobel26} J.~Strobel, M.~Azeem and S.~Leue. Computing actual causes for neural network predictions under structured causal inputs. \href{https://arxiv.org/abs/2608.03772v1}{arXiv:2608.03772v1}, 2026.
\bibitem{szarek1976} S.~J. Szarek. On the best constants in the Khinchin inequality. \href{https://doi.org/10.4064/sm-58-2-197-208}{\emph{Studia Mathematica}} 58(2):197--208, 1976.
\bibitem{thapastaab26} R.~B. Thapa and S.~Staab. Causal explanations for stratified Datalog. \href{https://arxiv.org/abs/2608.21141}{arXiv:2608.21141}, 2026.
\bibitem{tianpearl2000} J.~Tian and J.~Pearl. Probabilities of causation: bounds and identification. \emph{UAI}, pages 589--598, 2000. \href{https://arxiv.org/abs/1301.3898}{arXiv:1301.3898}. Journal version: \href{https://doi.org/10.1023/A:1018912507879}{\emph{Annals of Mathematics and Artificial Intelligence}} 28(1--4):287--313, 2000.
\bibitem{triantafyllou2023} S.~Triantafyllou and G.~Radanovic. Towards computationally efficient responsibility attribution in decentralized partially observable MDPs. \href{https://doi.org/10.65109/thrj7322}{\emph{AAMAS}}, pages 131--139, 2023. \href{https://arxiv.org/abs/2302.12676v1}{arXiv:2302.12676v1}.
\bibitem{triantafyllou2022} S.~Triantafyllou, A.~Singla and G.~Radanovic. Actual causality and responsibility attribution in decentralized partially observable Markov decision processes. \href{https://arxiv.org/abs/2204.00302}{arXiv:2204.00302}, 2022. In print: \href{https://doi.org/10.1145/3514094.3534133}{\emph{AIES}}, pages 739--752, 2022.
\bibitem{triantafyllou2024} S.~Triantafyllou, A.~Sukovic, D.~Mandal and G.~Radanovic. Agent-specific effects: a causal effect propagation analysis in multi-agent MDPs. \href{https://proceedings.mlr.press/v235/triantafyllou24a.html}{\emph{ICML}}, PMLR 235:48578--48607, 2024. \href{https://arxiv.org/abs/2310.11334}{arXiv:2310.11334}.
\bibitem{tsirtsis2021} S.~Tsirtsis, A.~De and M.~Gomez-Rodriguez. Counterfactual explanations in sequential decision making under uncertainty. \href{https://proceedings.neurips.cc/paper_files/paper/2021/hash/fd0a5a5e367a0955d81278062ef37429-Abstract.html}{\emph{NeurIPS}} 34:30127--30139, 2021. \href{https://arxiv.org/abs/2107.02776}{arXiv:2107.02776}.
\bibitem{tsirtsis2023} S.~Tsirtsis and M.~Gomez-Rodriguez. Finding counterfactually optimal action sequences in continuous state spaces. \href{https://doi.org/10.52202/075280-0143}{\emph{NeurIPS}} 36:3220--3247, 2023. \href{https://arxiv.org/abs/2306.03929}{arXiv:2306.03929}.
\bibitem{turansick2022} C.~Turansick. Identification in the random utility model. \href{https://arxiv.org/abs/2102.05570}{arXiv:2102.05570}, 2021. In print: \href{https://doi.org/10.1016/j.jet.2022.105489}{\emph{Journal of Economic Theory}} 203:105489, 2022.
\bibitem{urbaniak26} R.~Urbaniak, S.~Witty, D.~Waxman, A.~Zane, P.~Garg, E.~Bunnapradist, S.~Vaidyanathan, J.~Feser, D.~Lehe and E.~Bingham. A computationally feasible framework for causal probabilistic explanation. \href{https://arxiv.org/abs/2609.04177}{arXiv:2609.04177}, 2026.
\bibitem{vanderweele12} T.~J. VanderWeele and T.~S. Richardson. General theory for interactions in sufficient cause models with dichotomous exposures. \href{https://doi.org/10.1214/12-AOS1019}{\emph{Annals of Statistics}} 40(4):2128--2161, 2012. \href{https://arxiv.org/abs/1301.6921}{arXiv:1301.6921}.
\bibitem{vlontzos2023} A.~Vlontzos, B.~Kainz and C.~M. Gilligan-Lee. Estimating categorical counterfactuals via deep twin networks. \href{https://doi.org/10.1038/s42256-023-00611-x}{\emph{Nature Machine Intelligence}} 5(2):159--168, 2023. \href{https://arxiv.org/abs/2109.01904}{arXiv:2109.01904}.
\bibitem{vorobev1962} N.~N. Vorob'ev. Consistent families of measures and their extensions. \href{https://doi.org/10.1137/1107014}{\emph{Theory of Probability and Its Applications}} 7(2):147--163, 1962.
\bibitem{wang2026} X.~Wang, W.~Liu, X.~Zhang, C.~Zhang and Q.~Zhao. Bounding the probability of causation for multi-valued and partial mediation variables. \href{https://doi.org/10.1080/03610926.2025.2543195}{\emph{Communications in Statistics -- Theory and Methods}} 55(7):2129--2143, 2026.
\bibitem{survey2026} J.~Wang, Y.~Wang, M.~Chen, X.~Xie, C.~Chen, F.~Mu, Z.~Liu and Q.~Wang. A survey for LLM agent trajectory analysis: from failure attribution to enhancement. \href{https://doi.org/10.1109/TSE.2026.3717765}{\emph{IEEE Transactions on Software Engineering}} 52(11):3406--3426, 2026. \href{https://arxiv.org/abs/2612.05702}{arXiv:2612.05702}.
\bibitem{weslake13} B.~Weslake. A partial theory of actual causation. \href{https://bweslake.s3.amazonaws.com/research/papers/weslake_ac.pdf}{Manuscript}, version c4eb488 of 2 August 2013.
\bibitem{woydt26} T.~Woydt, M.~Ze\v{c}evi\'c, K.~Kersting and M.~Willig. Tracing actual causes with counterfactual witness maps. \emph{NeurIPS}, 2026. \href{https://arxiv.org/abs/2611.17937v1}{arXiv:2611.17937v1}.
\bibitem{wright85} R.~W. Wright. Causation in tort law. \href{https://doi.org/10.2307/3480373}{\emph{California Law Review}} 73(6):1735--1828, 1985.
\bibitem{agentlocate2026} Y.~Xia, A.~Gao, Y.~Quan, Z.~Liu and M.~Fang. Who broke the system? Failure localization in LLM-based multi-agent systems. \href{https://doi.org/10.52202/087202-0474}{\emph{COLM}}, pages 14328--14352, 2026. \href{https://arxiv.org/abs/2607.07989}{arXiv:2607.07989}.
\bibitem{xiao26} Z.~Xiao and W.~Xiong. A refinement of the Hitchcock definition of actual causation. \href{https://doi.org/10.1057/s41599-026-07470-y}{\emph{Humanities and Social Sciences Communications}} 13(1):1088, 2026.
\bibitem{xu2026trace} C.~Xu, H.~Wang, G.~Zhou and J.~Tan. Where the evidence lives: measuring privacy and diagnosability of exported AI-agent traces. \href{https://arxiv.org/abs/2611.20389v1}{arXiv:2611.20389v1}, 2026.
\bibitem{yadav2026} S.~Yadav, F.~J. Maliakkal, H.~Khadilkar and S.~Kalyanakrishnan. Using common random numbers for simulation-based planning with rollouts. \href{https://arxiv.org/abs/2605.04732v1}{arXiv:2605.04732v1}, 2026. In print: \href{https://rlj.cs.umass.edu/2026/papers/Paper52.html}{\emph{Reinforcement Learning Journal}} 7, 2026.
\bibitem{yellott1977} J.~I. Yellott. The relationship between Luce's choice axiom, Thurstone's theory of comparative judgment, and the double exponential distribution. \href{https://doi.org/10.1016/0022-2496(77)90026-8}{\emph{Journal of Mathematical Psychology}} 15(2):109--144, 1977.
\bibitem{zaffalon2024} M.~Zaffalon, A.~Antonucci, R.~Caba\~nas, D.~Huber and D.~Azzimonti. Efficient computation of counterfactual bounds. \href{https://arxiv.org/abs/2307.08304}{arXiv:2307.08304}, 2023. In print: \href{https://doi.org/10.1016/j.ijar.2023.109111}{\emph{International Journal of Approximate Reasoning}} 171:109111, 2024.
\bibitem{zeller2002} A.~Zeller and R.~Hildebrandt. Simplifying and isolating failure-inducing input. \href{https://doi.org/10.1109/32.988498}{\emph{IEEE Transactions on Software Engineering}} 28(2):183--200, 2002.
\bibitem{zhangtian2022} J.~Zhang, J.~Tian and E.~Bareinboim. Partial counterfactual identification from observational and experimental data. \href{https://proceedings.mlr.press/v162/zhang22ab.html}{\emph{ICML}}, PMLR 162:26548--26558, 2022. \href{https://arxiv.org/abs/2110.05690}{arXiv:2110.05690}.
\bibitem{agentracer2026} G.~Zhang, J.~Wang, J.~Chen, W.~Zhou, K.~Wang and S.~Yan. AgenTracer: who is inducing failure in the LLM agentic systems? \href{https://proceedings.iclr.cc/paper_files/paper/2026/hash/134ed7a477770f227f12450ef0cbb8f4-Abstract-Conference.html}{\emph{ICLR}}, pages 11377--11399, 2026. \href{https://arxiv.org/abs/2509.03312}{arXiv:2509.03312}.
\bibitem{whowhen2025} S.~Zhang et al. Which agent causes task failures and when? On automated failure attribution of LLM multi-agent systems. \href{https://proceedings.mlr.press/v267/zhang25cq.html}{\emph{ICML}}, PMLR 267:76583--76599, 2025. \href{https://arxiv.org/abs/2505.00212}{arXiv:2505.00212}.
\bibitem{zhou26} Z.~Zhou and M.~Kocaoglu. Towards completeness in causal discovery from soft interventions with known targets. \href{https://proceedings.mlr.press/v306/zhou26s.html}{\emph{ICML}}, PMLR 306:165069--165094, 2026.
\bibitem{zhousun2026} L.~Zhou and X.~Sun. Sharp bounds for posterior causal attribution given complete factual records. \href{https://arxiv.org/abs/2611.11307}{arXiv:2611.11307}, 2026.
\bibitem{zhu2026} Y.~Zhu and P.~Pu. TelemetrySuffBench: is agent telemetry sufficient for failure-origin diagnosis? \href{https://arxiv.org/abs/2608.07899v1}{arXiv:2608.07899v1}, 2026.
\bibitem{zinkevich2006} M.~Zinkevich, M.~Bowling, N.~Bard, M.~Kan and D.~Billings. Optimal unbiased estimators for evaluating agent performance. \emph{AAAI}, pages 573--578, 2006.

\end{thebibliography}
